\pdfoutput=1
\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,left=29mm,right=29mm,top=30mm,bottom=30mm]{geometry}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{booktabs,array,enumitem}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\usepackage[hyphens]{url}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,
  bookmarksnumbered=true,pdflang={en},
  pdftitle={Stationary digit transfer for factorial ratios and supercongruences at double Hasse roots},
  pdfauthor={Santiago Pineda Montoya}]{hyperref}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}

\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{introtheorem}{Theorem}

\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\A}{\mathcal A}
\newcommand{\B}{\mathcal B}
\newcommand{\U}{\mathcal U}
\newcommand{\V}{\mathcal V}
\newcommand{\Lcal}{\mathcal L}
\newcommand{\Fr}{\mathfrak F}

\newcommand{\dd}{\mathrm d}
\newcommand{\leg}[2]{\left(\frac{#1}{#2}\right)}
\renewcommand{\epsilon}{\varepsilon}
\begin{document}
\begingroup
\setbox0=\hbox{\normalfont\small\rmfamily X\textsc{X}\texttt{X}\textit{X}\textbf{X} \(X_1^2\)
 \footnotesize X\textsc{X}\textit{X}\texttt{X} \(X_1^2\)
 \scriptsize X\textsc{X}\textit{X}\texttt{X} \(X_1^2\)}
\endgroup

\title[Stationary digit transfer for factorial ratios]{Stationary digit transfer for factorial ratios\\ and supercongruences at double Hasse roots}

\author{Santiago Pineda Montoya}
\address{Universidad Nacional de Colombia, Medell\'in, Colombia}
\email{sapinedamo@unal.edu.co}

\date{December 9, 2026}


\begin{abstract}
We construct a stationary digit operator for balanced factorial ratios and determine its integral decomposition in the four elliptic hypergeometric signatures at a double Hasse root. At every odd prime and arbitrary factorial scale we classify the integral digit interpolants and compute their Gauss norms; the criterion is strictly stronger than Landau's integrality criterion. At a double root, where the first truncation vanishes, the normalized operator is conjugate over $\Z_p$ to the direct sum of a rank-three involution and the contraction $Q(x)\mapsto p^2Q(px)$, so that normalized blocks at heights $a$ and $a+2$ agree modulo $p^{2a+1}$, and modulo $p^{2a+2}$ for affine weights, at every offset. For two parameters of discriminant $-7$, an explicit degree-two endomorphism identifies the affine weights $65x+8$ and $63x+8$ with the product of the two complex multiplication eigenlines. The resulting one-step block congruence holds modulo $p^{2a+2}$ at every height $a$ and every offset, at every prime greater than seven, including the ramified quartic parameter at thirteen. In the quartic family the law also holds at five, with an exact valuation at every offset and height. At thirteen we identify the exact prefix valuation and two classes of offsets giving excess block precision. At inert primes it raises the modulus $p^2$ known from the work of Chisholm, Deines, Long, Nebe and Swisher to $p^3$ at height one. Together with Sun's split-prime evaluations, it completes the proof of all six height-one clauses of Z.-H. Sun's Conjectures 2.23 and 2.24 at their stated precisions; the affine evaluations at inert primes reach the third power of $p$, and the four inert polynomial evaluations are derived independently. At inert primes we compare three models of the same elliptic curve and determine their common Frobenius coefficient by an auxiliary central binomial sum. The resulting three initial moments determine every polynomial moment at the precision of the corresponding branch. For the quartic series at base $648$ we prove the affine one-step law at every prime greater than seven, reduce Z.-W. Sun's Euler-number congruence for an arbitrary multiplier to its first case, and prove that congruence at the primes five and seven.
\end{abstract}

\maketitle

\section{Factorial blocks and the main results}\label{sec:intro}
For a prime $p$ and a nonnegative integer $a$, a sum truncated at $p^a$ can be separated according to the last base-$p$ digit of its index. For a factorial ratio one must therefore compare the term at each nonnegative integer $k$ with the term at $pk+r$, where the digit $r$ ranges from $0$ to $p-1$. The first question is whether that change is represented by an integral power series on the entire closed $p$-adic unit disc. The second is what successive digit removals do to a weighted sum. At two specific parameters the answer gives all six height-one clauses of Z.-H. Sun's Conjectures 2.23 and 2.24, three in each conjecture (Theorem~\ref{th:all-sun}), and a recurrence at every height for their two affine weights (Theorem~\ref{th:cm-main}).

\subsection{Notation}
The objects below are used throughout. Table~\ref{tab:symbols} lists the symbols that occur in more than one section, with the place where each is introduced. Each later section introduces its own auxiliary symbols, and a symbol introduced inside a proof is local to that proof. Sans-serif letters such as $\mathsf b_j$, $\mathsf c$, $\mathsf P$, $\mathsf Q$ denote fixed auxiliary quantities and are distinct from the corresponding italic letters.

\paragraph{Factorial ratios and valuations.}
Let $L\ge1$ be an integer. Let $e_1,\ldots,e_L$ be integers satisfying $\sum_{\ell=1}^L\ell e_\ell=0$ and, for every nonnegative integer $n$, set
\[
 g_n=\prod_{\ell=1}^L((\ell n)!)^{e_\ell},\qquad
 c_b=\sum_{\substack{1\le\ell\le L\\ b\mid\ell}}e_\ell\quad (2\le b\le L).
\]
The equation on the exponents is the balance condition: the total coefficient of $n$ in the numerator factorial arguments equals that in the denominator. For example $g_n=(3n)!/((2n)!n!)$ has $(e_1,e_2,e_3)=(-1,-1,1)$ and $c_2=-1$, $c_3=1$. Landau's integrality criterion uses the values of the step function $y\mapsto\sum_{\ell}e_\ell\lfloor\ell y\rfloor$; Bober gives the criterion and its one-variable specialization in \cite[Theorem~3.1 and Lemma~3.2]{Bober}. The integers $c_b$ above measure individual jumps of that function. Section~\ref{sec:digits} derives the additional condition they impose on individual digit quotients.

We have $g_0=1$. Fix a prime $p>\max(7,L)$; this standing hypothesis is relaxed in Section~\ref{subsec:any-prime}, and smaller-prime specializations are stated explicitly when used below. Use $\Q_p$ for the $p$-adic field, $\Z_p$ for its valuation ring and $\F_p$ for its residue field. Write $v_p$ for the valuation with $v_p(p)=1$, $v_p(0)=+\infty$, and $|c|_p=p^{-v_p(c)}$. We write $\F_{p^2}$ for the quadratic extension of $\F_p$. A bar denotes reduction modulo $p$. Congruences in a power-series lattice are coefficientwise in its specified basis. For an indeterminate $t$ we write $\theta_t=t\,\dd/\dd t$. For a series $G$ in $x$, $[x^j]G$ denotes its coefficient of $x^j$. In digit sums $\sum_{r<p}$ means $\sum_{r=0}^{p-1}$. Heights, offsets and polynomial degrees used as indices are nonnegative integers. For an integer $n$ and an odd prime $p$, $\leg np$ is the Legendre symbol; the same notation is used for a rational number $n$ that is a $p$-adic unit. The letter $X$ denotes a polynomial indeterminate in Sections~\ref{sec:intro}, \ref{sec:finite}, \ref{sec:red} and~\ref{sec:blocks}; in Sections~\ref{sec:frob}, \ref{sec:cm} and~\ref{sec:othermoments} the letters $X,Y$ denote affine coordinates on elliptic curves. The printed symbols $F_p$ (the first truncation in the variable $z$, Section~\ref{sec:red}) and $\F_p$ (the residue field) are distinct.

\paragraph{Analytic weights.}
Write $\A=\Z_p\langle x\rangle$ for the restricted power series $\sum_{j\ge0} f_jx^j$ with $f_j\in\Z_p$ and $f_j\to0$. We give $\A$ the Gauss norm $\|\sum f_jx^j\|=\sup_j|f_j|_p$. This is the unit ball of the one-variable Tate algebra; the restricted-series definition and the Gauss norm are given in Bosch \cite[\S2.2, Definition~2 and the paragraph following it]{Bosch}. For $t\in\Z_p$ each series in $\A$ converges at $t$, since $|f_jt^j|_p\le |f_j|_p\to0$, and its value has absolute value at most its Gauss norm. The lattice of weights is
\[
 \B=\Z_p+\Z_p x+p\A .
\]
Equivalently the constant and linear coefficients are arbitrary, and all higher coefficients belong to $p\Z_p$. Set $\iota_0=\iota_1=0$, $\iota_j=1$ for $j\ge2$ and $\mathsf b_j=p^{\iota_j}x^j$. Each element of $\B$ is uniquely a convergent combination of the $\mathsf b_j$ with coefficients in $\Z_p$ tending to zero; these coefficients are its \emph{coordinates}, and the norm on $\B$ is the supremum of their absolute values. In particular $px^2$ has a nonzero class in $\B/p\B$, although its image in $\A/p\A$ is zero.

At the prime $p$, the $r$th digit quotient is the function $k\mapsto g_{pk+r}/g_k$ on the nonnegative integers, $0\le r<p$. An integral interpolant means a single $\Phi_r\in\A$ satisfying $\Phi_r(k)=g_{pk+r}/g_k$ at every nonnegative integer $k$. In particular the multiplicities of $p$ in the quotient are part of the interpolation problem.

\subsection{Digit interpolation}
Landau's criterion decides when every $g_n$ is an integer, that is, when the step function $\sum_\ell e_\ell\lfloor\ell y\rfloor$ is nonnegative \cite[Theorem~3.1]{Bober}. The first result asks for more: a single integral power series on the closed unit disc that interpolates each digit quotient. The answer is governed by the individual jumps $c_b$ rather than by the cumulative step function.

\begin{introtheorem}[Classification of integral digit interpolation]\label{th:class}
All $p$ digit quotients have interpolants $\Phi_r\in\A$ if and only if $c_b\ge0$ for every $2\le b\le L$. If any $c_b<0$, the last digit quotient is unbounded on the nonnegative integers. When all $c_b\ge0$, each $g_n$ is an integer. The condition $c_b\ge0$ for all $b$ is strictly stronger than Landau's criterion for the integrality of all $g_n$ \cite[Theorem~3.1]{Bober}: the ratio $\binom{3n}{n}$ satisfies Landau's criterion but has $c_2=-1$.
\end{introtheorem}
The example $\binom{3n}{n}$ is worked out in Example~\ref{ex:bad}. Corollary~\ref{cor:individual-digit} gives the sharper test for a specified $r$, including the order of each possible pole. Theorem~\ref{th:odd-digits} treats every odd prime and every factorial scale $L$ and computes the exact Gauss norm of the interpolant even when $p\le L$.

\subsection{Blocks and the stationary transfer operator}
From now on, except in Section~\ref{sec:digits}, assume $c_b\ge0$ for every $2\le b\le L$. Define the first truncation $H_p(w)=\sum_{r=0}^{p-1}g_rw^r$. Call a residue $\bar w\in\F_p^\times$ a \emph{double Hasse root} if $H_p(\bar w)=\theta_wH_p(\bar w)=0$ in $\F_p$. Since $\bar w$ is a unit, the second equation is equivalent to $H_p'(\bar w)=0$, so this definition asks for root multiplicity at least two in the reduced truncation. Let $w\in\Z_p^\times$ be any lift, let $\omega$ be the unique $(p-1)$st root of unity lifting $\bar w$, and write $u=w/\omega$. To see existence and uniqueness of this Teichm\"uller representative, reduce $X^{p-1}-1$ at $\bar w$. Fermat's theorem gives zero and the derivative $(p-1)\bar w^{p-2}$ is nonzero, so Hensel's lemma gives exactly one lift in this residue class. Consequently $u\equiv1\pmod p$. For $\varkappa\in1+p\Z_p$, put $U_\varkappa(x)=\exp(x\log\varkappa)$; the notation $\varkappa^x$ is also used for $U_\varkappa(x)$. Here we use $\log(1+y)=\sum_{j\ge1}(-1)^{j-1}y^j/j$ and $\exp(y)=\sum_{j\ge0}y^j/j!$. Both series converge here: $v_p((\varkappa-1)^j/j)\ge j-v_p(j)$ for the logarithm and $v_p((x\log\varkappa)^j/j!)\ge j-v_p(j!)$ on $|x|_p\le1$. The latter bound tends to infinity since $v_p(j!)=\sum_{i\ge1}\lfloor j/p^i\rfloor\le j/(p-1)$. For integral $n\ge0$ the exponential gives $U_\varkappa(n)=\varkappa^n$. This is the continuous interpolation of the powers in Conrad \cite[Theorem~2.1 and Definition~2.2]{Conrad}. For each $f\in\B$, write $\widetilde f=U_u f$ for the weight incorporating the chosen lift. For $a,m\ge0$, put
\begin{equation}\label{eq:block}
 I_{a,m}=\sum_{mp^a\le n<(m+1)p^a}g_n w^n f(n),\qquad
 B_a(m)=\frac{I_{a,m}}{p^a g_m\omega^m}.
\end{equation}
Thus height $a$ means a block of length $p^a$, starting at $mp^a$. At height zero the sum has just the summand $g_m w^m f(m)$, so $B_0(m)=u^m f(m)$. The division by $g_m$ takes place in $\Q_p$, even when $p\mid g_m$. Integrality of the normalized block under the hypotheses below is part of the conclusion. For an integer $h\ge1$, precision $p^h$ relative to a block means precision modulo $p^h$ on its normalized value $B_a(m)$. For $t\in\Z_p$ define
\begin{equation}\label{eq:transfer}
 T_t f(x)=\sum_{r=0}^{p-1}t^r\Phi_r(x)f(px+r),\qquad C=p^{-1}T_\omega .
\end{equation}
\begin{introtheorem}[All heights, all offsets]\label{th:station}
At a double Hasse root, $C$ preserves $\B$ and
\[
 B_a(m)=(C^a\widetilde f)(m)\qquad(a,m\ge0).
\]
The reduction of $C$ on $\B/p\B$ has image in the three-dimensional span of $1,x,px^2$. There is a $C$-stable decomposition into a free summand of rank at most three on which $C$ is invertible and a complementary summand on which its powers tend to zero in operator norm. For every $h\ge1$, relative precision $p^h$ at every positive height is computed by a fixed matrix of dimension $2(h+2)$ after the first step.
\end{introtheorem}
There is no bound on $a$ or $h$ in Theorem~\ref{th:station}. Beukers and Vlasenko construct a unit-root crystal from the Cartier operator when a Hasse--Witt matrix is invertible \cite[Theorem~4.3]{BV}. At a double Hasse root the first truncation $H_p$, which plays the role of the Hasse invariant in the four families below, vanishes together with its derivative; Theorem~\ref{th:station} supplies a finite-rank invertible part in this degenerate situation.

\subsection{The four elliptic signatures}
In the four special families below $d$ denotes the signature and $N$ the integer scale shown in its row. Write $(t)_n=t(t+1)\cdots(t+n-1)$, with $(t)_0=1$. Each row satisfies
$g_n=N^n\prod_{i=1}^3(\alpha_i)_n/(n!)^3$, where
$(\alpha_1,\alpha_2,\alpha_3)=(1/2,1/d,1-1/d)$.
\begin{center}
\begin{tabular}{ccl}
\toprule $d$ & $N$ & $g_n$ \\ \midrule
2 & 64 & $\binom{2n}{n}^{3}$ \\
3 & 108 & $\binom{2n}{n}^{2}\binom{3n}{n}$ \\
4 & 256 & $(4n)!/(n!)^{4}$ \\
6 & 1728 & $(6n)!/((3n)!(n!)^{3})$ \\ \bottomrule
\end{tabular}
\end{center}
\begin{introtheorem}[Integral diagonalization]\label{th:main}
Let $p>7$, take a row of the table, and let $\bar w$ be a double Hasse root. Then $1-N\bar w\ne0$. Put
$\chi_{\rm H}=-\leg{1-N\bar w}{p}\in\{1,-1\}$. Over $\Z_p$, $C$ on $\B$ is conjugate by a bounded isomorphism with bounded inverse to
\[
  \operatorname{diag}(1,-1,\chi_{\rm H})\ \oplus\ \big(Q(x)\longmapsto p^2Q(px)\text{ on }\A\big).
\]
In particular, for every lift $w$, every $m,a\ge0$ and every $f\in\B$,
\begin{align}
 B_{a+2}(m)&\equiv B_a(m)\pmod{p^{2a+1}},\label{eq:basebound}\\
 B_{a+2}(m)&\equiv B_a(m)\pmod{p^{2a+2}}
       \qquad\text{if }f(x)=\lambda_1x+\lambda_0,\quad \lambda_1,\lambda_0\in\Z_p.\label{eq:affbound}
\end{align}
\end{introtheorem}
For example, if $m=0$ and $f(x)=\lambda_1x+\lambda_0$, the normalized sum at \emph{every} even height is $\lambda_0\bmod p^2$ and at every odd height it is the height-one value modulo $p^2$. At each fixed offset the two parity subsequences converge $p$-adically. Their limits and the full error term are given in \eqref{eq:spectralblocks}. Chisholm, Deines, Long, Nebe and Swisher \cite{Chisholm} work with the same four families at complex multiplication parameters and at height one. In Theorem~\ref{th:main} the parameter is any double Hasse root in $\F_p^\times$, and the conclusion covers every height, every offset and every weight in $\B$.

\subsection{The two parameters of discriminant \texorpdfstring{$-7$}{-7}}
Sun's Conjectures 2.23 and 2.24 \cite{Sun} concern the quartic and sextic rows at the parameters $w_4=-1/3969$ and $w_6=-1/3375$, at which the associated elliptic curves have complex multiplication by the order of discriminant $-7$. Their affine clauses are instances of Zudilin's prediction that Ramanujan-type supercongruences hold modulo $p^3$ \cite{Zudilin}; see also \cite[Remark~1]{Chisholm}. The full statements are recalled in Section~\ref{subsec:sun-statements}.

\begin{introtheorem}[The two linear weights at discriminant $-7$]\label{th:cm-main}
Let $p>7$ be a prime and define $A_4=65$, $A_6=63$,
$w_4=-1/3969$, $w_6=-1/3375$ and
$\chi_4=\leg{p}{7}$, $\chi_6=\leg{-15}{p}$.
For $d\in\{4,6\}$ let $g_n$ be the factorial ratio of signature $d$ in the table. Then
\begin{equation}\label{eq:two-cm}
 \sum_{n=0}^{p-1}(A_d n+8)g_n w_d^n\equiv 8\chi_d p \pmod{p^3}.
\end{equation}
Let $B_a(m)$ be the normalized block of \eqref{eq:block} with $w=w_d$ and $f(x)=A_d x+8$. Then $B_a(m)\in\Z_p$ for every $a,m\ge0$, and
\begin{equation}\label{eq:step-cm}
 B_{a+1}(m)\equiv\chi_d B_a(m)\pmod{p^{2a+2}}\qquad(a,m\ge0).
\end{equation}
In particular $I_{a,0}\equiv8\chi_d^a p^a\pmod{p^{a+2}}$ for every $a\ge0$. At the inert primes $p\equiv3,5,6\pmod7$, congruence \eqref{eq:two-cm} improves the modulus $p^2$ of Chisholm, Deines, Long, Nebe and Swisher \cite[Theorem~1]{Chisholm} to $p^3$; at the split primes $p\equiv1,2,4\pmod7$ it is due to Sun \cite[Theorems~4.10 and 5.6]{SunSplit}. The cited evaluations give $a=m=0$. Equation~\eqref{eq:step-cm} includes every height and offset in the stated domains.
For $d=4$ the block law also extends to $p=5$; the exact valuations are given in Theorem~\ref{th:quartic-five}.
\end{introtheorem}
For the sextic row Beukers' modular method gives \eqref{eq:two-cm} at split primes up to a sign that is left undetermined \cite[Theorem~1.26]{Beukers}; in the account of the known cases modulo $p^3$ by Babei, Roy, Swisher, Tobin and Tu \cite[Section~6]{Babei}, the result quoted from Beukers concerns ordinary primes. Sun's statements concern height one only. Proposition~\ref{prop:eigenweight} proves \eqref{eq:step-cm} at regular inert primes, Theorem~\ref{th:quartic-thirteen} at the ramified quartic parameter $p=13$, and Proposition~\ref{prop:splitstep} at split primes; Remark~\ref{rem:split-from-p2} observes that the method also recovers the split case of \eqref{eq:two-cm} modulo $p^3$ from its form modulo $p^2$ in \cite[Theorem~1]{Chisholm}.

\begin{introtheorem}[Sun's Conjectures 2.23 and 2.24]\label{th:all-sun}
All three height-one clauses of each of \cite[Conjectures 2.23 and 2.24]{Sun} hold for every prime in its original domain ($p>7$, with $p\ne13$ in Conjecture~2.23). At split primes ($p\bmod7\in\{1,2,4\}$) the affine, quadratic and cubic weights are evaluated modulo $p^3$. At inert primes ($p\bmod7\in\{3,5,6\}$) the affine weights are evaluated modulo $p^3$ and the quadratic and cubic weights modulo $p^2$. The affine right sides are given in \eqref{eq:two-cm}. The four moment right sides in each branch are given in \eqref{eq:split-table} and \eqref{eq:inert-table}. At split primes the six clauses follow from the evaluations of Sun \cite[Theorems~4.10 and 5.6]{SunSplit} and of Sun and Ye \cite[Theorems~1.8 and 1.16]{SunYeSplit} through Sun's finite-difference identities \cite[Theorem~2.2]{SunSplit}. At inert primes the two affine clauses were known modulo $p^2$ \cite[Theorem~1]{Chisholm}, and the four moment clauses were obtained in the earlier manuscript \cite[Section~5]{R11}.
\end{introtheorem}
The split clauses are therefore not new in substance: the mechanism is the one Sun describes in \cite[Remarks~4.1 and 5.1]{SunSplit}, and Section~\ref{ssec:splitmom} carries out the computation for the two parameters. Theorem~\ref{th:all-sun} supplies the third digit in the two inert affine clauses left open in \cite[Section~5]{R11}. Its four inert moment formulas give a second derivation of the earlier table. For the inert moments, Sections~\ref{subsec:three-marks}--\ref{subsec:inert-eval} compare three CM fibres and fix their common Frobenius coefficient by the finite sum $R_7(p)=\sum_{k=0}^{(p-1)/2}\binom{2k}{k}^{3}/(k+1)$. Section~\ref{subsec:648} treats the three clauses of Conjecture~2.6 at base $648$. Its two polynomial clauses follow from evaluations of Sun and of Sun and Ye \cite{SunForms,SunSplit,SunYeSplit}. The new results there, collected in Theorem~\ref{th:648}, are the affine one-step law at every prime $p>7$, the reduction of Z.-W.~Sun's Euler-number congruence for an arbitrary multiplier \cite[Conjecture~23, Eq.~(2.24)]{SunOpen2019} to its first case, and the proof of that congruence at $p=5$ and $p=7$ in Appendix~\ref{app:648}. Corollary~\ref{cor:648-euler} gives the evaluation of the remaining residue at $p>7$ using the identity of \cite[Theorem~11.2]{BlocksCM} as its sole input from the companion manuscript. Theorems~\ref{th:class}--\ref{th:all-sun} are independent of that identity.

\subsection{Relation to earlier work}
The factorial-valuation criterion of Landau and its relation to step functions and hypergeometric series are discussed by Bober~\cite[\S3]{Bober}. Theorem~\ref{th:class} asks in addition for integral closed-disc interpolation of each quotient. Dwork's construction of $p$-adic periods~\cite{Dwork} and the account of hypergeometric Frobenius structures by Kedlaya~\cite{Kedlaya} provide the setting for the finite quotient of Section~\ref{sec:quot}. Beukers and Vlasenko~\cite[Theorem~4.3]{BV} construct a unit-root crystal using the Cartier operator under an invertible Hasse--Witt matrix hypothesis. At a double root in the four signatures the normalization $p^{-1}T_\omega$ gives an invertible action of rank three on the integral quotient constructed in Section~\ref{sec:quot}. Chisholm, Deines, Long, Nebe and Swisher~\cite{Chisholm} treat the four elliptic families and hypergeometric congruences at complex multiplication parameters; the integral lattice of Theorem~\ref{th:main} also records arbitrary offsets, analytic weights and a contracting summand with explicitly known action. The weighted height-one congruences in Sun~\cite{Sun} motivate the applications in Sections~\ref{sec:blocks}--\ref{sec:othermoments}. Zudilin formulated the general expectation that Ramanujan-type supercongruences hold modulo $p^3$ \cite{Zudilin}; Beukers' modular approach proves many of them at primes that split in the CM field \cite{Beukers}, and Babei et al.\ survey the known cases and the supersingular ones \cite[Sections~2, 6 and 7]{Babei}. At the two parameters of Theorem~\ref{th:cm-main}, the proof uses the actual mixed CM class in the de Rham basis. This yields the extra digit at height one and the modulus of the one-step identity at every higher height.

With $m=0$, the one-step law \eqref{eq:step-cm} reads
\[
 \sum_{n=0}^{p^{a+1}-1}(A_dn+8)g_nw_d^n\equiv\chi_d\,p\sum_{n=0}^{p^{a}-1}(A_dn+8)g_nw_d^n\pmod{p^{3a+3}}\qquad(a\ge0).
\]
Congruences of this shape, in which the truncation at $p^{a+1}$ is compared with a fixed multiple of the truncation at $p^{a}$, are the Dwork-type supercongruences that Swisher conjectured for the Ramanujan-type series of van Hamme \cite{Swisher}; Guo and Zudilin proved several of them through $q$-analogues \cite{GuoZudilin}. Theorem~\ref{th:cm-main} gives the statement of this type for the two series of discriminant $-7$, at inert as well as split primes, and in the stronger form \eqref{eq:step-cm} for every offset $m$.

\subsection{Method of proof}\label{subsec:method}
The proofs have three layers. Figure~\ref{fig:dependencies} records which statement uses which.

\smallskip\noindent\emph{The digit operator and its finite quotient.} The digit quotients $g_{pk+r}/g_k$ are interpolated by explicit series $\Phi_r$ (Lemma~\ref{lem:analytic}, Corollary~\ref{cor:est}); this proves Theorem~\ref{th:class}. Separating the last digit of the summation index turns a block of length $p^{a}$ into the $a$th iterate of $C=p^{-1}T_\omega$ applied to the weight, which proves Theorem~\ref{th:station} (Section~\ref{sec:finite}). Write $q=\sum_{b=2}^L c_b\#\{1\le a<b:\gcd(a,b)=1\}$ for the number of jumps counted with multiplicity and $N=\prod_{\ell=1}^L\ell^{\ell e_\ell}$. In the quotient construction we assume $q\ge1$ and $1-N\omega\in\Z_p^\times$. The first-order recurrence of $g_n$ gives an operator $K_t$ with $T_tK_tP=p^qK_{t^p}[\Phi_0(x)P(px)]$ for $P\in\A$; hence $T_\omega$ preserves the image of $K_\omega$, acts on it in the coordinates $Q\mapsto K_\omega[D_0Q]$, where $D_0=\prod_{i\ge0}\Phi_0(p^ix)$, as the contraction $Q(x)\mapsto p^qQ(px)$, and descends to the quotient $\A/K_\omega\A$, which is free of rank $q$ (Proposition~\ref{prop:kernel}).

\smallskip\noindent\emph{The Frobenius structure of the quotient.} For the four elliptic signatures $q=3$. The reduction of $C$ modulo $p$ is computed from the truncated hypergeometric series and its jets; Clausen's formula and a bilinear identity show that at a double Hasse root this reduction has characteristic polynomial $(X^2-1)(X-\chi_{\rm H})$ (Lemma~\ref{lem:clausen}, Lemma~\ref{lem:gram}, Proposition~\ref{prop:matrix}). The matrix $\Fr(w)$ of $T_w$ on the quotient satisfies the equation of a Frobenius structure for the hypergeometric equation, with explicit determinant and Gram identity (Lemma~\ref{lem:over}). Since that equation is the symmetric square of the Picard--Fuchs equation of an elliptic family (Lemmas~\ref{lem:symsq} and~\ref{lem:PF}), $\Fr$ is a constant multiple of the inverse of the geometric Frobenius (Lemma~\ref{lem:compare}). The Hasse bound and the reduction modulo $p$ then give $\Fr(\omega)^2=p^2I$ at a double Hasse root (Lemma~\ref{lem:geometric}, Proposition~\ref{prop:invol}). Combined with the contraction on $K_\omega\A$, this is Theorem~\ref{th:main} (Lemma~\ref{lem:structure}).

\smallskip\noindent\emph{The complex multiplication input.} At the two parameters of discriminant $-7$ an explicit endomorphism of degree two has two eigenlines on de Rham cohomology, and the row $(8,A_d,0)$ of the weight $A_dx+8$ spans their product (Section~\ref{subsec:cm-lines}). The Frobenius permutes the two eigenlines, so this row is an eigenrow of the closed Frobenius $F_{\rm cl}(w)$ (Lemma~\ref{lem:one-step-cm}). The three cases of Theorem~\ref{th:cm-main} differ in how the eigenvalue is found and in how the eigenrow is converted into a block congruence.
\begin{itemize}[leftmargin=2em]
\item At inert primes with $1-Nw$ a unit, the parameter is a double Hasse root, the eigenvalue is $\chi_{\rm H}\,p$ by the reduction modulo $p$, and Theorem~\ref{th:main} gives the one-step law (Proposition~\ref{prop:eigenweight}).
\item At split primes the constant weight has $(T_\omega 1)(0)=H_p(\omega)\in\Z_p^\times$ by the split evaluations of Section~\ref{ssec:splitmom}, so $(C1)(0)=H_p(\omega)/p$ is not integral. The determinant of $\Fr$ shows that the eigenvalue is $p$ times a sixth root of unity, Sun's evaluation modulo $p^2$ identifies the root, and the contraction on $K_\omega\A$ gives the one-step law directly (Proposition~\ref{prop:splitstep}).
\item At $p=13$ and $p=5$ in the quartic case the parameter lies in the residue disc of the singular point $z=1$. The division is carried out at $z=1$ itself, where it leaves a linear remainder; this remainder is a pair of periods and vanishes for the eigenvalue of the mixed line, by analytic continuation of the comparison of Lemma~\ref{lem:compare} over the branch disc (Proposition~\ref{prop:branch}). A finite computation identifies the eigenvalue and the quotient (Theorems~\ref{th:quartic-thirteen} and~\ref{th:quartic-five}).
\end{itemize}
For Theorem~\ref{th:all-sun}, two telescoping identities reduce the quadratic and cubic moments to the constant and linear moments and one further sum (Section~\ref{subsec:findiff}). At split primes these inputs are evaluations of Sun and of Sun and Ye (Section~\ref{ssec:splitmom}). At inert primes choose generators $\eta_1,\eta_2$ of the two CM eigenlines as normalized in Section~\ref{subsec:three-marks}. The closed Frobenius acts on the three classes $\eta_1^2,\eta_1\eta_2,\eta_2^2$ by an antidiagonal matrix with a single unknown entry, the same for three isomorphic fibres of signatures $2,4,6$, and the fibre of signature two expresses that entry through $R_7(p)$ (Lemmas~\ref{lem:aux}--\ref{lem:firstcol}, Proposition~\ref{prop:inertmom}). Base $648$ is treated by the same eigenrow argument at $p>7$, by Proposition~\ref{prop:branch} at $p=7$ and by a direct regular argument at $p=5$ (Theorem~\ref{th:648}, Proposition~\ref{prop:648-small}); the evaluation of the Euler-number residue at $p>7$ uses one identity from \cite{BlocksCM} and the congruence of Chen, Xie and He \cite{ChenXieHe} (Corollary~\ref{cor:648-euler}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
  font={\scriptsize\hyphenpenalty=10000 \exhyphenpenalty=10000 },
  box/.style={draw, rounded corners=1.5pt, align=center, text width=29mm, inner sep=1.8pt, minimum height=13.5mm},
  main/.style={box, very thick, fill=black!7},
  ext/.style={box, dashed},
  arr/.style={-{Stealth[length=1.7mm]}, semithick},
  x=38mm, y=-19.5mm]
\node[box]  (digits) at (0,0) {Digit interpolants $\Phi_r$\\ Lemma~\ref{lem:analytic}, Cor.~\ref{cor:est}};
\node[main] (thA)    at (1,0) {Theorem~\ref{th:class}};
\node[box]  (blocks) at (2,0) {Blocks are $C^a\widetilde f$, $C=p^{-1}T_\omega$\\ Section~\ref{sec:finite}};
\node[main] (thB)    at (3,0) {Theorem~\ref{th:station}};
\node[box]  (kernel) at (0,1) {Kernel $K_t$, finite quotient\\ Proposition~\ref{prop:kernel}};
\node[box]  (frob)   at (1,1) {$\Fr(w)$: determinant, Gram identity\\ Lemma~\ref{lem:over}};
\node[box]  (red)    at (2,1) {Reduction $M_w$ modulo $p$\\ Lemmas~\ref{lem:clausen}, \ref{lem:gram}; Prop.~\ref{prop:matrix}};
\node[box]  (comp)   at (0,2) {Elliptic families; $\Fr=\mathsf c\,\Xi_{\rm geom}^{-1}$\\ Lemmas~\ref{lem:symsq}--\ref{lem:compare}};
\node[box]  (invol)  at (1,2) {$\Fr(\omega)^2=p^2I$\\ Lemma~\ref{lem:geometric}, Prop.~\ref{prop:invol}};
\node[box]  (struct) at (2,2) {Two summands of $\B$\\ Lemma~\ref{lem:structure}};
\node[main] (thC)    at (3,2) {Theorem~\ref{th:main}\\ Corollary~\ref{cor:sign-test}};
\node[box]  (branch) at (0,3) {Division at $z=1$\\ Lemmas~\ref{lem:branch-solutions}--\ref{lem:constant}, Prop.~\ref{prop:branch}};
\node[box]  (mixed)  at (1,3) {Mixed CM line is an eigenrow of $F_{\rm cl}$\\ Section~\ref{subsec:cm-lines}, Lemma~\ref{lem:one-step-cm}};
\node[box]  (eig)    at (2,3) {One step, regular inert primes\\ Proposition~\ref{prop:eigenweight}};
\node[box]  (inert)  at (3,3) {Inert moments\\ Lemmas~\ref{lem:aux}--\ref{lem:firstcol}, Prop.~\ref{prop:inertmom}};
\node[ext]  (extb)   at (0,4) {\cite[Thm.~5.3]{SunSplit}, \cite[Thm.~11.2]{BlocksCM}, \cite{ChenXieHe}};
\node[box]  (b648)   at (1,4) {Base $648$\\ Theorem~\ref{th:648}, Prop.~\ref{prop:648-small}, Cor.~\ref{cor:648-euler}};
\node[box]  (split)  at (2,4) {One step, split primes\\ Proposition~\ref{prop:splitstep}};
\node[ext]  (sun)    at (3,4) {Split evaluations of Sun and Sun--Ye \cite{SunSplit,SunYeSplit}};
\node[box]  (small)  at (0,5) {$p=13$ and $p=5$\\ Theorems~\ref{th:quartic-thirteen}, \ref{th:quartic-five}};
\node[main] (thD)    at (2,5) {Theorem~\ref{th:cm-main}};
\node[main] (thE)    at (3,5) {Theorem~\ref{th:all-sun}};
\draw[arr] (digits) -- (thA);
\draw[arr] (digits.north) to[bend left=16] (blocks.north);
\draw[arr] (blocks) -- (thB);
\draw[arr] (digits) -- (kernel);
\draw[arr] (blocks) -- (red);
\draw[arr] (kernel) -- (frob);
\draw[arr] ([xshift=4mm]frob.south west) -- ([xshift=-4mm]comp.north east);
\draw[arr] ([xshift=4mm]red.south west) -- ([xshift=-4mm]invol.north east);
\draw[arr] (red) -- (struct);
\draw[arr] (comp) -- (invol);
\draw[arr] (invol) -- (struct);
\draw[arr] (struct) -- (thC);
\draw[arr] (comp) -- (branch);
\draw[arr] ([xshift=-4mm]comp.south east) -- ([xshift=4mm]mixed.north west);
\draw[arr] (invol) -- (mixed);
\draw[arr] (struct) -- (eig);
\draw[arr] ([xshift=4mm]thC.south west) -- ([xshift=-4mm]eig.north east);
\draw[arr] (mixed) -- (branch);
\draw[arr] (mixed) -- (eig);
\draw[arr] (eig) -- (inert);
\draw[arr] (mixed) -- (b648);
\draw[arr] ([xshift=-4mm]branch.south east) -- ([xshift=4mm]b648.north west);
\draw[arr] (extb) -- (b648);
\draw[arr] (split) -- (b648);
\draw[arr] (eig) -- (split);
\draw[arr] (sun) -- (split);
\draw[arr] ([xshift=4mm]inert.south west) -- ([xshift=-4mm]split.north east);
\draw[arr] (split) -- (thD);
\draw[arr] (sun) -- (thE);
\draw[arr] (thD) -- (thE);
\draw[arr] (small) -- (thD);
\draw[arr, rounded corners=2pt] (inert.east) -- ++(2.2mm,0) |- (thE.east);
\draw[arr, rounded corners=2pt] (branch.west) -- ++(-2.2mm,0) |- (small.west);
\end{tikzpicture}
\caption{Dependencies among the main statements. Shaded boxes are the theorems of Section~\ref{sec:intro}; dashed boxes are results taken from other works. An arrow means that the statement at its tail, or a step of its proof, is used in the proof of the statement at its head; arrows that follow by composition are omitted. The input from \cite{BlocksCM} in the base-$648$ box is required only for Corollary~\ref{cor:648-euler}.}\label{fig:dependencies}
\end{figure}

\subsection{Organization}
The method and dependency diagram are in Section~\ref{subsec:method}. Section~\ref{sec:digits} constructs the digit interpolants and proves Theorem~\ref{th:class}. Example~\ref{ex:valuation-one} shows why classification alone does not imply the extra power of $p$ at a double root. Section~\ref{sec:finite} assembles them into the transfer operator and proves Theorem~\ref{th:station}. Section~\ref{sec:quot} constructs the finite quotient and its contracting kernel. Sections~\ref{sec:red} and~\ref{sec:frob} compute the reduction of the quotient modulo $p$ and its Frobenius structure for the four elliptic signatures, and Section~\ref{subsec:structure} combines them to prove Theorem~\ref{th:main}. Example~\ref{ex:seventeen} contrasts the signs at $17$. Section~\ref{sec:cm} proves Theorem~\ref{th:cm-main} at inert primes, develops the division at a branch point (Section~\ref{subsec:branch}) and applies it to the quartic parameter at the primes $13$ and $5$. Section~\ref{sec:othermoments} proves Theorem~\ref{th:all-sun}, completes the proof of Theorem~\ref{th:cm-main} at split primes and treats base $648$. Section~\ref{subsec:excluded} checks the exceptional prime ranges. Appendix~\ref{app:648} proves the base-$648$ congruences at the primes $5$ and $7$.

\begin{table}[ht]
\centering\footnotesize
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}p{37mm}p{78mm}p{30mm}@{}}
\toprule
Symbol & Meaning & Introduced in\\
\midrule
$g_n$, $e_\ell$, $L$, $c_b$ & balanced factorial ratio, its exponents and scale, its jumps & Section~\ref{sec:intro}\\
$\A$, $\A_{\Q}$, $\|\cdot\|$ & restricted series over $\Z_p$ and over $\Q_p$, Gauss norm & Sections~\ref{sec:intro}, \ref{sec:digits}\\
$\B$, $\mathsf b_j$, $\iota_j$ & lattice of weights, its basis $\mathsf b_j=p^{\iota_j}x^j$ & Section~\ref{sec:intro}\\
$\Phi_r$, $\Phi_0$, $\Lambda$ & digit interpolants, zero digit and its logarithm & \eqref{eq:log}, \eqref{eq:digits}\\
$H_p$ & first truncation $\sum_{r<p}g_rw^r$ & Section~\ref{sec:intro}\\
$w$, $\omega$, $u$, $U_\varkappa$, $\widetilde f$ & unit lift, Teichm\"uller representative, $u=w/\omega$, $U_\varkappa(x)=\varkappa^x$, $\widetilde f=U_uf$ & Section~\ref{sec:intro}\\
$I_{a,m}$, $B_a(m)$ & block of height $a$ and offset $m$, normalized block & \eqref{eq:block}\\
$T_t$, $C$ & transfer operator, $C=p^{-1}T_\omega$ & \eqref{eq:transfer}\\
$d$, $N$, $\alpha_i$, $\sigma$ & signature, scale, parameters $\tfrac12,\tfrac1d,1-\tfrac1d$, $\sigma=(d-1)/d^2$ & Sections~\ref{sec:intro}, \ref{sec:red}\\
$E$, $\U$, $\V$ & projector on $\B$ and its two summands & Section~\ref{sec:finite}\\
$\mathcal S$, $q$, $K_t$, $D_0$ & multiset of fractions, its size, kernel operator, unit $\prod_i\Phi_0(p^ix)$ & Section~\ref{sec:quot}\\
$\mathcal R_t$, $\Lcal$ & remainder row modulo $K_t\A$, the lattice $\mathcal R_t(\B)$ & \eqref{eq:lattice}\\
$z$, $\theta$, $\rho_n$, $F_p$ & $z=Nw$, $\theta=z\,\dd/\dd z$, $\rho_n=g_n/N^n$, $F_p=\sum_{r<p}\rho_rz^r$ & Section~\ref{sec:red}\\
$\mathfrak L$, $A(z)$, $\Gamma(z)$ & hypergeometric operator, companion matrix, Gram form & Section~\ref{sec:red}\\
$M_w$, $\mu$, $\beta_w$, $\kappa$, $\chi_{\rm H}$ & reduction of $C$ at a double Hasse root and its entries & Proposition~\ref{prop:matrix}\\
$\Fr(w)$, $\mathcal P(t_1,t_2)$, $F_{\rm cl}(w)$ & Frobenius matrix, transport matrix, closed Frobenius matrix $\Fr(w)\mathcal P(w^p,w)$ & Sections~\ref{sec:frob}, \ref{sec:cm}\\
$\Psi$, $D_{\rm lat}$ & normalized matrix $p^{-1}D_{\rm lat}\Fr(\omega)D_{\rm lat}^{-1}$ & \eqref{eq:J}\\
$\tau$, $\mathfrak f_d$, $\eta$, $\mathbf e_0,\mathbf e_1,\mathbf e_2$ & parameter with $z=4\tau(1-\tau)$, cubic of the elliptic model, $\dd X/Y$, cyclic basis & Section~\ref{subsec:families}\\
$\tau^{\sharp}$, $\Xi_{\rm geom}$, $\mathsf c$ & Frobenius lift over $w\mapsto w^p$, geometric Frobenius, constant with $\Fr=\mathsf c\,\Xi_{\rm geom}^{-1}$ & Section~\ref{subsec:compare}\\
$\varrho$, $\phi_\varrho$, $\mathsf P$, $\mathsf Q$, $\mathfrak k$, $\mathfrak u_\theta$, $\mathfrak v_\theta$ & root of $\varrho^2-\varrho+2$, endomorphism, short Weierstrass coefficients, eigenline and connection coefficients & Section~\ref{subsec:cm-lines}\\
$y^{\flat}$ & lift of residue Frobenius & Lemma~\ref{lem:one-step-cm}, \S\ref{subsec:branch}\\
$A_d$, $w_d$, $\chi_d$ & slopes $65,63$, parameters $-\tfrac1{3969},-\tfrac1{3375}$, signs & Theorem~\ref{th:cm-main}\\
$\mathcal H$, $w_0$, $K_*$, $\operatorname{quo}_*$, $\operatorname{rem}_*$, $L_m$, $G_\gamma$ & $\prod_i(x+\alpha_i)$, $1/N$, kernel at $w_0$, quotient and remainder of the division by $K_*$, its loss, transfer series & Section~\ref{subsec:branch}\\
$z_d$, $\mathsf s_{d,k}$, $S_{d,j}$, $M_{d,j}$, $\Omega_d$, $\psi_d$ & $N_dw_d$, summands, raw and signed moments, reciprocal sum, character & Section~\ref{subsec:sun-statements}\\
$R_7(p)$, $x_7$, $y_7$ & $\sum_{k\le(p-1)/2}\binom{2k}k^3/(k+1)$; $p=x_7^2+7y_7^2$ & Section~\ref{subsec:sun-statements}\\
$\varepsilon_d$, $\mathsf H,\mathsf D,\mathsf J$, $\mathfrak l_d$, $\mathfrak m_d$, $\vartheta_p$ & $-\leg{1-z_d}p$, marked classes, coefficients of $\nabla\eta_1$, Frobenius coefficient & Section~\ref{subsec:three-marks}\\
\bottomrule
\end{tabular}
\caption{Symbols used in more than one section.}\label{tab:symbols}
\end{table}

\section{Interpolation of the digit quotients}\label{sec:digits}
The digit quotient $g_{pk+r}/g_k$ is the product of a quotient that does not depend on $r$ and a finite product of linear factors determined by $r$. The first factor is the zero digit; it is analytic and close to one for every balanced ratio. The second factor carries all possible poles, and their orders are the jumps $c_b$. The results are Theorem~\ref{th:class}, the finer digit-by-digit test of Corollary~\ref{cor:individual-digit}, and the criterion of Theorem~\ref{th:odd-digits}, which holds at every odd prime and every factorial scale.

Interpolation statements are extended from the nonnegative integers to the closed disc by the following elementary principle. Write $\A_{\Q}=\Q_p\langle x\rangle$ for the restricted series with coefficients in $\Q_p$, that is, the series $\sum_jf_jx^j$ with $f_j\in\Q_p$ and $f_j\to0$; its Gauss norm $\sup_j|f_j|_p$ has unit ball $\A$.
\begin{lemma}[Identity principle]\label{lem:identity}
Let $F\in\A_{\Q}$ vanish at every nonnegative integer. Then $F=0$. In particular two elements of $\A_{\Q}$ that agree at every nonnegative integer are equal.
\end{lemma}
\begin{proof}
Suppose $F=\sum_{j\ge j_0}f_jx^j$ with $f_{j_0}\ne0$. The coefficients are bounded, so there is $n_0$ with $|f_j|_p\,p^{-n_0}<|f_{j_0}|_p$ for every $j>j_0$. For $n\ge n_0$ and $j>j_0$ this gives $|f_jp^{nj}|_p\le|f_j|_pp^{-n}p^{-nj_0}<|f_{j_0}p^{nj_0}|_p$, so the term of degree $j_0$ strictly dominates all the others at $x=p^n$ and $F(p^n)\ne0$. This contradicts the vanishing of $F$ at the nonnegative integer $p^n$.
\end{proof}

\subsection{The zero digit}
The zero digit is treated first, because every other digit quotient is the zero digit multiplied by a finite product. Its logarithm is an explicit power series whose coefficients are controlled by the power sums $\Sigma_s^*$ of the inverses of the units modulo $p$.

For an integer $k\ge0$ one has the exact factorization
\[
 (p\ell k)!=p^{\ell k}(\ell k)!\,
 ((p-1)!)^{\ell k}\prod_{n=0}^{\ell k-1}\prod_{i=1}^{p-1}(1+pn/i).
\]
Indeed $pn+i=i(1+pn/i)$ for the unit factors and the other factors are $p,2p,\ldots,\ell kp$. Removing the multiples of $p$ from $(p\ell k)!$ gives a factor $p^{\ell k}(\ell k)!$ and leaves $\ell k$ complete groups of units. In $g_{pk}/g_k$, both $p^{k\sum\ell e_\ell}$ and $((p-1)!)^{k\sum\ell e_\ell}$ cancel. Thus
\[
 \frac{g_{pk}}{g_k}=
 \prod_{\ell=1}^L\prod_{n=0}^{\ell k-1}
       \prod_{i=1}^{p-1}(1+pn/i)^{e_\ell}.
\]
Write $\Sigma_s^*=\sum_{i=1}^{p-1}i^{-s}$ in $\Z_p$ and $\Pi_s(y)=\sum_{n=0}^{y-1}n^s$ for integral $y\ge0$, extended by its polynomial in $\Q[y]$. At $x=k$ the logarithm turns the finite product into a sum of $e_\ell\log(1+pn/i)$. Inserting $\log(1+y)=\sum_{s\ge1}(-1)^{s-1}y^s/s$ is valid because $v_p(pn/i)\ge1$ for $n\ne0$, and the summand at $n=0$ vanishes. For each $s$, the sum over $i$ is $\Sigma_s^*$ and the sum over $n$ is $\Pi_s(\ell k)$. This gives the following candidate for the logarithm at general $x$.
\begin{equation}\label{eq:log}
 \Lambda(x)=\sum_{s\ge1}\frac{(-1)^{s-1}p^s\Sigma_s^*}{s}
                 \sum_{\ell=1}^L e_\ell \Pi_s(\ell x).
\end{equation}
\begin{lemma}\label{lem:analytic}
The series \eqref{eq:log} converges in $\A$. Its exponential $\Phi_0$ is in $1+p^3x\A$, interpolates the zero digit, and satisfies $v_p([x^j]\Phi_0)\ge j/2$ for $j\ge0$.
\end{lemma}
\begin{proof}
\emph{The polynomials $\Pi_s$.} Use the falling factorials $n^{\underline i}=\prod_{j=0}^{i-1}(n-j)$, with $n^{\underline 0}=1$. The identity $n\,n^{\underline i}=n^{\underline{i+1}}+i n^{\underline i}$ proves by induction on $s$ that
\[
 n^s=\sum_{i=0}^{s}S(s,i)\,n^{\underline i}
\]
with integers $S(s,i)$ (the Stirling numbers of the second kind). Also $(n+1)^{\underline{i+1}}-n^{\underline{i+1}}=(i+1)n^{\underline i}$, so the sum of $n^{\underline i}$ over $0\le n\le y-1$ telescopes to $y^{\underline{i+1}}/(i+1)$. Hence
\[
 \Pi_s(y)=\sum_{i=0}^{s}\frac{S(s,i)}{i+1}\,y^{\underline{i+1}} .
\]
Each $y^{\underline{i+1}}$ is a polynomial with integer coefficients, divisible by $y$, of degree $i+1\le s+1$. Hence $\Pi_s(0)=0$, $\deg \Pi_s\le s+1$, and the coefficients of $\Pi_s$ have valuation at least $-\max_{i\le s}v_p(i+1)\ge-\lfloor\log_p(s+1)\rfloor$.

\emph{The power sums.} For $1\le s<p-1$ choose $y\in\F_p^\times$ with $y^{s}\ne1$; a generator of the cyclic group $\F_p^\times$ has this property because $(p-1)\nmid s$. Multiplication by $y$ permutes $\F_p^\times$, so $\sum_{i}i^{-s}=y^{-s}\sum_ii^{-s}$ in $\F_p$, and therefore $\sum_ii^{-s}=0$ in $\F_p$. Hence $\Sigma_s^*\in p\Z_p$. For $s=1$ pair $i$ with $p-i$: since $(p-i)^{-1}=-i^{-1}(1-p/i)^{-1}\equiv-i^{-1}-pi^{-2}\pmod{p^2}$, summation over $i$ gives $\Sigma_1^*\equiv-\Sigma_1^*-p\Sigma_2^*\pmod{p^2}$. As $\Sigma_2^*\in p\Z_p$, this gives $2\Sigma_1^*\equiv0\pmod{p^2}$, so $\Sigma_1^*\in p^2\Z_p$.

\emph{Valuations of the coefficients of $\Lambda$.} Consider the summand of index $s$ in \eqref{eq:log}. Its nonzero coefficients have degree $j$ with $1\le j\le s+1$, and each has valuation at least
\[
 s+v_p(\Sigma_s^*)-v_p(s)-\lfloor\log_p(s+1)\rfloor .
\]
For $s=1$ this bound is $1+2-0-0=3$, and for $s=2$ it is $2+1-0-0=3$. For $3\le s<p-1$ it is $s+1-0-0=s+1$, and for $s=p-1$ it is $(p-1)+0-0-1=p-2$. For $s\ge p$, use $p^n\ge pn$ for $n\ge1$: applied to $p^{v_p(s)}\le s$ and to $p^{\lfloor\log_p(s+1)\rfloor}\le s+1$ it gives $v_p(s)\le s/p$ and $\lfloor\log_p(s+1)\rfloor\le(s+1)/p$. The lower bound is therefore
\[
 s-v_p(s)-\lfloor\log_p(s+1)\rfloor\ge s-\frac{2s+1}{p}\ge \frac{s+1}{2}+1 ,
\]
where the last inequality holds because the difference of its two sides is $((p-4)s-3p-2)/(2p)$, which is nonnegative for $s\ge p\ge11$. In every case the bound tends to infinity with $s$, so \eqref{eq:log} converges in the Gauss norm, and $\Lambda\in x\A$ because $\Pi_s(0)=0$. Comparing the bound with the degree $j\le s+1$ in each of the four ranges shows that every coefficient of degree $j\ge1$ of $\Lambda$ has valuation at least $j/2+1$: for $s=1,2$ one has $3\ge j/2+1$ because $j\le3$; for $3\le s<p-1$ one has $s+1\ge j\ge j/2+1$ when $j\ge2$ and $s+1\ge4$ when $j=1$; for $s=p-1$ one has $p-2\ge p/2+1\ge j/2+1$; and for $s\ge p$ one has $(s+1)/2+1\ge j/2+1$. The same list shows that every coefficient of $\Lambda$ has valuation at least three, since $s+1\ge4$, $p-2\ge9$ and $(s+1)/2+1\ge7$ in the last three ranges.

\emph{The exponential.} A term of $[x^j]\Lambda^k$ is a product of coefficients of $\Lambda$ indexed by $j_1+\cdots+j_k=j$ with all $j_i\ge1$; its valuation is at least $\sum_i(j_i/2+1)=j/2+k$. In $\Lambda^k/k!$ the coefficient of $x^j$ therefore has valuation at least $j/2+k-v_p(k!)$, and $k-v_p(k!)\ge k-k/(p-1)=k(p-2)/(p-1)$. This lower bound tends to infinity with $k$, so $\Phi_0=\exp(\Lambda)=\sum_{k\ge0}\Lambda^k/k!$ converges in $\A$, and $v_p([x^j]\Phi_0)\ge j/2$.

\emph{Interpolation.} Evaluation at a nonnegative integer $k$ is a continuous ring homomorphism $\A\to\Z_p$, so $\Phi_0(k)=\exp(\Lambda(k))$. By the computation preceding \eqref{eq:log}, $\Lambda(k)$ is the $p$-adic logarithm of the finite product $g_{pk}/g_k\in1+p\Z_p$. The $p$-adic exponential and logarithm are inverse bijections between $p\Z_p$ and $1+p\Z_p$ for odd $p$, so $\Phi_0(k)=g_{pk}/g_k$.

\emph{The congruence modulo $p^3$.} Every coefficient of $\Lambda$ has valuation at least three, so every coefficient of $\Lambda^k/k!$ has valuation at least $3k-v_p(k!)$. For $1\le k<p$ this is $3k\ge3$, and for $k\ge p$ it is at least $3k-k/(p-1)\ge2k\ge3$. Since $\Lambda\in x\A$, this gives $\Phi_0-1=\sum_{k\ge1}\Lambda^k/k!\in p^3x\A$.
\end{proof}

\subsection{The nonzero digits}
A nonzero digit adds finitely many consecutive factors to each factorial. Those factors that are divisible by $p$ produce linear polynomials $1+bx/a$, indexed by reduced fractions $a/b\le r/p$, and these are the only possible sources of poles on the closed disc. In Sections~\ref{sec:digits} and~\ref{sec:quot} the letters $a$ and $b$ denote the numerator and the denominator of a reduced fraction; heights do not occur in these two sections.

Fix a digit $0\le r<p$ and first take an integer $k\ge0$. Isolate the zero digit by writing
\[
 \frac{g_{pk+r}}{g_k}=\frac{g_{pk}}{g_k}
       \prod_{\ell=1}^{L}\left(
       \frac{(\ell pk+\ell r)!}{(\ell pk)!}\right)^{e_\ell}.
\]
If $r=0$ the product of new factors is empty. For $r>0$ expand each factorial quotient as a product of $\ell r$ consecutive integers. For every $\ell$ this gives
\[
 \frac{(\ell pk+\ell r)!}{(\ell pk)!}
 =\prod_{i=1}^{\ell r}(\ell pk+i)
 =(\ell r)!\prod_{i=1}^{\ell r}(1+\ell pk/i).
\]
These identities hold in $\Q$ also for negative exponents, since all factors at nonnegative $k$ are nonzero. The product of the extracted constants is $\prod_\ell((\ell r)!)^{e_\ell}=g_r$. For $p\nmid i$ leave the factor as it stands. For $p\mid i$ write $i=pj$; the condition on $i$ becomes $1\le j\le\lfloor\ell r/p\rfloor$. Its factor is $1+\ell k/j$. Reduce $j/\ell$ to $a/b$ with $(a,b)=1$. Then $0<a/b\le r/p<1$, $2\le b\le\ell$, and $1+\ell k/j=1+bk/a$.

Conversely, fix a reduced fraction in this range. A given $\ell\le L$ produces it if and only if $b\mid\ell$: for $\ell=b\ell'$ the unique index is $j=a\ell'$, and $j\le\ell r/p$ follows from $a/b\le r/p$. Thus the total exponent of the corresponding factor is
\[
       \sum_{1\le \ell'\le\lfloor L/b\rfloor}e_{b\ell'}=c_b .
\]
Grouping the factors and replacing $k$ by $x$ gives the exact finite product
\begin{equation}\label{eq:digits}
 \Phi_r(x)=\Phi_0(x)g_r
 \prod_{\substack{0<a/b\le r/p,\ (a,b)=1\\2\le b\le L}}
          (1+bx/a)^{c_b}
 \prod_{\ell=1}^L\prod_{\substack{1\le i\le\ell r\\p\nmid i}}
          (1+\ell px/i)^{e_\ell}.
\end{equation}
For a concrete instance take $g_n=\binom{2n}{n}$, $p=11$ and $r=6$. Here $e_1=-2,e_2=1$ and $g_6=924$. The numerator contributes $i=1,\ldots,12$, its only multiple of $11$ being $i=11$ with $j=1$, $j/\ell=1/2$; neither denominator list $1,\ldots,6$ contains a multiple of $11$. Thus the factor with reduced denominator $2$ occurs once. Formula~\eqref{eq:digits} becomes
\[
 924\Phi_0(x)(1+2x)
 \frac{\displaystyle\prod_{1\le i\le12,\ i\ne11}(1+22x/i)}
      {\displaystyle\prod_{i=1}^{6}(1+11x/i)^2}.
\]
At $x=0$ this gives $924$, and at an integer $x=k$ multiplying each bracket by its extracted integer $i$ recovers exactly $g_{11k+6}/g_k$.

Until analyticity has been established, the right side is understood as a meromorphic function, a quotient of restricted series over $\Q_p$. At nonnegative integers its value is the digit quotient $g_{pk+r}/g_k$ just derived. For an index $p\nmid i$ the scalar $\ell p/i$ lies in $p\Z_p$. For an integer $e$, the coefficient of degree $n$ in $(1+\ell px/i)^e$ is $\binom en(\ell p/i)^n$. For $e<0$ use $\binom en=(-1)^n\binom{-e+n-1}{n}$, an integer. Hence the coefficients in degree $n$ are in $p^n\Z_p$ for both exponents $e$ and $-e$. Each such factor and its reciprocal belong to $\A$. Together with Lemma~\ref{lem:analytic}, this shows that all possible poles of \eqref{eq:digits} come from the displayed rational linear factors.

\begin{corollary}[Which individual digits interpolate]\label{cor:individual-digit}
Fix a balanced factorial ratio and $p>\max(7,L)$. For a given digit $r$, the quotient $g_{pk+r}/g_k$ has an interpolant in $\A$ if and only if
\[
 c_b\ge0\quad\text{for every }2\le b\le L\text{ with }br\ge p .
\]
More precisely, every reduced $a/b\le r/p$ with $a>0$ gives order $c_b$ at $x=-a/b$ in \eqref{eq:digits}. If there is a negative $c_b$, put $b_* =\max\{b:c_b<0\}$. The good digits are exactly $0\le r<\lceil p/b_*\rceil$.
\end{corollary}
\begin{proof}
As $a<b\le L<p$, the point $-a/b$ belongs to $\Z_p$ and $b/a$ is a unit. At this point precisely one distinct linear factor vanishes. All other linear factors take nonzero values there, the last product is invertible, $g_r$ is a nonzero rational number, and $\Phi_0$ is a unit. Factoring $1+bx/a=(b/a)(x+a/b)$ therefore gives order $c_b$. A negative order gives unbounded values on nonnegative integers tending $p$-adically to that point (the nonnegative representatives of $-a/b$ modulo $p^n$, for increasing $n$), which is impossible for an element of $\A$, whose values on $\Z_p$ have absolute value at most one. The least positive fraction with denominator $b$ is $1/b$, so such a pole occurs exactly when $c_b<0$ and $br\ge p$ for some $b$.

If there is no pole, every exponent $c_b$ occurring in the middle product is nonnegative, because a fraction $a/b\le r/p$ has $br\ge pa\ge p$. The middle product is then a polynomial over $\Z_p$, as each $b/a$ is a unit. Its degree counts all the included linear factors with multiplicities. Reversing the reduced-fraction count, that is, counting the pairs $(\ell,j)$ with $1\le j\le\lfloor\ell r/p\rfloor$ with weight $e_\ell$, gives that degree as $\sum_\ell e_\ell\lfloor\ell r/p\rfloor$. Since $\ell r<p^2$, Legendre's formula gives $v_p((\ell r)!)=\lfloor\ell r/p\rfloor$, and hence the degree equals $v_p(g_r)$; in particular $v_p(g_r)\ge0$. Thus the scalar $g_r$ and the whole product are integral, and \eqref{eq:digits} defines an element of $\A$ that interpolates the digit quotient. Among the negative exponents the threshold $\lceil p/b\rceil$ is smallest for $b=b_*$. This proves the stated initial interval.
\end{proof}

For instance, take $g_n=\binom{3n}{n}$ and $p=11$. Since $c_2=-1$ and $c_3=1$, the good digits are $0,1,2,3,4,5$. At $r=6$ the reduced fractions are $1/3,1/2$, giving the middle product $(1+3x)/(1+2x)$. The valuation of $g_6$ is $\lfloor18/11\rfloor-\lfloor12/11\rfloor-\lfloor6/11\rfloor=0$. For the nonnegative integers $k_n=(11^n-1)/2$ with $n\ge1$, one has $1+2k_n=11^n$ and $1+3k_n=(3\cdot11^n-1)/2$, a unit. Since $\Phi_0$, $g_6$ and the last product in \eqref{eq:digits} are units, $v_{11}(g_{11k_n+6}/g_{k_n})=-n$. This gives the actual rate of divergence at the first bad digit.

\subsection{An arbitrary factorial scale and every odd prime}\label{subsec:any-prime}
The restriction $p>\max(7,L)$ is dropped until the end of Section~\ref{subsec:any-prime}. The exponents $e_\ell$ are still balanced. Let $p$ be any odd prime and $L$ any positive integer. For $0\le r<p$, let $\mathcal F_r$ be the reduced fractions $a/b$ with $0<a/b\le r/p$ and $2\le b\le L$. All sums over $\mathcal F_r$ below use this reduced representation once. Set
\[
 \mathfrak h_r=v_p(g_r)-\sum_{\substack{a/b\in\mathcal F_r\\p\nmid b}}c_b v_p(a).
\]
\begin{theorem}[Digit criterion at every odd prime]\label{th:odd-digits}
The digit $r$ has an interpolant in $\A_{\Q}$ if and only if
$c_b\ge0$ for every $b$ with $2\le b\le L$, $br\ge p$ and $p\nmid b$. When it exists, the norm of the unique interpolant is $p^{-\mathfrak h_r}$. Thus it lies in $\A$ exactly when the indicated sign conditions hold and $\mathfrak h_r\ge0$.
\end{theorem}
\begin{proof}
First construct the zero digit. The finite-product and logarithmic expansion leading to \eqref{eq:log} is valid at nonnegative integers for any odd $p$. The falling-factorial argument bounds the valuation of each coefficient in summand $s$ below by
$s-v_p(s)-\lfloor\log_p(s+1)\rfloor$, since $\Sigma_s^*\in\Z_p$. This bound is at least one for $s=1,2$. For $s\ge3$ it is bounded below by $(s-1)/3$: use $p^j\ge3j$ for $j\ge1$, first for $p^{v_p(s)}\le s$ and then for $p^{\lfloor\log_p(s+1)\rfloor}\le s+1$. The valuation is integral, so each summand lies in $p x\A$ and their norms tend to zero. Thus $\Lambda\in px\A$. Since $v_p(j!)\le j/(p-1)$, the series $\exp(\pm\Lambda)$ converge in $\A$ for $p\ge3$ and are inverses, both congruent to $1$ modulo $p$. At nonnegative integers the exponential and logarithm are inverse on $1+p\Z_p$. This constructs the required unit $\Phi_0$ without a restriction on $L$.

The integer factorization giving \eqref{eq:digits} used neither $p>L$ nor a lower bound on $p$. The last product is a unit of norm one, together with its inverse. If $p\mid b$ in $\mathcal F_r$, then $p\nmid a$ and $1+bx/a\in1+px\A$ is likewise an invertible factor for either sign of $c_b$. If $p\nmid b$, the zero $-a/b$ is in $\Z_p$. Different reduced fractions give different zeros. At this point all other factors are finite and nonzero, so the order is exactly $c_b$. The least positive fraction with denominator $b$ is $1/b$. A negative order thus gives precisely the obstruction in the statement: along nonnegative integers tending to that zero, the values are unbounded, whereas every element of $\A_{\Q}$ is bounded on $\Z_p$ by its Gauss norm.

If the sign conditions hold, the remaining factors for $p\nmid b$ are polynomials. Their individual norms are $\|1+bx/a\|=\max(1,|b/a|_p)=p^{v_p(a)}$. The Gauss norm of a product of restricted series over $\Q_p$ equals the product of their norms. Indeed scale both series to norm one; their reductions are nonzero polynomials in the domain $\F_p[x]$, so the product still has norm one. Multiplying the norms in \eqref{eq:digits}, including the scalar $|g_r|_p$ and the norm one of $\Phi_0$ and of the last product, gives $p^{-\mathfrak h_r}$. Uniqueness is Lemma~\ref{lem:identity}.
\end{proof}

When $p>L$, no $a$ or $b$ appearing in $\mathcal F_r$ is divisible by $p$. If the sign test holds, $\mathfrak h_r=v_p(g_r)$ is the nonnegative polynomial degree computed in Corollary~\ref{cor:individual-digit}. Thus its digit-by-digit classification in fact holds for every odd $p>L$, including $3,5,7$ when eligible. For $L\ge p$ both changes in the test matter. Take $g_n=\binom{(p+1)n}{n}$ for an odd prime $p$. Its only negative $c_b$ is $c_p=-1$, and its pole at $-1/p$ whenever this fraction occurs is outside the disc. For every fraction in $\mathcal F_r$ one has $a\le\lfloor(p+1)(p-1)/p\rfloor=p-1$. Hence $\mathfrak h_r=v_p(g_r)\ge0$, and all $p$ digits interpolate integrally. Alternatively take $g_n=(n!)^p/(pn)!$ and $r=1$. The only fraction in $\mathcal F_1$ is $1/p$. There is again no pole on the disc, but $\mathfrak h_1=v_p(1/p!)=-1$ and the interpolant has norm $p$. In particular its value at zero is already nonintegral. For an example where a numerator affects the norm, take $p=3$, $r=2$ and $g_n=(5n)!/(n!)^5$. Here $c_5=1$ is the only nonzero jump. Among $1/5,2/5,3/5$, only $3/5$ contributes to the sum in $\mathfrak h_2$. Thus $v_3(g_2)=v_3(10!)=3+1=4$, whereas $\mathfrak h_2=4-1=3$, giving norm $3^{-3}$.

From here on the standing hypothesis $p>\max(7,L)$ is again in force; it is needed for the sharper coefficient estimates and for the stationary operator.
\begin{proof}[Proof of Theorem~\ref{th:class}]
If all $c_b\ge0$, the middle product in \eqref{eq:digits} is an integral polynomial of degree $\sum_\ell e_\ell\lfloor\ell r/p\rfloor=v_p(g_r)$, by the proof of Corollary~\ref{cor:individual-digit}. Multiplication by $g_r$ gives coefficients of valuation at least $v_p(g_r)$, hence at least $j$ in degree $j\le v_p(g_r)$. Formula~\eqref{eq:digits} now defines $\Phi_r\in\A$. For integrality of $g_n$ at \emph{every} prime $p'$, put $\delta_{\rm fac}(y)=\sum_\ell e_\ell\lfloor\ell y\rfloor$ for real $y\ge0$. The term $e_\ell\lfloor\ell y\rfloor$ jumps by $e_\ell$ exactly at the points $y$ with $\ell y\in\Z$; hence on $[0,1)$ the function $\delta_{\rm fac}$ is a step function whose jump at a reduced fraction $a/b$ is $\sum_{b\mid\ell}e_\ell=c_b\ge0$, and $\delta_{\rm fac}(0)=0$. Thus $\delta_{\rm fac}\ge0$ on $[0,1)$. Balance gives $\delta_{\rm fac}(y+1)=\delta_{\rm fac}(y)+\sum_\ell\ell e_\ell=\delta_{\rm fac}(y)$, so $\delta_{\rm fac}\ge0$ everywhere. Legendre's factorial formula $v_{p'}(n!)=\sum_{i\ge1}\lfloor n/p'^{\,i}\rfloor$ gives $v_{p'}(g_n)=\sum_{i\ge1}\delta_{\rm fac}(n/p'^{\,i})\ge0$.

If $c_b<0$ for some $b$, then $b(p-1)\ge p$ and Corollary~\ref{cor:individual-digit} supplies a pole for the last digit. Taking the nonnegative representative of $-b^{-1}\bmod p^n$ for increasing $n$ produces integers tending to $-1/b$ and unbounded values there. Finally the interpolants are unique by Lemma~\ref{lem:identity}.
\end{proof}

\begin{corollary}\label{cor:est}
In the classified family, for every $r$, $v_p([x^j]\Phi_r)\ge j/2$. In addition $[x]\Phi_r\in p\Z_p$, $[x^2]\Phi_r\in p^2\Z_p$, and every coefficient in degrees $j\ge3$ lies in $p^3\Z_p$.
\end{corollary}
\begin{proof}
Write $\Phi_r=\Phi_0\Phi_r^{\circ}$, where $\Phi_r^{\circ}$ is $g_r$ times the two finite products in \eqref{eq:digits}. In the proof of Theorem~\ref{th:class} the scalar $g_r$ times the middle product is an integral polynomial whose coefficients have valuation at least its degree $v_p(g_r)$; in particular its coefficient of degree $i$ has valuation at least $i$. The last product has coefficient of degree $i$ in $p^i\Z_p$. By convolution, $v_p([x^j]\Phi_r^{\circ})\ge j$ for every $j$. Convolving once more with the bound $v_p([x^i]\Phi_0)\ge i/2$ of Lemma~\ref{lem:analytic} gives
\[
 v_p([x^j]\Phi_r)\ge\min_{0\le i\le j}\big(i/2+(j-i)\big)\ge j/2 .
\]
Finally $\Phi_0\equiv1\pmod{p^3\A}$ by Lemma~\ref{lem:analytic}, so $\Phi_r\equiv\Phi_r^{\circ}\pmod{p^3\A}$, and the bound $v_p([x^j]\Phi_r^{\circ})\ge j$ gives the three remaining statements.
\end{proof}

\begin{example}\label{ex:bad}
For $g_n=\binom{3n}{n}$ one has $(e_1,e_2,e_3)=(-1,-1,1)$. The values $g_n$ are integral, so Landau's condition holds, but $c_2=-1$. By Corollary~\ref{cor:individual-digit} the digits $r\ge\lceil p/2\rceil$ have no integral interpolant; the computation at $p=11$ and $r=6$ given after that corollary exhibits the divergence.
\end{example}

\begin{example}\label{ex:valuation-one}
The next example shows that the second-order vanishing of the first truncation proved in Section~\ref{sec:red} for the four elliptic signatures does not hold for every classified ratio. For $g_n=\binom{2n}{n}^{6}$ one has $c_2=6$. At $p=41$ and $\bar w=31$ the three sums $\sum_{k=0}^{40}k^j g_k31^k$ for $j=0,1,2$ are respectively $943,410,849$ modulo $1681$. Here is the calculation in blocks. For $k<20$ start with $g_0=1$ and use
$g_{k+1}31^{k+1}=31\,\{2(2k+1)/(k+1)\}^6\,g_k31^k\bmod 1681$.
For $21\le k\le40$, $(2k)!$ contains a factor of $41$ and $k!$ is a unit, so $g_k31^k\equiv0\pmod{1681}$. Summing the indicated consecutive terms gives
\[
\begin{array}{c|rrr}
 k&\sum g_k31^k&\sum k\, g_k31^k&\sum k^2g_k31^k\\ \hline
 0\text{--}4&52&956&1061\\5\text{--}9&599&45&347\\
 10\text{--}14&443&1550&1512\\15\text{--}20&1530&1221&1291\\ \hline
 \text{total modulo }1681&943&410&849
\end{array}
\]
The first two totals vanish modulo $41$, so $\bar w=31$ is a double Hasse root in the sense of Section~\ref{sec:intro}; the third total does not vanish, so the root is exactly double. Moreover $4^6\cdot31\equiv40\not\equiv1\pmod{41}$, where $4^6=2^{2\cdot6}$ is the scale $N$ attached to this ratio in Section~\ref{sec:quot}. The unweighted first truncation $H_{41}(31)\equiv943\pmod{41^2}$ has valuation exactly one. For the four signatures of Section~\ref{sec:intro} the same truncation has valuation at least two at every double root (Proposition~\ref{prop:matrix}).
\end{example}

From Section~\ref{sec:finite} onward we assume $c_b\ge0$ for every $b$. The double-root hypothesis is required when discussing the normalized endomorphism on $\B$. The unnormalized identity of Section~\ref{sec:quot} is valid at arbitrary unit parameters.

\section{Normalized blocks and finite computation}\label{sec:finite}
The digit interpolants assemble into the operator $T_t$ of \eqref{eq:transfer}. Three facts are established: the normalization $C=p^{-1}T_\omega$ preserves the lattice $\B$ at a double Hasse root, iterating $C$ computes the normalized blocks, and every finite relative precision is governed by an explicit finite matrix. Together they prove Theorem~\ref{th:station}.

For $f=\sum_n f_nx^n\in\A$ and $t\in\Z_p$, the binomial theorem shows that the coefficient of degree $j$ in $f(px+r)$ is $p^j\sum_{n\ge j}f_n\binom nj r^{n-j}\in p^j\Z_p$. Together with Corollary~\ref{cor:est}, this gives the same bounds for $T_t f$ as for the individual digit functions: $v_p([x^j]T_tf)\ge j/2$, $[x]T_tf\in p\Z_p$, $[x^2]T_tf\in p^2\Z_p$, and $[x^j]T_tf\in p^3\Z_p$ for $j\ge3$. Its constant term is $\sum_{r<p} t^rg_r f(r)$, because $\Phi_r(0)=g_r$. It follows that
\begin{equation}\label{eq:stab}
 p^{-1}T_t f\in\A
 \quad\Longleftrightarrow\quad \sum t^rg_r f(r)\equiv0\pmod p
 \quad\Longleftrightarrow\quad p^{-1}T_t f\in\B.
\end{equation}
Indeed the coefficient of degree one is divisible by $p$ and every coefficient of degree $\ge2$ is divisible by $p^2$ before division, so after division by $p$ only the constant term can fail to be integral, and the coefficients of degree $\ge2$ remain divisible by $p$. For $f\in\B$ one has $f\equiv f_0+f_1 x\pmod{p\A}$. Evaluating the constant coefficient gives
\[
 \sum_{r=0}^{p-1}t^r g_r f(r)
 \equiv f_0 H_p(\bar t)+f_1(\theta_w H_p)(\bar t)\pmod p.
\]
Indeed the coefficient of $f_1$ is $\sum_{r=0}^{p-1} r g_r\bar t^{\,r}$, which is $(\theta_wH_p)(\bar t)$ by the definition of $\theta_w$. Both terms vanish at a double root $\bar t=\bar w$. This verifies the conditions of \eqref{eq:stab} for every $f\in\B$ and every $t$ in that residue class. In particular $C$ is an endomorphism of the complete lattice $\B$, of operator norm at most one.

The series $U_u(x)=\exp(x\log u)$ and its inverse belong to $1+p\A$ since their coefficients of degree $j\ge1$ have valuation at least $j-v_p(j!)\ge j(p-2)/(p-1)>0$. Multiplication by either preserves $\B$, because $p\A\subset\B$. For every nonnegative integer $n$, $U_u(n)=u^n$. In \eqref{eq:block} put $\widetilde f=U_u f$ and use $\omega^p=\omega$. Separating $n=pk+r$ once combines the $p$ summands over $r$ at fixed $k$ into $g_k\omega^k(T_\omega \widetilde f)(k)$. Specifically the upper-digit index then runs from $mp^{a-1}$ to $(m+1)p^{a-1}-1$. This gives $I_{a,m}(f;w)=I_{a-1,m}(T_\omega \widetilde f;\omega)$, where the arguments indicate the weight and base in \eqref{eq:block}. At height zero the single term equals $g_m\omega^m\widetilde f(m)$. Repeating $a$ times proves $I_{a,m}=p^ag_m\omega^m(C^a\widetilde f)(m)$, also for $a=0$. This identity holds in $\Q_p$ for every unit lift $w$, with $C=p^{-1}T_\omega$ regarded as a map $\A\to p^{-1}\A$; the double-root hypothesis is needed only for the integrality of $C$.

\subsection{The invertible summand}
The reduction of $C$ modulo $p$ has rank at most three, so its invertible part lives in a three-dimensional space. A Hensel-type iteration lifts the corresponding idempotent to a projector $E$ on $\B$, and splits $\B$ into a free summand of rank at most three, on which $C$ is invertible, and a summand on which $C$ is topologically nilpotent.

Assume that $\bar w$ is a double Hasse root. Use the basis $\mathsf b_j$ of Section~\ref{sec:intro}. Write $\overline{\B}=\B/p\B$, $\bar C$ for the map induced by $C$ on $\overline{\B}$, and $\bar{\mathsf b}_j$ for the classes of the basis elements. Division by $p$ in \eqref{eq:transfer}, followed by reduction in this basis, shows
\[
 \bar C(\overline{\B})\subset \overline{\B}_{\le2}:=\langle\bar{\mathsf b}_0,\bar{\mathsf b}_1,\bar{\mathsf b}_2\rangle_{\F_p},
\]
since the coefficients of degree three and above of $T_\omega f$ are in $p^3\Z_p$, hence those of $Cf$ are in $p^2\Z_p$, and $\mathsf b_j=px^j$ for $j\ge3$. Write $A_{\rm red}=\bar C|_{\overline{\B}_{\le2}}$, $r_{\rm st}=\operatorname{rank}(A_{\rm red}^3)$ and $k_{\rm st}=4-r_{\rm st}$. Since $\bar C(\overline{\B})\subseteq \overline{\B}_{\le2}$, we have $\bar C^j(\overline{\B})\subseteq A_{\rm red}^{j-1}(\overline{\B}_{\le2})$ for $j\ge1$. The images of $A_{\rm red}^j$ form a decreasing chain of subspaces of a three-dimensional space, so they stabilize by $j=3$. On their stable image $A_{\rm red}$ is invertible, and $\overline{\B}_{\le2}=\operatorname{im} A_{\rm red}^3\oplus\ker A_{\rm red}^3$: stabilization gives trivial intersection and rank plus nullity gives dimension three. The second summand has dimension $3-r_{\rm st}$ and $A_{\rm red}$ is nilpotent on it, so $A_{\rm red}^{3-r_{\rm st}}$ kills it and maps $\overline{\B}_{\le2}$ onto the stable image. It follows that $\bar C^{k_{\rm st}}$ maps $\overline{\B}$ onto the stable image. Choose $n\ge k_{\rm st}$ divisible by the order of the automorphism induced by $A_{\rm red}$ on the stable image (any $n\ge k_{\rm st}$ if $r_{\rm st}=0$). Then $\bar C^n$ maps $\overline{\B}$ onto the stable image and is the identity there, so $\bar C^n$ is a projector.

Let $\operatorname{End}(\B)$ denote the bounded $\Z_p$-linear endomorphisms with the operator norm; it is complete, and $p^j\operatorname{End}(\B)$ consists of the endomorphisms with image in $p^j\B$. Set $E^{(0)}=C^n$ and $E^{(i+1)}=3(E^{(i)})^2-2(E^{(i)})^3$. The polynomial identities
\begin{align*}
 (3X^2-2X^3)-X&=-(2X-1)(X^2-X),\\
 (3X^2-2X^3)^2-(3X^2-2X^3)&=(X^2-X)^2(4X^2-4X-3)
\end{align*}
show that $E^{(i+1)}-E^{(i)}$ is divisible by $(E^{(i)})^2-E^{(i)}$ and that $(E^{(i+1)})^2-E^{(i+1)}$ is divisible by $((E^{(i)})^2-E^{(i)})^2$. Starting from $(E^{(0)})^2-E^{(0)}\in p\operatorname{End}(\B)$, induction gives $(E^{(i)})^2-E^{(i)}\in p^{2^i}\operatorname{End}(\B)$ and $E^{(i+1)}-E^{(i)}\in p^{2^i}\operatorname{End}(\B)$. Hence $E^{(i)}$ converges in $\operatorname{End}(\B)$ to a projector $E$. Each $E^{(i)}$ is a polynomial in $C$, so $E$ commutes with $C$, and the reduction of $E$ is $\bar C^n$. Put $\U=E\B$ and $\V=(1-E)\B$, so that $\B=\U\oplus\V$ and both summands are stable under $C$. Since $\U\cap p\B=p\U$ (if $Ey=pz$ then $Ey=E(Ey)=pEz$), the quotient $\U/p\U$ is identified with the image of $\bar E$, of dimension $r_{\rm st}$. Let $\upsilon_1,\ldots,\upsilon_{r_{\rm st}}\in\U$ lift a basis of $\U/p\U$. For $y\in\U$, choose digits $\mathsf d_{0i}\in\{0,\ldots,p-1\}$ so that $y-\sum_i \mathsf d_{0i}\upsilon_i\in p\U$. Divide the difference by $p$ and repeat. After $n'$ steps,
\[
 y=\sum_i\left(\sum_{j=0}^{n'-1}p^j \mathsf d_{ji}\right)\upsilon_i+p^{n'} y^{(n')},\qquad y^{(n')}\in\U.
\]
The error tends to zero in the lattice norm; each inner sum converges in $\Z_p$. For independence, a nonzero relation divided by the smallest coefficient valuation would reduce to a nontrivial relation in $\U/p\U$. This proves freeness. The matrix of $C|_\U$ in this basis has invertible reduction, so its determinant is a unit and its adjugate formula gives its integral inverse. For $y\in\V$ the reduction of $C^{k_{\rm st}}y$ lies in the stable image, on which $\bar E$ is the identity, and also in the image of $1-\bar E$, because $C$ commutes with $E$; hence it is zero. Thus $C^{k_{\rm st}}y\in p\B\cap\V=p\V$, that is, $C^{k_{\rm st}}\V\subset p\V$, and the powers of $C$ tend to zero on $\V$ in operator norm. Consequently any normalized scalar block sequence, reduced modulo $p^h$, satisfies after height $k_{\rm st} h$ the recurrence given by the characteristic polynomial of $C|_\U$ (the tail vanishes if $r_{\rm st}=0$). This proves the second and third assertions of Theorem~\ref{th:station}.

\subsection{Arbitrary relative precision}
The half-degree bound of Corollary~\ref{cor:est} implies that, modulo $p^h$, every image of $C$ is represented by a polynomial of degree less than $2(h+2)$. The action of $C$ on these polynomials is a finite matrix whose entries can be computed from finitely many factorial values. This gives the last assertion of Theorem~\ref{th:station} and the finite tests below.

Fix $h\ge1$, let $s=h+2$, $D=2s$ and $n_{\rm samp}=3s$. Interpolate $\Phi_r$ at the integers $0,\ldots,n_{\rm samp}-1$ using samples known modulo $p^{s+v_p((n_{\rm samp}-1)!)}$. For a node index $i$ the Lagrange cardinal polynomial is
\[
 \ell_i(X)=\frac{\prod_{0\le j<n_{\rm samp},\,j\ne i}(X-j)}
 {(-1)^{n_{\rm samp}-1-i}i!(n_{\rm samp}-1-i)!}.
\]
The quotient $(n_{\rm samp}-1)!/[i!(n_{\rm samp}-1-i)!]$ is a binomial coefficient. Hence interpolating errors in the samples can lose at most $v_p((n_{\rm samp}-1)!)$ digits in any coefficient. The samples are factorial ratios; strip the powers of $p$ first, then invert only units. The coefficients in the interpolating polynomial are correct modulo $p^s$ for the true series truncated below $n_{\rm samp}$, because each Lagrange basis denominator divides $(n_{\rm samp}-1)!$ and the discarded tail has valuation at least $\lceil n_{\rm samp}/2\rceil$. Indeed $v_p((n_{\rm samp}-1)!)\le(n_{\rm samp}-1)/(p-1)$, and $\lceil n_{\rm samp}/2\rceil-v_p((n_{\rm samp}-1)!)\ge s$. More explicitly, if $P$ is the truncation of $\Phi_r$ below degree $n_{\rm samp}$, then $\|\Phi_r-P\|\le p^{-\lceil n_{\rm samp}/2\rceil}$. Interpolating $P$ recovers $P$ exactly; the interpolated tail and sample errors lie in $p^s\A$ because
$\lceil3s/2\rceil-(3s-1)/(p-1)\ge 3s/2-(3s-1)/10\ge s$.
Discard powers $x^D$ and above and write $\Phi_r^{[D]}(x)$ for the resulting polynomial. All such discarded coefficients vanish modulo $p^s$, since $v_p([x^j]\Phi_r)\ge j/2\ge s$ for $j\ge D$.

The same half-degree bound holds for $T_\omega f$ for every $f\in\A$. For $j\ge D$ the coefficient $[x^j]T_\omega f$ therefore has valuation at least $s=h+2$, the coefficient $[x^j]Cf$ has valuation at least $h+1$, and the coordinate of $Cf$ on $\mathsf b_j=px^j$ has valuation at least $h$. Thus the image of $C$ modulo $p^h\B$ is represented by a polynomial of degree $<D$, in the basis $\mathsf b_j$. Its action on those polynomials is
\begin{equation}\label{eq:matrix}
 (\mathsf T_h)_{ji}=p^{\iota_i-1-\iota_j}
    [x^j]\sum_{r=0}^{p-1}\omega^r \Phi_r^{[D]}(x)(px+r)^i\pmod{p^h},
 \qquad 0\le i,j<D .
\end{equation}
The exponent entails division by at most $p^2$, which accounts for the choice of $s$. For the Teichm\"uller lift, $w^{p^{s-1}}=\omega u^{p^{s-1}}$. For $j\ge1$ and $y\in\Z_p$ the binomial expansion of $(1+p^j y)^p$ lies in $1+p^{j+1}\Z_p$, so $u^{p^{s-1}}\equiv1\bmod p^s$. Use $w^{p^{s-1}}$ for $\omega$ modulo $p^s$. For a general restricted input first apply $C$ before projecting; an input polynomial correct modulo $p^{h+2}\A$ suffices for that step. Thereafter multiply repeatedly by \eqref{eq:matrix}. This proves Theorem~\ref{th:station}.

\begin{corollary}[A finite test for a block recurrence]\label{cor:test}
Let $\bar w$ be a double Hasse root and $f\in\B$. Fix $h\ge1$, $a_*\ge1$, $\gamma\in\Z_p$ and $D=2(h+2)$. The congruence $B_{a+1}(m)\equiv\gamma B_a(m)\pmod{p^h}$ for all $a\ge a_*$ and $m\ge0$ holds if and only if it holds for $a_*\le a<a_*+D$ and $0\le m<D$.
\end{corollary}
\begin{proof}
Set $\mathcal X=C^{a_*}(C-\gamma)\widetilde f$ and $\mathcal X_j=C^j\mathcal X$ for $j\ge0$, so that $\mathcal X_j(m)=B_{a_*+j+1}(m)-\gamma B_{a_*+j}(m)$ by Theorem~\ref{th:station}. Since $a_*\ge1$, $\mathcal X$ lies in the image of $C$. Let $\mathbf c$ be its coordinate column modulo $p^h$ in the finite representation of \eqref{eq:matrix}, and let $\mathrm{ev}(m)=(\mathsf b_i(m))_{0\le i<D}$ be the evaluation row. Then
\[
 \mathcal X_j(m)\equiv \mathrm{ev}(m)\mathsf T_h^{\,j}\mathbf c\pmod{p^h}.
\]
For each fixed $j$ this is the evaluation of a polynomial $P_j$ of degree $<D$. Define the shift $(\mathsf S P)(m)=P(m+1)$ and the difference $\Delta=\mathsf S-I$. Each application of $\Delta$ lowers the degree, so $\Delta^D P_j=0$. Expanding $\mathsf S^m=(I+\Delta)^m$ and $\Delta^i=(\mathsf S-I)^i$ gives the two identities
\[
 P_j(m)=\sum_{i=0}^{D-1}\binom mi\Delta^i P_j(0),\qquad
 \Delta^iP_j(0)=\sum_{n=0}^{i}(-1)^{i-n}\binom in P_j(n).
\]
Both sums have integer coefficients for $m\ge0$. Thus vanishing at the first $D$ offsets implies vanishing at every offset modulo $p^h$ even if $D\ge p$.

Write $\det(XI-\mathsf T_h)=X^D+\sum_{i=0}^{D-1}\mathsf c_iX^i$ over $\Z/p^h\Z$, with $X$ an indeterminate. Multiplying the Cayley--Hamilton identity on the left by $\mathrm{ev}(m)\mathsf T_h^{\,j}$ and on the right by $\mathbf c$ gives, at each fixed $m$,
\[
 \mathcal X_{j+D}(m)\equiv-\sum_{i=0}^{D-1}\mathsf c_i \mathcal X_{j+i}(m)\pmod{p^h}.
\]
The test in the statement gives $\mathcal X_j(m)\equiv0$ modulo $p^h$ at every offset for $0\le j<D$ by the two difference formulas. Induction on $j$ now proves the assertion for every height. The reverse implication is restriction to the specified heights and offsets.
\end{proof}

\begin{corollary}[A two-height test at small precision]\label{cor:short}
Let $\bar w$ be a double Hasse root and $f\in\B$. If $s=h+2<p-1$, the degree cutoff in \eqref{eq:matrix} can be reduced from $2s$ to $s$. With $\mathcal X=C^{a_*}(C-\gamma)\widetilde f$ as in Corollary~\ref{cor:test}, a necessary and sufficient test for the same progression is
\[
 \mathcal X(m)\equiv0\pmod{p^h}\quad(0\le m<s),\qquad
 (C\mathcal X)(0)\equiv0\pmod{p^h}.
\]
\end{corollary}
\begin{proof}
In the logarithm \eqref{eq:log}, each summand of index $n<p-1$ has coefficient valuation at least its degree, by the bounds in the proof of Lemma~\ref{lem:analytic}. The summands of index $n\ge p-1$ are zero modulo $p^s$. Indeed, their coefficients have valuation at least $n-v_p(n)-\lfloor\log_p(n+1)\rfloor$, which equals $p-2$ for $n=p-1$. For $n\ge p$ put $k=\lfloor\log_p(n+1)\rfloor\ge1$, so that $v_p(n)\le k$ and $n\ge p^k-1$. If $k=1$, then $p\le n<p^2-1$ and the bound is at least $n-2\ge p-2$. If $k\ge2$, the bound is at least $p^k-1-2k\ge p^2-5\ge p-2$. In every case the valuation is at least $p-2\ge s$. Let $\Lambda_{<}$ be the sum of the summands of index $n<p-1$. Then $\Lambda\equiv\Lambda_{<}\pmod{p^s\A}$, and the coefficient of $x^j$ in $\Lambda_{<}$ has valuation at least $j$. Both series are integral, so $\Lambda^k\equiv\Lambda_{<}^k\pmod{p^s\A}$ for every $k$, and the coefficient of $x^j$ in $\Lambda_{<}^k$ has valuation at least $j$. For $k<s$ the factorial $k!$ is a unit because $s<p$, and for $k\ge s$ the series $\Lambda^k/k!$ vanishes modulo $p^s$ because $3k-v_p(k!)\ge2k\ge s$. Hence $\Phi_0\equiv\sum_{k<s}\Lambda_{<}^k/k!\pmod{p^s\A}$, and the coefficient of $x^j$ on the right has valuation at least $j$. By the proof of Corollary~\ref{cor:est}, $\Phi_r=\Phi_0\Phi_r^{\circ}$ with $v_p([x^j]\Phi_r^{\circ})\ge j$, and the coefficient of $x^j$ in $f(px+r)$ lies in $p^j\Z_p$ for every $f\in\A$. Multiplying these three bounds, the coefficient of $x^j$ in $T_\omega f$ is congruent modulo $p^s$ to an element of $p^j\Z_p$, so $T_\omega f$ is congruent modulo $p^s\A$ to a polynomial of degree less than $s$. Since $a_*\ge1$, $\mathcal X=C\mathcal Y_0$ with $\mathcal Y_0=C^{a_*-1}(C-\gamma)\widetilde f\in\B$ and $C=p^{-1}T_\omega$. Hence $\mathcal X$ is congruent modulo $p^{s-1}\A=p^{h+1}\A$ to a polynomial of degree less than $s$, and its coordinates on $\mathsf b_j=px^j$ with $j\ge s$ are divisible by $p^h$. Thus $\mathcal X$ has a representative of degree $<s$ modulo $p^h\B$. Suppose that the first $s$ values of this representative vanish modulo $p^h$. The Vandermonde matrix on the nodes $0,\ldots,s-1$ has determinant $\prod_{0\le i<j<s}(j-i)$, a unit because $s<p$, so every coefficient of the representative is divisible by $p^h$. Hence $\mathcal X=p^h\mathcal Y$ for some $\mathcal Y\in\A$. The last test is then exactly $\sum_r\omega^rg_r\mathcal Y(r)\equiv0\bmod p$. By \eqref{eq:stab}, $C\mathcal Y\in\B$, so every subsequent iterate of $\mathcal Y$ is integral as well. Multiplication by $p^h$ proves sufficiency. Necessity follows by evaluation.
\end{proof}

\section{A finite quotient and its contracting kernel}\label{sec:quot}
The factorial ratio satisfies a first-order recurrence with polynomial coefficients. The associated difference operator $K_t$ telescopes under the transfer operator, so its image is stable and $T_t$ descends to a finite quotient. The quotient is free of rank $q$ and carries the invertible part of Theorem~\ref{th:main}; the image of $K_\omega$ carries its contracting part.

Let $\mathcal S$ contain each reduced fraction $a/b$ with $0<a<b\le L$ exactly $c_b$ times. Set
\[
 q=\#\mathcal S=\sum_{b=2}^L c_b\cdot\#\{1\le a<b:\ (a,b)=1\},\qquad
 N=\prod_{\ell=1}^L\ell^{\ell e_\ell}\in\Z_p^\times .
\]
Each $\alpha\in\mathcal S$ lies in $\Z_p$, because its denominator is at most $L<p$. Assume $q\ge1$ throughout Section~\ref{sec:quot}. For every $\ell$ one has
\[
 \frac{(\ell(n+1))!}{(\ell n)!}=\prod_{i=1}^{\ell}(\ell n+i)=\ell^\ell\prod_{i=1}^\ell\Big(n+\frac i\ell\Big),
 \qquad\text{hence}\qquad
 \frac{g_{n+1}}{g_n}=N\prod_{\ell=1}^L\prod_{i=1}^{\ell}\Big(n+\frac i\ell\Big)^{e_\ell}.
\]
A reduced fraction $a/b<1$ occurs as $i/\ell$ exactly for the multiples $\ell$ of $b$, so the exponent of $n+a/b$ is $c_b$. The value $i/\ell=1$ occurs once for every $\ell$, so the exponent of $n+1$ is $\sum_\ell e_\ell$. Counting all $\ell$ fractions $1/\ell,\ldots,\ell/\ell$ with multiplicity $e_\ell$ gives $q+\sum_\ell e_\ell=\sum_\ell \ell e_\ell=0$, so $\sum_\ell e_\ell=-q$. Therefore
\begin{equation}\label{eq:ratio}
 (n+1)^qg_{n+1}=N\prod_{\alpha\in\mathcal S}(n+\alpha)g_n\qquad(n\ge0).
\end{equation}
The table in Section~\ref{sec:intro} can be reconstructed as follows:
\[
\begin{array}{c|l|l|c}
 d&\text{nonzero }(\ell,e_\ell)&\text{nonzero }(b,c_b),\ b>1&N\\\hline
 2&(1,-6),(2,3)&(2,3)&2^6\\
 3&(1,-5),(2,1),(3,1)&(2,1),(3,1)&2^2 3^3\\
 4&(1,-4),(4,1)&(2,1),(4,1)&4^4\\
 6&(1,-3),(3,-1),(6,1)&(2,1),(6,1)&6^6/3^3
\end{array}
\]
For example, for $d=6$ one has $c_2=e_6=1$, $c_3=e_3+e_6=0$ and $c_6=e_6=1$. All four rows have $q=3$ and the three fractions $1/2,1/d,1-1/d$, with repetitions allowed; these are the parameters $\alpha_1,\alpha_2,\alpha_3$ of Section~\ref{sec:intro}. For $t\in\Z_p$ and $P\in\A$ define
\[
 K_tP(x)=x^qP(x)-Nt\prod_{\alpha\in\mathcal S}(x+\alpha)P(x+1).
\]
Translation $P(x)\mapsto P(x+1)$ maps $\A$ to itself with norm at most one: on a monomial it is given by the binomial expansion, which has integer coefficients, and the general case follows by passage to the closure. Hence $K_t$ is a bounded $\Z_p$-linear map $\A\to\A$ of norm at most one. Finally put
\[
 D_0(x)=\prod_{i\ge0}\Phi_0(p^i x).
\]
The proof of Proposition~\ref{prop:kernel} shows that this product converges in $\A$ and that $D_0\in1+p^3x\A$; in particular $D_0$ is a unit of $\A$.

\begin{proposition}\label{prop:kernel}
For any $t\in\Z_p^\times$ and any $P\in\A$ we have
\begin{equation}\label{eq:telescope}
 T_t K_tP=p^qK_{t^p}\big[\Phi_0(x)P(px)\big].
\end{equation}
Write $\Z_p[x]_{<q}$ for the polynomials of degree less than $q$, including zero. If $1-Nt$ is a unit, there is an integral topological direct sum
\[
 \A=\Z_p[x]_{<q}\oplus K_t\A ,
\]
and both projections have norm at most one. At $t=\omega$ with $1-N\omega$ a unit, the map $Q\mapsto K_\omega[D_0Q]$ is an isomorphism of $\A$ onto $K_\omega\A$, bounded with bounded inverse, and
\[
 T_\omega K_\omega[D_0Q]=K_\omega\big[D_0\cdot p^qQ(px)\big]\qquad(Q\in\A).
\]
Thus the restriction of $T_\omega$ to $K_\omega\A$ is conjugate over $\Z_p$ to $Q(x)\mapsto p^qQ(px)$ on $\A$.
\end{proposition}
\begin{proof}
\emph{The telescoping identity.} Fix an integer $k\ge0$, put $n_r=pk+r$ for $0\le r\le p$, and put $\Upsilon_P(n)=n^qg_nP(n)$. By \eqref{eq:ratio},
\[
 g_nK_tP(n)=n^qg_nP(n)-t\,(n+1)^qg_{n+1}P(n+1)=\Upsilon_P(n)-t\,\Upsilon_P(n+1).
\]
Since $\Phi_r(k)=g_{n_r}/g_k$, the $r$th summand of $(T_tK_tP)(k)$, multiplied by $g_k$, is
\[
 t^r g_{n_r} K_tP(n_r)=t^r\Upsilon_P(n_r)-t^{r+1}\Upsilon_P(n_r+1).
\]
As $n_r+1=n_{r+1}$, summing over $0\le r<p$ telescopes to $[\Upsilon_P(pk)-t^p\Upsilon_P(pk+p)]/g_k$. The two survivors are
\[
 (pk)^q\frac{g_{pk}}{g_k}P(pk)
  -t^p(p(k+1))^q\frac{g_{p(k+1)}}{g_k}P(p(k+1)).
\]
In the second term factor the quotient as
\[
 \frac{g_{p(k+1)}}{g_k}
   =\Phi_0(k+1)\frac{g_{k+1}}{g_k},\qquad
 (k+1)^q\frac{g_{k+1}}{g_k}
   =N\prod_{\alpha\in\mathcal S}(k+\alpha).
\]
Define $P^{\sharp}(x)=\Phi_0(x)P(px)\in\A$. Since $g_{pk}/g_k=\Phi_0(k)$, substitution in the two endpoint terms yields
\[
 p^q\left[k^q P^{\sharp}(k)-Nt^p\prod_{\alpha\in\mathcal S}(k+\alpha)P^{\sharp}(k+1)\right]
 =p^q(K_{t^p}P^{\sharp})(k).
\]
This proves \eqref{eq:telescope} at each nonnegative integer $k$ and hence in $\A$ by Lemma~\ref{lem:identity}.

\emph{The direct sum.} The leading term of $K_tx^j$ is $(1-Nt)x^{j+q}$. Let $\mathsf G$ be a polynomial of degree $j+q\ge q$ with leading coefficient $\operatorname{lc}(\mathsf G)$, and replace it by $\mathsf G-\operatorname{lc}(\mathsf G)(1-Nt)^{-1}K_tx^j$. The top term cancels and the degree decreases. Since $K_tx^j$ has coefficients in $\Z_p$ and $1-Nt$ is a unit, the nonarchimedean triangle inequality bounds every coefficient of the new polynomial by $\|\mathsf G\|$. Iterating until the degree is less than $q$ gives
\[
 \mathsf G=\mathsf G_{\rm rem}+K_t\mathsf G_{\rm quo},\qquad \deg \mathsf G_{\rm rem}<q,\qquad
 \|\mathsf G_{\rm rem}\|,\ \|\mathsf G_{\rm quo}\|\le\|\mathsf G\| .
\]
The decomposition is unique: if a polynomial of degree less than $q$ equals $K_tP$ for a nonzero polynomial $P$ of degree $j$, comparing the coefficients of $x^{j+q}$ gives $(1-Nt)\operatorname{lc}(P)=0$, which is impossible. For a restricted series, apply the division to its truncations. The norm bounds applied to differences of truncations show that the remainders and the quotients form Cauchy sequences, so the two maps $\mathsf G\mapsto \mathsf G_{\rm rem}$ and $\mathsf G\mapsto\mathsf G_{\rm quo}$ extend to $\Z_p$-linear maps on $\A$ of norm at most one. The identity $\mathsf G=\mathsf G_{\rm rem}+K_t\mathsf G_{\rm quo}$ and the two inverse identities, which say that a polynomial of degree less than $q$ plus $K_tP$ has that polynomial as remainder and $P$ as quotient, hold on polynomials and pass to the limit by continuity. This proves the asserted direct sum, with $K_t$ an isomorphism of $\A$ onto its image.

\emph{The unit $D_0$.} Put $D_0^{(n)}(x)=\prod_{i=0}^{n-1}\Phi_0(p^ix)$ for $n\ge1$. By Lemma~\ref{lem:analytic}, $\Phi_0\in1+p^3x\A$, so the $i$th factor $\Phi_0(p^ix)$ lies in $1+p^{i+3}x\A$. Each partial product therefore has norm one, and $D_0^{(n+1)}-D_0^{(n)}=D_0^{(n)}(\Phi_0(p^nx)-1)\in p^{n+3}x\A$. Completeness gives the limit $D_0\in1+p^3x\A$, with inverse $\sum_{k\ge0}(1-D_0)^k$. Removing the first factor gives $D_0(x)=\Phi_0(x)D_0(px)$.

\emph{The conjugation.} Substitute $P=D_0Q$ and $t=\omega=\omega^p$ in \eqref{eq:telescope}. The right side is
\[
 p^qK_\omega[\Phi_0(x)D_0(px)Q(px)]
   =K_\omega[D_0(x)\,p^qQ(px)].
\]
Multiplication by $D_0$ and the isomorphism $K_\omega$ from $\A$ onto $K_\omega\A$ are both bounded with bounded inverses. Thus $Q\mapsto K_\omega[D_0Q]$ implements the claimed conjugation.
\end{proof}
When $1-Nt$ is a unit, call $t$ \emph{regular}. For regular $t$ and $f\in\A$ let $\mathcal R_t f\in\Z_p^{q}$ be the row of coefficients of the polynomial remainder of $f$ in the direct sum of Proposition~\ref{prop:kernel}, ordered by increasing degree. Thus $\mathcal R_t$ has norm at most one, its kernel on $\A$ is $K_t\A$, and it fixes the polynomials of degree less than $q$. For the four signatures $q=3$, and
\begin{equation}\label{eq:lattice}
 \mathcal R_t(\B)=\Lcal:=\Z_p\oplus\Z_p\oplus p\Z_p,\qquad
 \ker(\mathcal R_t|_{\B})=pK_t\A .
\end{equation}
In fact $\mathcal R_t$ fixes $1,x,x^2$, so $\mathcal R_t(\Z_p+\Z_px)=\Z_p\oplus\Z_p\oplus0$ and $\mathcal R_t(p\A)=p\Z_p^3$; adding the two gives $\mathcal R_t(\B)=\Lcal$. If $f=f_0+f_1x+pP\in\B$ with $P\in\A$ lies in the kernel, then $(f_0,f_1,0)=-p\mathcal R_t(P)$, so $f_0,f_1\in p\Z_p$. Hence $f\in p\A$ and $\mathcal R_t(f/p)=0$, that is, $f/p\in K_t\A$. Conversely every element of $pK_t\A$ belongs to $\B$ and has zero remainder. Thus the integral quotient $\B/pK_t\A\cong\Lcal$ is specified directly by the formulas for the sums. Its geometric interpretation, in Section~\ref{sec:frob}, is used over $\Q_p$.

\section{The three coordinates modulo \texorpdfstring{$p$}{p}}\label{sec:red}
For the four elliptic signatures the reduction of $C$ modulo $p$ is a $3\times3$ matrix whose entries are values of the first truncation and of its parameter jets. Proposition~\ref{prop:matrix} computes that matrix at a double Hasse root. The two inputs are Clausen's factorization of the truncated ${}_3F_2$, which forces every root away from $z=1$ to be exactly double, and a symmetric bilinear identity for the jets, which fixes the diagonal sign $\chi_{\rm H}$ and the extra vanishing of the truncation modulo $p^2$.

Fix one of the four signatures and a prime $p>7$. Write $z=Nw$, $\theta=z\,\dd/\dd z$, $\rho_n=g_n/N^n=\prod_{i=1}^3(\alpha_i)_n/(n!)^3$ for $n\ge0$, $F_p(z)=\sum_{r<p}\rho_rz^r$, and $\sigma=(d-1)/d^2=\alpha_2\alpha_3$. Thus $F_p(Nw)=H_p(w)$ and $(\theta F_p)(Nw)=(\theta_wH_p)(w)$. For a double Hasse root $\bar w$ put $z_0=N\bar w\in\F_p^\times$; evaluation at $z_0$ uses coefficientwise reduction, whereas at $z=Nw$ divisions by $p$ are taken before reduction.

\begin{lemma}\label{lem:clausen}
Every root of $F_p\bmod p$ in $\overline{\F}_p$ other than $1$ is exactly double. A root at $1$, if present, is simple.
\end{lemma}
\begin{proof}
Let $l$ be the smaller residue of $-1/d,-(1-1/d)$ in $[0,p-1]$. They are complementary in $p-1$. If $p=kd+1$, then $dk\equiv-1\pmod p$. If $p=kd-1$, then $d(k-1)\equiv1-d\pmod p$. The smaller residue is respectively $k$ or $k-1$, giving $l=\lfloor p/d\rfloor$. These exhaust the primes under consideration. Hence $\{1/d,1-1/d\}\equiv\{-l,1+l\}\pmod p$, and the parameters $1/d,1-1/d$ may be replaced by $-l,1+l$ modulo $p$ at all indices $r<p$. For upper parameters $\mathsf a_1,\ldots,\mathsf a_{k+1}$ and lower parameters $\mathsf c_1,\ldots,\mathsf c_k$, where $k\in\{1,2\}$, our convention for the hypergeometric series is
\[
 {}_{k+1}F_k(\mathsf a_1,\ldots,\mathsf a_{k+1};\mathsf c_1,\ldots,\mathsf c_k;z)
  =\sum_{n\ge0}\frac{\prod_i(\mathsf a_i)_n}{\prod_j(\mathsf c_j)_n}\frac{z^n}{n!}.
\]
The terminating identity is
\[
 {}_3F_2(1/2,-l,1+l;1,1;z)=P_l(\sqrt{1-z})^2 ,
\]
where $P_l$ is the Legendre polynomial with $P_l(1)=1$. To prove it, take a variable $\tau$ and put $y=1-2\tau$, so $z=4\tau(1-\tau)=1-y^2$. The Jacobi polynomial formula specialized to parameters $(0,0)$ gives the first equality below \cite[Eq.~18.5.7]{DLMF}. The Gauss quadratic transformation, applied with the two upper parameters $-l/2$ and $(1+l)/2$, whose sum is $1/2$, gives the second near $\tau=0$ \cite[Eq.~15.8.18]{DLMF}. Thus
\[
 P_l(1-2\tau)={}_2F_1(-l,1+l;1;\tau)
   ={}_2F_1(-l/2,(1+l)/2;1;4\tau(1-\tau)).
\]
Clausen's identity \cite[Eq.~16.12.2]{DLMF} expresses the square of a series ${}_2F_1$ whose lower parameter exceeds the sum of its upper parameters by $1/2$ as a series ${}_3F_2$ whose upper parameters are the doubles of the two upper parameters and their sum, and whose lower parameters are the old lower parameter $\mathsf c_1$ and $2\mathsf c_1-1=2(\mathsf a_1+\mathsf a_2)$, where $\mathsf a_1,\mathsf a_2$ are the old upper parameters and $\mathsf c_1=\mathsf a_1+\mathsf a_2+1/2$. For the upper parameters $-l/2$ and $(1+l)/2$ the doubles are $-l$ and $1+l$, the sum is $1/2$, and both lower parameters are $1$. Clausen's identity therefore squares the last series to the displayed $ {}_3F_2$ in the variable $z=4\tau(1-\tau)$. This first gives an identity of power series at $\tau=0$. The left side squared is a polynomial in $y^2=1-z$ since $P_l(-y)=(-1)^lP_l(y)$, and the $ {}_3F_2$ terminates at $l$. Both sides are polynomials in $z$ that agree as power series in $\tau$, so they are equal.

For $r<p$ all three denominator factorials are units, and $(-l)_r$ vanishes for $r>l$. Coefficientwise reduction of the terminating series therefore gives exactly $F_p\bmod p$, so that $F_p(z)\equiv P_l(y)^2\pmod p$ with $y^2=1-z$. The polynomial $P_l(y)=\sum_{k=0}^l\binom lk\binom{l+k}{k}((y-1)/2)^k$ has $p$-integral coefficients and degree $l<p$. Its roots in $\overline{\F}_p$ are simple. Indeed $P_l(\pm1)=(\pm1)^l\ne0$, and if $P_l$ and $P_l'$ vanished at $y_0\ne\pm1$, the equation
$(1-y^2)P_l''-2yP_l'+l(l+1)P_l=0$ would give $P_l''(y_0)=0$. Differentiating the equation $n$ times leaves coefficient $1-y^2$ on $P_l^{(n+2)}$, while the remaining derivatives have order at most $n+1$. Induction forces all derivatives through order $l$ to vanish at $y_0$. Since $l<p$, Taylor expansion about $y_0$ would give $P_l=0$, contradicting $P_l(1)=1$. By the parity of $P_l$ its nonzero roots come in pairs $\pm y_1,\ldots,\pm y_n$ with distinct squares, and $0$ is a root exactly when $l$ is odd. Hence, with a nonzero constant $\mathsf k$, and with $\mathsf o=1$ if $l$ is odd and $\mathsf o=0$ if $l$ is even,
\[
 P_l(y)^2=\mathsf k\,y^{2\mathsf o}\prod_{i=1}^{n}(y^2-y_i^2)^2
 =\mathsf k\,(1-z)^{\mathsf o}\prod_{i=1}^{n}(1-y_i^2-z)^2 .
\]
The roots $z=1-y_i^2$ are pairwise distinct, different from $1$ because $y_i\ne0$, and exactly double; the root $z=1$ occurs only if $\mathsf o=1$ and is then simple.
\end{proof}

\subsection{The deformed truncation and the reduced matrix}
The dependence of the digit interpolants on $x$ is captured by a deformation of the truncation $F_p$ in an auxiliary variable $\nu$. Its jets in $\nu$ give the reduction of the transfer operator on the first three basis vectors.

For $0\le r<p$ and an indeterminate $\nu$ define
\[
 \rho_r(\nu)=\frac{\prod_{i=1}^3(\nu+\alpha_i)_r}{((1+\nu)_r)^3},\qquad
 F_p(\nu,z)=\sum_{r<p}\rho_r(\nu)z^r ,
\]
so that $\rho_r(0)=\rho_r$ and $F_p(0,z)=F_p(z)$. For $r<p$ the denominator takes the unit value $(r!)^3$ at $\nu=0$, so all the Taylor coefficients at $\nu=0$ of $\rho_r$ are in $\Z_p$. Let
\[
 \mathfrak L(\Theta)=\Theta^3-z\prod_{i=1}^3(\Theta+\alpha_i)
   =(1-z)\Theta^3-z\big(\tfrac32\Theta^2+(\tfrac12+\sigma)\Theta+\tfrac\sigma2\big)
\]
be the hypergeometric operator in an indeterminate $\Theta$; the second form uses $\prod_i(\Theta+\alpha_i)=(\Theta+\tfrac12)(\Theta^2+\Theta+\sigma)$. Define, for $0\le i,j\le2$,
\[
 \widehat J_{ij}=[\nu^j](\theta+\nu)^iF_p(\nu,z)\in\Z_p[z],\qquad
 J_{ij}=\widehat J_{ij}\bmod p\in\F_p[z],
\]
and write $J=(J_{ij})$ for the matrix with row index $i$ and column index $j$. The digit interpolants satisfy
\begin{equation}\label{eq:poch}
 \Phi_r(x)=\Phi_0(x)N^r \rho_r(px)\qquad(0\le r<p).
\end{equation}
Indeed, at an integer $k\ge0$, applying \eqref{eq:ratio} with $q=3$ successively at $n=pk,\ldots,pk+r-1$ gives
\[
 \frac{g_{pk+r}}{g_{pk}}
 =\prod_{j=0}^{r-1}\frac{N\prod_i(pk+j+\alpha_i)}{(pk+j+1)^3}
 =N^r\rho_r(pk),
\]
and every denominator $pk+j+1$ here is a unit because $j+1\le r<p$. Multiplying by $g_{pk}/g_k=\Phi_0(k)$ gives \eqref{eq:poch} at $x=k$. Both sides of \eqref{eq:poch} belong to $\A$, because $(1+px)_r$ is a unit of $\A$ for $r<p$, so Lemma~\ref{lem:identity} gives \eqref{eq:poch} in $\A$.

By \eqref{eq:poch} and $\Phi_0\equiv1\pmod{p^3\A}$ (Lemma~\ref{lem:analytic}), for $i\ge0$ and any lift $w$ with $z=Nw$,
\[
 T_wx^i=\sum_{r<p}w^r\Phi_r(x)(px+r)^i\equiv\sum_{r<p}z^r\rho_r(px)(px+r)^i
 =\big[(\theta+\nu)^iF_p(\nu,z)\big]_{\nu=px}\pmod{p^3\A},
\]
since $(\theta+\nu)^i(\rho_r(\nu)z^r)=(r+\nu)^i\rho_r(\nu)z^r$. Hence, for $0\le i,j\le2$, the coefficient of $x^j$ in $T_wx^i$ is $p^j\widehat J_{ij}(Nw)$ modulo $p^3$. Now pass to $C_w:=p^{-1}T_w$ and to the basis $\mathsf b_i=p^{\iota_i}x^i$. The coordinate of $C_w\mathsf b_i=p^{\iota_i-1}T_wx^i$ on $\mathsf b_j$ is $p^{\iota_i-1-\iota_j}[x^j]T_wx^i\equiv p^{\,j+\iota_i-1-\iota_j}\widehat J_{ij}(Nw)$. Arranged with output index $j$ as row and input index $i$ as column, the exponents $j+\iota_i-1-\iota_j$ are
\[
 \begin{pmatrix}-1&-1&0\\0&0&1\\0&0&1\end{pmatrix}.
\]
At a double Hasse root the two divisions by $p$ in row zero are integral, because $\widehat J_{00}(Nw)=F_p(Nw)=H_p(w)$ and $\widehat J_{10}(Nw)=(\theta F_p)(Nw)=(\theta_wH_p)(w)$ are divisible by $p$. The bottom two entries of the last column vanish modulo $p$. The congruence for $[x^j]T_wx^i$ holds modulo $p^3$ and the entries are obtained after division by at most $p^2$, so they are determined modulo $p$. Therefore, in the basis $\bar{\mathsf b}_0,\bar{\mathsf b}_1,\bar{\mathsf b}_2$ of $\overline{\B}_{\le2}$, the matrix of $\bar C_w$ at a double root, with input columns, is
\begin{equation}\label{eq:raw}
 \begin{pmatrix}
 F_p(Nw)/p & (\theta F_p)(Nw)/p & J_{20}(z_0)\\
 J_{01}(z_0) & J_{11}(z_0) & 0 \\
 J_{02}(z_0) & J_{12}(z_0) & 0
 \end{pmatrix}\pmod p.
\end{equation}

\subsection{A bilinear identity for the digit jets}
The companion matrix $A(z)$ of the hypergeometric equation preserves an explicit symmetric form $\Gamma(z)$. Applied to the truncated jets, this invariance survives reduction modulo $p$ up to the boundary factor $1-z^p$, and it determines the jet matrix $J$ at a double root.

Let
\[
 \Gamma(z)=\begin{pmatrix}
 -\sigma z&-z/2&1-z\\-z/2&-(1-z)&0\\1-z&0&0
 \end{pmatrix},\quad
 A(z)=\begin{pmatrix}
 0&1&0\\0&0&1\\
 \dfrac{\sigma z}{2(1-z)}&
 \dfrac{(1/2+\sigma)z}{1-z}&
 \dfrac{3z}{2(1-z)}
 \end{pmatrix}.
\]
The last row of $A(z)$ expresses $\mathfrak L(\Theta)=0$ in the form $\Theta^3=\frac{z}{1-z}(\tfrac32\Theta^2+(\tfrac12+\sigma)\Theta+\tfrac\sigma2)$, so $A(z)$ is the companion matrix of the hypergeometric equation $\mathfrak L(\theta)y=0$ for the column $(y,\theta y,\theta^2y)^{\mathsf t}$. Multiplication gives
\[
 \Gamma A=\begin{pmatrix}
 \sigma z/2&z/2&z\\0&-z/2&-(1-z)\\0&1-z&0
 \end{pmatrix}.
\]
Since $\Gamma$ is symmetric, $A^{\mathsf t}\Gamma=(\Gamma A)^{\mathsf t}$. Adding its transpose gives first row $(\sigma z,z/2,z)$ and lower-right block $\operatorname{diag}(-z,0)$. Applying $\theta$ to the entries of $\Gamma$ gives first row $(-\sigma z,-z/2,-z)$ and lower-right block $\operatorname{diag}(z,0)$, the negatives of these entries. Hence
\begin{equation}\label{eq:gram}
 \theta \Gamma+A^{\mathsf t}\Gamma+\Gamma A=0 .
\end{equation}
\begin{lemma}\label{lem:gram}
Over $\F_p[z]$ one has
\[
 J^{\mathsf t}\Gamma(z)J=(1-z^p)\Gamma(0),\qquad
 \det J=(1-z)^{3(p-1)/2}.
\]
\end{lemma}
\begin{proof}
Work with two indeterminates $\nu$ and $\tilde \nu$ and reduce all coefficients modulo $p$, so that $\rho_r(\nu)\in\F_p(\nu)$ is regular at $\nu=0$. Put $\boldsymbol y_\nu=((\theta+\nu)^iF_p(\nu,z))_{i=0}^2$ as a column.

\emph{Step 1: an inhomogeneous equation.} For $1\le r<p$ the coefficient of $z^r$ in $\mathfrak L(\theta+\nu)F_p(\nu,z)$ is
\[
 (r+\nu)^3\rho_r(\nu)-\prod_i(r-1+\nu+\alpha_i)\,\rho_{r-1}(\nu)=0,
\]
because $\rho_r(\nu)/\rho_{r-1}(\nu)=\prod_i(\nu+\alpha_i+r-1)/(\nu+r)^3$. The constant term is $\nu^3\rho_0(\nu)=\nu^3$. The coefficient of $z^p$ is
\[
 -\prod_i(p-1+\nu+\alpha_i)\,\rho_{p-1}(\nu)=-\frac{\prod_i(\nu+\alpha_i)_p}{\prod_{j=1}^{p-1}(\nu+j)^3}.
\]
Each set $\{\alpha_i+j:0\le j<p\}$ runs through $\F_p$, so each numerator product is $\prod_{c\in\F_p}(\nu+c)=\nu^p-\nu$, whereas $\prod_{j=1}^{p-1}(\nu+j)=(\nu^p-\nu)/\nu$. Cancelling the three copies of $\nu^p-\nu$ leaves $-\nu^3$. Hence
\[
 \mathfrak L(\theta+\nu)F_p(\nu,z)=\nu^3(1-z^p).
\]
Dividing by $1-z$ and using the second form of $\mathfrak L$, this reads
\[
 (\theta+\nu)\boldsymbol y_\nu=A(z)\boldsymbol y_\nu+\frac{\nu^3(1-z^p)}{1-z}\,(0,0,1)^{\mathsf t}.
\]

\emph{Step 2: the pairing.} By the product rule,
\[
 \theta(\boldsymbol y_\nu^{\mathsf t}\Gamma \boldsymbol y_{\tilde \nu})
 =(\theta\boldsymbol y_\nu)^{\mathsf t}\Gamma \boldsymbol y_{\tilde \nu}
  +\boldsymbol y_\nu^{\mathsf t}(\theta\Gamma) \boldsymbol y_{\tilde \nu}
  +\boldsymbol y_\nu^{\mathsf t}\Gamma\,\theta \boldsymbol y_{\tilde \nu}.
\]
Insert $\theta\boldsymbol y_\nu=(A-\nu)\boldsymbol y_\nu+\frac{\nu^3(1-z^p)}{1-z}(0,0,1)^{\mathsf t}$ and the same formula for $\tilde \nu$. The terms containing $A$ and $\theta\Gamma$ combine to $\boldsymbol y_\nu^{\mathsf t}(A^{\mathsf t}\Gamma+\theta\Gamma+\Gamma A)\boldsymbol y_{\tilde \nu}=0$ by \eqref{eq:gram}. The terms $-\nu$ and $-\tilde \nu$ give $-(\nu+\tilde \nu)\boldsymbol y_\nu^{\mathsf t}\Gamma \boldsymbol y_{\tilde \nu}$. Since $(0,0,1)\Gamma=(1-z,0,0)$ and the first entry of $\boldsymbol y_{\tilde \nu}$ is $F_p(\tilde \nu,z)$, the two inhomogeneous terms give $(1-z^p)\{\nu^3F_p(\tilde \nu,z)+\tilde \nu^3F_p(\nu,z)\}$. Therefore
\[
 (\theta+\nu+\tilde \nu)(\boldsymbol y_\nu^{\mathsf t}\Gamma \boldsymbol y_{\tilde \nu})
 =(1-z^p)\{\nu^3F_p(\tilde \nu,z)+\tilde \nu^3F_p(\nu,z)\}.
\]

\emph{Step 3: solving coefficient by coefficient.} The entries of $\boldsymbol y_\nu$ have degree at most $p-1$ in $z$ and those of $\Gamma$ have degree at most one, so $\boldsymbol y_\nu^{\mathsf t}\Gamma \boldsymbol y_{\tilde \nu}=\sum_{n=0}^{2p-1}\mathsf q_nz^n$ with coefficients $\mathsf q_n\in\F_p(\nu,\tilde \nu)$. Comparing coefficients of $z^n$ gives $(n+\nu+\tilde \nu)\mathsf q_n=\nu^3\rho_n(\tilde \nu)+\tilde \nu^3\rho_n(\nu)$ for $0\le n<p$ and $(n+\nu+\tilde \nu)\mathsf q_n=-(\nu^3\rho_{n-p}(\tilde \nu)+\tilde \nu^3\rho_{n-p}(\nu))$ for $p\le n<2p$. Since $n+p=n$ in $\F_p$, this gives $\mathsf q_{n+p}=-\mathsf q_n$ for $0\le n<p$, and
\[
 \boldsymbol y_\nu^{\mathsf t}\Gamma \boldsymbol y_{\tilde \nu}
 =(1-z^p)\sum_{r<p}\frac{\nu^3\rho_r(\tilde \nu)+\tilde \nu^3\rho_r(\nu)}{r+\nu+\tilde \nu}z^r .
\]

\emph{Step 4: reading off the jets.} Expand both sides in powers of $\nu$ and $\tilde \nu$ and work modulo the ideal $(\nu^3,\tilde \nu^3)$. For $r>0$ the denominator $r+\nu+\tilde \nu$ is invertible in $\F_p[[\nu,\tilde \nu]]$ and the numerator lies in $(\nu^3,\tilde \nu^3)$, so each such term vanishes. The term $r=0$ equals $(\nu^3+\tilde \nu^3)/(\nu+\tilde \nu)=\nu^2-\nu\tilde \nu+\tilde \nu^2$. On the left, $\boldsymbol y_\nu\equiv\sum_{j=0}^2\nu^j J_{\bullet j}$ modulo $\nu^3$, where $J_{\bullet j}$ is column $j$ of $J$, so the coefficient of $\nu^j\tilde \nu^{j'}$ is $J_{\bullet j}^{\mathsf t}\Gamma J_{\bullet j'}=(J^{\mathsf t}\Gamma J)_{jj'}$. On the right only the monomials $\nu^2$, $\nu\tilde \nu$, $\tilde \nu^2$ occur, with coefficients $1,-1,1$. The matrix with entries $1$ at $(2,0)$ and $(0,2)$, $-1$ at $(1,1)$ and zero elsewhere is $\Gamma(0)$. This proves the first identity.

\emph{Step 5: the determinant.} The only nonzero entry of the last row of $\Gamma(z)$ is $1-z$, in column zero, and its cofactor is $\det\begin{pmatrix}-z/2&1-z\\-(1-z)&0\end{pmatrix}=(1-z)^2$. Hence $\det \Gamma(z)=(1-z)^3$, and $\det\Gamma(0)=1$. Taking determinants in the first identity gives $(\det J)^2(1-z)^3=(1-z^p)^3=(1-z)^{3p}$, hence $(\det J)^2=(1-z)^{3(p-1)}$ in $\F_p[z]$. As $\F_p[z]$ is a domain, $\det J=\pm(1-z)^{3(p-1)/2}$. At $z=0$ one has $F_p(\nu,0)=1$ and $(\theta+\nu)^iF_p(\nu,0)=\nu^i$, so $J(0)=I$ and the sign is $+$.
\end{proof}

\begin{proposition}\label{prop:matrix}
Let $\bar w$ be a double Hasse root of one of the four signatures, with $p>7$, and let $w$ be any lift. Then $z_0\ne1$, $H_p(w)=F_p(Nw)\in p^2\Z_p$, and the matrix \eqref{eq:raw} is
\[
 M_w=\begin{pmatrix}0&\beta_w&\mu\\0&\chi_{\rm H}&0\\1/\mu&\kappa&0\end{pmatrix},
 \qquad\text{where}\quad
 \begin{aligned}
 \mu&=(\theta^2F_p)(z_0)\ne0,\\
 \beta_w&=(\theta F_p)(Nw)/p\bmod p,\\
 \kappa&=J_{12}(z_0).
 \end{aligned}
\]
Its characteristic polynomial in an indeterminate $X$ is $(X^2-1)(X-\chi_{\rm H})$. Moreover
\begin{equation}\label{eq:Msquare}
 M_w^2-I=(\beta_w+\chi_{\rm H}\mu\kappa)\begin{pmatrix}\chi_{\rm H}\\0\\1/\mu\end{pmatrix}(0,1,0),
 \qquad (M_w^2-I)^2=0 .
\end{equation}
\end{proposition}
\begin{proof}
The residue $z_0$ is a root of $F_p\bmod p$ of multiplicity at least two, because $F_p(z_0)=H_p(\bar w)=0$ and $(\theta F_p)(z_0)=(\theta_wH_p)(\bar w)=0$. By Lemma~\ref{lem:clausen}, $z_0\ne1$ and the root is exactly double, so $\mu=(\theta^2F_p)(z_0)=z_0^2F_p''(z_0)\ne0$. All entries of $J$ below are evaluated at $z_0$. Column zero of $J$ consists of $J_{i0}=(\theta^iF_p)(z_0)$, so it is $(0,0,\mu)^{\mathsf t}$. By Lemma~\ref{lem:gram}, the pairing of column zero with column $j$ is $\mu(1-z_0)J_{0j}=(1-z_0^p)\Gamma(0)_{0j}$, because the last row of $\Gamma(z_0)$ is $(1-z_0,0,0)$. For $j=1$ this gives $J_{01}=0$, and for $j=2$ it gives $\mu J_{02}=(1-z_0^p)/(1-z_0)=(1-z_0)^{p-1}=1$. Expanding the determinant along column zero gives $\det J=\mu(J_{01}J_{12}-J_{02}J_{11})=-\mu J_{02}J_{11}=-J_{11}$. By Lemma~\ref{lem:gram} and Euler's criterion,
\[
 J_{11}=-(1-z_0)^{3(p-1)/2}=-\Big(\leg{1-z_0}{p}\Big)^{3}=-\leg{1-z_0}{p}=\chi_{\rm H}.
\]

It remains to find $F_p(Nw)/p\bmod p$. Over $\Q_p$ one has the exact equation $\mathfrak L(\theta)F_p=-p^3\rho_pz^p$. Here $\rho_p$ is a unit by $g_p/g_1=\Phi_0(1)\in1+p^3\Z_p$ and $p>7$. Put $\boldsymbol y=(F_p,\theta F_p,\theta^2F_p)^{\mathsf t}$ and $\mathcal I=\boldsymbol y^{\mathsf t}\Gamma\boldsymbol y$. The inhomogeneous equation and the bilinear identity give
\[
\begin{aligned}
 \theta\boldsymbol y-A\boldsymbol y
 &= (0,0,-p^3\rho_pz^p/(1-z))^{\mathsf t},\\
 \boldsymbol y^{\mathsf t}\Gamma(0,0,1)^{\mathsf t}&=(1-z)F_p,\\
 \theta\mathcal I
 &=2\boldsymbol y^{\mathsf t}\Gamma(\theta\boldsymbol y-A\boldsymbol y)
     +\boldsymbol y^{\mathsf t}(\theta \Gamma+A^{\mathsf t}\Gamma+\Gamma A)\boldsymbol y
 =-2p^3\rho_pz^pF_p .
\end{aligned}
\]
The constant term of $\mathcal I$ is zero. For $1\le n\le 2p-1$, $n[z^n]\mathcal I$ is in $p^3\Z_p$ and $v_p(n)\le1$. Since the degree is at most $2p-1$, every coefficient lies in $p^2\Z_p$. Multiplication in the defining quadratic form gives
\[
 \mathcal I=-\sigma zF_p^2-zF_p\theta F_p-(1-z)(\theta F_p)^2
                 +2(1-z)F_p\theta^2F_p .
\]
At $z=Nw$ the first three terms are in $p^2\Z_p$ by the double-root condition. Subtract them from $\mathcal I(Nw)\in p^2\Z_p$. The remaining term is $F_p(Nw)$ times $2(1-Nw)(\theta^2F_p)(Nw)$, which reduces to $2(1-z_0)\mu\ne0$ and is therefore a unit. Hence $F_p(Nw)\in p^2\Z_p$ and the top left entry in \eqref{eq:raw} vanishes. The remaining entries of \eqref{eq:raw} are $\beta_w$, $J_{20}=\mu$, $J_{01}=0$, $J_{11}=\chi_{\rm H}$, $J_{02}=1/\mu$ and $J_{12}=\kappa$, which gives $M_w$.
Finally
\[
 \det(XI-M_w)=(X-\chi_{\rm H})\det\begin{pmatrix}X&-\mu\\-1/\mu&X\end{pmatrix}
 =(X-\chi_{\rm H})(X^2-1).
\]
by expansion along the middle row. Multiplying out and using $\chi_{\rm H}^2=1$,
\[
 M_w^2=\begin{pmatrix}1&\chi_{\rm H}\beta_w+\mu\kappa&0\\0&1&0\\0&\beta_w/\mu+\chi_{\rm H}\kappa&1\end{pmatrix},
\]
which is the first formula in \eqref{eq:Msquare}: the entries of column one of $M_w^2-I$ are $(\beta_w+\chi_{\rm H}\mu\kappa)\chi_{\rm H}=\chi_{\rm H}\beta_w+\mu\kappa$, zero, and $(\beta_w+\chi_{\rm H}\mu\kappa)/\mu$. The matrix $M_w^2-I$ has square zero because $(0,1,0)(\chi_{\rm H},0,1/\mu)^{\mathsf t}=0$.
\end{proof}
For a numerical reconstruction, take $p=11$, $d=2$ and the double Hasse root $\bar w=4$, for which $\omega\equiv81\pmod{121}$, since $4^{11}\equiv81\pmod{121}$. Use the lift $w=81$ and set $\mathsf U_i(k)=(T_w \mathsf b_i)(k)$ for $k=0,1,2$, that is, the sum of $w^rg_{11k+r}\mathsf b_i(11k+r)/g_k$ over $0\le r<11$, with $g_n=\binom{2n}{n}^3$ and $(g_0,g_1,g_2)=(1,8,216)$, all units at $11$. Modulo $11^3=1331$ each $T_w \mathsf b_i$ is represented by a polynomial $\mathsf u_{i,0}+\mathsf u_{i,1}x+\mathsf u_{i,2}x^2$ of degree at most two, by the bounds at the beginning of Section~\ref{sec:finite}. Then $\mathsf u_{i,0}=\mathsf U_i(0)$, $2\mathsf u_{i,2}=\mathsf U_i(2)-2\mathsf U_i(1)+\mathsf U_i(0)$ and $\mathsf u_{i,1}=\mathsf U_i(1)-\mathsf u_{i,0}-\mathsf u_{i,2}$. The rightmost column lists the coordinates of $C_w\mathsf b_i$ on $\bar{\mathsf b}_0,\bar{\mathsf b}_1,\bar{\mathsf b}_2$, that is, column $i$ of $M_w$.
\[
\begin{array}{c|rrr|rrr|c}
 i&\mathsf U_i(0)&\mathsf U_i(1)&\mathsf U_i(2)&\mathsf u_{i,0}&\mathsf u_{i,1}&\mathsf u_{i,2}& (\mathsf u_{i,0}/11,\mathsf u_{i,1}/11,\mathsf u_{i,2}/121)\bmod11\\\hline
 0&726&1089&484&726&847&847&(0,0,7)\\
 1&1177&77&550&1177&110&121&(8,10,1)\\
 2&330&451&572&330&121&0&(8,0,0)
\end{array}
\]
Thus $M_w$ has successive rows $(0,8,8),(0,10,0),(7,1,0)$, in agreement with Proposition~\ref{prop:matrix}: here $\mu=8$, $1/\mu=7$, $\chi_{\rm H}=-1\equiv10$ because $1-N\bar w=-255\equiv9$ is a square modulo $11$, $\beta_w=8$ and $\kappa=1$. Since $w\equiv\omega\pmod{121}$, this is also $M_\omega$. The lift $w=4$ changes the entry in row $0$, column $1$ from $8$ to $5$. Indeed, for a polynomial $P\in\Z_p[z]$ and $k\in\Z_p$, $P(z(1+pk))\equiv P(z)+pk\,(\theta P)(z)\bmod p^2$ by the binomial theorem. Applied to $P=\theta F_p$, this shows that replacing $w$ by $w(1+pk)$ increases $\beta_w$ by $k\mu$ and leaves the other entries fixed; and $4\equiv81(1+11)\pmod{121}$, so $\beta_4=8+8\equiv5$. The two-step action on the stationary lift is determined integrally in Section~\ref{sec:frob}.

\section{Frobenius on the integral quotient}\label{sec:frob}
For the four elliptic signatures, with $p>7$, a Frobenius matrix $\Fr(w)$ is constructed from the factorial operator itself. A \emph{Frobenius intertwiner} for the companion system $\theta_w y=A(Nw)y$ and the lift $w\mapsto w^p$ means an invertible matrix function $\Fr(w)$ satisfying \eqref{eq:horizontal} below; equivalently, $\Fr(w)$ takes solution columns at $w^p$ to solution columns at $w$. \emph{Overconvergence} means that its entries and those of its inverse extend analytically to a strict neighborhood of the complement of the residue discs of the singular points; explicit bounds for such a neighborhood are given in Lemma~\ref{lem:over}. The comparison with the elliptic families (Sections~\ref{subsec:families} and~\ref{subsec:compare}) determines the projective action of $\Fr$ after two steps, and the determinant and the integral lattice are fixed by the digit construction. The outcome is Proposition~\ref{prop:invol}: the normalized matrix at the stationary point is an involution.

\subsection{A connection on remainders}
The operator $\theta_w+x$ commutes with the difference operator $K_w$, so it descends to the quotient by $K_w\A$, where it becomes the companion connection of the hypergeometric equation. The transfer operator intertwines this connection at $w$ with $p$ times the connection at $w^p$, which is the defining property of a Frobenius structure.

In the coordinate $z=Nw$ the lift $w\mapsto w^p$ sends $z$ to $Nw^p=N^{1-p}z^p$; the parameter $w$ is kept throughout so that this factor remains visible. Allow $w$ to vary and let $\theta_w=w\,\dd/\dd w$ act on coefficients, with $x$ independent of $w$. The operator $\nabla=\theta_w+x$ on weights $P=P(w,x)$ that are polynomial in $x$ preserves the relations modulo $K_w$. More precisely,
\[
  (\theta_w+x)K_w P=K_w\big((\theta_w+x)P\big).
\]
Put $\mathcal H(x)=\prod_{i=1}^3(x+\alpha_i)$. At $(w,x)$ the left side is
\[
 x^3(\theta_w+x)P(w,x)-Nw\mathcal H(x)(\theta_w+x+1)P(w,x+1).
\]
In the second term, the product rule applied to the factor $w$ contributes $Nw\mathcal H(x)P(w,x+1)$, which accounts for the summand $1$. The right side is $x^3(\theta_w+x)P(w,x)-Nw\mathcal H(x)\big[(\theta_w+x)P\big](w,x+1)$, and $\big[(\theta_w+x)P\big](w,x+1)=(\theta_w+x+1)P(w,x+1)$, so the two sides agree. For a row $v=(v_0,v_1,v_2)$ of functions of $w$, representing the remainder $v_0+v_1x+v_2x^2$, reduction modulo $K_w$ therefore turns $\nabla$ into $v\mapsto\theta_w v+v A(Nw)$. Indeed multiplication by $x$ sends $1,x$ to $x,x^2$, and $K_w1\equiv0$ gives, on expanding $\mathcal H(x)=(x+1/2)(x^2+x+\sigma)=x^3+\tfrac32x^2+(\tfrac12+\sigma)x+\tfrac\sigma2$,
\[
 x^3=\frac{Nw}{1-Nw}\big(\tfrac32x^2+(\tfrac12+\sigma)x+\sigma/2\big)
 \quad\bmod K_w .
\]
Write $A_{i,j}$ for the entry of $A$ in row $i$ and column $j$, with indices starting at zero. Then $x(v_0+v_1x+v_2x^2)=v_0x+v_1x^2+v_2x^3$ has remainder row
\[
 (0,v_0,v_1)+v_2\big(A_{2,0},A_{2,1},A_{2,2}\big)(Nw)=vA(Nw).
\]
This is the companion connection for $\mathfrak L(\theta_w)y=0$ with $z=Nw$, written on rows.

For a unit $w$ such that $w$ and $w^p$ are regular, let $\Fr(w)$ be the $3\times3$ matrix whose $i$th row is $\mathcal R_{w^p}(T_w x^i)$ for $i=0,1,2$, with the index starting at zero. By \eqref{eq:telescope} one has the fibre identity
\begin{equation}\label{eq:row}
 \mathcal R_{w^p}(T_w f)=\mathcal R_w(f)\Fr(w)
\end{equation}
for every $f\in\A$. This follows by writing $f$ as its polynomial remainder plus an element of $K_w\A$: the transfer of the remainder is the corresponding combination of the rows of $\Fr(w)$, and the transfer of the second term lies in $K_{w^p}\A$, on which $\mathcal R_{w^p}$ vanishes. For sections $f(w,x)$, differentiation under the finite digit sum gives
\[
 (\theta_w+px)T_w f=T_w((\theta_w+x)f).
\]
To see the equality term by term note that $\theta_w(w^r)=rw^r$, while $x$ on the right is evaluated at $px+r$. Reducing and applying the preceding connection on source and target proves
\begin{equation}\label{eq:horizontal}
 \theta_w\Fr=A(Nw)\Fr-p\Fr A(Nw^p).
\end{equation}
Indeed let $v=\mathcal R_w(f)$ be the row of a source section. The target section $T_wf$ has row $v\Fr$ at the parameter $w^p$, and $\theta_w=p\,\theta_{w^p}$ on functions of $w^p$. Applying the connection of the preceding paragraph at the parameter $w^p$ to the left side and at the parameter $w$ to the right side of $(\theta_w+px)T_wf=T_w((\theta_w+x)f)$, and then \eqref{eq:row}, gives
\[
 \theta_w(v\Fr)+p\,v\Fr A(Nw^p)
       =(\theta_wv+vA(Nw))\Fr .
\]
Cancel $(\theta_wv)\Fr$ and take $v$ successively equal to each coordinate row. The analytic justification of these manipulations is part of the proof of Lemma~\ref{lem:over}.

\begin{lemma}\label{lem:over}
The matrix $\Fr$ extends to an overconvergent Frobenius intertwiner on the complement of the residue discs of $1/N$ and $\infty$; it is analytic on the residue disc of $0$. Its determinant satisfies
\begin{equation}\label{eq:det}
 (\det\Fr(w))^2=p^6\left(\frac{1-Nw^p}{1-Nw}\right)^3.
\end{equation}
On the same domain $\Fr$ satisfies the Gram identity
\[
 \Fr(t)^{\mathsf t}\Gamma(Nt)\Fr(t)=p^2\Gamma(Nt^p)
\]
for the form $\Gamma$ of \eqref{eq:gram}. At a regular unit $w\in\Z_p^\times$, for which $w^p$ lies in the residue disc of $w$, write $F_{\rm cl}=\Fr(w)\mathcal P(w^p,w)$, where $\mathcal P(s,t)$ solves $\theta_s\mathcal P=A(Ns)\mathcal P$, $\mathcal P(t,t)=I$, on the residue disc. If a row $v=(l_0,l_1,0)$ with $l_1\ne0$ satisfies $v F_{\rm cl}=\gamma v$, then $\gamma=p$ or $-p$.
\end{lemma}
\begin{proof}
For $s$ an indeterminate put $\mathbf r_j(s)=\mathcal R_s(x^j)$. The polynomial reduction above gives
$\mathbf r_{j+1}=\theta_s \mathbf r_j+\mathbf r_j A(Ns)$, with $\mathbf r_0=(1,0,0)$. Thus $\mathbf r_j$ has entries in $\Z_p[s,(1-Ns)^{-1}]$. More explicitly all have common denominator $(1-Ns)^j$ and numerators of degree at most $j$: a logarithmic derivative or multiplication by the companion matrix increases both bounds by at most one. Explicitly put $s_1=1-Ns$ and $\mathbf r_j=\boldsymbol n_j/s_1^j$ with row-polynomial numerator $\boldsymbol n_j$. Then
\[
 \boldsymbol n_{j+1}=s_1\theta_s\boldsymbol n_j+jNs\boldsymbol n_j+\boldsymbol n_j\,s_1A(Ns).
\]
All coefficients of $s_1A(Ns)$ are integral and of degree at most one. This proves both the numerator degree bound and integrality by induction. This argument also justifies manipulation of the reduction as a function of the parameter.

For each of the three input monomials, its unnormalized transfer has $x^j$ coefficient a polynomial in $w$ of degree $<p$ all of whose coefficients have valuation at least $j/2$ (Corollary~\ref{cor:est} and the expansion of $(px+r)^i$). On the strict neighborhood
\[
 |w|_p\le p^{\varepsilon_{\rm oc}},\qquad |1-Nw|_p\ge p^{-\varepsilon_{\rm oc}},
\]
where $\varepsilon_{\rm oc}>0$ is small, we have $|1-Nw^p|_p\ge p^{-p\varepsilon_{\rm oc}}$. In fact $1-Nw^p-(1-Nw)^p$ has coefficients divisible by $p$ since $N^p\equiv N$, and its norm there is at most $p^{-1+p\varepsilon_{\rm oc}}$. Take $2p\varepsilon_{\rm oc}<1$ to make that norm strictly less than $|(1-Nw)^p|_p$. The bound on the rational functions then gives $\|\mathbf r_j(w^p)\|\le p^{2p\varepsilon_{\rm oc} j}$. Choose also $2p\varepsilon_{\rm oc}<1/2$. For example $\varepsilon_{\rm oc}=1/(8p)$ is admissible. The degree $<p$ of the digit polynomial contributes a fixed factor $p^{(p-1)\varepsilon_{\rm oc}}$, so the norm of its $j$th reduced summand is bounded by $p^{(p-1)\varepsilon_{\rm oc}-(1/2-2p\varepsilon_{\rm oc})j}$. Each row series defining $\Fr$ converges uniformly on this neighborhood with geometrically decreasing terms. Restricting away from zero if desired produces a strict neighborhood of the punctured residue curve. The same estimates on a slightly smaller neighborhood permit differentiation. They justify \eqref{eq:horizontal} there and give a connected analytic domain on which the matrix also extends at $w=0$.

At $w=0$, $\mathcal R_0$ is reduction modulo $x^3$ and $T_0 x^i=\Phi_0(x)(px)^i$. Thus $\Fr(0)$ is triangular with diagonal $(1,p,p^2)$. Near zero, \eqref{eq:horizontal} gives
$\theta_w\log\det\Fr=\operatorname{tr}A(Nw)-p\operatorname{tr}A(Nw^p)$.
Here $\operatorname{tr}A(z)=3z/(2(1-z))$. Write $D_{\det}(w)=\det\Fr(w)$. Jacobi's formula gives $\theta_wD_{\det}/D_{\det}=\operatorname{tr}(\Fr^{-1}\theta_w\Fr)$. Taking twice this expression and substituting the two traces gives
\[
  2\frac{\theta_wD_{\det}}{D_{\det}}=
  \frac{3Nw}{1-Nw}-\frac{3pNw^p}{1-Nw^p}
  =3\theta_w\log\!\left(\frac{1-Nw^p}{1-Nw}\right).
\]
Thus $D_{\det}^2((1-Nw)/(1-Nw^p))^3$ has zero derivative and its value at zero is $(1\cdot p\cdot p^2)^2=p^6$. This yields \eqref{eq:det} as an identity of analytic germs. The identity extends to the connected neighborhood by analytic continuation (equivalently by injectivity into the Taylor germs at zero). Its right side is invertible there. This proves invertibility of $\Fr$ and completes the construction of $\Fr$.

\emph{The Gram identity.} For an integer $y$ set $\mathsf m(y)=\prod_{i=1}^{p-1}(1+py/i)=\prod_{i=1}^{p-1}(i+py)/\prod_{i=1}^{p-1}i$. Replacing $i$ by $p-i$ in the numerator shows that $\mathsf m(-1-y)=\mathsf m(y)$: the factor $i-p-py$ becomes $-((p-i)+py)$, and the number $p-1$ of factors is even. Define
\[
 \Lambda_1(y)=\sum_{s\ge1}(-1)^{s-1}p^s\Sigma_s^*\Pi_s(y)/s ,
\]
so that $\Lambda(x)=\sum_\ell e_\ell\Lambda_1(\ell x)$ by \eqref{eq:log}. The coefficient bounds in the proof of Lemma~\ref{lem:analytic} apply to this single argument and give convergence in $\A$. Since $\Pi_s(0)=0$ and $\Pi_s(y+1)-\Pi_s(y)=y^s$ as polynomials, $\Lambda_1(0)=0$ and
\[
 \Lambda_1(y+1)-\Lambda_1(y)=\sum_{s\ge1}(-1)^{s-1}\frac{p^s\Sigma_s^*}{s}\,y^s
\]
in $\A$. At an integer $y$ the right side is $\sum_{i=1}^{p-1}\log(1+py/i)=\log\mathsf m(y)$. Summing this relation over $y=-n,\ldots,-1$ and using $\mathsf m(-1-y)=\mathsf m(y)$ gives $-\Lambda_1(-n)=\sum_{y=0}^{n-1}\log\mathsf m(y)=\Lambda_1(n)$ for every integer $n\ge0$. By Lemma~\ref{lem:identity}, applied to $\Lambda_1(x)+\Lambda_1(-x)$, the series $\Lambda_1$ is odd. Hence $\Lambda$ is odd and $\Phi_0(-x)\Phi_0(x)=\exp(\Lambda(-x)+\Lambda(x))=1$. Write $\phi_j=[x^j]\Phi_0(x)$; comparison of the coefficients of $x^2$ in $\Phi_0(-x)\Phi_0(x)=1$ gives $2\phi_2=\phi_1^2$.
Consequently the matrices at zero are
\[
 F_* =\Fr(0)=\begin{pmatrix}1&\phi_1&\phi_2\\0&p&p\phi_1\\0&0&p^2\end{pmatrix},
 \qquad \Gamma(0)=\begin{pmatrix}0&0&1\\0&-1&0\\1&0&0\end{pmatrix}.
\]
In $F_*^{\mathsf t}\Gamma(0)F_*$ the $(0,2)$ and $(2,0)$ entries are $p^2$, the $(1,1)$ entry is $-p^2$, the $(1,2)$ and $(2,1)$ entries are $p^2\phi_1-p^2\phi_1=0$, the $(2,2)$ entry is $p^2(2\phi_2-\phi_1^2)=0$, and the remaining entries vanish because $F_*$ is upper triangular. This gives the Gram identity at zero. Put $\mathsf W(t)=\Fr(t)^{\mathsf t}\Gamma(Nt)\Fr(t)$. Equation~\eqref{eq:horizontal} and $\theta\Gamma+A^{\mathsf t}\Gamma+\Gamma A=0$ give
\[
 \theta_t\mathsf W=-p A(Nt^p)^{\mathsf t}\mathsf W-p\mathsf W A(Nt^p).
\]
Indeed, with $A=A(Nt)$ and $A_p=A(Nt^p)$, \eqref{eq:horizontal} gives $\theta_t\mathsf W=(A\Fr-p\Fr A_p)^{\mathsf t}\Gamma\Fr+\Fr^{\mathsf t}(\theta\Gamma)\Fr+\Fr^{\mathsf t}\Gamma(A\Fr-p\Fr A_p)$, and the three terms without the factor $p$ add up to $\Fr^{\mathsf t}(A^{\mathsf t}\Gamma+\theta\Gamma+\Gamma A)\Fr=0$. The same equation holds for $p^2\Gamma(Nt^p)$, because $\theta_t\big(\Gamma(Nt^p)\big)=p\,(\theta\Gamma)(Nt^p)=-p\big(A^{\mathsf t}\Gamma+\Gamma A\big)(Nt^p)$. The difference $\mathsf W-p^2\Gamma(Nt^p)$ vanishes at $t=0$. If it were not zero, let $\mathsf D_j$ be its first nonzero Taylor coefficient at $t=0$, of index $j>0$. As $A(Nt^p)=A(0)+O(t^p)$, comparing the coefficients of $t^j$ gives
$j\mathsf D_j=-p(A(0)^{\mathsf t}\mathsf D_j+\mathsf D_jA(0))$. The matrix $A(0)$ is nilpotent, so left multiplication by $A(0)^{\mathsf t}$ and right multiplication by $A(0)$ are commuting nilpotent operators on $3\times3$ matrices, and their sum is nilpotent. Hence $j$ plus $p$ times this sum is invertible in characteristic zero, which forces $\mathsf D_j=0$, a contradiction. The equality extends to the whole domain by the analytic continuation used for \eqref{eq:det}.
By \eqref{eq:gram}, $\theta_s\big(\mathcal P(s,w)^{\mathsf t}\Gamma(Ns)\mathcal P(s,w)\big)=\mathcal P^{\mathsf t}(A^{\mathsf t}\Gamma+\theta\Gamma+\Gamma A)\mathcal P=0$, so this product is constant on the residue disc and equals its value $\Gamma(Nw)$ at $s=w$. Taking $s=w^p$ in the Gram identity for $\Fr(w)$ gives $F_{\rm cl}^{\mathsf t}\Gamma(Nw) F_{\rm cl}=p^2\,\mathcal P(w^p,w)^{\mathsf t}\Gamma(Nw^p)\mathcal P(w^p,w)=p^2\Gamma(Nw)$, and inverting,
$F_{\rm cl}\Gamma(Nw)^{-1}F_{\rm cl}^{\mathsf t}=p^2\Gamma(Nw)^{-1}$.
Let $\mathbf k=(k_0,k_1,k_2)^{\mathsf t}$ be the column with $\Gamma(z)\mathbf k=v^{\mathsf t}$, where $z=Nw$. Its last row gives $(1-z)k_0=0$, so $k_0=0$, and its middle row then gives $-(1-z)k_1=l_1$. Hence $v\Gamma(z)^{-1}v^{\mathsf t}=v\mathbf k=l_1k_1=-l_1^2/(1-z)\ne0$. Multiplication on the two sides of the last matrix identity by $v$ and $v^{\mathsf t}$ gives $\gamma^2=p^2$.
\end{proof}

In the basis $\mathsf b_0,\mathsf b_1,\mathsf b_2$ of the row lattice $\Lcal$ of \eqref{eq:lattice}, the normalized quotient at the stationary point has row matrix
\begin{equation}\label{eq:J}
 \Psi =p^{-1}D_{\rm lat}\Fr(\omega)D_{\rm lat}^{-1},\qquad D_{\rm lat}=\operatorname{diag}(1,1,p).
\end{equation}
Here $\bar w$ is a double Hasse root, so $1-N\omega$ is a unit by Proposition~\ref{prop:matrix} and $\omega$ is regular. Equation~\eqref{eq:row} and the stability of $\B$ prove that $\Psi$ is integral. To see the scaling, a row $v\in\Z_p^3$ of lattice coordinates represents the element $f=\sum_iv_i\mathsf b_i$ with $\mathcal R_\omega(f)=vD_{\rm lat}$ in the ordinary monomial basis. Transfer, division by $p$, and return to lattice coordinates successively give $vD_{\rm lat}\Fr(\omega)$, $p^{-1}vD_{\rm lat}\Fr(\omega)$, and $p^{-1}vD_{\rm lat}\Fr(\omega)D_{\rm lat}^{-1}=v\Psi$; this is the row of lattice coordinates of $\mathcal R_\omega(Cf)\in\Lcal$, hence integral. Thus
\begin{equation}\label{eq:PsiC}
 \mathcal R_\omega(Cf)D_{\rm lat}^{-1}=\big(\mathcal R_\omega(f)D_{\rm lat}^{-1}\big)\Psi\qquad(f\in\B).
\end{equation}
The reduction of $\Psi$ is $M_\omega^{\mathsf t}$. Indeed $C\mathsf b_i\equiv\sum_j(M_\omega)_{ji}\mathsf b_j\pmod{p\B}$ for $i=0,1,2$, and $\mathcal R_\omega$ fixes $\mathsf b_0,\mathsf b_1,\mathsf b_2$ and maps $p\B$ into $p\Lcal$, so row $i$ of $\Psi$ is congruent to $((M_\omega)_{0i},(M_\omega)_{1i},(M_\omega)_{2i})$. Proposition~\ref{prop:matrix} gives $\det M_\omega=-\chi_{\rm H}$, a unit, so $\Psi\in\mathrm{GL}_3(\Z_p)$. Equation~\eqref{eq:det} at $\omega^p=\omega$ gives $(\det \Psi)^2=p^{-6}(\det\Fr(\omega))^2=1$.

\subsection{The elliptic families and their Gauss equations}\label{subsec:families}
The companion system is the symmetric square of a Gauss hypergeometric equation, and that equation is the Picard--Fuchs equation of an explicit family of elliptic curves after the quadratic change of variable $z=4\tau(1-\tau)$. Both facts are verified by direct computation, and they produce a basis of the symmetric square of the de Rham cohomology in which the Gauss--Manin connection is the companion connection of Section~\ref{sec:red}.

Put
\[
 G_1(z)=\frac{z}{2(1-z)},\qquad G_0(z)=\frac{\sigma z}{4(1-z)} .
\]
Gauss's hypergeometric equation with upper parameters $1/(2d)$ and $(1-1/d)/2$, whose sum is $1/2$ and whose product is $\sigma/4$, and lower parameter $1$ is $z(1-z)y''+(1-3z/2)y'-\sigma y/4=0$. Multiplying by $z/(1-z)$ and using $\theta^2y=z^2y''+zy'$ gives its Euler form
\begin{equation}\label{eq:gauss-euler}
 \theta^2 y=G_1\theta y+G_0y ,
\end{equation}
because $\theta^2y=\big(z-\tfrac{z(1-3z/2)}{1-z}\big)y'+G_0y=\tfrac{z^2}{2(1-z)}y'+G_0y$.
\begin{lemma}[Symmetric square]\label{lem:symsq}
Let $\theta$ be a derivation of a commutative $\Q(z)$-algebra extending $z\,\dd/\dd z$, and let $y_1,y_2$ be elements satisfying \eqref{eq:gauss-euler}. Then $\mathfrak L(\theta)(y_1y_2)=0$, that is,
\[
 \theta^3(y_1y_2)=\frac{3z}{2(1-z)}\theta^2(y_1y_2)+\frac{(1/2+\sigma)z}{1-z}\theta(y_1y_2)+\frac{\sigma z}{2(1-z)}\,y_1y_2 ,
\]
and the coefficients on the right are the entries of the last row of $A(z)$.
\end{lemma}
\begin{proof}
By polarization, $2y_1y_2=(y_1+y_2)^2-y_1^2-y_2^2$, and $y_1+y_2$ also satisfies \eqref{eq:gauss-euler}, so it suffices to treat $\mathsf e=y^2$ for one solution $y$. Then $\theta\mathsf e=2y\theta y$ and, by \eqref{eq:gauss-euler},
\[
 \theta^2\mathsf e=2(\theta y)^2+2y\theta^2y=2(\theta y)^2+G_1\theta \mathsf e+2G_0\mathsf e .
\]
Differentiating once more,
\[
 \theta^3\mathsf e=4\,\theta y\,\theta^2y+(\theta G_1)\theta \mathsf e+G_1\theta^2\mathsf e+2(\theta G_0)\mathsf e+2G_0\theta \mathsf e .
\]
Here $4\,\theta y\,\theta^2y=4G_1(\theta y)^2+4G_0y\theta y=4G_1(\theta y)^2+2G_0\theta \mathsf e$, and the preceding display gives $2(\theta y)^2=\theta^2\mathsf e-G_1\theta \mathsf e-2G_0\mathsf e$. Substituting,
\[
 \theta^3\mathsf e=3G_1\theta^2\mathsf e+
 (\theta G_1-2G_1^2+4G_0)\theta \mathsf e+
 (2\theta G_0-4G_1G_0)\mathsf e .
\]
In detail $\theta G_1=z/(2(1-z)^2)$ and $\theta G_0=\sigma z/(4(1-z)^2)$. Hence
\[
\begin{aligned}
 \theta G_1-2G_1^2+4G_0
 &=\frac{z-z^2}{2(1-z)^2}+\frac{\sigma z}{1-z}
   =\frac{z(1/2+\sigma)}{1-z},\\
 2\theta G_0-4G_1G_0
 &=\frac{\sigma z-\sigma z^2}{2(1-z)^2}
   =\frac{\sigma z}{2(1-z)} .
\end{aligned}
\]
Together with $3G_1=3z/(2(1-z))$ these are the three entries in the last row of $A(z)$.
\end{proof}

For independent solutions $y_1,y_2$ of \eqref{eq:gauss-euler} in a field of functions, the three products $y_1^2,y_1y_2,y_2^2$ are linearly independent over the constants: a relation would give a quadratic equation with constant coefficients satisfied by the nonconstant ratio $y_2/y_1$. By Lemma~\ref{lem:symsq} they form a basis of the solutions of $\mathfrak L(\theta)y=0$.

\smallskip\noindent\emph{The quadratic change of variable.} Write $Z_\tau=4\tau(1-\tau)$, $\partial_\tau=\dd/\dd\tau$, and $\tilde y(\tau)=y(Z_\tau)$ for a function $y$ of $z$. Primes denote derivatives with respect to the displayed variable. The chain rule gives $y'=\tilde y'/Z_\tau'$ and $y''=\tilde y''/(Z_\tau')^2-\tilde y'Z_\tau''/(Z_\tau')^3$, where $Z_\tau'=4(1-2\tau)$ and $Z_\tau''=-8$. Substituting into $z(1-z)y''+(1-3z/2)y'-\sigma y/4$ and multiplying by $(Z_\tau')^2/(Z_\tau(1-Z_\tau))$ gives $\tilde y''$ plus $\tilde y'$ and $\tilde y$ times the following two coefficients. As $1-Z_\tau=(1-2\tau)^2$, they simplify to
\[
 \frac{(1-3Z_\tau/2)Z_\tau'}{Z_\tau(1-Z_\tau)}-\frac{Z_\tau''}{Z_\tau'}
    =\frac{1-2\tau}{\tau(1-\tau)},\qquad
 -\frac{\sigma (Z_\tau')^2}{4 Z_\tau(1-Z_\tau)}
    =-\frac{\sigma}{\tau(1-\tau)} .
\]
For the first, $\frac{(1-6\tau+6\tau^2)\cdot4(1-2\tau)}{4\tau(1-\tau)(1-2\tau)^2}+\frac{2}{1-2\tau}=\frac{1-6\tau+6\tau^2+2\tau-2\tau^2}{\tau(1-\tau)(1-2\tau)}=\frac{(1-2\tau)^2}{\tau(1-\tau)(1-2\tau)}$; for the second, $(Z_\tau')^2=16(1-2\tau)^2=4Z_\tau(1-Z_\tau)/(\tau(1-\tau))$. Thus, with
\[
 \mathcal G_d=\tau(1-\tau)\partial_\tau^2+(1-2\tau)\partial_\tau-\sigma ,
\]
which is the Gauss operator with upper parameters $1/d$, $1-1/d$ and lower parameter $1$, one has the operator identities
\begin{equation}\label{eq:pullback}
\begin{aligned}
 \Big[z(1-z)\frac{\dd^2}{\dd z^2}+(1-\tfrac32z)\frac{\dd}{\dd z}-\frac\sigma4\Big]_{z=Z_\tau}&=\tfrac14\,\mathcal G_d,\\
 \big[\theta^2-G_1\theta-G_0\big]_{z=Z_\tau}&=\frac{Z_\tau}{4(1-Z_\tau)}\,\mathcal G_d,
 \qquad
 \theta=\frac{\tau(1-\tau)}{1-2\tau}\,\partial_\tau .
\end{aligned}
\end{equation}
To see all three coefficients of the first identity put $u_\tau=\tau(1-\tau)$ and $v_\tau=1-2\tau$. Then $Z_\tau=4u_\tau$, $1-Z_\tau=v_\tau^2$, $Z_\tau'=4v_\tau$ and $Z_\tau''=-8$. By the chain rule
\[
 \frac{\dd^2}{\dd z^2}=\frac{\partial_\tau^2}{(Z_\tau')^2}
                 -\frac{Z_\tau''}{(Z_\tau')^3}\partial_\tau .
\]
The coefficient of $\partial_\tau^2$ is $4u_\tau v_\tau^2/(16v_\tau^2)=u_\tau/4$. That of $\partial_\tau$ is
\[
 \frac{32u_\tau v_\tau^2}{64v_\tau^3}+\frac{1-6u_\tau}{4v_\tau}
 =\frac{1-4u_\tau}{4v_\tau}=\frac{v_\tau}{4}.
\]
The constant remains $-\sigma/4$. For the second identity use $z^2\dd^2/\dd z^2=\theta^2-\theta$ and multiply the first by $z/(1-z)$, which gives the coefficients $1,-z/(2(1-z)),-\sigma z/(4(1-z))$ of $\theta^2,\theta,1$. The third is $\theta=Z_\tau\,(Z_\tau')^{-1}\partial_\tau$. This is the Gauss quadratic transformation used in the proof of Lemma~\ref{lem:clausen}, at the level of differential operators.

\smallskip\noindent\emph{The elliptic models.}
For each signature write the elliptic model after completing the square as $Y^2=\mathfrak f_d(X,\tau)$, with affine coordinates $X,Y$. The following cubics come from the models listed in \cite[Section~2]{Chisholm}; see also \cite[Remark~7]{Chisholm}. The discriminants shown are those of the elliptic models, namely $16$ times the ordinary discriminant of the monic cubic.
\[
\begin{array}{c|l|l}
d & \mathfrak f_d(X,\tau) & \Delta_{\rm ell}\\\hline
2&X(X-1)(X-\tau)&16\tau^2(1-\tau)^2\\
3&X^3+(X+\tau/27)^2/4&(\tau/27)^3(1-\tau)\\
4&X(X^2+X+\tau/4)&\tau^2(1-\tau)\\
6&X^3+X^2/4-\tau/432&\tau(1-\tau)/432
\end{array}
\]
For a monic cubic $X^3+\mathsf f_{2}X^2+\mathsf f_{1}X+\mathsf f_{0}$, the model discriminant is
\[
16(\mathsf f_{2}^2\mathsf f_{1}^2-4\mathsf f_{1}^3-4\mathsf f_{2}^3\mathsf f_{0}-27\mathsf f_{0}^2+18\mathsf f_{2}\mathsf f_{1}\mathsf f_{0}).
\]
For $d=4$, $(\mathsf f_{2},\mathsf f_{1},\mathsf f_{0})=(1,\tau/4,0)$ gives $16((\tau/4)^2-4(\tau/4)^3)=\tau^2(1-\tau)$. For $d=3$, the substitution $Y=Y_1+(X+\tau/27)/2$ turns the model $Y_1^2+(X+\tau/27)Y_1=X^3$ of \cite{Chisholm} into the displayed cubic; for $d=6$ the substitution $Y=Y_1+X/2$ does the same for $Y_1^2+XY_1=X^3-\tau/432$. For completeness, in signature two the three roots give the squared differences $1,\tau^2,(1-\tau)^2$, whose product is multiplied by $16$. In signature three set $a_\tau=\tau/27$, so the three coefficients are $(1/4,a_\tau/2,a_\tau^2/4)$ in descending order. The discriminant is
\[
 16\left(\frac{a_\tau^2}{64}-\frac{a_\tau^3}{2}
 -\frac{a_\tau^2}{64}-\frac{27a_\tau^4}{16}
 +\frac{18a_\tau^3}{32}\right)=a_\tau^3(1-27a_\tau).
\]
In signature six the coefficients are $(1/4,0,-\tau/432)$, giving
\[
 16\left(\frac{4\tau}{4^3\cdot432}-\frac{27\tau^2}{432^2}\right)
 =\frac{\tau(1-\tau)}{432}.
\]
In every row the discriminant is a unit times a product of powers of $\tau$ and $1-\tau$, the unit being a product of powers of $2$ and $3$. Write $\eta=\dd X/Y$ for the invariant differential and $[\,\cdot\,]$ for classes in the relative first de Rham cohomology $H^1_{\mathrm{dR}}$ of the family, with its Gauss--Manin connection $\nabla$.

\begin{lemma}[Picard--Fuchs equation]\label{lem:PF}
Work in characteristic zero over the $\tau$-line with $0,1,\infty$ removed, and fix a signature $d$ with $\mathfrak f=\mathfrak f_d$.
\begin{enumerate}
\item There is a polynomial $\mathfrak R=\sum_{j=0}^4\mathfrak r_j X^j$ with coefficients in $\Q[\tau]$ such that $\mathcal G_d\eta=\tfrac12\,\dd_X(\mathfrak R/Y^3)$, where $\mathcal G_d$ acts at fixed $X$ and $\dd_X$ is the differential on the fibre. Consequently $\mathcal G_d[\eta]=0$ for the Gauss--Manin connection $\nabla_{\partial_\tau}$.
\item The classes $[\eta]$ and $\nabla_{\partial_\tau}[\eta]$ form a basis of $H^1_{\mathrm{dR}}$ at every point.
\item After removing also $\tau=1/2$, put $\theta=\frac{\tau(1-\tau)}{1-2\tau}\partial_\tau$ and $z=4\tau(1-\tau)$. Then $\nabla_\theta^2[\eta]=G_1\nabla_\theta[\eta]+G_0[\eta]$, and the classes
\[
 \mathbf e_0=[\eta]^2,\qquad \mathbf e_1=\nabla_{\theta} \mathbf e_0,\qquad \mathbf e_2=\nabla_{\theta}\mathbf e_1
\]
form a basis of $\operatorname{Sym}^2H^1_{\mathrm{dR}}$ at every point. For a row $v=(v_0,v_1,v_2)$ of functions, $\nabla_\theta(\sum_iv_i\mathbf e_i)=\sum_i(\theta v+vA(z))_i\,\mathbf e_i$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) At fixed $X$,
\[
 \partial_\tau(\mathfrak f^{-1/2})=-\frac{\mathfrak f_\tau}{2\mathfrak f^{3/2}},
 \qquad
 \partial_\tau^2(\mathfrak f^{-1/2})
 =\frac{3\mathfrak f_\tau^2-2\mathfrak f\mathfrak f_{\tau\tau}}{4\mathfrak f^{5/2}}.
\]
Write $\mathfrak N=\tau(1-\tau)(3\mathfrak f_\tau^2-2\mathfrak f\mathfrak f_{\tau\tau})-2(1-2\tau)\mathfrak f\mathfrak f_\tau-4\sigma \mathfrak f^2$. Since $\eta=\mathfrak f^{-1/2}\dd X$, it follows that $\mathcal G_d\eta=\mathfrak N\,\dd X/(4\mathfrak f^{5/2})$. Seek $\mathfrak R=\sum_{j=0}^4\mathfrak r_j X^j$ such that
\begin{equation}\label{eq:ellcert}
 \mathfrak N=2\mathfrak f\mathfrak R_X-3\mathfrak f_X\mathfrak R,\qquad
 \mathcal G_d\eta=\tfrac12\,\dd_X(\mathfrak R/Y^3).
\end{equation}
The second equality follows from the first by differentiating $\mathfrak R\mathfrak f^{-3/2}$: indeed $\dd_X(\mathfrak R\mathfrak f^{-3/2})=(2\mathfrak f\mathfrak R_X-3\mathfrak f_X\mathfrak R)\,\dd X/(2\mathfrak f^{5/2})$. For reproducible coefficient comparison put $\mathfrak f=\sum_{i=0}^3 \mathsf f_{i}X^i$ with $\mathsf f_{3}=1$. The coefficient of $X^k$ on the right of the first identity is $\sum_{i+j=k+1}(2j-3i)\mathsf f_{i} \mathfrak r_j$. For $k=6,5,4,3,2$ the next unknown is $\mathfrak r_{k-2}$, which enters through $i=3$ with coefficient $2(k-2)-9=2k-13$. Explicitly, for each $k$ in this descending order,
\[
 \mathfrak r_{k-2}=\frac{[X^k]\mathfrak N-
 \sum_{\substack{0\le i\le3,\ 0\le j\le4\\i+j=k+1,\ j>k-2}}(2j-3i)\mathsf f_{i} \mathfrak r_j}{2k-13}.
\]
For $k=6$ the sum is empty and $[X^6]\mathfrak N=-4\sigma$, giving $\mathfrak r_4=4\sigma$. The next four pivots give $\mathfrak r_3,\mathfrak r_2,\mathfrak r_1,\mathfrak r_0$ in order. The coefficients at $k=0,1$ check the result. The table gives a common denominator $\mathsf n_d$ and the five numerators $\mathsf n_d\mathfrak r_j$:
\[
\begin{array}{c|r|rrrrr}
d&\mathsf n_d&\mathsf n_d\mathfrak r_0&\mathsf n_d\mathfrak r_1&\mathsf n_d\mathfrak r_2&\mathsf n_d\mathfrak r_3&\mathsf n_d\mathfrak r_4\\\hline
2&1&0&0&1&-2&1\\
3&13122&0&\tau(9-2\tau)&27(4\tau+9)&3888&11664\\
4&16&0&0&\tau+4&16&12\\
6&23328&-\tau&-3(4\tau+9)&162&4320&12960
\end{array}
\]
For instance, in signature $2$ the result is $\mathfrak R=X^2(X-1)^2$. To exhibit the four remaining pivots put $\mathfrak n_k=[X^k]\mathfrak N$ for $0\le k\le6$. Enumerating the pairs $(i,j)$ with $i+j=k+1$ yields
\[
\begin{aligned}
 3\mathfrak r_3&=2\mathsf f_2\mathfrak r_4-\mathfrak n_5,\\
 5\mathfrak r_2&=5\mathsf f_1\mathfrak r_4-\mathfrak n_4,\\
 7\mathfrak r_1&=8\mathsf f_0\mathfrak r_4+3\mathsf f_1\mathfrak r_3-2\mathsf f_2\mathfrak r_2-\mathfrak n_3,\\
 9\mathfrak r_0&=6\mathsf f_0\mathfrak r_3+\mathsf f_1\mathfrak r_2-4\mathsf f_2\mathfrak r_1-\mathfrak n_2 .
\end{aligned}
\]
The unused coefficients require
$\mathfrak n_0=2\mathsf f_0\mathfrak r_1-3\mathsf f_1\mathfrak r_0$ and
$\mathfrak n_1=4\mathsf f_0\mathfrak r_2-\mathsf f_1\mathfrak r_1-6\mathsf f_2\mathfrak r_0$.
Expanding $\mathfrak N$ at $X=0$ and substituting the entries of the table in these expressions give the following common values on the two sides:
\[
\begin{array}{c|cc}
d & \mathsf n_d\mathfrak n_0 & \mathsf n_d\mathfrak n_1\\ \hline
2,4&0&0\\
3&\tau^3(9-2\tau)/1458&\tau^2(10\tau+9)/54\\
6&\tau(4\tau+9)/72&0
\end{array}
\]
This accounts for all seven coefficients in \eqref{eq:ellcert}.

On the open affine chart with $Y\ne0$, differentiating at fixed $X$ represents the Gauss--Manin derivative. Restriction from the complete smooth curve is injective on first de Rham cohomology: in the description by differentials of the second kind modulo exact rational differentials, a rational primitive on this open set is already a rational function on the curve. Hence the exact differential in \eqref{eq:ellcert} gives the relation $\mathcal G_d[\eta]=0$ in the cohomology of the complete curve.

(2) The class of $\eta$ is nonzero: a rational function whose differential is holomorphic has no poles in characteristic zero and is constant on a complete curve. The Gauss equation $\mathcal G_dy=0$ is irreducible by \cite[Proposition 3.1.11]{Kedlaya}, since the differences $1/d-1$ and $(1-1/d)-1$ between its upper and lower parameters are nonintegral. Consider the differential module generated by one element subject to the relation $\mathcal G_d$; it is free of rank two over the ring of functions on the punctured $\tau$-line, with basis the generator and its derivative, because the leading coefficient $\tau(1-\tau)$ of $\mathcal G_d$ is invertible there. By (1) it maps horizontally to $H^1_{\mathrm{dR}}$, sending the generator to $[\eta]$. The map is nonzero because $[\eta]\ne0$, so its kernel is a proper differential submodule and vanishes by irreducibility. An injective horizontal map between vector bundles with connection of the same rank on a smooth curve in characteristic zero is an isomorphism, since its cokernel is a coherent module with connection, hence locally free, of rank zero. This proves (2).

(3) By \eqref{eq:pullback} and (1), $(\nabla_\theta^2-G_1\nabla_\theta-G_0)[\eta]=\frac{z}{4(1-z)}\mathcal G_d[\eta]=0$ wherever $1-2\tau$ is invertible. The symmetric algebra of $H^1_{\mathrm{dR}}$, with the derivation induced by $\nabla_\theta$, is a commutative algebra to which Lemma~\ref{lem:symsq} applies. Hence $\mathbf e_0=[\eta]^2$ satisfies $\nabla_\theta\mathbf e_2=A_{2,0}\mathbf e_0+A_{2,1}\mathbf e_1+A_{2,2}\mathbf e_2$, and together with $\nabla_\theta\mathbf e_0=\mathbf e_1$ and $\nabla_\theta\mathbf e_1=\mathbf e_2$ this is the stated formula on rows. By (2) and the invertibility of $\tau(1-\tau)/(1-2\tau)$, the classes $[\eta]$ and $\nabla_\theta[\eta]$ form a basis of $H^1_{\mathrm{dR}}$. In the induced basis $[\eta]^2$, $[\eta]\nabla_\theta[\eta]$, $(\nabla_\theta[\eta])^2$ of the symmetric square one has $\mathbf e_0=[\eta]^2$, $\mathbf e_1=2[\eta]\nabla_\theta[\eta]$ and $\mathbf e_2=2(\nabla_\theta[\eta])^2+2G_1[\eta]\nabla_\theta[\eta]+2G_0[\eta]^2$. This change of basis is triangular with diagonal $(1,2,2)$, so $\mathbf e_0,\mathbf e_1,\mathbf e_2$ is a basis.
\end{proof}
The basis $\mathbf e_0,\mathbf e_1,\mathbf e_2$ is called the \emph{cyclic basis}. Since $\theta=\theta_z=\theta_w$, Lemma~\ref{lem:PF}(3) identifies the Gauss--Manin connection in the cyclic basis with the connection $v\mapsto\theta_wv+vA(Nw)$ of Section~\ref{sec:frob} on rows.

\subsection{Comparison with elliptic Frobenius}\label{subsec:compare}
The digit matrix $\Fr$ and the crystalline Frobenius of the elliptic families satisfy the same horizontality equation in the cyclic basis. A uniqueness theorem for overconvergent intertwiners therefore identifies them up to a scalar, and the Hasse bound forces the square of the normalized matrix at a double Hasse root to have a scalar sixth power. Together with the reduction modulo $p$ of Section~\ref{sec:red}, this proves $\Psi^2=I$.

Fix $p>7$ and a signature. The families $Y^2=\mathfrak f_d(X,\tau)$ have good reduction over the $\tau$-line with the residue discs of $0,1,\infty$ removed, because their discriminants are units there. Their relative first rigid cohomology is an overconvergent $F$-isocrystal whose underlying module with connection is the relative de Rham cohomology with its Gauss--Manin connection, and whose Frobenius structure induces on the fibre at a lift of a residue point the Frobenius of the first crystalline cohomology of the residue elliptic curve; this is the direct-image and base-change theorem for liftable smooth proper morphisms \cite[Theorems 3.1.1 and 3.1.2]{Etesse}. Above $w\mapsto w^p$ choose the Frobenius lift $\tau\mapsto\tau^{\sharp}$ determined by
\[
 4\tau^{\sharp}(1-\tau^{\sharp})=Nw^p,\qquad \tau^{\sharp}\equiv\tau^p\pmod p,\qquad\text{where }Nw=4\tau(1-\tau).
\]
Explicitly, $1-2\tau^{\sharp}$ equals $(1-2\tau)^p$ times the square root congruent to one of $(1-Nw^p)/(1-Nw)^p$; the binomial series of this square root converges on a strict neighborhood of the complement of the residue discs of $1/2$ and $\infty$, by the unit estimate in the proof of Lemma~\ref{lem:over}. Let $\Xi_{\rm geom}(\tau)$ be the matrix of the Frobenius structure of the symmetric square in the cyclic basis: a class at $\tau^{\sharp}$ with coordinate row $v$ is sent to the class at $\tau$ with coordinate row $v\,\Xi_{\rm geom}(\tau)$.

\begin{lemma}[Projective comparison]\label{lem:compare}
On a strict neighborhood of the complement of the residue discs of $0,1,1/2,\infty$ in the $\tau$-line, the matrix $\Fr(w)$, regarded as a function of $\tau$ through $Nw=4\tau(1-\tau)$, satisfies
\[
 \Fr=\mathsf c\,\Xi_{\rm geom}^{-1}\qquad\text{for a constant }\mathsf c\in\Q_p^\times .
\]
\end{lemma}
\begin{proof}
Horizontality of the Frobenius structure says that the map from the pullback of the module at $\tau^{\sharp}$ to the module at $\tau$ commutes with the connections. The pulled-back cyclic basis at $\tau^{\sharp}$ has connection matrix $p\,A(Nw^p)$ with respect to $\theta_w$, because $\theta_w\big(g(w^p)\big)=p\,(\theta g)(w^p)$ for every function $g$. Hence, for a row $v$ of functions, the class at $\tau^{\sharp}$ with coordinate row $v$ has derivative with row $\theta_wv+p\,vA(Nw^p)$; its image has row $v\,\Xi_{\rm geom}$ and derivative with row $\theta_w(v\,\Xi_{\rm geom})+v\,\Xi_{\rm geom}A(Nw)$. Equating the image of the derivative with the derivative of the image, for all $v$, gives
\[
 \theta_w \Xi_{\rm geom}=p A(Nw^p)\Xi_{\rm geom}-\Xi_{\rm geom}A(Nw).
\]
Since $\theta_w(\Xi_{\rm geom}^{-1})=-\Xi_{\rm geom}^{-1}(\theta_w\Xi_{\rm geom})\Xi_{\rm geom}^{-1}$, the inverse satisfies $\theta_w\Xi_{\rm geom}^{-1}=A(Nw)\Xi_{\rm geom}^{-1}-p\,\Xi_{\rm geom}^{-1}A(Nw^p)$, which is \eqref{eq:horizontal}. Thus $\Xi_{\rm geom}^{-1}$ and the pullback of $\Fr$ are two overconvergent Frobenius intertwiners, for the lift $\tau\mapsto\tau^{\sharp}$, of the pullback to the $\tau$-line of the companion system, that is, of the symmetric square of the Gauss--Manin connection in the cyclic basis.

Uniqueness up to a scalar in $\Q_p^\times$ is \cite[Lemma 2.3.6]{Kedlaya}, which is stated for the lift $\tau\mapsto\tau^p$; the Taylor isomorphism transports intertwiners for one Frobenius lift functorially to intertwiners for another \cite[Remark 2.3.7]{Kedlaya}, so both intertwiners may be transported to the lift $\tau\mapsto\tau^p$ and back. We verify the hypotheses of that lemma on the $\tau$-line with punctures $0,1,1/2,\infty$. The punctures are distinct modulo $p$. The connection is regular singular with $p$-integral rational exponents: for the Gauss equation $\mathcal G_dy=0$ the exponents at infinity are $1/d,1-1/d$, at $0,1$ they are zero, and $1/2$ is an ordinary point; the exponents of the symmetric square are the pairwise sums, with possible integral shifts under the rational change to the cyclic basis, so their denominators divide $d$ and are prime to $p$. On an open residue disc of good reduction the connection has a full basis of horizontal sections, by the convergent Taylor isomorphism of the relative cohomology. It remains to check absolute irreducibility of the symmetric square. The local monodromies at $0,1$ of the zero-balanced Gauss equation are nontrivial unipotents. The Wronskian $\mathcal W=y_1y_2'-y_1'y_2$ satisfies $\mathcal W'/\mathcal W=-(1-2\tau)/(\tau(1-\tau))$, whence $\mathcal W=\mathrm{const}/(\tau(1-\tau))$. At either point the repeated exponent is zero and this Wronskian has a simple pole, so a second holomorphic solution is impossible. Their invariant lines are different. Indeed, on a common invariant line both unipotents would act as the identity. The inverse of their product, the monodromy at infinity, would then have eigenvalue one. Its two exponents $1/d$ and $1-1/d$ are nonintegral, so neither of its eigenvalues is one. Their powers are dense in the two corresponding one-parameter unipotent subgroups in the Zariski topology. In coordinates given by the distinct invariant lines these are the upper and lower unipotent subgroups, which generate $\mathrm{SL}_2$. Its symmetric square is irreducible. The rational differential module has the same absolute irreducibility over $\overline{\Q}_p(\tau)$: a rational submodule defined over an extension of algebraically closed constants is described, after bounding degrees by its chosen generators, by finitely many polynomial equations and nonvanishing minors. Their solvability descends to $\overline{\Q}$ and would yield a complex submodule. This checks the hypotheses, and the two intertwiners differ by a constant $\mathsf c\in\Q_p^\times$.
\end{proof}

\begin{lemma}\label{lem:geometric}
Let $\bar w$ be a double Hasse root. Then the matrix $(\Psi^2)^6$ is scalar.
\end{lemma}
\begin{proof}
Since $N\omega$ and $1-N\omega$ are units, the equation $4\tau(1-\tau)=N\omega$ has two roots, with distinct reductions different from $0,1,1/2$; they are defined over the unramified extension of $\Q_p$ of degree at most two. Let $\tau$ be one of them. Since $\omega^p=\omega$, the point $\tau^{\sharp}$ is again a root, namely the one whose residue is the $p$th power of the residue of $\tau$, and $\tau^{\sharp\sharp}=\tau$. By Lemma~\ref{lem:compare}, applied at $\tau$ and at $\tau^{\sharp}$, both of which lie over $w=\omega$,
\[
 \Fr(\omega)^2=\mathsf c^2\,\Xi_{\rm geom}(\tau)^{-1}\Xi_{\rm geom}(\tau^{\sharp})^{-1}
 =\mathsf c^2\big(\Xi_{\rm geom}(\tau^{\sharp})\Xi_{\rm geom}(\tau)\big)^{-1}.
\]
The product $\Xi_{\rm geom}(\tau^{\sharp})\Xi_{\rm geom}(\tau)$ sends rows at $\tau^{\sharp\sharp}=\tau$ to rows at $\tau$; by the fibre comparison it is the matrix, in the cyclic basis at $\tau$, of the symmetric square of the $p^2$-power Frobenius of the residue elliptic curve $\overline{\mathcal E}$ at $\bar\tau$, a curve over $\F_{p^2}$, acting on its first crystalline cohomology. If $\bar\tau\in\F_p$, this Frobenius is the square of the $p$-power Frobenius. Taylor transport to another Frobenius lift conjugates this two-step endomorphism, by the cocycle identity, so the statements below about its eigenvalues do not depend on the lift.

Let $\pi_1,\pi_2$ be the eigenvalues of this $p^2$-power Frobenius on the first cohomology. They satisfy $\pi_1\pi_2=p^2$ and $\pi_1+\pi_2=a_{\mathcal E}\in\Z$, with $|a_{\mathcal E}|\le2p$ by the Hasse bound \cite[Ch.~V, Theorems~1.1 and 2.3.1]{Silverman}. The eigenvalues of its symmetric square are $\pi_1^2,\pi_1\pi_2,\pi_2^2$. By \eqref{eq:J}, $\Fr(\omega)^2=p^2D_{\rm lat}^{-1}\Psi^2D_{\rm lat}$ with $\Psi^2\in\mathrm{GL}_3(\Z_p)$, so the three eigenvalues of $\Fr(\omega)^2$ have valuation two. By the displayed identity they are $\mathsf c^2/\pi_1^2$, $\mathsf c^2/(\pi_1\pi_2)$ and $\mathsf c^2/\pi_2^2$, so $\pi_1^2,\pi_1\pi_2,\pi_2^2$ have equal valuation. Since $\pi_1\pi_2=p^2$, this gives $v_p(\pi_1)=v_p(\pi_2)=1$; hence $p\mid a_{\mathcal E}$ and $a_{\mathcal E}/p\in\{0,\pm1,\pm2\}$.

If $a_{\mathcal E}/p\in\{0,1,-1\}$, the numbers $\pi_1/p$ and $\pi_2/p$ have product $1$ and sum $0$, $1$ or $-1$; they are the two primitive fourth, sixth or third roots of unity, respectively. They are distinct, and the ratio $\pi_1/\pi_2=(\pi_1/p)^2$ has order $2$, $3$ or $3$. Consequently $(\pi_1^2)^6=(\pi_1\pi_2)^6=(\pi_2^2)^6$. The Frobenius has two distinct eigenlines, so its symmetric square is diagonalizable, and the sixth power of the symmetric square is scalar. If $a_{\mathcal E}/p=\pm2$, then $\pi_1=\pi_2=\pm p$ and the $p^2$-power Frobenius endomorphism $\mathrm{Frob}_{p^2}$ of $\overline{\mathcal E}$ satisfies $(\mathrm{Frob}_{p^2}\mp[p])^2=0$ in the endomorphism ring. A nonzero endomorphism of an elliptic curve is an isogeny, so its square is not zero; hence $\mathrm{Frob}_{p^2}=[\pm p]$, which acts as a scalar on cohomology, and its symmetric square is scalar. In all cases the sixth power of $\Xi_{\rm geom}(\tau^{\sharp})\Xi_{\rm geom}(\tau)$ is scalar, hence so are $(\Fr(\omega)^2)^6$ and $(\Psi^2)^6=p^{-12}D_{\rm lat}(\Fr(\omega)^2)^6D_{\rm lat}^{-1}$.
\end{proof}

\begin{proposition}\label{prop:invol}
Let $p>7$ and let $\bar w$ be a double Hasse root of one of the four signatures. Then $\Psi^2=I$, and consequently $\Fr(\omega)^2=p^2I$ and $M_\omega^2=I$.
\end{proposition}
\begin{proof}
By Proposition~\ref{prop:matrix} and $\Psi\bmod p=M_\omega^{\mathsf t}$, one has $\Psi^2\bmod p=I+\mathcal N$ with $\mathcal N^2=0$. By Lemma~\ref{lem:geometric}, $(\Psi^2)^6=\mathsf c_\Psi I$ for a scalar $\mathsf c_\Psi$, which lies in $\Z_p^\times$ because $\Psi\in\mathrm{GL}_3(\Z_p)$. Modulo $p$ this reads $(I+\mathcal N)^6=I+6\mathcal N=\bar{\mathsf c}_\Psi I$. Thus $6\mathcal N$ is a scalar matrix and nilpotent, hence zero; since $p>7$, $\mathcal N=0$ and $\mathsf c_\Psi\equiv1\pmod p$. The determinant gives $\mathsf c_\Psi^3=(\det \Psi)^{12}=1$. As $\mathsf c_\Psi^3-1=(\mathsf c_\Psi-1)(\mathsf c_\Psi^2+\mathsf c_\Psi+1)$ and the second factor is congruent to $3$, a unit, we get $\mathsf c_\Psi=1$. Finally $\sum_{i=0}^5 (\Psi^2)^i\equiv6I\pmod p$ is invertible over $\Z_p$, and its product with $\Psi^2-I$ is $(\Psi^2)^6-I=0$. Hence $\Psi^2=I$. The other two assertions follow from \eqref{eq:J} and from the reduction $\Psi\bmod p=M_\omega^{\mathsf t}$.
\end{proof}

\section{Integral diagonalization and block congruences}\label{sec:blocks}
The involution $\Psi$ of Section~\ref{sec:frob} acts on the integral quotient, and the kernel of the quotient map is the contracting summand of Section~\ref{sec:finite}. Combining the two gives the integral diagonalization of Theorem~\ref{th:main} and an exact formula for every normalized block. The formula yields the two-height congruences, a criterion for one-step recurrences, and the reduction of the weighted clauses of Sun's conjectures to a single evaluation at height one.

\subsection{The two summands and the proof of Theorem~\ref{th:main}}\label{subsec:structure}
The decomposition $\B=\U\oplus\V$ of Section~\ref{sec:finite} was constructed from the reduction of $C$ alone. For the four signatures both summands are identified explicitly: the remainder map carries $\U$ onto the lattice $\Lcal$, where $C$ becomes the involution $\Psi$, and $\V$ is the image of $pK_\omega$, where $C$ is conjugate to an explicit dilation.

\begin{lemma}[Structure of the two summands]\label{lem:structure}
Let $p>7$, take one of the four signatures, and let $\bar w$ be a double Hasse root. Let $E$, $\U=E\B$ and $\V=(1-E)\B$ be as in Section~\ref{sec:finite}, and let $\Psi$ and $D_{\rm lat}$ be as in \eqref{eq:J}.
\begin{enumerate}
\item One has $r_{\rm st}=3$ and $k_{\rm st}=1$. The reduction $\bar E$ is the identity on $\overline{\B}_{\le2}$, the lattice $\U$ is free of rank three with basis $E\mathsf b_0,E\mathsf b_1,E\mathsf b_2$, and $C\V\subset p\V$.
\item The map $y\mapsto\mathcal R_\omega(y)D_{\rm lat}^{-1}$ restricts to an isomorphism $\U\to\Z_p^3$ which transforms $C|_{\U}$ into right multiplication by $\Psi$. In particular $C^2$ is the identity on $\U$.
\item One has $\V=pK_\omega\A$. The map $Q\mapsto pK_\omega[D_0Q]$ is an isomorphism of $\A$ onto $\V$, bounded with bounded inverse, which transforms $C|_{\V}$ into $Q(x)\mapsto p^2Q(px)$.
\item Let $f(x)=\lambda_1x+\lambda_0$ with $\lambda_0,\lambda_1\in\Z_p$, let $w$ be any lift of $\bar w$ and $\widetilde f=U_uf$. Then $(1-E)\widetilde f\in p\V$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) In the basis $\bar{\mathsf b}_0,\bar{\mathsf b}_1,\bar{\mathsf b}_2$ the map $A_{\rm red}=\bar C|_{\overline{\B}_{\le2}}$ has matrix $M_\omega$, whose $i$th column lists the coordinates of $\bar C\bar{\mathsf b}_i$. Expanding along column zero of the matrix in Proposition~\ref{prop:matrix} gives $\det M_\omega=\mu^{-1}(\beta_\omega\cdot0-\mu\chi_{\rm H})=-\chi_{\rm H}$, a unit. Hence $A_{\rm red}$ is invertible, its stable image is all of $\overline{\B}_{\le2}$, and $r_{\rm st}=3$, $k_{\rm st}=4-r_{\rm st}=1$. By construction $\bar E$ is the projector onto the stable image, so it is the identity on $\overline{\B}_{\le2}$ and the classes of $E\mathsf b_0,E\mathsf b_1,E\mathsf b_2$ in $\U/p\U$ are $\bar{\mathsf b}_0,\bar{\mathsf b}_1,\bar{\mathsf b}_2$. Lifts of a basis of $\U/p\U$ form a basis of $\U$, and $C^{k_{\rm st}}\V\subset p\V$; both facts were proved in Section~\ref{sec:finite}.

(2) By (1), $E\mathsf b_i=\mathsf b_i+py_i$ with $y_i\in\B$, so $\mathcal R_\omega(E\mathsf b_i)\equiv\mathcal R_\omega(\mathsf b_i)\pmod{p\Lcal}$ by \eqref{eq:lattice}. The rows $\mathcal R_\omega(\mathsf b_i)D_{\rm lat}^{-1}$, $i=0,1,2$, are the three unit rows, because $\mathsf b_0=1$, $\mathsf b_1=x$ and $\mathsf b_2=px^2$. Thus the $3\times3$ matrix with rows $\mathcal R_\omega(E\mathsf b_i)D_{\rm lat}^{-1}$ is congruent to the identity modulo $p$ and is invertible over $\Z_p$: the map sends a basis of $\U$ to a basis of $\Z_p^3$. The compatibility with $C$ and $\Psi$ is \eqref{eq:PsiC}. Since $\Psi^2=I$ by Proposition~\ref{prop:invol}, the elements $C^2y$ and $y$ of $\U$ have the same image for every $y\in\U$, so $C^2y=y$.

(3) Let $y\in\V$. By (1), $C^jy\in p^j\V$ for every $j\ge0$, so $\mathcal R_\omega(C^jy)D_{\rm lat}^{-1}\in p^j\Z_p^3$. By \eqref{eq:PsiC},
\[
 \mathcal R_\omega(y)D_{\rm lat}^{-1}=\big(\mathcal R_\omega(C^jy)D_{\rm lat}^{-1}\big)\Psi^{-j}\in p^j\Z_p^3
 \qquad(j\ge0),
\]
because $\Psi^{-1}$ is integral. Hence $\mathcal R_\omega(y)=0$ and $\V\subset\ker(\mathcal R_\omega|_{\B})=pK_\omega\A$ by \eqref{eq:lattice}. Conversely let $y'\in\B$ with $\mathcal R_\omega(y')=0$. Then $\mathcal R_\omega(Ey')=\mathcal R_\omega(y')-\mathcal R_\omega((1-E)y')=0$ by what was just proved, so $Ey'=0$ by (2), and $y'\in\V$. This proves $\V=pK_\omega\A$. By Proposition~\ref{prop:kernel}, $Q\mapsto K_\omega[D_0Q]$ is an isomorphism of $\A$ onto $K_\omega\A$, bounded with bounded inverse for the Gauss norm, and
\[
 C\big(pK_\omega[D_0Q]\big)=T_\omega K_\omega[D_0Q]=K_\omega\big[D_0\cdot p^3Q(px)\big]=pK_\omega\big[D_0\cdot p^2Q(px)\big].
\]
Finally, for $P\in\A$ the coordinates of $pP$ in the basis $\mathsf b_j$ are $p[x^0]P$, $p[x^1]P$ and $[x^j]P$ for $j\ge2$, so the norm of $pP$ in $\B$ lies between $p^{-1}\|P\|$ and $\|P\|$; multiplication by $p$ is therefore bounded with bounded inverse from $K_\omega\A$ onto $\V$.

(4) Since $U_u(x)=\exp(x\log u)$, the coefficient of $x^j$ in $\widetilde f$ is
\[
 \lambda_0\frac{(\log u)^j}{j!}+\lambda_1\frac{(\log u)^{j-1}}{(j-1)!}\qquad(j\ge1),
\]
and $v_p(\log u)\ge1$. For $j\ge3$ both terms have valuation at least two: if $j-1<p$, then $v_p((j-1)!)=0$ and $j-1\ge2$, while $v_p(j!)\le1$ and $j\ge3$; if $j-1\ge p$, the bound $v_p(n!)\le n/(p-1)$ gives valuations at least $(j-1)(p-2)/(p-1)\ge2$. For $j=2$ the coefficient lies in $p\Z_p$. Hence the coordinates of $\widetilde f$ on $\mathsf b_j=px^j$ are integral for $j=2$ and divisible by $p$ for $j\ge3$, and the class of $\widetilde f$ in $\overline{\B}$ lies in $\overline{\B}_{\le2}$. By (1), $\bar E$ fixes this class, so $(1-E)\widetilde f\in p\B\cap\V$. If $y\in\B$ and $py\in\V$, then $py=(1-E)(py)=p(1-E)y\in p\V$. Hence $(1-E)\widetilde f\in p\V$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
The assertion $1-N\bar w\ne0$ is part of Proposition~\ref{prop:matrix}, where $z_0=N\bar w$.

\emph{The conjugation.} The projectors $E$ and $1-E$ are bounded, so $\B=\U\oplus\V$ is a topological direct sum. By Lemma~\ref{lem:structure}(2) and~(3), the bounded isomorphism
\[
 \B\longrightarrow\Z_p^3\oplus\A,\qquad y\longmapsto\big(\mathcal R_\omega(Ey)D_{\rm lat}^{-1},\,Q\big),\quad\text{where }(1-E)y=pK_\omega[D_0Q],
\]
has bounded inverse and transforms $C$ into $\Psi\oplus(Q(x)\mapsto p^2Q(px))$, with $\Psi$ acting on rows from the right. It remains to diagonalize $\Psi$. Since $\Psi^2=I$ and $2$ is a unit, set $\Psi_\pm=(I\pm\Psi)/2$. Directly $\Psi_\pm^2=(I\pm2\Psi+\Psi^2)/4=\Psi_\pm$, $\Psi_+\Psi_-=(I-\Psi^2)/4=0$, $\Psi_++\Psi_-=I$ and $\Psi\Psi_\pm=\pm\Psi_\pm$. Thus $\Z_p^3=\Z_p^3\Psi_+\oplus\Z_p^3\Psi_-$, the two summands are free, and $\Psi$ acts on them as $+1$ and $-1$. The rank of each summand equals the rank of its reduction modulo $p$, which is the multiplicity of the corresponding eigenvalue of $\Psi\bmod p=M_\omega^{\mathsf t}$. By Proposition~\ref{prop:matrix} the characteristic polynomial of $M_\omega$ is $(X^2-1)(X-\chi_{\rm H})$, so in a basis adapted to the two summands $\Psi$ becomes $\operatorname{diag}(1,-1,\chi_{\rm H})$. On the second summand of $\Z_p^3\oplus\A$, the monomial $x^j$ is an eigenvector of $Q(x)\mapsto p^2Q(px)$ with eigenvalue $p^{j+2}$, for every $j\ge0$.

\emph{The block formula.} Let $f\in\B$, let $w$ be a lift of $\bar w$ and $\widetilde f=U_uf$, so that $B_a(m)=(C^a\widetilde f)(m)$ by Theorem~\ref{th:station}. Put $f_\pm=(1\pm C)E\widetilde f/2\in\U$. By Lemma~\ref{lem:structure}(2), $Cf_\pm=\pm f_\pm$ and $E\widetilde f=f_++f_-$. By Lemma~\ref{lem:structure}(3) there is a unique $Q=\sum_{j\ge0}\hat q_jx^j\in\A$ with $(1-E)\widetilde f=pK_\omega[D_0Q]$, and the $a$th power of $Q(x)\mapsto p^2Q(px)$ is $Q(x)\mapsto p^{2a}Q(p^ax)$ by induction on $a$. Hence
\begin{equation}\label{eq:spectralblocks}
 B_a(m)=f_+(m)+(-1)^af_-(m)
   +p\sum_{j\ge0}\hat q_j p^{(j+2)a}K_\omega[D_0x^j](m)\qquad(a,m\ge0).
\end{equation}
The series converges because $\hat q_j\to0$ and every $K_\omega[D_0x^j]$ belongs to $\A$, so that its value at $m$ is in $\Z_p$; the termwise evaluation is justified by the continuity of $K_\omega$, of multiplication by $D_0$ and of evaluation at $m$.

\emph{The two congruences.} In \eqref{eq:spectralblocks} the two sign terms are the same at heights $a$ and $a+2$. Since $p^{(j+2)(a+2)}-p^{(j+2)a}=p^{2a}\,p^{ja}(p^{2(j+2)}-1)$,
\[
 B_{a+2}(m)-B_a(m)=p^{2a+1}\sum_{j\ge0}\hat q_j p^{ja}
 (p^{2(j+2)}-1)\,K_\omega[D_0 x^j](m).
\]
Each factor after $p^{2a+1}$ is integral. This proves \eqref{eq:basebound}. If $f$ is affine, Lemma~\ref{lem:structure}(4) gives $(1-E)\widetilde f\in p\V=p^2K_\omega\A$, so every $\hat q_j$ belongs to $p\Z_p$. This proves \eqref{eq:affbound}.
\end{proof}

In the basis of the proof the operator $C$ is compact over $\Q_p$, since the diagonal entries on its infinite summand tend to zero. Its Fredholm determinant, obtained by taking limits of finite diagonal truncations, is, in an indeterminate $X$,
\[
 \det(1-XC)=(1-X^2)(1-\chi_{\rm H}X)\prod_{j=2}^{\infty}(1-p^jX).
\]

\subsection{One-step recurrences}\label{subsec:onestep}
Theorem~\ref{th:main} compares heights $a$ and $a+2$. Whether an individual weight satisfies a recurrence after a single height is decided by the same rank-three matrix $\Psi$; the criterion explains the restriction to particular affine weights in Theorem~\ref{th:cm-main}.
\begin{corollary}[One-step criterion for analytic weights]\label{cor:sign-test}
Assume the hypotheses of Theorem~\ref{th:main}. Let $f\in\B$, let $w$ be a lift of $\bar w$, let $\varepsilon\in\{1,-1\}$, and let $v=\mathcal R_\omega(\widetilde f)D_{\rm lat}^{-1}\in\Z_p^3$ be the row of coordinates of the remainder of $\widetilde f$ in the lattice basis of \eqref{eq:J}. The following conditions are equivalent:
\begin{enumerate}
\item $v\Psi=\varepsilon v$ (the zero row is allowed);
\item $B_{a+1}(m)-\varepsilon B_a(m)\to0$ as $a\to\infty$ for each $m\ge0$;
\item $B_{a+1}(m)-\varepsilon B_a(m)\in p^{2a+1}\Z_p$ for every $a,m\ge0$.
\end{enumerate}
For an affine weight $f(x)=\lambda_1x+\lambda_0$ satisfying the first condition the modulus in (3) improves to $p^{2a+2}$.
\end{corollary}
\begin{proof}
Let $f_{+},f_{-}$ and $\hat q_j$ be as in \eqref{eq:spectralblocks}. By Lemma~\ref{lem:structure}(3), $v=\mathcal R_\omega(E\widetilde f)D_{\rm lat}^{-1}$, and by Lemma~\ref{lem:structure}(2), $v\Psi-\varepsilon v$ is the image of $(C-\varepsilon)E\widetilde f=-2\varepsilon f_{-\varepsilon}$ under an injective map. The first condition is therefore $f_{-\varepsilon}=0$. Subtract $\varepsilon$ times \eqref{eq:spectralblocks} from the same formula at height $a+1$. The term of sign $\varepsilon$ cancels and that of the other sign contributes $-2\varepsilon(-\varepsilon)^a f_{-\varepsilon}(m)$, so
\[
 B_{a+1}(m)-\varepsilon B_a(m)=-2\varepsilon(-\varepsilon)^a f_{-\varepsilon}(m)+
 p^{2a+1}\sum_{j\ge0}\hat q_j p^{ja}(p^{j+2}-\varepsilon)
                    K_\omega[D_0x^j](m).
\]
The series belongs to $\Z_p$. Thus (1) implies (3), which implies (2). Conversely, (2) forces the sign term to tend to zero at each $m$. Its absolute value is independent of $a$ since $p>2$. Therefore $f_{-\varepsilon}(m)=0$ at every nonnegative integer $m$, and $f_{-\varepsilon}=0$ by Lemma~\ref{lem:identity}. This gives (1). For affine $f$, Lemma~\ref{lem:structure}(4) gives $p\mid\hat q_j$ for every $j$, which supplies one extra power of $p$.
\end{proof}

For a concrete obstruction to extending \eqref{eq:step-cm} to all polynomial weights, take the quartic row, $p=17$, $w=-1/3969$, and $f(x)=17x^2\in\B$. At offset zero, $B_0(0)=0$ and
\[
 B_1(0)=\sum_{n=0}^{16}n^2\frac{(4n)!}{(n!)^4}w^n .
\]
For $n\ge5$ the numerator has a factor $17$ and the denominator is a unit. For $n=0,1,2,3,4$ the factorial ratios reduce to $1,7,4,3,4$; for the last one use $16!\equiv-1$, $4!\equiv7$ and $7^4\equiv4\bmod17$. As $w\equiv2\bmod17$, the four contributions at $n=1,2,3,4$ reduce to $14,13,12,4$. They sum to $43\equiv9\bmod17$. The single-step law already fails modulo $17$ at $a=m=0$ for either choice of sign.
\begin{corollary}[A one-height test for all offsets at the leading digit]\label{cor:leadblocks}
Let $p>7$, let $\bar w$ be a double Hasse root of one of the four signatures, let $w$ be a lift and $f(x)=\lambda_1x+\lambda_0$ with $\lambda_0,\lambda_1\in\Z_p$. The congruences
\[
 B_{a+1}(m)\equiv \chi_{\rm H}B_a(m)\pmod p
 \qquad(a\ge1,\ m\ge0)
\]
hold if and only if the single congruence $B_1(0)\equiv \chi_{\rm H}\lambda_0\pmod p$ holds. If $\lambda_1$ is a unit, the same congruences with $-\chi_{\rm H}$ in place of $\chi_{\rm H}$ fail.
\end{corollary}
\begin{proof}
Put $C_w=T_w/p$. Since $U_u(px+r)=u^r\,U_{u^p}(x)$ and $\omega^ru^r=w^r$, the definition \eqref{eq:transfer} gives $C(U_u f)=U_{u^p} C_w f$. Since $p\log u\in p^2\Z_p$, the series $U_{u^p}-1=\sum_{j\ge1}(px\log u)^j/j!$ lies in $p^2\A$, so multiplication by $U_{u^p}$ is the identity modulo $p\B$. By Proposition~\ref{prop:matrix}, applied to the lift $w$, the class of $C\widetilde f$ in $\overline{\B}_{\le2}$ has coordinate column $\lambda_0$ times column zero plus $\lambda_1$ times column one of $M_w$:
\[
 \mathbf c_1=(\lambda_1 \beta_w,\lambda_1\chi_{\rm H},\lambda_0/\mu+\lambda_1\kappa)^{\mathsf t},
 \qquad \beta_w=(\theta F_p)(Nw)/p\bmod p.
\]
Evaluation at $0$ annihilates $\mathsf b_1$, $\mathsf b_2$ and maps $p\B$ into $p\Z_p$, so $B_1(0)\equiv\lambda_1 \beta_w\pmod p$. For $a\ge1$ the class of $C^a\widetilde f$ has coordinate column $M_\omega^{a-1}\mathbf c_1$. Proposition~\ref{prop:invol} gives $M_\omega^2=I$ and hence, by \eqref{eq:Msquare}, $\beta_\omega=-\chi_{\rm H}\mu\kappa$. Multiplying out,
\[
 M_\omega \mathbf c_1=(\lambda_0,\lambda_1,\lambda_1 \beta_w/\mu+\lambda_1\chi_{\rm H}\kappa)^{\mathsf t}:
\]
the first coordinate is $\beta_\omega\lambda_1\chi_{\rm H}+\mu(\lambda_0/\mu+\lambda_1\kappa)=\lambda_0+\lambda_1\chi_{\rm H}(\beta_\omega+\chi_{\rm H}\mu\kappa)=\lambda_0$. Comparing with $\chi_{\rm H}\mathbf c_1=(\chi_{\rm H}\lambda_1\beta_w,\lambda_1,\chi_{\rm H}\lambda_0/\mu+\chi_{\rm H}\lambda_1\kappa)^{\mathsf t}$, one sees that $M_\omega \mathbf c_1=\chi_{\rm H}\mathbf c_1$ if and only if $\lambda_1 \beta_w=\chi_{\rm H}\lambda_0$, that is, if and only if $B_1(0)\equiv\chi_{\rm H}\lambda_0\pmod p$. In that case $M_\omega^{a}\mathbf c_1=\chi_{\rm H}M_\omega^{a-1}\mathbf c_1$ for every $a\ge1$, so $C^{a+1}\widetilde f\equiv\chi_{\rm H}C^a\widetilde f\pmod{p\B}$, and evaluation at $m$ gives the congruence at every offset. Conversely the congruence at $a=1$, $m=0$ together with $B_2(0)\equiv B_0(0)=\lambda_0\pmod p$ from \eqref{eq:affbound} gives $\chi_{\rm H}B_1(0)\equiv\lambda_0$, which is the height-one congruence.

For the last assertion, the class of $C^2\widetilde f+\chi_{\rm H}C\widetilde f$ in $\overline{\B}_{\le2}$ has coordinate column $M_\omega\mathbf c_1+\chi_{\rm H}\mathbf c_1$, whose coordinate of index one is $\lambda_1+\lambda_1=2\lambda_1$ by the two columns just computed. The value at $m$ of a class with coordinates $(\mathsf x_0,\mathsf x_1,\mathsf x_2)$ is $\mathsf x_0+\mathsf x_1m$ modulo $p$, because $\mathsf b_2(m)=pm^2$. If $B_2(m)\equiv-\chi_{\rm H}B_1(m)\pmod p$ held for $m=0$ and $m=1$, the coordinate of index one would vanish, which is impossible when $\lambda_1$ is a unit, as $p$ is odd.
\end{proof}
Corollary~\ref{cor:leadblocks} is not used in the proofs of Theorems~\ref{th:cm-main} and~\ref{th:all-sun}. It shows that, modulo $p$, the sign of a one-step law for an affine weight with unit slope can only be $\chi_{\rm H}$, the sign that Proposition~\ref{prop:eigenweight} establishes at full precision, and that the first height already decides whether the law holds modulo $p$.

\subsection{Three specializations from Sun's conjectures}
Three weighted clauses in Sun's list of conjectures \cite{Sun} have parameters that are double Hasse roots at one residue branch of primes. At these parameters Theorem~\ref{th:main} reduces every height to the first two heights. The two clauses of discriminant $-7$ are then settled in Section~\ref{sec:cm}.

Write $W_a=I_{a,0}$ and recall $B_a(0)=W_a/p^a$, including $B_0(0)=\lambda_0$ for $f(x)=\lambda_1x+\lambda_0$. The weighted parts of \cite[Conjectures 2.6, 2.23 and 2.24]{Sun} contain the following truncations at $a=1$. The conditions in the last column specify the primes covered by the double-root theorem in these examples; they are not the prime ranges of Sun's statements, which are recalled in Remark~\ref{rem:sun26} and in Section~\ref{subsec:sun-statements}.
\begin{center}
\begin{tabular}{cccll}
\toprule Conjecture & $d$ & $1/w$ & $f(x)$ & Prime condition in addition to $p>7$\\
\midrule
2.6  &4& $648$ &$7x+1$ & $p\equiv3\bmod4$\\
2.23 &4& $-3969$ &$65x+8$ & $p\bmod7\in\{3,5,6\}$, $p\ne13$\\
2.24 &6& $-3375$ &$63x+8$ & $p\bmod7\in\{3,5,6\}$\\
\bottomrule
\end{tabular}
\end{center}
For the two quartic rows the unweighted first truncation vanishes modulo $p$ in these classes by \cite[Theorem 5.1]{SunII}. The quantities $1-Nw$ equal $(7/9)^2$ and $(65/63)^2$, respectively, and are units in the displayed ranges. Lemma~\ref{lem:clausen} therefore gives double roots. For the sextic row, $1-Nw=189/125=(3\sqrt{105}/25)^2$. By \cite[Corollary 2.5]{SunIII}, $P_{\lfloor p/6\rfloor}(3\sqrt{105}/25)\equiv0\pmod p$ in the displayed classes, allowing the square root in $\F_{p^2}$. Its argument is a unit. The same lemma proves the double-root condition. The explicit use of $1-Nw$ explains the exclusion from this double-root argument of the singular quartic specialization at $p=13$, where $65\equiv0$. Its affine block law follows from Theorem~\ref{th:quartic-thirteen}.

\begin{corollary}\label{cor:sun}
In the second and third rows respectively put $\chi=\leg p7$ and $\chi=\leg{-15}p$. For each prime in the indicated row the following are equivalent:
\begin{align*}
 W_1&\equiv 8\chi p\pmod{p^3},\\
 W_a&\equiv 8\chi^a p^a\pmod{p^{a+2}}\qquad\text{for all }a\ge0 .
\end{align*}
In the first row the complete sequence of positive heights $B_a(0)\bmod p^3$ is determined by $B_1(0)$ and $B_2(0)$: every positive odd height agrees with $B_1(0)$ and every positive even height with $B_2(0)$.
\end{corollary}
\begin{proof}
Equation~\eqref{eq:affbound} gives $B_{a+2}(0)\equiv B_a(0)\pmod{p^2}$ for all $a\ge0$. In the last two rows $B_0(0)=8$. If $W_1\equiv8\chi p\pmod{p^3}$, then $B_1(0)\equiv8\chi\pmod{p^2}$, and induction on $a$ gives $B_a(0)\equiv8\pmod{p^2}$ for even $a$ and $B_a(0)\equiv8\chi\pmod{p^2}$ for odd $a$; as $\chi^2=1$, this is $W_a=p^aB_a(0)\equiv8\chi^ap^a\pmod{p^{a+2}}$. The converse is the case $a=1$. In the first row use $2a+2\ge4$ for $a\ge1$ in \eqref{eq:affbound}. At $a=0$ the theorem supplies only two relative digits, so the initial evaluation and the relation between the two parity classes at three relative digits have to be determined separately.
\end{proof}
\begin{remark}\label{rem:sun26}
The affine clause of \cite[Conjecture~2.6]{Sun} reads
\[
 \sum_{k=0}^{p-1}(7k+1)\frac{\binom{2k}{k}^2\binom{4k}{2k}}{648^k}\equiv(-1)^{\frac{p-1}{2}}p-\frac{745}{447}p^3E_{p-3}\pmod{p^4}\qquad(p>3,\ p\ne149),
\]
where $E_j$ is defined by $2/(e^t+e^{-t})=\sum_{j\ge0} E_j t^j/j!$. Section~\ref{subsec:648} reduces the fourth power to a single residue (Theorem~\ref{th:648}) and evaluates that residue using the external identity of \cite[Theorem~11.2]{BlocksCM} (Corollary~\ref{cor:648-euler}). The first row of Corollary~\ref{cor:sun} concerns only the branch $p\equiv3\pmod 4$ and only the precision $p^3$ relative to $p^a$; it neither proves nor uses this height-one evaluation.
\end{remark}

Sun's original formulations concern height one. Corollary~\ref{cor:sun} proves a height propagation law and isolates the precise input for an extension to every height. Theorem~\ref{th:cm-main} supplies these two arithmetic evaluations. Section~\ref{sec:othermoments} evaluates the quadratic and cubic weights in the same numbered conjectures.

\begin{example}\label{ex:seventeen}
For $p=17$ in the two discriminant-seven rows one finds $W_1\equiv-136,136\pmod{4913}$, respectively. Consequently modulo $17^2$ the sequence $B_a(0)$ in the quartic row is $8,-8,8,-8,\ldots$, and in the sextic row it is identically $8$. Here are the terms of the initial calculation. The inverses of $-3969$ and $-3375$ modulo $4913$ are $3742$ and $2514$. For $0\le k<16$ the unweighted term $g_kw^k$ is computed modulo $4913$ from $g_0w^0=1$ by the recurrence
\[
 (k+1)^3 g_{k+1}w^{k+1}=Nw\,(k+1/2)(k+1/d)(k+1-1/d)\,g_kw^k ,
\]
which is \eqref{eq:ratio} multiplied by $w$. The denominators here are units modulo $4913$. The table lists the least nonnegative residues of $(\lambda_1k+\lambda_0)g_kw^k$ modulo $4913$ and their sum:
\[
\begin{array}{c|rrrrrrrrr}
 &k=0&1&2&3&4&5&6&7&8\\\hline
 d=4&8&2042&3874&2866&3960&595&1819&323&1717\\
 d=6&8&3513&3721&1003&1785&1445&3740&833&4318\\\hline
 &k=9&10&11&12&13&14&15&16&\mathrm{total}\\\hline
 d=4&4624&2601&2890&2023&0&0&0&0&4777\\
 d=6&2601&3179&1445&2890&4624&4335&0&0&136
\end{array}
\]
Since $4777=4913-8\cdot17$ and $136=8\cdot17$, division by $17$ gives $-8$ and $8$ modulo $289$ at height one. The height-one calculation, together with the two-step theorem, gives these assertions for every height at this prime. Check~05 in the computational archive~\cite{Certificates} evaluates both initial sums directly with integer binomial coefficients and modular inverses.
\end{example}

\section{One-step congruences at the two CM parameters}\label{sec:cm}
Here CM means complex multiplication by an imaginary quadratic order. The cyclic basis of Section~\ref{sec:frob} is used to locate the two affine weights exactly in the fibre before reducing at $p$. For an endomorphism with distinct eigenlines $\mathcal M_1,\mathcal M_2$ on first de Rham cohomology, write $\mathcal M_1\mathcal M_2$ for the one-dimensional subspace of its symmetric square spanned by the products $v_1v_2$ with $v_i\in \mathcal M_i$; it is called the \emph{mixed line}. This description is independent of the ordering of the lines. The outcome is the proof of Theorem~\ref{th:cm-main} at inert primes, including the one-step law \eqref{eq:step-cm} at regular inert primes. The quartic branch-point primes $5,13$ are treated in Sections~\ref{subsec:quartic-thirteen} and~\ref{subsec:quartic-five}; the split primes are completed in Section~\ref{subsec:splitstep}.

\subsection{The two CM lines in an algebraic de Rham basis}\label{subsec:cm-lines}
The two parameters of Theorem~\ref{th:cm-main} correspond to elliptic curves with $j$-invariant $-3375$, which have complex multiplication by the order of discriminant $-7$. An explicit endomorphism of degree two, obtained from V\'elu's formulas, has two eigenlines on de Rham cohomology. Both lines and the Gauss--Manin derivative of $[\eta]$ are computed below, and the affine weights $A_dx+8$ are shown to mark the mixed line.

Work first in characteristic zero. On a smooth short Weierstrass model
\[
 \mathcal E:\ Y^2=\xi^3+\mathsf P\xi+\mathsf Q,\qquad \eta=\dd \xi/Y,
\]
write $[\mathfrak g\eta]$ for the de Rham class of a differential of the second kind $\mathfrak g\eta$, where $\mathfrak g$ is a rational function on $\mathcal E$.
At infinity $\xi\eta$ has a double pole with zero residue. Its class is independent of $[\eta]$: if the sum of $\xi\eta$ and a constant multiple of $\eta$ were exact, its primitive would have a unique simple pole at infinity and thus define a degree-one map from the genus-one curve to the projective line. Thus $[\eta],[\xi\eta]$ form a basis of the two-dimensional first de Rham cohomology.

\smallskip\noindent\emph{The root of the cubic.} Suppose the $j$-invariant is $-3375$. The formula
$j=1728\cdot4\mathsf P^3/(4\mathsf P^3+27\mathsf Q^2)$ gives $1728\cdot4\mathsf P^3=-3375(4\mathsf P^3+27\mathsf Q^2)$, that is $20412\,\mathsf P^3=-91125\,\mathsf Q^2$, so $\mathsf Q^2/\mathsf P^3=-28/125$; in particular $\mathsf P \mathsf Q\ne0$. Choose either root $\varrho$ of $\varrho^2-\varrho+2=0$, so that $\varrho=(1\pm\sqrt{-7})/2$, and put
\[
 \varsigma=\frac{5(\varrho-4)}{14},\qquad \xi_0=\varsigma\,\frac{\mathsf Q}{\mathsf P}.
\]
Successive multiplications by $\varrho$, reducing by $\varrho^2=\varrho-2$ each time, give
\[
 \varrho^3=-\varrho-2,\qquad \varrho^4=2-3\varrho,\qquad
 \varrho^5=6-\varrho,\qquad \varrho^6=5\varrho+2 .
\]
Also $(\varrho-4)^2=\varrho^2-8\varrho+16=14-7\varrho$ and $(\varrho-4)^3=(14-7\varrho)(\varrho-4)=35\varrho-42$. Thus
$28\varsigma^3/125=(35\varrho-42)/98=\varsigma+1$,
$420\varsigma^2/125=(3/7)(14-7\varrho)=6-3\varrho$,
and $14\varsigma=5\varrho-20$. This gives
\[
 -\tfrac{28}{125}\varsigma^3+\varsigma+1=0,\qquad
 -4+\tfrac{420}{125}\varsigma^2=\varrho^4,\qquad
 22+14\varsigma=\varrho^6 .
\]
The first identity, multiplied by $\mathsf Q$ and combined with $\mathsf Q^2/\mathsf P^3=-28/125$, says $\xi_0^3+\mathsf P\xi_0+\mathsf Q=0$: indeed $\xi_0^3=\varsigma^3\mathsf Q\cdot\mathsf Q^2/\mathsf P^3$ and $\mathsf P\xi_0=\varsigma\mathsf Q$. In the same way the other two give $-4\mathsf P-15\xi_0^2=\varrho^4 \mathsf P$ and $22\mathsf Q+14\mathsf P\xi_0=\varrho^6\mathsf Q$.

\smallskip\noindent\emph{The endomorphism of degree two.} Write $\zeta=\xi-\xi_0$ and $\mathsf P_{*}=3\xi_0^2+\mathsf P$. Expanding $(\zeta+\xi_0)^3+\mathsf P(\zeta+\xi_0)+\mathsf Q$ and using $\xi_0^3+\mathsf P\xi_0+\mathsf Q=0$ gives $Y^2=\zeta^3+3\xi_0\zeta^2+\mathsf P_{*}\zeta$. Write $O$ for the point at infinity. V\'elu's construction for the subgroup $\{O,(\xi_0,0)\}$ gives an isogeny of degree two \cite[pp.~A238--A241]{Velu}. In the chosen coordinates its formulas are
\[
 \hat\xi=\xi+\frac{\mathsf P_{*}}{\xi-\xi_0},\qquad \widehat Y=Y\!\left(1-\frac{\mathsf P_{*}}{(\xi-\xi_0)^2}\right).
\]
Indeed put $\hat\zeta=\zeta+3\xi_0+\mathsf P_{*}/\zeta$. One has $\hat\zeta=Y^2/\zeta^2$ and $(\hat\zeta-3\xi_0)^2-4\mathsf P_{*}=(\zeta-\mathsf P_{*}/\zeta)^2$.
Multiplication gives $\widehat Y^2=\hat\zeta\big((\hat\zeta-3\xi_0)^2-4\mathsf P_{*}\big)$.
The translation $\hat\xi=\hat\zeta-2\xi_0$ produces $\widehat Y^2=\hat\xi^3+\widehat{\mathsf P}\hat\xi+\widehat{\mathsf Q}$ with
\[
 \widehat{\mathsf P}=-4\mathsf P-15\xi_0^2,\qquad \widehat{\mathsf Q}=-22\xi_0^3-8\mathsf P\xi_0=22\mathsf Q+14\mathsf P\xi_0,
\]
because $(\hat\xi+2\xi_0)\big((\hat\xi-\xi_0)^2-4\mathsf P_{*}\big)=\hat\xi^3+(-3\xi_0^2-4\mathsf P_{*})\hat\xi+2\xi_0^3-8\xi_0\mathsf P_{*}$ and $\mathsf P_{*}=3\xi_0^2+\mathsf P$; the last equality uses $\xi_0^3=-\mathsf P\xi_0-\mathsf Q$.
The rational map extends at every point of the smooth source by \cite[Ch.~II, Proposition~2.1]{Silverman}. At infinity $\xi$ has a pole of order two and $\mathsf P_{*}/(\xi-\xi_0)$ has a zero, so $\hat\xi$ has a pole and the image is $O$. A morphism of elliptic curves preserving $O$ is a homomorphism \cite[Ch.~III, Theorem~4.8]{Silverman}. The other pole of $\hat\xi$ is the point $(\xi_0,0)$, since $\xi_0$ is a simple root of the cubic and $\mathsf P_{*}=3\xi_0^2+\mathsf P\ne0$. These are precisely the points above $O$. In characteristic zero the isogeny is separable, and its degree is the size two of that kernel. As $(\widehat{\mathsf P},\widehat{\mathsf Q})=(\varrho^4 \mathsf P,\varrho^6\mathsf Q)$, the scaling $(\hat\xi,\widehat Y)\mapsto(\varrho^{-2}\hat\xi,\varrho^{-3}\widehat Y)$ returns to $\mathcal E$ and gives an endomorphism $\phi_\varrho$ of $\mathcal E$.

\smallskip\noindent\emph{The two eigenlines.} Since $\dd \hat\xi=(1-\mathsf P_{*}/(\xi-\xi_0)^2)\,\dd\xi$, one has $\dd\hat\xi/\widehat Y=\dd \xi/Y$ on the source, and $\phi_\varrho^*\eta=\dd(\varrho^{-2}\hat\xi)/(\varrho^{-3}\widehat Y)=\varrho\,\dd\hat\xi/\widehat Y=\varrho\eta$, so $\phi_\varrho^*[\eta]=\varrho[\eta]$. Moreover
\[
 2\dd(Y/\zeta)=(\zeta-\mathsf P_{*}/\zeta)\eta ,
 \qquad [\hat\xi\eta]=[(\xi+\zeta)\eta]=[(2\xi-\xi_0)\eta].
\]
For the first identity differentiate $Y^2=\zeta^3+3\xi_0\zeta^2+\mathsf P_{*}\zeta$, which gives $2\dd(Y/\zeta)=(\zeta^3-\mathsf P_{*}\zeta)\,\dd\zeta/(\zeta^2Y)$; for the second note $[\mathsf P_{*}\zeta^{-1}\eta]=[\zeta\eta]$ by the first, and $\hat\xi=\xi+\mathsf P_{*}/\zeta$. Consequently $\phi_\varrho^*[\xi\eta]=\varrho^{-1}[\hat\xi\eta]=2\varrho^{-1}[\xi\eta]-\varrho^{-1}\xi_0[\eta]$, and $2\varrho^{-1}=1-\varrho$ because $\varrho(1-\varrho)=2$. For a second eigenvector of the form $[(\xi+\mathfrak k)\eta]$, with eigenvalue $1-\varrho$, comparison of the coefficients of $[\eta]$ gives
$-\varrho^{-1}\xi_0+\mathfrak k\varrho=\mathfrak k(1-\varrho)$. Thus
\[
 \mathfrak k=\frac{\xi_0}{\varrho(2\varrho-1)}=\frac{5\mathsf Q}{14\mathsf P},
 \qquad
 \phi_\varrho^*[\eta]=\varrho[\eta],\qquad
 \phi_\varrho^*[(\xi+\mathfrak k)\eta]=(1-\varrho)[(\xi+\mathfrak k)\eta].
\]
Here $\varrho(2\varrho-1)=\varrho^2+(\varrho^2-\varrho)=\varrho^2-2=\varrho-4$; hence $\mathfrak k=\xi_0/(\varrho-4)=\varsigma\mathsf Q/((\varrho-4)\mathsf P)=5\mathsf Q/(14\mathsf P)$. In particular the two lines are independent of the choice of root. Both eigenvalues and the formula defining the endomorphism are compatible with field automorphisms: conjugating $\varrho$ exchanges $\phi_\varrho$ and $\phi_{1-\varrho}$ when the coefficients of $\mathcal E$ are fixed.

\smallskip\noindent\emph{The derivative of the invariant differential.} For the monic cubic $\mathfrak f=X^3+\mathsf f_{2}X^2+\mathsf f_{1}X+\mathsf f_{0}$ of Section~\ref{subsec:families} put $\xi=X+\mathsf f_{2}/3$, $\mathsf P=\mathsf f_{1}-\mathsf f_{2}^2/3$, $\mathsf Q=\mathsf f_{0}-\mathsf f_{2}\mathsf f_{1}/3+2\mathsf f_{2}^3/27$, so that $\mathfrak f=\xi^3+\mathsf P\xi+\mathsf Q$. In the two families below $\mathsf f_{2}$ is constant, so differentiation in $\tau$ at fixed $X$ is differentiation at fixed $\xi$. Write $\partial_\tau\mathsf P,\partial_\tau\mathsf Q$ for the derivatives in the parameter and put $\Delta_0=4\mathsf P^3+27\mathsf Q^2$. Define
\[
\begin{aligned}
 \mathfrak u&=\frac{-2\mathsf P^2\partial_\tau\mathsf P-9\mathsf Q\partial_\tau\mathsf Q}{2\Delta_0}, & \mathfrak v&=\frac{-6\mathsf P\partial_\tau\mathsf Q+9\mathsf Q\partial_\tau\mathsf P}{2\Delta_0},\\
 \mathfrak t&=\frac{4\mathsf P^2\partial_\tau\mathsf Q-6\mathsf P\mathsf Q\partial_\tau\mathsf P}{\Delta_0}, & \mathfrak T&=\mathfrak t+2\mathfrak u\xi-2\mathfrak v\xi^2 .
\end{aligned}
\]
The claim is that
\[
 \partial_\tau\eta=(\mathfrak u+\mathfrak v\xi)\eta+\dd_\xi(\mathfrak T/Y).
\]
Since $\partial_\tau\eta=-(\xi\partial_\tau\mathsf P+\partial_\tau\mathsf Q)\,\dd\xi/(2Y^3)$ and $\dd_\xi(\mathfrak T/Y)=(2\mathfrak T_\xi\mathfrak f-\mathfrak T\mathfrak f_\xi)\,\dd\xi/(2Y^3)$, putting both sides over $2Y^3$ shows that the claim is equivalent to the polynomial identity
\[
 -(\xi\partial_\tau\mathsf P+\partial_\tau\mathsf Q)=2(\mathfrak u+\mathfrak v\xi)\mathfrak f+2\mathfrak T_\xi \mathfrak f-\mathfrak T\mathfrak f_\xi .
\]
On the right the coefficients of $\xi^4,\xi^3$ are $2\mathfrak v-8\mathfrak v+6\mathfrak v=0$ and $2\mathfrak u+4\mathfrak u-6\mathfrak u=0$. Those of $\xi^2,\xi,1$ are respectively $-3\mathfrak t-4\mathsf P\mathfrak v$, $4\mathsf P\mathfrak u-6\mathsf Q\mathfrak v$ and $6\mathsf Q\mathfrak u-\mathsf P\mathfrak t$. Comparing with the coefficients of $-(\xi\partial_\tau\mathsf P+\partial_\tau\mathsf Q)$ first gives $\mathfrak t=-4\mathsf P\mathfrak v/3$ and then
\[
 \begin{pmatrix}4\mathsf P&-6\mathsf Q\\6\mathsf Q&4\mathsf P^2/3\end{pmatrix}
 \binom{\mathfrak u}{\mathfrak v}=\binom{-\partial_\tau\mathsf P}{-\partial_\tau\mathsf Q}.
\]
The determinant is $16\mathsf P^3/3+36\mathsf Q^2=4\Delta_0/3$. Smoothness makes $\Delta_0$ nonzero. Replacing its first column by the right side gives determinant $-4\mathsf P^2\partial_\tau\mathsf P/3-6\mathsf Q\partial_\tau\mathsf Q$, and replacing its second column gives $-4\mathsf P\partial_\tau\mathsf Q+6\mathsf Q\partial_\tau\mathsf P$. Dividing each by $4\Delta_0/3$ gives the stated $\mathfrak u,\mathfrak v$. Putting the latter into $-4\mathsf P\mathfrak v/3$ gives $\mathfrak t$. Thus the polynomial identity holds at every smooth fibre. Passing to de Rham classes kills $\dd_\xi(\mathfrak T/Y)$. By \eqref{eq:pullback}, $\theta_z=\frac{\tau(1-\tau)}{1-2\tau}\partial_\tau$ for $z=4\tau(1-\tau)$. Therefore
\[
 \nabla_{\theta_z}[\eta]=[(\mathfrak u_\theta+\mathfrak v_\theta\xi)\eta],\qquad
 \mathfrak u_\theta=\frac{\tau(1-\tau)}{1-2\tau}\,\mathfrak u,\quad \mathfrak v_\theta=\frac{\tau(1-\tau)}{1-2\tau}\,\mathfrak v .
\]

\smallskip\noindent\emph{The two fibres.} For $d=4$ the parameter is $z=Nw_4=-256/3969$; choose $\tau=64/63$, a root of $4\tau(1-\tau)=z$. The cubic $X(X^2+X+\tau/4)$ has $\mathsf P=\tau/4-1/3$ and $\mathsf Q=2/27-\tau/12$. For $d=6$ the parameter is $z=Nw_6=-1728/3375$; fix a square root $\sqrt{105}$ and take $\tau=(1+3\sqrt{105}/25)/2$, for which $(1-2\tau)^2=189/125=1-z$. Here $\mathsf P=-1/48$ and $\mathsf Q=1/864-\tau/432$. Both choices of the square root are allowed in the formulas. These specializations give
\[
\begin{array}{c|rr|rrr|c}
 d&\mathsf P&\mathsf Q&\mathfrak u_\theta&\mathfrak v_\theta&\mathfrak k&\mathfrak u_\theta-\mathfrak v_\theta \mathfrak k\\\hline
 4&-5/63&-2/189&-11/130&-63/130&1/21&-4/65\\
 6&-1/48&-\sqrt{105}/7200&-1/12&-5\sqrt{105}/63&\sqrt{105}/420&-4/63
\end{array}
\]
In either row $\mathsf Q^2/\mathsf P^3=-28/125$, as required for the preceding construction, and $\mathfrak k=5\mathsf Q/(14\mathsf P)$. The product rule in the symmetric square now gives, with $A_4=65$ and $A_6=63$,
\begin{equation}\label{eq:marked}
 (8+A_d\nabla_{\theta_z})[\eta]^2
   = 2A_d[\eta]\big(\nabla_{\theta_z}[\eta]+(4/A_d)[\eta]\big)
   = 2A_d \mathfrak v_\theta\, [\eta]\,[(\xi+\mathfrak k)\eta],
\end{equation}
because $\nabla_{\theta_z}[\eta]+(4/A_d)[\eta]=[(\mathfrak u_\theta+4/A_d+\mathfrak v_\theta\xi)\eta]$ and $\mathfrak u_\theta+4/A_d=\mathfrak v_\theta\mathfrak k$ by the last column of the table.
The left side is $8\mathbf e_0+A_d\mathbf e_1$ in the cyclic basis of Lemma~\ref{lem:PF}, so \eqref{eq:marked} says that the row $(8,A_d,0)$ spans the mixed line of the two eigenlines of $\phi_\varrho^*$. In the sextic family the deck transformation $\tau\mapsto1-\tau$ preserves $\mathsf P$ and sends $\mathsf Q,\mathfrak k$ to $-\mathsf Q,-\mathfrak k$. The isomorphism between these models $(\xi,Y)\mapsto(-\xi,iY)$, $i^2=-1$, pulls back the holomorphic differential to $i\eta$, and the complementary differential to $-i(\xi+\mathfrak k)\eta$. As this change is defined on the entire family after adjoining $i$, it multiplies the cyclic vector $[\eta]^2$ and its first two $\theta_z$-derivatives by $-1$ under deck identification. In particular it preserves the labels of both lines in the comparison, and introduces only a scalar on the cyclic companion system.

\subsection{Frobenius on the marked line}
The Frobenius structure of Section~\ref{sec:frob} commutes with the CM endomorphism up to arithmetic conjugation. It therefore preserves the mixed line, and at a double Hasse root the eigenvalue on that line is $\pm p$.

For two points $t_1,t_2$ of an open residue disc on which $t$ and $1-Nt$ are units, write $\mathcal P(t_1,t_2)$ for the value at $t_1$ of the matrix solution of $\theta_t\mathcal P=A(Nt)\mathcal P$ on that disc with value $I$ at $t_2$; it transports solution columns of $\theta_t y=A(Nt)y$ from $t_2$ to $t_1$. The solution converges on the whole open disc, by the Taylor isomorphism recalled in the proof of Lemma~\ref{lem:compare}. Uniqueness of solutions gives
\[
 \mathcal P(t_1,t_1)=I,\qquad \mathcal P(t_1,t_2)\mathcal P(t_2,t_3)=\mathcal P(t_1,t_3),\qquad
 \theta_{t_2}\mathcal P(t_1,t_2)=-\mathcal P(t_1,t_2)A(Nt_2),
\]
the last identity by differentiating $\mathcal P(t_1,t_2)\mathcal P(t_2,t_1)=I$. A horizontal section $\sum_iv_i(t)\mathbf e_i$ of the connection $v\mapsto\theta_tv+vA(Nt)$ on rows therefore satisfies $v(t_1)=v(t_2)\mathcal P(t_2,t_1)$.

\begin{lemma}[The mixed CM line after one Frobenius step]\label{lem:one-step-cm}
Let $p>7$, let $d$ be one of the four signatures, and let $w\in\Z_p^\times$ be such that $1-Nw$ is a unit. Let $\tau_*$ be a root of $4\tau(1-\tau)=Nw$, and write $\mathcal E_{\tau_*}$ for the fibre $Y^2=\mathfrak f_d(X,\tau_*)$. Assume that $\mathcal E_{\tau_*}$ has an endomorphism $\phi$ whose action $\phi^*$ on $H^1_{\mathrm{dR}}(\mathcal E_{\tau_*})$ has two distinct eigenvalues, and that $\tau_*$, the coefficients of $\phi$ and the two eigenvalues lie in a finite unramified extension $\mathcal K$ of $\Q_p$. Define
\[
  F_{\rm cl}(w)=\Fr(w)\mathcal P(w^p,w).
\]
Suppose that a nonzero row $v_{\rm mix}\in\Q_p^3$, in the cyclic basis $\mathbf e_0,\mathbf e_1,\mathbf e_2$ of
$\operatorname{Sym}^2H^1_{\mathrm{dR}}(\mathcal E_{\tau_*})$, spans the mixed line of the two eigenlines of $\phi^*$. Then $v_{\rm mix} F_{\rm cl}(w)=\gamma\, v_{\rm mix}$ for some
$\gamma\in\Q_p^\times$. If $\bar w$ is a double Hasse root, then $\gamma\in\{p,-p\}$.
\end{lemma}
The hypotheses hold for the two fibres of Section~\ref{subsec:cm-lines}, that is, for $w=w_4$ with $\tau_*=64/63$ and $p\ne13$, and for $w=w_6$ with either sextic lift $\tau_*$, with $\phi=\phi_\varrho$: the numbers $\tau_*$ and $\varrho$ and the coefficients of $\phi_\varrho$ lie in the compositum of $\Q_p(\sqrt{-7})$ and $\Q_p(\sqrt{105})$, which is unramified because $p>7$, and the eigenvalues $\varrho$ and $1-\varrho$ of $\phi_\varrho^*$ are distinct. The same holds for the auxiliary fibre of signature two used in Section~\ref{subsec:three-marks}.
\begin{proof}
\emph{Step 1: the integral model.} Let $\F_{\mathcal K}$ be the residue field of $\mathcal K$. Since $N$, $w$ and $1-Nw$ are units, $\tau_*$, $1-\tau_*$ and $1-2\tau_*$ are units; in particular the two roots of $4\tau(1-\tau)=Nw$ are distinct modulo $p$, and the model $Y^2=\mathfrak f_d(X,\tau_*)$ is smooth over the ring of integers of $\mathcal K$, by the discriminants listed in Section~\ref{subsec:families}. The endomorphism $\phi$ extends to this smooth Weierstrass model by
the N\'eron mapping property. Indeed the smooth Weierstrass model is the full N\'eron model (its special fibre is connected), and that mapping property extends a morphism from the generic fibre of the smooth source uniquely \cite[Proposition~5.7.26 and Theorem~5.7.30]{Poonen}. These observations
apply also to the Galois conjugates of $\phi$. Let $y\mapsto y^{\flat}$ denote the automorphism of $\mathcal K$ inducing $y\mapsto y^p$ on $\F_{\mathcal K}$; an object obtained by applying this automorphism to the coefficients of another one carries the same superscript.

\emph{Step 2: Frobenius and the CM endomorphism.}
The smooth proper model $\mathcal E_{\tau_*^{\flat}}$ is obtained by applying the automorphism
to the coefficients of $\mathcal E_{\tau_*}$, so its reduction is the Frobenius twist
$\overline{\mathcal E}_{\tau_*}^{(p)}$ of the reduction $\overline{\mathcal E}_{\tau_*}$. Write $\mathrm{Frob}_p:\overline{\mathcal E}_{\tau_*}\to\overline{\mathcal E}_{\tau_*^{\flat}}$
for the relative Frobenius morphism and $\phi^{\flat}$ for the conjugate endomorphism of $\mathcal E_{\tau_*^\flat}$.
Naturality of relative Frobenius gives
\[
 \mathrm{Frob}_p\circ\bar \phi=\overline{\phi^{\flat}}\circ \mathrm{Frob}_p .
\]
Indeed on functions the commutation says that pullback by $\bar \phi$ commutes
with taking $p$th powers. The crystalline--de Rham comparison for a
smooth proper lift, functorial in morphisms of lifts
\cite[Theorem~7.1, Corollary~7.4 and Remark~7.5]{BerthelotOgus} (see also \cite[Tags 07MW and 07MZ]{StacksCryst}), identifies the crystalline pullbacks by the two
reduced endomorphisms with the de Rham pullbacks by $\phi$ and $\phi^{\flat}$.
After inverting $p$, crystalline pullback by $\mathrm{Frob}_p$ gives an invertible map
\[
 \Xi:H^1_{\mathrm{dR}}(\mathcal E_{\tau_*^{\flat}}/\mathcal K)\longrightarrow
       H^1_{\mathrm{dR}}(\mathcal E_{\tau_*}/\mathcal K),\qquad
 \phi^* \Xi=\Xi(\phi^{\flat})^* .
\]
Here the construction is $\mathcal K$-linear between the displayed conjugate
fibres; identifying both fibres in advance would instead give a semilinear
operator. If a class is an eigenvector of $(\phi^{\flat})^*$, its image under $\Xi$ is an eigenvector of $\phi^*$ with the same eigenvalue. The eigenvalues of $(\phi^{\flat})^*$ are the same unordered
pair as those of $\phi^*$: an endomorphism of an elliptic curve is a root of the quadratic polynomial with integer coefficients $\phi^2-[\operatorname{tr}\phi]\phi+[\deg\phi]=0$, where $[\operatorname{tr}\phi]=\phi+\hat\phi$ for the dual isogeny $\hat\phi$ \cite[Ch.~III, Theorem~6.2]{Silverman}; trace and degree are the same for $\phi$ and for its conjugate $\phi^{\flat}$, and the two distinct eigenvalues of $\phi^*$ are the roots of this polynomial. Consequently $\Xi$ maps the
unordered pair of eigenlines at $\tau_*^{\flat}$ bijectively to that at $\tau_*$, and its symmetric square takes the mixed line at $\tau_*^{\flat}$ to the mixed line at $\tau_*$.

\emph{Step 3: comparison with the digit matrix.}
The cover with coordinate $\tau$ is \'etale over the $w$-line at the points under consideration, because $1-2\tau_*$ is a unit. Let $\tau_*^{\sharp}$ be the image of $\tau_*$ under the Frobenius lift of Section~\ref{subsec:compare}; it lies above $w^p$ and reduces to $\bar\tau_*^p$. Above $w$ the point with
this reduction is $\tau_*^{\flat}$, since $w\in\Q_p$. By Lemma~\ref{lem:compare}, $\Fr(w)=\mathsf c\,\Xi_{\rm geom}(\tau_*)^{-1}$, so right multiplication by $\Fr(w)$ sends coordinate rows at $\tau_*$ to coordinate rows at $\tau_*^{\sharp}$. The points $\tau_*^{\sharp}$ and $\tau_*^{\flat}$ lie in one residue disc of good reduction, and horizontal transport of rows from the first, above $w^p$, to the second, above $w$, is right multiplication by $\mathcal P(w^p,w)$. Fibre comparison for the
smooth proper direct image \cite[Theorems 3.1.1 and 3.1.2]{Etesse} identifies the symmetric square of the crystalline map $\Xi$
between the two displayed lifts with the composite of Taylor transport of rows from $\tau_*^{\flat}$ to $\tau_*^{\sharp}$, which is right multiplication by $\mathcal P(w,w^p)$, followed by the geometric
one-step Frobenius $\Xi_{\rm geom}(\tau_*)$. Equivalently, one may change the Frobenius
lift locally so that it sends $\tau_*$ to $\tau_*^{\flat}$, by the Taylor isomorphism
\cite[Remark 2.3.7]{Kedlaya}; Taylor transport identifies two
evaluations of the same crystal at lifts of one residue point. Thus the symmetric square of $\Xi$ is right multiplication by $\mathcal P(w,w^p)\,\Xi_{\rm geom}(\tau_*)$, and its inverse is right multiplication by $\Xi_{\rm geom}(\tau_*)^{-1}\mathcal P(w^p,w)=\mathsf c^{-1}F_{\rm cl}(w)$. Hence right multiplication by $F_{\rm cl}(w)$ sends rows at $\tau_*$ to rows at $\tau_*^{\flat}$ and equals $\mathsf c$ times the inverse of the symmetric square of $\Xi$. By Step~2 it maps the mixed line at $\tau_*$ to the mixed line at $\tau_*^{\flat}$.
The cyclic basis is defined over the base field, and its identification
with differential classes commutes with the automorphism of $\mathcal K$. Since the coordinates of $v_{\rm mix}$ belong to $\Q_p$, the
mixed line at $\tau_*^{\flat}$ is spanned by the same row $v_{\rm mix}$. Thus
$v_{\rm mix}F_{\rm cl}(w)=\gamma\, v_{\rm mix}$ with $\gamma\ne0$. This argument includes the case $\tau_*^{\flat}=1-\tau_*$.

\emph{Step 4: the eigenvalue.} Both sides of
\[
 \Fr(w)=\mathcal P(w,\omega)\Fr(\omega)\mathcal P(\omega,w^p)
\]
satisfy \eqref{eq:horizontal} on the residue disc of $\omega$: for the right side use $\theta_w\mathcal P(w,\omega)=A(Nw)\mathcal P(w,\omega)$ and $\theta_w\mathcal P(\omega,w^p)=-p\,\mathcal P(\omega,w^p)A(Nw^p)$. They agree at $w=\omega$, where $\omega^p=\omega$, and therefore everywhere on the disc. Multiplying by $\mathcal P(w^p,w)$ gives
\[
 F_{\rm cl}(w)=\mathcal P(w,\omega)\Fr(\omega)\mathcal P(\omega,w).
\]
If $\bar w$ is a double Hasse root, then $\Fr(\omega)^2=p^2 I$ by Proposition~\ref{prop:invol}. Hence $F_{\rm cl}(w)^2=\mathcal P(w,\omega)\Fr(\omega)^2\mathcal P(\omega,w)=p^2I$, so $\gamma^2=p^2$.
\end{proof}

\subsection{The integral sign and the error at every height}
The transport step is formulated for an arbitrary affine weight whose coefficient row is an eigenrow of $F_{\rm cl}(w)$. This isolates the precise property of the CM calculation that is needed in the application: the eigenvalue is forced to be $\chi_{\rm H}\,p$, and the one-step law follows with the modulus $p^{2a+2}$.
\begin{proposition}\label{prop:eigenweight}
Let $p>7$. In any of the four signatures, let $w$ be a lift of a double Hasse root. Let $f(x)=\lambda_1x+\lambda_0$ with $\lambda_1\in\Z_p^\times$ and $\lambda_0\in\Z_p$. Suppose the row $(\lambda_0,\lambda_1,0)$ spans an eigenline of $F_{\rm cl}(w)=\Fr(w)\mathcal P(w^p,w)$. Then, for all $a,m\ge0$,
\[
   B_{a+1}(m)-\chi_{\rm H}B_a(m)\in p^{2a+2}\Z_p .
\]
\end{proposition}
\begin{proof}
\emph{Step 1: Taylor transport is the change of weight.} Keep $w$ fixed and let $t$ vary on its residue disc. Set $\widetilde f_t(x)=U_{w/t}(x)f(x)$, so that $\widetilde f_w=f$ and $\widetilde f_\omega=\widetilde f$. On $|t-w|_p\le p^{-1}$ the exponential converges in $\A$ and
$\theta_t \widetilde f_t=-x\widetilde f_t$, because $\theta_t\log(w/t)=-1$. Also $U_{w/t}(x+1)=(w/t)U_{w/t}(x)$, so
\[
 K_t(U_{w/t}P)=x^3U_{w/t}P-Nt\,\mathcal H(x)\,(w/t)U_{w/t}P(x+1)=U_{w/t}K_w P
\]
for every $P\in\A$. Writing $v(t)=\mathcal R_t(\widetilde f_t)$ and using the connection on remainders of Section~\ref{sec:frob} gives
\[
 \theta_t v(t)+v(t)A(Nt)=\mathcal R_t((\theta_t+x)\widetilde f_t)=0,\qquad
 v(w)=(\lambda_0,\lambda_1,0).
\]
The reduction identity for the analytic weight $\widetilde f_t$ follows by taking its polynomial truncations: on this closed disc $1-Nt$ is a unit and the bounded remainder maps converge uniformly. Differentiating the expansion for $U_{w/t}$ is justified on a slightly larger disc (choose $|\log(w/t)|_p<p^{-1/(p-1)}$).
The row $v(w)\mathcal P(w,t)$ satisfies this same equation and initial condition. Hence
\[
 \mathcal R_\omega(\widetilde f)=v(\omega)=(\lambda_0,\lambda_1,0)\,\mathcal P(w,\omega).
\]

\emph{Step 2: the sign.} By Step~4 of the proof of Lemma~\ref{lem:one-step-cm}, which uses only that $w$ lies in the residue disc of $\omega$, $F_{\rm cl}(w)=\mathcal P(w,\omega)\Fr(\omega)\mathcal P(\omega,w)$. If $(\lambda_0,\lambda_1,0)F_{\rm cl}(w)=\gamma(\lambda_0,\lambda_1,0)$, multiplying on the right by $\mathcal P(w,\omega)$ gives $v(\omega)\Fr(\omega)=\gamma\,v(\omega)$. Since $\Fr(\omega)^2=p^2 I$ by Proposition~\ref{prop:invol}, $\gamma^2=p^2$ and $\varepsilon=\gamma/p\in\{1,-1\}$. In lattice coordinates, \eqref{eq:J} gives
\[
 \big(v(\omega)D_{\rm lat}^{-1}\big)\Psi=\varepsilon\,v(\omega)D_{\rm lat}^{-1}.
\]
The row $v(\omega)D_{\rm lat}^{-1}$ is integral since $\widetilde f\in\B$. Its coordinate of index one is congruent to $\lambda_1$ modulo $p$: indeed $\widetilde f=f+pP$ with $P\in\A$, because $U_{w/\omega}\equiv1\pmod{p\A}$, and $\mathcal R_\omega$ fixes $f$, so $v(\omega)=(\lambda_0,\lambda_1,0)+p\mathcal R_\omega(P)$. Reducing the displayed identity modulo $p$ and transposing, the column $\bar v^{\mathsf t}$ of residues satisfies $M_\omega\bar v^{\mathsf t}=\varepsilon\bar v^{\mathsf t}$. The row of index one of $M_\omega$ is $(0,\chi_{\rm H},0)$ by Proposition~\ref{prop:matrix}. Thus $(\varepsilon-\chi_{\rm H})\lambda_1\equiv0\pmod p$. Since $\lambda_1$ is a unit and $p$ is odd, $\varepsilon=\chi_{\rm H}$. In the terms of Corollary~\ref{cor:sign-test}, the row $v(\omega)D_{\rm lat}^{-1}$ satisfies its condition~(1) with the sign $\chi_{\rm H}$, so that corollary already gives the assertion; Step~3 repeats its proof in order to exhibit the error term, which is used in Example~\ref{ex:sharp-cm} and in Section~\ref{subsec:splitstep}.

\emph{Step 3: the two summands.} By Lemma~\ref{lem:structure}(2) and~(3), $\mathcal R_\omega(E\widetilde f)=\mathcal R_\omega(\widetilde f)=v(\omega)$, and $CE\widetilde f$ and $\chi_{\rm H}E\widetilde f$ are two elements of $\U$ with the same image $\chi_{\rm H}v(\omega)$; hence $CE\widetilde f=\chi_{\rm H}E\widetilde f$. By Lemma~\ref{lem:structure}(4), $(1-E)\widetilde f\in p\V=p^2K_\omega\A$. Since $D_0$ is a unit, there is $Q\in\A$ such that $(1-E)\widetilde f=p^2K_\omega[D_0 Q]$. The conjugation of Lemma~\ref{lem:structure}(3) then gives
\[
 C^a(1-E)\widetilde f=p^{2a+2}K_\omega[D_0 Q(p^a x)]\qquad(a\ge0) .
\]
Subtract $\chi_{\rm H}C^a \widetilde f$ from $C^{a+1}\widetilde f$. The two terms involving $E\widetilde f$ cancel. The two contributions from $1-E$ are $p^{2a+4}K_\omega[D_0Q(p^{a+1}x)]$ and $-\chi_{\rm H}p^{2a+2}K_\omega[D_0Q(p^ax)]$, and both belong to $p^{2a+2}\A$, since $K_\omega$ is integral. Evaluating at $x=m$ and using Theorem~\ref{th:station} proves the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:cm-main} at inert primes]
Let $p>7$ with $p\bmod7\in\{3,5,6\}$, and $p\ne13$ when $d=4$. By the discussion preceding Corollary~\ref{cor:sun}, $\bar w_d$ is a double Hasse root and $1-Nw_d$ is a unit. By \eqref{eq:marked}, the row $(8,A_d,0)$ spans the mixed line of the two eigenlines of $\phi_\varrho^*$, so Lemma~\ref{lem:one-step-cm}, whose hypotheses were verified after its statement, gives exactly the hypothesis of Proposition~\ref{prop:eigenweight} for $f(x)=A_dx+8$. Both slopes $A_d$ are units at the indicated primes, since $65=5\cdot13$, $63=3^2\cdot7$, and $p\ne13$ in the quartic row. For $d=4$ one has $1-Nw=(65/63)^2$, so $\chi_{\rm H}=-1=\leg p7$ at inert primes. For $d=6$ one has $1-Nw=105(3/25)^2$. By quadratic reciprocity $\leg{-7}p=\leg p7=-1$ in these classes, and $105=(-15)(-7)$, whence $\chi_{\rm H}=-\leg{105}p=\leg{-15}p$. In both cases $\chi_{\rm H}=\chi_d$, and Proposition~\ref{prop:eigenweight} is \eqref{eq:step-cm}. The integrality $B_a(m)\in\Z_p$ is part of Theorem~\ref{th:station}. Reducing \eqref{eq:step-cm} at the common precision $p^2$ and iterating gives
\[
 B_a(m)\equiv \chi_d^a(w/\omega)^m(A_d m+8)\pmod{p^2}
\]
because $B_0(m)=(w/\omega)^m f(m)$. With $m=0$, $B_0(0)=8$ and $I_{a,0}=p^a B_a(0)$, which yields $I_{a,0}\equiv8\chi_d^ap^a\pmod{p^{a+2}}$ and, for $a=1$, the congruence \eqref{eq:two-cm}.
\end{proof}

\begin{proof}[Proof of \eqref{eq:two-cm} at split primes]
The remaining nonzero residue classes modulo seven are $1,2,4$. For these classes, \cite[Theorem 5.6]{SunSplit} gives the right side $8p$ of \eqref{eq:two-cm} in the quartic case and \cite[Theorem 4.10]{SunSplit} gives $8\leg{-15}p p$ in the sextic case, both modulo $p^3$. The quartic numerator in that work is $\binom{2n}n^2\binom{4n}{2n}=(4n)!/(n!)^4$; the sextic one is $\binom{2n}n\binom{3n}n\binom{6n}{3n}=(6n)!/((3n)!(n!)^3)$. The split quartic sign is $\leg p7=1$. Thus the summands and signs agree, and \eqref{eq:two-cm} holds on both original prime domains. The one-step law \eqref{eq:step-cm} at split primes is proved in Proposition~\ref{prop:splitstep}.
\end{proof}

In terms of the unnormalized blocks, the one-step law at the inert primes reads
\[
 I_{a+1,m}-\chi_d\, p\, I_{a,m}\in p^{3a+3}g_m\Z_p .
\]
Indeed the normalization in \eqref{eq:block} multiplies \eqref{eq:step-cm} by $p^{a+1}g_m\omega^m$, with $\omega$ a unit.

For the quartic evaluation at $p=13$, which lies outside the range of Proposition~\ref{prop:eigenweight} because the reduction has $z=1$, a singularity of the companion equation and a branch point of the $\tau$-cover (the elliptic curve itself has good reduction), a direct computation suffices. The inverse of $-3969$ modulo $13^3=2197$ is $1251$. The consecutive ratios of the factorial terms as in \eqref{eq:ratio}, followed by multiplication by $65n+8$, give for $n=0,\ldots,12$ the residues
\[
 8,1343,1494,1263,390,1586,910,338,338,1014,0,0,0 .
\]
Their integer sum is $8684\equiv2093\equiv-8\cdot13\pmod{2197}$, and $\leg{13}{7}=-1$. This gives \eqref{eq:two-cm} for $d=4$ and $p=13$. Theorem~\ref{th:quartic-thirteen} below determines the higher blocks at this prime.

\begin{example}[Sharpness at every height]\label{ex:sharp-cm}
At $p=17$, $d=4$ and $m=0$, the valuation of $B_{a+1}(0)+B_a(0)$ is exactly $2a+2$ at every height. To see why a finite calculation determines this assertion, let $Q\in\A$ be the series with $(1-E)\widetilde f=p^2K_\omega[D_0Q]$ of Step~3 in the proof of Proposition~\ref{prop:eigenweight}. For $a\ge1$, $Q(p^a x)\equiv Q(0)\pmod{p\A}$. Subtraction of the two contracting terms gives
\[
 \frac{B_{a+1}(m)-\chi_d B_a(m)}{p^{2a+2}}
 \equiv-\chi_d Q(0)K_\omega[D_0](m)\pmod p \qquad(a\ge1).
\]
The right side is independent of $a\ge1$. It thus suffices to calculate at $a=0$ and $a=1$.

For reproducibility, work modulo $17^7$. The integers $g_n=(4n)!/(n!)^4$ are generated from $g_0=1$ by the exact recurrence $g_{n+1}=g_n(4n+1)(4n+2)(4n+3)(4n+4)/(n+1)^4$, and $w^n$ is replaced by the $n$th power of the inverse of $-3969$ modulo $17^7$. The sums $I_{1,0}=\sum_{n<17}(65n+8)g_nw^n$ and $I_{2,0}=\sum_{n<289}(65n+8)g_nw^n$ then have least nonnegative residues $33236309$ and $231522524$ modulo $17^7$. Thus $B_1(0)=I_{1,0}/17\equiv535220$ and $B_2(0)=I_{2,0}/17^2\equiv801116\pmod{17^5}$. Since $B_0(0)=8$ and $\chi_4=-1$, the quotients $(B_1(0)+8)/17^2$ and $(B_2(0)+B_1(0))/17^4$ are both $16\bmod17$. This proves the stated exact valuation, including $a=0$.
\end{example}

\subsection{Division at a branch point of the quartic family}\label{subsec:branch}
Proposition~\ref{prop:eigenweight} requires $1-Nw$ to be a unit. At three places below the parameter lies instead in the residue disc of the singular point $z=1$: the quartic parameter $w_4$ at $p=13$ and at $p=5$, and the base $648$ at $p=7$. There the quotient of Section~\ref{sec:quot} is not available over $\Z_p$, because the leading coefficient $1-Nw$ of $K_w$ is not a unit. The replacement is to divide by the operator at $w_0=1/N$ itself, where $K_{w_0}$ loses one degree and leaves a linear remainder, and to identify the two remainder coefficients with the values of two solutions of the hypergeometric equation that are analytic at $z=1$. Proposition~\ref{prop:branch} then shows that the remainder of the transfer of a mixed CM weight vanishes for one explicit eigenvalue.

Up to and including Proposition~\ref{prop:branch} the signature is $d=4$, so that $N=256$, $g_n=(4n)!/(n!)^4$ and $\sigma=3/16$, and $p\ge5$ is a prime. For $p\in\{5,7\}$ the digit interpolants $\Phi_r$ and the operators $T_t$ are defined by the formulas of Sections~\ref{sec:digits} and~\ref{sec:finite}; Lemmas~\ref{lem:A-bounds} and~\ref{lem:A-regular} in Appendix~\ref{app:648} show that the bounds of Corollary~\ref{cor:est} and the results of Section~\ref{sec:frob} used below hold for the quartic signature at these two primes. Put
\[
\begin{gathered}
 w_0=\frac1N,\qquad \mathcal H(x)=(x+\tfrac14)(x+\tfrac12)(x+\tfrac34)=x^3+\tfrac32x^2+\tfrac{11}{16}x+\tfrac3{32},\\
 K_*P(x)=x^3P(x)-\mathcal H(x)P(x+1)\qquad(P\in\A_{\Q}),
\end{gathered}
\]
so that $K_*=K_{w_0}$ in the notation of Section~\ref{sec:quot}. Let $\A_{1/2}$ be the set of series $G=\sum_jG_jx^j\in\Q_p[[x]]$ for which $v_p(G_j)-j/2$ is bounded below; it is contained in $\A_{\Q}$ and is stable under multiplication. When evaluating at points of $\mathbb C_p$, the completed algebraic closure of $\Q_p$, we use the same notation with coefficients in $\mathbb C_p$ and the same valuation bound. The following estimates and division formulas apply over either field.

\smallskip\noindent\emph{Division by $K_*$.} The polynomial $K_*x^j=x^{j+3}-\mathcal H(x)(x+1)^j$ has integer coefficients away from the denominators $2,16,32$ of $\mathcal H$, and its terms of degree $j+3$ cancel. Its coefficient of $x^{j+2}$ is $-(j+\tfrac32)=-(2j+3)/2$, which is not zero. Hence every polynomial is uniquely a sum $K_*\mathsf q+\mathsf r_0+\mathsf r_1x$ with a polynomial $\mathsf q$ and constants $\mathsf r_0,\mathsf r_1$: existence follows by descending induction on the degree, subtracting from a polynomial of degree $m\ge2$ with leading coefficient $\mathsf a$ the multiple $-2\mathsf a(2m-1)^{-1}K_*x^{m-2}$, and uniqueness holds because $K_*\mathsf q$ has degree $\deg\mathsf q+2\ge2$ when $\mathsf q\ne0$. Write $\operatorname{quo}_*(x^m)$ and $\operatorname{rem}_*(x^m)=(\operatorname{rem}_{*,0}(x^m),\operatorname{rem}_{*,1}(x^m))$ for the quotient and the remainder row of the monomial $x^m$. The reduction of $x^m$ divides successively by a subset of the odd numbers $2m-1,2m-3,\ldots,3$, each at most once, and all other operations are integral at $p$. Therefore $p^{L_m}\operatorname{quo}_*(x^m)$ and $p^{L_m}\operatorname{rem}_*(x^m)$ have coefficients in $\Z_p$, where
\begin{equation}\label{eq:loss}
 L_m=\sum_{k=2}^{m}v_p(2k-1)=v_p\Big(\frac{(2m)!}{2^mm!}\Big)=v_p((2m)!)-v_p(m!)\le\frac{m}{p-1}+\log_p(2m)\qquad(m\ge1),
\end{equation}
and $L_0=0$. The second equality holds because the product of the odd numbers up to $2m-1$ is $(2m)!/(2^mm!)$. For the inequality write $L_m=\sum_{i\ge1}(\lfloor2m/p^i\rfloor-\lfloor m/p^i\rfloor)$ by Legendre's formula; the term of index $i$ vanishes when $p^i>2m$ and is at most $m/p^i+1$ in general, because $\lfloor2y\rfloor-\lfloor y\rfloor\le y+1$ for real $y\ge0$. For $G=\sum_mG_mx^m\in\A_{1/2}$ the numbers $v_p(G_m)-L_m$ tend to infinity, since $m/2-m/(p-1)\ge m/4$. Hence the series
\[
 \operatorname{quo}_*(G)=\sum_{m\ge0}G_m\operatorname{quo}_*(x^m)\in\A_{\Q},\qquad \operatorname{rem}_*(G)=\sum_{m\ge0}G_m\operatorname{rem}_*(x^m)\in\Q_p^2
\]
converge, and since $K_*$ is continuous for the Gauss norm,
\begin{equation}\label{eq:sing-division}
 G=K_*\operatorname{quo}_*(G)+\operatorname{rem}_{*,0}(G)+\operatorname{rem}_{*,1}(G)\,x\qquad(G\in\A_{1/2}).
\end{equation}

\smallskip\noindent\emph{The branch disc.} Use the coordinate $t=1-2\tau$ on the $\tau$-line, so that
\[
 z=4\tau(1-\tau)=1-t^2,\qquad w=\frac{1-t^2}{N},\qquad \theta=z\frac{\dd}{\dd z}=-\frac{1-t^2}{2t}\,\frac{\dd}{\dd t};
\]
the last formula is the third identity of \eqref{eq:pullback}, because $\tau(1-\tau)=(1-t^2)/4$ and $\partial_\tau=-2\,\dd/\dd t$. Let $\mathbb D$ be the open disc $|t|_p<1$, with points in the completion of an algebraic closure of $\Q_p$; \emph{analytic on $\mathbb D$} means given by a power series in $t$ that converges on $\mathbb D$. On $\mathbb D$ the numbers $\tau=(1-t)/2$ and $1-\tau=(1+t)/2$ are units, so the discriminant $\tau^2(1-\tau)$ of the quartic family is a unit and the family has good reduction. As recalled in the proof of Lemma~\ref{lem:compare}, the Gauss--Manin connection on $H^1_{\rm dR}$ then has a full basis of horizontal sections that are analytic on $\mathbb D$. The same holds for $\mathcal M=\operatorname{Sym}^2H^1_{\rm dR}$ and for its dual $\mathcal M^\vee$. Write $\langle\,\cdot\,,\cdot\,\rangle$ for the pairing between $\mathcal M$ and $\mathcal M^\vee$, and $\mathbf e_0,\mathbf e_1,\mathbf e_2$ for the cyclic basis of Lemma~\ref{lem:PF}, which is a basis of $\mathcal M$ at every point of $\mathbb D$ other than $t=0$.

\begin{lemma}[Solutions on the branch disc]\label{lem:branch-solutions}
Let $\mathrm{Sol}$ be the space of the functions $y=\langle\mathbf e_0,\mathsf h\rangle$ on $\mathbb D$, where $\mathsf h$ runs through the horizontal sections of $\mathcal M^\vee$ that are analytic on $\mathbb D$.
\begin{enumerate}
\item Every $y=\langle\mathbf e_0,\mathsf h\rangle\in\mathrm{Sol}$ is analytic on $\mathbb D$ and satisfies $\theta^ky=\langle\nabla_\theta^k\mathbf e_0,\mathsf h\rangle$ for every $k\ge0$ and $\mathfrak L(\theta)y=0$ on $\mathbb D\smallsetminus\{0\}$. The map $\mathsf h\mapsto\langle\mathbf e_0,\mathsf h\rangle$ is injective, and $\mathrm{Sol}$ has dimension three.
\item A nonzero function that is analytic on $\mathbb D$ and satisfies $\mathfrak L(\theta)y=0$ on $\mathbb D\smallsetminus\{0\}$ vanishes at $t=0$ to order at most two. Consequently $\mathrm{Sol}$ is the space of all such functions, and $y\mapsto(y(0),y'(0),y''(0))$, with derivatives in $t$, is a bijection from $\mathrm{Sol}$ onto the space of triples.
\item If $y\in\mathrm{Sol}$, then $t\mapsto y(-t)$ lies in $\mathrm{Sol}$. The subspace $\mathrm{Sol}^+$ of even functions has dimension two. Each $y\in\mathrm{Sol}^+$ is an analytic function of $z$ on the disc $|z-1|_p<1$ and satisfies $\mathfrak L(\theta)y=0$ there, and $y\mapsto(y(1),(\theta y)(1))$, with values at $z=1$, is a bijection from $\mathrm{Sol}^+$ onto the space of pairs. In particular there are unique $y_0,y_1\in\mathrm{Sol}^+$ with
\[
 \big(y_0(1),(\theta y_0)(1)\big)=(1,0),\qquad \big(y_1(1),(\theta y_1)(1)\big)=(0,1).
\]
\end{enumerate}
\end{lemma}
\begin{proof}
(1) The section $\mathbf e_0=[\eta]^2$ is defined on all of $\mathbb D$, so $y$ is analytic. Since $\mathsf h$ is horizontal, $\frac{\dd}{\dd t}\langle\mathbf m,\mathsf h\rangle=\langle\nabla_{\dd/\dd t}\mathbf m,\mathsf h\rangle$ for every section $\mathbf m$ of $\mathcal M$, hence $\theta\langle\mathbf m,\mathsf h\rangle=\langle\nabla_\theta\mathbf m,\mathsf h\rangle$ on $\mathbb D\smallsetminus\{0\}$, and induction gives the formula for $\theta^ky$. By Lemma~\ref{lem:PF}(3), $\nabla_\theta^3\mathbf e_0=A_{2,0}\mathbf e_0+A_{2,1}\mathbf e_1+A_{2,2}\mathbf e_2$, where $A_{2,j}$ are the entries of the last row of $A(z)$. Pairing with $\mathsf h$ gives $\theta^3y=A_{2,0}y+A_{2,1}\theta y+A_{2,2}\theta^2y$, which is $\mathfrak L(\theta)y=0$ after multiplication by $1-z$. If $\langle\mathbf e_0,\mathsf h\rangle=0$, then $\langle\mathbf e_k,\mathsf h\rangle=\theta^k\langle\mathbf e_0,\mathsf h\rangle=0$ for $k=0,1,2$ on $\mathbb D\smallsetminus\{0\}$; as $\mathbf e_0,\mathbf e_1,\mathbf e_2$ is a basis there, $\mathsf h=0$. The horizontal sections of $\mathcal M^\vee$ form a space of dimension three, so $\dim\mathrm{Sol}=3$.

(2) Let $y=\sum_{m\ge n}\mathsf y_mt^m$ with $\mathsf y_n\ne0$ be such a function. From $\theta t^m=-\tfrac m2t^{m-2}+\tfrac m2t^m$ one obtains, for $k=1,2,3$, that $\theta^ky$ has no terms of degree less than $n-2k$ and that its coefficient of $t^{n-2k}$ is $\mathsf y_n$ times
\[
 -\frac n2,\qquad \frac{n(n-2)}4,\qquad -\frac{n(n-2)(n-4)}8 ,
\]
respectively. In the equation $(1-z)\theta^3y=z\big(\tfrac32\theta^2y+(\tfrac12+\sigma)\theta y+\tfrac\sigma2y\big)$, with $1-z=t^2$ and $z=1-t^2$, compare the coefficients of $t^{n-4}$. On the left it is $-n(n-2)(n-4)\mathsf y_n/8$. On the right only the term $\tfrac32\theta^2y$ contributes in this degree, with coefficient $3n(n-2)\mathsf y_n/8$. Hence $n(n-2)(n-4)+3n(n-2)=n(n-1)(n-2)=0$, and $n\in\{0,1,2\}$. The map $y\mapsto(y(0),y'(0),y''(0))$ is therefore injective on the space of all analytic solutions on $\mathbb D$. That space contains $\mathrm{Sol}$, which has dimension three by (1). Hence the two spaces coincide and the map is bijective.

(3) The operator $\theta=-\frac{1-t^2}{2t}\frac{\dd}{\dd t}$ and the function $z=1-t^2$ are unchanged by $t\mapsto-t$, so $y(-t)$ is again an analytic solution on $\mathbb D$, and it lies in $\mathrm{Sol}$ by (2). An even function has $y'(0)=0$. Conversely, if $y\in\mathrm{Sol}$ and $y'(0)=0$, then $y(t)-y(-t)\in\mathrm{Sol}$ has vanishing value and vanishing first and second derivatives at $0$, so it is zero by (2). Thus $\mathrm{Sol}^+$ is the subspace $y'(0)=0$, and $y\mapsto(y(0),y''(0))$ is a bijection from $\mathrm{Sol}^+$ onto the space of pairs. An even power series in $t$ is a power series $\mathsf Y(t^2)=\mathsf Y(1-z)$ converging for $|t^2|_p<1$, so $y$ is an analytic function of $z$ on $|z-1|_p<1$. Then $\theta^ky$ is analytic in $z$ on this disc for every $k$, and the equation $\mathfrak L(\theta)y=0$, valid for $z\ne1$, holds at $z=1$ by continuity. To distinguish coordinates in the last calculation write $y(t)=y^{[z]}(1-t^2)$. Then $y^{[z]}(1)=y(0)$ and $(\theta y^{[z]})(1)=-\mathsf Y'(0)=-y''(0)/2$. Thus the two values in the $z$ coordinate determine and are determined by $y(0),y''(0)$ in the $t$ coordinate. We suppress the superscript when the coordinate is specified.
\end{proof}

For a real number $\varepsilon>0$ write $\mathbb D^{z}_\varepsilon$ for the closed disc $|z-1|_p\le p^{-\varepsilon}$, and $\|g\|_\varepsilon$ for the supremum norm of an analytic function $g=\sum_k\mathsf g_k(z-1)^k$ on $\mathbb D^{z}_\varepsilon$; thus $\|g\|_\varepsilon=\sup_k|\mathsf g_k|_pp^{-\varepsilon k}$. Since $|k\mathsf g_k|_pp^{-\varepsilon(k-1)}\le p^{\varepsilon}|\mathsf g_k|_pp^{-\varepsilon k}$ and $|z|_p=1$ on $\mathbb D^{z}_\varepsilon$,
\begin{equation}\label{eq:theta-norm}
 \|\theta g\|_\varepsilon\le p^{\varepsilon}\|g\|_\varepsilon .
\end{equation}
Let $y\in\mathrm{Sol}^+$, let $z_1$ be a point with $|z_1-1|_p<1$ and let $G=\sum_jG_jx^j\in\A_{1/2}$. Choose $0<\varepsilon<1/2$ with $z_1\in\mathbb D^{z}_\varepsilon$. By \eqref{eq:theta-norm}, $|(\theta^jy)(z_1)|_p\le p^{\varepsilon j}\|y\|_\varepsilon$, so the terms of the series
\begin{equation}\label{eq:functional}
 \mathsf Y(y,z_1;G)=\sum_{j\ge0}G_j\,(\theta^jy)(z_1)
\end{equation}
are bounded by a constant times $p^{-(1/2-\varepsilon)j}$, and the series converges. For a polynomial $G$ this is the value at $z_1$ of $G(\theta)y$. Write $\mathsf Y_i(z_1;G)=\mathsf Y(y_i,z_1;G)$ for $i=0,1$.

\begin{lemma}[The remainder as a pair of periods]\label{lem:branch-functional}
Let $y\in\mathrm{Sol}^+$ and $G\in\A_{1/2}$.
\begin{enumerate}
\item $\operatorname{rem}_{*,i}(G)=\mathsf Y_i(1;G)$ for $i=0,1$.
\item Let $\varkappa$ be a number with $|\varkappa-1|_p\le p^{-1}$ and let $|z_1-1|_p<1$. Then $U_\varkappa G\in\A_{1/2}$ and $\mathsf Y(y,z_1;U_\varkappa G)=\mathsf Y(y,\varkappa z_1;G)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) As operators on functions of $z$ one has $\theta^jz=z(\theta+1)^j$, hence
\[
 \theta^j\big(\theta^3-z\mathcal H(\theta)\big)=\theta^{j+3}-z(\theta+1)^j\mathcal H(\theta).
\]
At $z=1$ the right side is the operator $(K_*x^j)(\theta)$. Since $\theta^3-z\mathcal H(\theta)=\mathfrak L(\theta)$ annihilates $y_i$ by Lemma~\ref{lem:branch-solutions}(3), this gives $\mathsf Y_i(1;K_*x^j)=0$ for every $j\ge0$, and therefore $\mathsf Y_i(1;K_*\mathsf q)=0$ for every polynomial $\mathsf q$. For a linear polynomial, $\mathsf Y_i(1;\mathsf r_0+\mathsf r_1x)=\mathsf r_0y_i(1)+\mathsf r_1(\theta y_i)(1)=\mathsf r_i$ by the choice of $y_0,y_1$. Applying $\mathsf Y_i(1;\,\cdot\,)$ to $x^m=K_*\operatorname{quo}_*(x^m)+\operatorname{rem}_{*,0}(x^m)+\operatorname{rem}_{*,1}(x^m)x$ gives $\mathsf Y_i(1;x^m)=\operatorname{rem}_{*,i}(x^m)$. Multiplying by $G_m$ and summing over $m$ gives (1), because both $\mathsf Y_i(1;G)$ and $\operatorname{rem}_{*,i}(G)$ are defined by these termwise sums.

(2) The coefficient of $x^n$ in $U_\varkappa$ is $(\log\varkappa)^n/n!$, of valuation at least $n-v_p(n!)\ge n(p-2)/(p-1)\ge3n/4$, so $U_\varkappa\in\A_{1/2}$ and $U_\varkappa G\in\A_{1/2}$. Choose $0<\varepsilon<1/2$ with $z_1\in\mathbb D^{z}_\varepsilon$; then $\varkappa z_1\in\mathbb D^{z}_\varepsilon$, because $|\varkappa z_1-1|_p\le\max(|\varkappa-1|_p,|z_1-1|_p)$. For every function $g$ analytic on $\mathbb D^{z}_\varepsilon$,
\begin{equation}\label{eq:mult-taylor}
 \sum_{n\ge0}\frac{(\log\varkappa)^n}{n!}(\theta^ng)(z_1)=g(\varkappa z_1).
\end{equation}
Indeed, by \eqref{eq:theta-norm} the term of index $n$ is bounded by $p^{-(3/4-\varepsilon)n}\|g\|_\varepsilon$, so the left side converges and is bounded by $\|g\|_\varepsilon$, as is the right side. Both sides are linear in $g$. For $g=z^k$ one has $\theta^ng=k^nz^k$, and the left side is $\exp(k\log\varkappa)z_1^k=(\varkappa z_1)^k$. The polynomials in $z$ are dense in the analytic functions on $\mathbb D^{z}_\varepsilon$ for the norm $\|\cdot\|_\varepsilon$, which gives \eqref{eq:mult-taylor} in general. Now
\[
 \mathsf Y(y,z_1;U_\varkappa G)=\sum_{j\ge0}\sum_{n\ge0}G_j\frac{(\log\varkappa)^n}{n!}(\theta^{n+j}y)(z_1)
 =\sum_{j\ge0}G_j(\theta^jy)(\varkappa z_1)=\mathsf Y(y,\varkappa z_1;G).
\]
The first equality is the definition \eqref{eq:functional} after expanding the product $U_\varkappa G$; the terms of the double series are bounded by a constant times $p^{-(1/2-\varepsilon)j-(3/4-\varepsilon)n}$, so they tend to zero and the series may be summed in any order. The second equality is \eqref{eq:mult-taylor} for $g=\theta^jy$.
\end{proof}

\begin{lemma}[The constant of the projective comparison]\label{lem:constant}
The constant $\mathsf c$ of Lemma~\ref{lem:compare} satisfies $\mathsf c^6=p^{12}$.
\end{lemma}
\begin{proof}
Choose a root of unity $\omega_1\in\Z_p$ of order dividing $p-1$ with $N\omega_1\not\equiv1\pmod p$; this excludes at most one of the $p-1\ge4$ such roots. Then $N\omega_1$ and $1-N\omega_1$ are units and $\omega_1^p=\omega_1$. The first paragraph of the proof of Lemma~\ref{lem:geometric} uses only these three properties. For a root $\tau$ of $4\tau(1-\tau)=N\omega_1$ it gives
\[
 \Fr(\omega_1)^2=\mathsf c^2\big(\Xi_{\rm geom}(\tau^{\sharp})\Xi_{\rm geom}(\tau)\big)^{-1},
\]
where $\Xi_{\rm geom}(\tau^{\sharp})\Xi_{\rm geom}(\tau)$ is the matrix of the symmetric square of the $p^2$-power Frobenius of the residue curve on its first crystalline cohomology. If $\pi_1,\pi_2$ are the eigenvalues of that Frobenius, then $\pi_1\pi_2=p^2$, as in the second paragraph of the same proof, and the symmetric square has eigenvalues $\pi_1^2,\pi_1\pi_2,\pi_2^2$ and determinant $(\pi_1\pi_2)^3=p^6$. Taking determinants gives $(\det\Fr(\omega_1))^2=\mathsf c^6p^{-6}$. On the other hand \eqref{eq:det} at $\omega_1^p=\omega_1$ gives $(\det\Fr(\omega_1))^2=p^6$. Hence $\mathsf c^6=p^{12}$.
\end{proof}

\begin{proposition}[Vanishing of the remainder at a branch point]\label{prop:branch}
Let $t_*\in p\Z_p$ with $t_*\ne0$, and put
\[
 \tau_*=\frac{1-t_*}2,\qquad z_*=1-t_*^2,\qquad w=\frac{z_*}{N}.
\]
Assume that the fibre $\mathcal E_{\tau_*}$ of the quartic family has an endomorphism $\phi$ whose action $\phi^*$ on $H^1_{\rm dR}(\mathcal E_{\tau_*})$ has two distinct eigenvalues, and that the coefficients of $\phi$ and the two eigenvalues lie in a finite unramified extension $\mathcal K$ of $\Q_p$. Let $f(x)=\lambda_1x+\lambda_0$ with $\lambda_0,\lambda_1\in\Z_p$, and assume that the row $(\lambda_0,\lambda_1,0)$, in the cyclic basis at $\tau_*$, is nonzero and spans the mixed line of the two eigenlines of $\phi^*$. For $\gamma\in\Q_p$ put
\begin{equation}\label{eq:Ggamma}
 G_\gamma(x)=\Big(\frac{w^p}{w_0}\Big)^x\sum_{r=0}^{p-1}w^r\Phi_r(x)f(px+r)-\gamma\Big(\frac{w}{w_0}\Big)^xf(x),
\end{equation}
where $\varkappa^x$ stands for $U_\varkappa(x)$. Then $G_\gamma\in\A_{1/2}$, and there is a number $\gamma_*\in\Q_p$ with
\[
 \gamma_*^6=p^6\qquad\text{and}\qquad \operatorname{rem}_*(G_{\gamma_*})=0,\quad\text{that is,}\quad G_{\gamma_*}=K_*\operatorname{quo}_*(G_{\gamma_*}).
\]
\end{proposition}
\begin{proof}
\emph{Step 1: the remainder in terms of periods.} The numbers $w/w_0=z_*$ and $w^p/w=w^{p-1}$ are congruent to $1$ modulo $p$, the first because $t_*\in p\Z_p$ and the second by Fermat's theorem, since $w$ is a unit. Put $\mathcal T_*P=U_{w^p/w}\,T_wP$ for $P\in\A$. By Corollary~\ref{cor:est} and the first paragraph of Section~\ref{sec:finite}, $T_wP\in\A_{1/2}$, and $U_\varkappa\in\A_{1/2}$ for $\varkappa\in1+p\Z_p$ by the proof of Lemma~\ref{lem:branch-functional}(2). Hence $\mathcal T_*f$, $f$ and
\[
 G_\gamma=U_{z_*}\big(\mathcal T_*f-\gamma f\big)
\]
belong to $\A_{1/2}$. By Lemma~\ref{lem:branch-functional}, applied with $\varkappa=z_*$ and $z_1=1$,
\begin{equation}\label{eq:branch-step1}
 \operatorname{rem}_{*,i}(G_\gamma)=\mathsf Y_i(1;G_\gamma)=\mathsf Y_i(z_*;\mathcal T_*f)-\gamma\,\mathsf Y_i(z_*;f)\qquad(i=0,1).
\end{equation}

\emph{Step 2: two Frobenius lifts.} For $t\in\mathbb D$ put $t^{\natural}=t^p+t_*-t_*^p$. The map $t\mapsto t^{\natural}$ is congruent to $t\mapsto t^p$ modulo $p$, maps $\mathbb D$ into itself and fixes $t_*$. Let $\varepsilon_1>0$ be so small that the annulus $\mathbb D_{\rm out}=\{p^{-\varepsilon_1}\le|t|_p<1\}$ lies in the strict neighborhood on which Lemma~\ref{lem:compare} holds; on $\mathbb D_{\rm out}$ the Frobenius lift of Section~\ref{subsec:compare} reads $t\mapsto t^{\sharp}=1-2\tau^{\sharp}$, where $t^{\sharp}$ is $t^p$ times a square root congruent to one, and $1-(t^{\sharp})^2=Nw^p$ for $w=w(t)=(1-t^2)/N$. It maps $\mathbb D_{\rm out}$ into $\mathbb D$. The module $\mathcal M$ with its connection underlies an $F$-isocrystal (Section~\ref{subsec:compare}): each of the two lifts $t\mapsto t^{\natural}$ and $t\mapsto t^{\sharp}$ comes with a horizontal isomorphism whose fibres are invertible linear maps
\[
 \mathcal F_\natural(t):\mathcal M_{t^{\natural}}\longrightarrow\mathcal M_t\quad(t\in\mathbb D),\qquad
 \mathcal F_\sharp(t):\mathcal M_{t^{\sharp}}\longrightarrow\mathcal M_t\quad(t\in\mathbb D_{\rm out}),
\]
analytic in $t$, and the two are related by the Taylor isomorphism \cite[Remark~2.3.7]{Kedlaya}:
\begin{equation}\label{eq:change-lift}
 \mathcal F_{\natural}(t)=\mathcal F_\sharp(t)\circ\mathrm{PT}\big(t^{\natural}\to t^{\sharp}\big)\qquad(t\in\mathbb D_{\rm out}),
\end{equation}
where $\mathrm{PT}(t_1\to t_2):\mathcal M_{t_1}\to\mathcal M_{t_2}$ denotes parallel transport along the horizontal sections on $\mathbb D$. By the definition of $\Xi_{\rm geom}$ in Section~\ref{subsec:compare}, the map $\mathcal F_\sharp(t)$ sends the class at $t^{\sharp}$ with coordinate row $v$ in the cyclic basis to the class at $t$ with coordinate row $v\,\Xi_{\rm geom}(\tau)$.

For a horizontal section $\mathsf h$ of $\mathcal M^\vee$ on $\mathbb D$ define $(\mathcal F^*\mathsf h)(t)=\mathsf h(t^{\natural})\circ\mathcal F_{\natural}(t)^{-1}$, a linear form on $\mathcal M_t$. Since $\mathcal F_{\natural}$ is horizontal, $\mathcal F^*\mathsf h$ is again a horizontal section of $\mathcal M^\vee$ on $\mathbb D$. For $t\in\mathbb D_{\rm out}$, \eqref{eq:change-lift} gives
\begin{equation}\label{eq:Fstar}
 (\mathcal F^*\mathsf h)(t)=\mathsf h(t^{\natural})\circ\mathrm{PT}\big(t^{\sharp}\to t^{\natural}\big)\circ\mathcal F_\sharp(t)^{-1}=\mathsf h(t^{\sharp})\circ\mathcal F_\sharp(t)^{-1},
\end{equation}
because the value of the horizontal form $\mathsf h$ on a parallel-transported vector does not depend on the point. For $y=\langle\mathbf e_0,\mathsf h\rangle\in\mathrm{Sol}$ put $\widehat y=\langle\mathbf e_0,\mathcal F^*\mathsf h\rangle\in\mathrm{Sol}$.

\emph{Step 3: the digit transfer computes $\widehat y$ on the annulus.} Let $t\in\mathbb D_{\rm out}$, $w=w(t)$, and let $P=P_0+P_1x+P_2x^2$. By linearity it suffices in Steps~3--5 to take $P_i\in\Z_p$, since one can first take the three monomials and then extend scalars. We claim that
\begin{equation}\label{eq:star-annulus}
 \sum_{j\ge0}[x^j](T_wP)\cdot(\theta^jy)(t^{\sharp})=\mathsf c\,\big(P(\theta)\widehat y\big)(t)\qquad(y\in\mathrm{Sol}).
\end{equation}
Let $\mathbf r_j(s)=\mathcal R_s(x^j)$ be the rows of the proof of Lemma~\ref{lem:over}. They satisfy $\mathbf r_0=(1,0,0)$ and $\mathbf r_{j+1}=\theta_s\mathbf r_j+\mathbf r_jA(Ns)$, which is the recursion for the coordinate rows of $\nabla_\theta^j\mathbf e_0$ in the cyclic basis, by Lemma~\ref{lem:PF}(3). The point $t^{\sharp}$ lies above the parameter $w^p$, so $\nabla_\theta^j\mathbf e_0=\sum_i\mathbf r_j(w^p)_i\mathbf e_i$ there, and Lemma~\ref{lem:branch-solutions}(1) gives $(\theta^jy)(t^{\sharp})=\mathbf r_j(w^p)\,\mathbf h$, where $\mathbf h$ is the column with entries $\langle\mathbf e_i,\mathsf h\rangle(t^{\sharp})$, $i=0,1,2$. By the proof of Lemma~\ref{lem:over}, the series $\sum_j[x^j](T_wx^i)\,\mathbf r_j(w^p)$ converges on the strict neighborhood to row $i$ of $\Fr(w)$. Hence the left side of \eqref{eq:star-annulus} equals $(P_0,P_1,P_2)\Fr(w)\,\mathbf h$, and by Lemma~\ref{lem:compare} this is $\mathsf c\,(P_0,P_1,P_2)\,\Xi_{\rm geom}(\tau)^{-1}\mathbf h$. The row $(P_0,P_1,P_2)\,\Xi_{\rm geom}(\tau)^{-1}$ is the coordinate row at $t^{\sharp}$ of $\mathcal F_\sharp(t)^{-1}$ applied to the class $\sum_iP_i\mathbf e_i=P(\nabla_\theta)\mathbf e_0$ at $t$. Therefore the left side of \eqref{eq:star-annulus} is
\[
 \mathsf c\,\big\langle\mathcal F_\sharp(t)^{-1}\big(P(\nabla_\theta)\mathbf e_0(t)\big),\mathsf h(t^{\sharp})\big\rangle
 =\mathsf c\,\big\langle P(\nabla_\theta)\mathbf e_0,\mathcal F^*\mathsf h\big\rangle(t)=\mathsf c\,\big(P(\theta)\widehat y\big)(t),
\]
by \eqref{eq:Fstar} and Lemma~\ref{lem:branch-solutions}(1) for $\widehat y$.

\emph{Step 4: an analytic function on the whole disc.} For $t\in\mathbb D$ put
\[
 z'(t)=1-(t^{\natural})^2,\qquad \varkappa(t)=\frac{Nw(t)^p}{z'(t)},\qquad \mathcal T_tP=U_{\varkappa(t)}\,T_{w(t)}P .
\]
The denominator $z'(t)$ is a polynomial in $t$ over $\Z_p$ with constant term in $1+p\Z_p$, so it is a unit of $\Z_p[[t]]$. Modulo $p$ it is congruent to $1-t^{2p}$, and so is the numerator $N^{1-p}(1-t^2)^p$, because $N^{p-1}\equiv1$. Hence $\varkappa(t)\in1+p\Z_p[[t]]$, the series $\log\varkappa(t)=\sum_{n\ge1}(-1)^{n-1}(\varkappa(t)-1)^n/n$ converges in $p\Z_p[[t]]$, and the coefficient $(\log\varkappa(t))^n/n!$ of $x^n$ in $U_{\varkappa(t)}$ lies in $p^{\lceil3n/4\rceil}\Z_p[[t]]$. The coefficient of $x^i$ in $T_{w(t)}P=\sum_{r<p}w(t)^r\Phi_r(x)P(px+r)$ is a polynomial in $t$ with coefficients in $p^{\lceil i/2\rceil}\Z_p$, by Corollary~\ref{cor:est}. Consequently
\[
 \mathsf t_j(t)=[x^j]\,\mathcal T_tP\in p^{\lceil j/2\rceil}\Z_p[[t]],\qquad\text{so that}\qquad \sup_{\mathbb D}|\mathsf t_j|_p\le p^{-j/2}.
\]
Let $y\in\mathrm{Sol}^+$ and define
\[
 \mathfrak Y_P(t)=\mathsf Y\big(y,z'(t);\mathcal T_tP\big)=\sum_{j\ge0}\mathsf t_j(t)\,(\theta^jy)(z'(t))\qquad(t\in\mathbb D).
\]
We show that $\mathfrak Y_P$ is analytic on $\mathbb D$. Fix $\varepsilon>0$ and consider the closed disc $|t|_p\le p^{-\varepsilon}$. There $|t^{\natural}|_p\le\max(p^{-p\varepsilon},p^{-1})$, so $z'(t)$ lies in $\mathbb D^{z}_{\varepsilon'}$ with $\varepsilon'=\min(2p\varepsilon,2,\tfrac14)$. The function $\theta^jy$ is analytic in $z$ on $\mathbb D^{z}_{\varepsilon'}$ with $\|\theta^jy\|_{\varepsilon'}\le p^{j/4}\|y\|_{\varepsilon'}$, by \eqref{eq:theta-norm}. Its composite with the polynomial map $z'$ is analytic on $|t|_p\le p^{-\varepsilon}$ with the same bound. The term of index $j$ of $\mathfrak Y_P$ is therefore analytic on this closed disc with supremum at most $p^{-j/4}\|y\|_{\varepsilon'}$, the series converges uniformly there, and its sum is analytic. As $\varepsilon$ is arbitrary, $\mathfrak Y_P$ is analytic on $\mathbb D$.

For $t\in\mathbb D_{\rm out}$ apply Lemma~\ref{lem:branch-functional}(2) with $z_1=z'(t)$ and $\varkappa=\varkappa(t)$, for which $\varkappa z_1=Nw^p=1-(t^{\sharp})^2$. Since $y$ is a function of $z$, the value of $\theta^jy$ at $z=Nw^p$ is its value at the point $t^{\sharp}$, and
\begin{equation}\label{eq:star-digit}
 \mathfrak Y_P(t)=\mathsf Y\big(y,Nw^p;T_wP\big)=\sum_{j\ge0}[x^j](T_wP)\cdot(\theta^jy)(t^{\sharp})\qquad(t\in\mathbb D_{\rm out}).
\end{equation}

\emph{Step 5: continuation to the fixed point.} Let $y=\langle\mathbf e_0,\mathsf h\rangle\in\mathrm{Sol}^+$ and let $P$ have degree at most two. By \eqref{eq:star-digit} and \eqref{eq:star-annulus},
\[
 \mathfrak Y_P(t)=\mathsf c\,\big(P(\theta)\widehat y\big)(t)\qquad(t\in\mathbb D_{\rm out}).
\]
The left side is analytic on $\mathbb D$. On the right, $\widehat y$ is analytic on $\mathbb D$ and $\theta=-\frac{1-t^2}{2t}\frac{\dd}{\dd t}$, so $t^4P(\theta)\widehat y$ is analytic on $\mathbb D$. Thus $\mathsf d(t)=t^4\big(\mathfrak Y_P(t)-\mathsf c\,P(\theta)\widehat y(t)\big)$ is a power series converging on $\mathbb D$ that vanishes at every point of $\mathbb D_{\rm out}$. Choose $t_1\in\mathbb D_{\rm out}$. The Taylor expansion of $\mathsf d$ at $t_1$ converges for $|t-t_1|_p<1$ and vanishes for $|t-t_1|_p<|t_1|_p$, since such points lie in $\mathbb D_{\rm out}$. A power series that vanishes on a disc is zero, by the argument of Lemma~\ref{lem:identity}; hence $\mathsf d=0$. As $t_*\ne0$, this gives at $t=t_*$, where $t_*^{\natural}=t_*$, $z'(t_*)=z_*$ and $\mathcal T_{t_*}=\mathcal T_*$,
\begin{equation}\label{eq:star-fixed}
 \mathsf Y(y,z_*;\mathcal T_*P)=\mathsf c\,\big(P(\theta)\widehat y\big)(t_*)
 =\mathsf c\,\big\langle\mathcal F_{\natural}(t_*)^{-1}\big(P(\nabla_\theta)\mathbf e_0(t_*)\big),\mathsf h(t_*)\big\rangle .
\end{equation}

\emph{Step 6: the mixed line at the fixed point.} The lift $t\mapsto t^{\natural}$ fixes the point $t_*\in\Q_p$, whose residue lies in $\F_p$. By the fibre comparison recalled in Section~\ref{subsec:compare}, $\mathcal F_{\natural}(t_*)$ is the symmetric square of the Frobenius map $\Xi$ of the first crystalline cohomology of the reduction of $\mathcal E_{\tau_*}$, identified with $H^1_{\rm dR}(\mathcal E_{\tau_*})$. Steps~1 and~2 of the proof of Lemma~\ref{lem:one-step-cm} apply to $\mathcal E_{\tau_*}$, whose model is smooth because $\tau_*$ and $1-\tau_*$ are units; here $\tau_*^{\flat}=\tau_*$. They show that, after extension of scalars to $\mathcal K$, the map $\Xi$ sends the unordered pair of eigenlines of $\phi^*$ to itself. Let $\eta_1,\eta_2$ span the two eigenlines. Either $\Xi\eta_1=\mathsf c_1\eta_1$ and $\Xi\eta_2=\mathsf c_2\eta_2$, or $\Xi\eta_1=\mathsf c_1\eta_2$ and $\Xi\eta_2=\mathsf c_2\eta_1$; in both cases the symmetric square of $\Xi$ multiplies $\eta_1\eta_2$ by $\mathsf c_1\mathsf c_2$, and $\det\Xi$ equals $\mathsf c_1\mathsf c_2$ in the first case and $-\mathsf c_1\mathsf c_2$ in the second. The two eigenvalues of the Frobenius of an elliptic curve over $\F_p$ on its first cohomology have product $p$ \cite[Ch.~V, Theorem~2.3.1]{Silverman}, so $\det\Xi=p$ and $\mathsf c_1\mathsf c_2\in\{p,-p\}$.

Let $\mathbf m=\lambda_0\mathbf e_0+\lambda_1\mathbf e_1=f(\nabla_\theta)\mathbf e_0$ at $t_*$. By hypothesis $\mathbf m$ spans the mixed line, so $\mathcal F_{\natural}(t_*)\mathbf m=\mathsf c_1\mathsf c_2\,\mathbf m$. Apply \eqref{eq:star-fixed} to $y=y_i$ and to $P=1$ and $P=x$, and combine with the coefficients $\lambda_0,\lambda_1$:
\[
 \mathsf Y_i(z_*;\mathcal T_*f)=\frac{\mathsf c}{\mathsf c_1\mathsf c_2}\,\langle\mathbf m,\mathsf h_i(t_*)\rangle=\frac{\mathsf c}{\mathsf c_1\mathsf c_2}\,\big(f(\theta)y_i\big)(z_*)=\gamma_*\,\mathsf Y_i(z_*;f),\qquad\gamma_*=\frac{\mathsf c}{\mathsf c_1\mathsf c_2},
\]
where $y_i=\langle\mathbf e_0,\mathsf h_i\rangle$. By \eqref{eq:branch-step1}, $\operatorname{rem}_*(G_{\gamma_*})=0$, and \eqref{eq:sing-division} gives $G_{\gamma_*}=K_*\operatorname{quo}_*(G_{\gamma_*})$. The number $\gamma_*$ lies in $\Q_p$ because $\mathsf c\in\Q_p^\times$, and $\gamma_*^6=\mathsf c^6/(\mathsf c_1\mathsf c_2)^6=p^{12}/p^6=p^6$ by Lemma~\ref{lem:constant}.
\end{proof}
In each rational application below a finite computation determines $\gamma_*$ among at most six candidates. Indeed, if two sixth roots of unity $u,v\in\Z_p$ have the same reduction, then
\[
 0=u^6-v^6=(u-v)\sum_{j=0}^5u^{5-j}v^j,\qquad
 \sum_{j=0}^5u^{5-j}v^j\equiv6v^5\not\equiv0\pmod p
\]
since $p\ge5$. Thus $u=v$ and a congruence for $\gamma_*/p$ modulo $p$ suffices.

\paragraph{Quadratic lifts in signatures two and four.}\label{ext:quadratic-branch}
We give the variant needed for the small primes in Section~12 of the companion manuscript \cite{BlocksCM}. Here $p\in\{5,7\}$ and $d\in\{2,4\}$. For $d=2$ take
\[
 N=64,\qquad g_n=\binom{2n}{n}^3,\qquad
 \sigma=\tfrac14,\qquad \mathcal H(x)=(x+\tfrac12)^3.
\]
For $d=4$ keep the data at the start of this subsection. All objects below, including the comparison scalar $\mathsf c$ of Lemma~\ref{lem:compare}, are taken in the chosen signature. In either case put $w_0=1/N$ and $K_*=K_{w_0}$. Let $\mathcal K=\Q_p(\sqrt{-7})$ and let $\mathfrak m$ and $k$ be the maximal ideal and residue field of its ring of integers $\mathcal O$. At $5$ the element $-7$ reduces to the nonsquare $3$, so $\mathcal K$ is unramified quadratic and we take $\flat$ to be its Frobenius automorphism. At $7$ the polynomial $X^2+7$ is Eisenstein, $k=\F_7$ and we take $\flat$ to be the identity. In both cases $\flat$ induces the $p$-power map on $k$. Take
\[
 0\ne t_*\in\mathfrak m,\qquad z_*=1-t_*^2\in 1+p\Z_p,\qquad
 w=z_*/N,\qquad \tau_*=(1-t_*)/2.
\]
Thus $t_*^\flat=\pm t_*$. Assume that $\mathcal E_{\tau_*}$ has an endomorphism over $\mathcal K$ with two distinct eigenvalues on first de Rham cohomology, and that $f(x)=\lambda_0+\lambda_1x$, with $\lambda_0\in\Z_p^\times$, $\lambda_1\in\Z_p$, gives a row $(\lambda_0,\lambda_1,0)$ spanning its mixed line.

Use the lift $t^\natural=t^p$ and define the map between the two fibres by
\[
 \mathcal F_*=\mathcal F_\natural(t_*)\circ
       \mathrm{PT}(t_*^\flat\to t_*^p):\mathcal M_{t_*^\flat}\longrightarrow\mathcal M_{t_*}.
\]
Then $\mathcal F_*$ maps the conjugate mixed line onto the mixed line. In the two cyclic frames the row of $f$ is taken by $\mathsf c\,\mathcal F_*^{-1}$ to $\gamma_*$ times the same row, where
\[
 \gamma_*\in\Q_p,\qquad \gamma_*^{12}=p^{12},\qquad
 \operatorname{rem}_*(G_{\gamma_*})=0
\]
with $G_\gamma$ as in \eqref{eq:Ggamma}. In particular, the parameter $t_*=-3\sqrt{-7}$ at $7$ has $z_*=64$ and $v_7(t_*)=1/2$. It is eligible for this assertion even though it is outside $7\Z_7$.

\begin{proof}
\emph{Continuation on the disc.}
Lemmas~\ref{lem:A-bounds} and~\ref{lem:A-regular} supply the two signatures at these primes. For signature two the coefficient of $x^2$ in $\mathcal H$ is still $3/2$, so the leading divisor of degree $m$ is still $-(2m-1)/2$ and the loss is \eqref{eq:loss}. The Legendre discriminant $16\tau^2(1-\tau)^2$ is a unit throughout $\mathbb D$. The computation of the coefficient of $t^{n-4}$ in Lemma~\ref{lem:branch-solutions} depends only on the coefficient $3/2$, giving $n(n-1)(n-2)=0$ in this case too. The even solutions therefore have the same normalization, and \eqref{eq:theta-norm} and the proof of Lemma~\ref{lem:branch-functional} apply with this $\mathcal H$.

More generally, in either signature take a lift $b(t)\in\Z_p[[t]]$ congruent to $t^p$ modulo $p$. It carries $\mathbb D$ into itself. In horizontal bases on $\mathbb D$, transport from $b(t)$ to $t^p$ identifies the two source fibres, so the matrix of $\mathcal F_\natural(t)\circ\mathrm{PT}(b(t)\to t^p)$ is constant in these bases. This construction also applies to a lift defined only on an outer annulus and taking its values in $\mathbb D$. On a common annulus the resulting maps agree after transport by \eqref{eq:change-lift}. In the cyclic frames one changes bases by the pairings of the three sections $\nabla_\theta^i\mathbf e_0$, $0\le i\le2$, with a horizontal dual basis. These pairings are meromorphic on $\mathbb D$ because $\theta=-(1-t^2)(2t)^{-1}\dd/\dd t$. Their determinant is nonzero away from $t=0$ by cyclicity. Thus for a lift defined on the whole disc the matrix and its inverse are meromorphic there, with possible poles only at $t=0$ and $b(t)=0$. Equality of such matrices on an outer annulus implies equality wherever both sides are defined, by clearing the denominators of the change of basis and using the power-series argument of Step~5 above.

For $b(t)=t^p$ the quantities in Step~4 are
\[
 z'(t)=1-t^{2p},\qquad
 \varkappa(t)=N^{1-p}(1-t^2)^p/(1-t^{2p})\in1+p\Z_p[[t]].
\]
The coefficient bound for $\mathsf t_j$ of that step is unchanged. On $|t|_p\le p^{-\varepsilon}$ one now has $|z'(t)-1|_p\le p^{-2p\varepsilon}$, so taking $\varepsilon'=\min(2p\varepsilon,1/4)$ bounds term $j$ by $p^{-j/4}\|y\|_{\varepsilon'}$. Consequently \eqref{eq:star-annulus} and \eqref{eq:star-digit} give the identity of Step~5 for every $t\ne0$ in $\mathbb D$. At $t_*$, both $\varkappa(t_*)z'(t_*)$ and $(w^p/w)z_*$ equal $Nw^p$. Applying Lemma~\ref{lem:branch-functional}(2) to each product and transporting the horizontal form $\mathsf h$ gives, for $y=\langle\mathbf e_0,\mathsf h\rangle\in\mathrm{Sol}^+$ and $\deg P\le2$,
\[
\begin{aligned}
 \mathsf Y(y,z_*;U_{w^p/w}T_wP)
 &=\mathsf Y(y,z'(t_*);U_{\varkappa(t_*)}T_wP)\\
 &=\mathsf c\,\langle\mathcal F_\natural(t_*)^{-1}
           (P(\nabla_\theta)\mathbf e_0(t_*)),\mathsf h(t_*^p)\rangle\\
 &=\mathsf c\,\langle\mathcal F_*^{-1}
           (P(\nabla_\theta)\mathbf e_0(t_*)),\mathsf h(t_*^\flat)\rangle .
\end{aligned}
\]

\emph{Comparison over the quadratic ring.}
For clarity, at $7$ one needs a comparison over a ramified lift. In both cases the maps $x\mapsto x^j/j!$ for $j\ge1$ give divided powers on $\mathfrak m$: for $x\in\mathfrak m$,
\[
 v_p(x^j/j!)\ge j/2-(j-1)/(p-1)>0 ,
\]
and this tends to infinity. They extend the canonical divided powers on $p$ and descend modulo $p^n$ for $n\ge1$, since $v_p((p^nu)^j/j!)\ge nj-(j-1)/(p-1)\ge n$ for $u\in\mathcal O$. The binomial formula for divided powers then gives independence of the representative. Thus the map from the length-$n$ Witt vectors of $k$ to $\mathcal O/p^n$ respects the divided powers of the two ideals of reduction to $k$.

Apply the crystalline comparison for a smooth lift and crystalline base change to this map \cite[Theorems~7.1 and~7.8, Corollaries~7.4 and~7.11, and Remark~7.5]{BerthelotOgus}. The de Rham groups of a smooth proper elliptic curve are free and commute with base change, so taking first cohomology introduces no torsion terms. Passing to the inverse limit and inverting $p$ identifies the first crystalline cohomology of the special fibre, extended to $\mathcal K$, with the first de Rham cohomology of the lift. The crystal identifies two lifts of the same point by the Taylor map of the Gauss--Manin connection: the term of order $j$ uses the divided power $(t_2-t_1)^j/j!$ and the $j$th covariant derivative in the integral smooth coordinate. The displayed estimate gives convergence for $t_1,t_2\in\mathfrak m$. This is precisely $\mathrm{PT}$, since pairing the Taylor map with a horizontal form preserves its value. In particular the source lift $t_*^p$ can be replaced by $t_*^\flat$ as in the definition of $\mathcal F_*$.

The endomorphism extends over $\mathcal O$ by the N\'eron mapping property as in Step~1 of Lemma~\ref{lem:one-step-cm}. Denote it by $\phi$, and write $\Xi_*$ for the first-cohomology map underlying $\mathcal F_*$. Functoriality and
$\mathrm{Frob}_p\circ\bar\phi=\overline{\phi^\flat}\circ\mathrm{Frob}_p$
give $\phi^*\Xi_*=\Xi_*(\phi^\flat)^*$. Thus $\Xi_*$ carries the conjugate pair of eigenlines to the original pair and $\mathcal F_*=\operatorname{Sym}^2\Xi_*$ carries their products to one another. In the conjugate cyclic frame the mixed row has the same rational coefficients. This defines the multiplier $\gamma_*\in\mathcal K$ of $\mathsf c\,\mathcal F_*^{-1}$. For $P=f$, evenness gives $(f(\theta)y_i)(t_*^\flat)=(f(\theta)y_i^{[z]})(z_*)$, with the right side evaluated in the $z$ coordinate. The preceding pairing and \eqref{eq:branch-step1} therefore give $\operatorname{rem}_*(G_{\gamma_*})=0$.

\emph{Descent of the multiplier.}
Both $U_{z_*}f$ and $U_{w^p/w_0}T_w f$ have rational $p$-adic coefficients. The first component of the remainder of $U_{z_*}f$ is a unit. Indeed its constant coefficient is $\lambda_0$, its linear term contributes zero to this component, and at degree $m\ge2$ the valuation after division is at least
\[
 m-1-v_p((m-1)!)-L_m=m-1-v_p((2m)!)+v_p(m).
\]
This is positive at $m=2$ since $p\ge5$, and positive for $m>2$ since $v_p((2m)!)\le 2m/(p-1)\le m/2$. The first remainder equation therefore expresses $\gamma_*$ as a quotient of two elements of $\Q_p$ with nonzero denominator. Finally $\flat^2$ is the identity and the two successive geometric maps on first cohomology compose to the $p^2$-power Frobenius, of determinant $p^2$. In an eigenbasis the composite is diagonal or antidiagonal, so on the mixed product its symmetric square acts by $\pm p^2$. The two scalar multipliers of the scaled inverse have product $\gamma_*\gamma_*^\flat=\gamma_*^2=\mathsf c^2/(\pm p^2)$. Taking sixth powers and using $\mathsf c^6=p^{12}$ gives $\gamma_*^{12}=p^{12}$.
\end{proof}

\subsection{The ramified quartic parameter at thirteen}
\label{subsec:quartic-thirteen}
At $p=13$ one has $1-Nw_4=(65/63)^2\equiv0\pmod{13}$, so the quartic parameter lies in the residue disc of the singular point $z=1$. Proposition~\ref{prop:branch} applies with $t_*=-65/63$, and a finite computation identifies its eigenvalue and the quotient modulo $13^4$. Theorem~\ref{th:quartic-thirteen} extends the one-step law \eqref{eq:step-cm} to this prime, which is excluded from \cite[Conjecture~2.23]{Sun}, and Corollary~\ref{cor:thirteen-excess} identifies the offsets with excess precision.

Here $p=13$, $N=256$, $w=w_4=-1/3969$, $w_0=1/N$ and
$f(x)=65x+8$. Put $g_n=(4n)!/(n!)^4$ and
$W(n)=\sum_{0\le k<n}g_kw^kf(k)$, with $W(0)=0$.
Let $\omega$ be the Teichm\"uller representative of $w\bmod p$.
The blocks $I_{a,m}=W((m+1)p^a)-W(mp^a)$ and
$B_a(m)=I_{a,m}/(p^a g_m\omega^m)$ are those of \eqref{eq:block}. The polynomial $\mathcal H$, the operator $K_*$, the maps $\operatorname{quo}_*$ and $\operatorname{rem}_*$, the loss $L_m$ and the series $G_\gamma$ are those of Section~\ref{subsec:branch}.

\begin{theorem}\label{th:quartic-thirteen}
For every positive integer $n$ the normalized prefix difference satisfies
\[
 \frac{W(pn)+pW(n)}{p^3n^3g_nw_0^n}\equiv-3\pmod p.
\]
For every $a,m\ge0$, $B_a(m)$ is integral and
\[
 \frac{B_{a+1}(m)+B_a(m)}{p^{2a+2}}
     \equiv 2(m-5)(m-7)\pmod p.
\]
In particular the quartic one-step law extends to $13$ for every height
and offset, with exactly the stated exponent whenever
$m\not\equiv5,7\pmod {13}$.
\end{theorem}

\begin{proof}
\emph{The hypotheses of Proposition~\ref{prop:branch}.} Take $t_*=-65/63$, which has valuation one. Then $z_*=1-t_*^2=-256/3969=Nw$ and $\tau_*=(1-t_*)/2=64/63$, the point of Section~\ref{subsec:cm-lines}. The fibre $\mathcal E_{\tau_*}$ has the endomorphism $\phi_\varrho$ of that section, with the distinct eigenvalues $\varrho$ and $1-\varrho$ on $H^1_{\rm dR}$; it is defined over $\Q_{13}(\sqrt{-7})$, which is unramified. By \eqref{eq:marked} the row $(8,65,0)$ spans the mixed line. Proposition~\ref{prop:branch} therefore gives a number $\gamma_*\in\Q_{13}$ with
\[
 \gamma_*^6=13^6\qquad\text{and}\qquad\operatorname{rem}_*(G_{\gamma_*})=0 .
\]

\emph{Coefficient bounds.} By Corollary~\ref{cor:est} and the first paragraph of Section~\ref{sec:finite}, $v_p([x^j]T_wf)\ge j/2$. For $\varkappa\in1+p\Z_p$ the coefficient of $x^n$ in $\varkappa^x$ has valuation at least $n-v_p(n!)\ge11n/12$. Hence the first term of \eqref{eq:Ggamma} has its coefficient of $x^j$ of valuation at least $j/2$. Put
\[
 g_*(x)=\Big(\frac w{w_0}\Big)^xf(x)=z_*^x\,(65x+8),
\]
so that $G_\gamma=G_{-p}-(\gamma+p)\,g_*$. Since $v_p(z_*-1)=2$, also $v_p(\log z_*)=2$, and for $m\ge1$ the coefficient
\[
 [x^m]g_*=8\,\frac{(\log z_*)^m}{m!}+65\,\frac{(\log z_*)^{m-1}}{(m-1)!}
\]
has valuation at least $\min\big(2m-v_p(m!),\,1+2(m-1)-v_p((m-1)!)\big)\ge2m-1-v_p(m!)\ge m/2$. Consequently $v_p([x^j]G_\gamma)\ge j/2$ for every $\gamma\in p\Z_p$.

\emph{The loss of precision.} Here $v_p((2m)!)\le2m/(p-1)=m/6$, so \eqref{eq:loss} gives $L_m\le m/6$. If $v_p(G_m)\ge m/2$, the term of degree $m$ of $G$ contributes to $\operatorname{quo}_*(G)$ and to $\operatorname{rem}_*(G)$ with valuation at least $m/2-m/6=m/3$.

\emph{A finite computation.}
The terms of $G_{-p}$ of degree $m\ge12$ contribute valuation at least $4$ to the quotient and to the remainder. Their coefficients have valuation at least $6$, so modulo $p^5$ the series $G_{-p}$ is a polynomial of degree at most $11$, and for $m\le11$ the division loses at most $L_{11}=v_p(22!)-v_p(11!)=1$ digit. Thus the residues of $\operatorname{quo}_*(G_{-p})$ and $\operatorname{rem}_*(G_{-p})$ modulo $p^4$ are determined by the residues modulo $p^5$ of the coefficients of $G_{-p}$ in degrees $0,\ldots,11$.
Evaluate $G_{-p}$ at the nodes $j=0,\ldots,11$ by
$\Phi_r(j)=g_{pj+r}/g_j$. The residues modulo $13^5$, in order, are
\[
\begin{gathered}
125229,19773,351520,63713,327353,85683,\\
138411,171366,241670,35152,351520,134017.
\end{gathered}
\]
Newton interpolation with the coefficients
$\Delta^jG_{-p}(0)/j!$, in which each $j!$ with $j\le11$ is a unit, gives the nonzero
monomial coefficients $125229,4394,4394,257049$ in degrees
$0,1,2,3$ modulo $13^5$; the cubic with these coefficients takes the twelve listed values at the nodes. Here $125229=57\cdot13^3$, $4394=2\cdot13^3$ and $257049=9\cdot13^4$.
Descending division by $K_*$, with $\mathcal H(x)=x^3+\tfrac32x^2+\tfrac{11}{16}x+\tfrac3{32}$, yields
\[
 \operatorname{rem}_*(G_{-p})\equiv(0,0),\qquad \operatorname{quo}_*(G_{-p})\equiv6591=3p^3
                            \pmod {p^4}
\]
coefficientwise. Indeed $K_*1=x^3-\mathcal H(x)=-\tfrac32x^2-\tfrac{11}{16}x-\tfrac3{32}$, and modulo $13$ one has $\tfrac9{32}\equiv8$, $\tfrac{33}{16}\equiv11$ and $\tfrac92\equiv11$, so the four coefficients $57+\tfrac9{32}$, $2+\tfrac{33}{16}$, $2+\tfrac92$ and $9\cdot13$ of $p^{-3}\big(G_{-p}-K_*(3p^3)\big)$ in degrees $0,1,2,3$ are divisible by $13$. Thus $G_{-p}-K_*(3p^3)$ has its coefficients of degree at most three in $p^4\Z_p$, where the division loses no digit because $L_3=0$, and its coefficients of degree $4,\ldots,11$ in $p^5\Z_p$, where it loses at most one.

\emph{The eigenvalue.} The remainder row of $g_*$ is congruent to $(8,0)$ modulo $p$. Indeed $\operatorname{rem}_*(1)=(1,0)$ and $\operatorname{rem}_*(x)=(0,1)$, the constant term of $g_*$ is $8$, its linear coefficient $8\log z_*+65$ is divisible by $p$, and for $m\ge2$ its coefficient of $x^m$ has valuation at least $2m-1-v_p(m!)$, which exceeds $L_m=v_p((2m)!)-v_p(m!)$ because $v_p((2m)!)\le m/6<2m-1$.
Applying $\operatorname{rem}_*$ to $G_{\gamma_*}=G_{-p}-(\gamma_*+p)g_*$ gives
\[
 0=\operatorname{rem}_*(G_{-p})-(\gamma_*+p)\operatorname{rem}_*(g_*).
\]
The first coordinate of $\operatorname{rem}_*(g_*)$ is a unit and $\operatorname{rem}_*(G_{-p})\equiv0\pmod{p^4}$, so $\gamma_*\equiv-p\pmod{p^4}$. Write $\gamma_*=\zeta p$ with $\zeta^6=1$. Then $\zeta\equiv-1\pmod{p^3}$. The sixth roots of unity in $\Z_p$ are pairwise incongruent modulo $p$, because $X^6-1$ has no repeated root modulo a prime $p>3$. Hence $\zeta=-1$ and $\gamma_*=-p$. Thus $\operatorname{rem}_*(G_{-p})=0$ exactly, $G_{-p}=K_*\operatorname{quo}_*(G_{-p})$, and
\[
 \mathcal J_{13}(x)=p^{-3}\operatorname{quo}_*(G_{-p})(x)
\]
is an element of $\A$ with $\mathcal J_{13}\equiv3\pmod p$ coefficientwise.

\emph{Endpoints and normalized blocks.}
Multiply the exact identity $G_{-p}=p^3K_*\mathcal J_{13}$ at $x=j$ by $g_jw_0^j$ and sum over
$0\le j<n$. By \eqref{eq:Ggamma} and $\Phi_r(j)=g_{pj+r}/g_j$,
\[
 g_jw_0^jG_{-p}(j)=\sum_{r<p}g_{pj+r}w^{pj+r}f(pj+r)+p\,g_jw^jf(j),
\]
so the left sides add up to $W(pn)+pW(n)$. On the right, \eqref{eq:ratio} gives
$(j+1)^3g_{j+1}w_0=g_j\mathcal H(j)$, hence $g_jw_0^jK_*\mathcal J_{13}(j)=j^3g_jw_0^j\mathcal J_{13}(j)-(j+1)^3g_{j+1}w_0^{j+1}\mathcal J_{13}(j+1)$, and the sum telescopes. Consequently
\[
               W(pn)+pW(n)=-p^3 n^3g_nw_0^n \mathcal J_{13}(n).
\]
In particular its valuation is exactly $3+3v_p(n)+v_p(g_n)$
for every $n\ge1$.

Since $Nw\equiv1\pmod p$, the numbers $w_0$, $w$ and $\omega$ have the same residue, so $w_0^{p^a}/\omega=(w_0/\omega)^{p^a}$ lies in $1+p^{a+1}\Z_p$. For $a\ge0$ define units of $\A$ by
\[
 \mathcal U_{13,a}(x)=(w_0^{p^a}/\omega)^x\prod_{j=0}^{a-1}\Phi_0(p^j x).
\]
For an integer $m\ge0$ the product equals $g_{p^am}/g_m$, and $\mathcal U_{13,a}\equiv1\pmod{p\A}$
because $\Phi_0\in1+p^3x\A$ (Lemma~\ref{lem:analytic}) and $U_\varkappa\in1+p\A$ for $\varkappa\in1+p\Z_p$. Set
\[
 \mathcal D_{13,a}(x)=x^3\mathcal U_{13,a}(x)\mathcal J_{13}(p^ax)
             -N\omega \mathcal H(x)\mathcal U_{13,a}(x+1)\mathcal J_{13}(p^a(x+1)).
\]
Subtract the prefix identity at $n=mp^a$ from that at $n=(m+1)p^a$ and divide by $p^{a+1}g_m\omega^m$.
In the term with $n=mp^a$ use $g_{mp^a}/g_m=\prod_{j<a}\Phi_0(p^jm)$ and $w_0^{mp^a}/\omega^m=(w_0^{p^a}/\omega)^m$. In the term with $n=(m+1)p^a$ use in addition
$(m+1)^3g_{m+1}=Ng_m\mathcal H(m)$ and $w_0^{(m+1)p^a}/\omega^m=\omega\,(w_0^{p^a}/\omega)^{m+1}$. This gives
$B_{a+1}(m)+B_a(m)=p^{2a+2}\mathcal D_{13,a}(m)$.
The series $\mathcal D_{13,a}$ belongs to $\A$. Since $B_0(m)=(w/\omega)^mf(m)$ is integral, induction on $a$ gives
integrality at every height. Finally $N\omega\equiv1\pmod p$ and $\mathcal J_{13}\equiv3$, $\mathcal U_{13,a}\equiv1\pmod p$,
hence $\mathcal D_{13,a}\equiv3(x^3-\mathcal H(x))\equiv2x^2+2x+5=2(x-5)(x-7)\pmod {13}$
coefficientwise. The first assertion of the theorem is the prefix identity divided by $p^3n^3g_nw_0^n$.
\end{proof}

\begin{corollary}[All excess valuations at thirteen]\label{cor:thirteen-excess}
For every $a\ge0$ there are unique $13$-adic integers
$\mathsf z_a\equiv5$ and $\mathsf z_a'\equiv7\pmod {13}$ satisfying
$\mathcal D_{13,a}(\mathsf z_a)=\mathcal D_{13,a}(\mathsf z_a')=0$. For every $m\ge0$,
\[
 v_{13}(B_{a+1}(m)+B_a(m))
 =2a+2+v_{13}(m-\mathsf z_a)+v_{13}(m-\mathsf z_a').
\]
At height zero their residues modulo $169$ are respectively $57,72$;
at every positive height they are $44,59$.
\end{corollary}
\begin{proof}
\emph{A form of Hensel's lemma.} Let $J\in\A$ and $c\in\Z_p$. Since $x^j-c^j=(x-c)\sum_{k=0}^{j-1}x^{j-1-k}c^k$, one has $J(x)=J(c)+(x-c)J_c(x)$ with $J_c\in\A$, and $J_c(c)=J'(c)$. Suppose that the reduction $\bar J\in\F_p[x]$ has a simple root $\bar c_0\in\F_p$. Then $J$ has a unique zero $\mathsf z\in\Z_p$ with residue $\bar c_0$, and $J=(x-\mathsf z)J_{\mathsf z}$. For the existence start from a lift $c_0$ of $\bar c_0$ and put $c_{n+1}=c_n-J(c_n)/J_{c_n}(c_n)$; the value $J_{c_n}(c_n)$ is a unit because its residue is $\bar J'(\bar c_0)\ne0$. Then
\[
 J(c_{n+1})=J(c_n)+(c_{n+1}-c_n)J_{c_n}(c_{n+1})=(c_{n+1}-c_n)\big(J_{c_n}(c_{n+1})-J_{c_n}(c_n)\big)
\]
is divisible by $(c_{n+1}-c_n)^2$, so $v_p(J(c_n))$ at least doubles at each step and $c_n$ converges to a zero. If $\mathsf z,\mathsf z'$ are two zeros with the same residue, then $0=J(\mathsf z')=(\mathsf z'-\mathsf z)J_{\mathsf z}(\mathsf z')$ and $J_{\mathsf z}(\mathsf z')$ is a unit, so $\mathsf z'=\mathsf z$.

\emph{The two zeros.} By Theorem~\ref{th:quartic-thirteen} the reduction of $\mathcal D_{13,a}$ is $2(x-5)(x-7)$, with the two simple roots $5$ and $7$. Hence there are unique zeros $\mathsf z_a\equiv5$ and $\mathsf z_a'\equiv7$, and $\mathcal D_{13,a}=(x-\mathsf z_a)J_1$ with $J_1\in\A$ reducing to $2(x-7)$. As $\mathsf z_a'-\mathsf z_a$ is a unit, $J_1(\mathsf z_a')=0$, and $J_1=(x-\mathsf z_a')J_2$ with $J_2\in\A$ reducing to the constant $2$. Thus $J_2(m)$ is a unit for every $m\in\Z_p$ and
\[
 \mathcal D_{13,a}(m)=(m-\mathsf z_a)(m-\mathsf z_a')J_2(m),
\]
which proves the valuation identity, with the convention $v_p(0)=+\infty$.

\emph{The residues modulo $169$.} The Teichm\"uller representative of $w\equiv3\pmod{13}$ is $\omega\equiv146\pmod{169}$.
Let $a\ge1$. Then $\mathcal U_{13,a}\equiv1\pmod{169}$, since
$w_0^{p^a}/\omega\in1+p^{a+1}\Z_p$ and
$\Phi_0\equiv1\pmod{p^3}$. Moreover
$\mathcal J_{13}(p^ax)\equiv \mathcal J_{13}(0)\pmod{169}$, since the coefficients of $\mathcal J_{13}$ in positive degree are divisible by $p$.
Therefore $\mathcal D_{13,a}\equiv\mathcal J_{13}(0)\big(x^3-256\cdot146\,\mathcal H(x)\big)\pmod{169}$, and the two zeros are the solutions of
$x^3-256\cdot146\,\mathcal H(x)\equiv0\pmod{169}$ with residues $5$ and $7$, namely $44$ and $59$.
For $a=0$, direct evaluation of the two blocks $B_1(m)+B_0(m)$ at $m=5$ and $m=7$ gives
$\mathcal D_{13,0}(5)\equiv39$ and $\mathcal D_{13,0}(7)\equiv78\pmod{169}$. The derivative of $2(x-5)(x-7)$ is $4x-24$, with values
$-4$ and $4$ at $5$ and $7$. The first step of the iteration above gives $5-39/(-4)\equiv5+4\cdot13=57$ and $7-78/4\equiv7+5\cdot13=72\pmod{169}$.
\end{proof}

\subsection{The complete quartic offset law at five}
\label{subsec:quartic-five}
At $p=5$ the quartic parameter is again a branch point, since $5\mid65$, and the coefficient bounds of Section~\ref{sec:digits} have to be checked directly because $p<7$. The singular division of Section~\ref{subsec:quartic-thirteen} then gives the exact valuation of every block (Theorem~\ref{th:quartic-five}), together with a counterexample at the remaining unit prime $2$.

Retain $w,w_0,N,g_n,f,W,I_{a,m},B_a(m)$ from Section~\ref{subsec:quartic-thirteen},
now taking $p=5$ and its own Teichm\"uller representative $\omega=1$.
Thus $B_a(m)=I_{a,m}/(5^a g_m)$. The prime $5$ lies outside the
original domain of Conjecture~2.23.

\begin{theorem}\label{th:quartic-five}
The series $\mathcal J_5\in\Z_5\langle x\rangle$ constructed in the proof has a unique zero $\mathsf z_5\in\Z_5$; it satisfies $\mathsf z_5\equiv13\pmod{25}$.
For every positive integer $n$,
\[
 v_5(W(5n)+5W(n))=4+3v_5(n)+v_5(g_n)+v_5(n-\mathsf z_5).
\]
Every normalized block is integral. Its exact increment valuation is
\[
 v_5(B_{a+1}(m)+B_a(m))=
 \begin{cases}
 4,&a=0,\ m\equiv3\pmod5,\\
 2a+3,&\text{otherwise}.
 \end{cases}
\]
Thus the quartic affine law holds for every odd prime at which $w$
is a unit. With the same sign $\left(\frac{p}{7}\right)$ the
all-offset assertion fails at the remaining unit prime $p=2$.
\end{theorem}

\begin{proof}
The polynomial $\mathcal H$, the operator $K_*$, the maps $\operatorname{quo}_*$, $\operatorname{rem}_*$ and the series $G_\gamma$ are those of Section~\ref{subsec:branch}, now with $p=5$. Two points need separate treatment at this prime: the coefficient bounds of Section~\ref{sec:digits}, which were proved for $p>7$, and the larger loss of precision in the division.
For the zero digit the summand of index $j\ge1$ in the logarithm has
degree at most $j+1$ and coefficient valuations bounded below by
\[
  j+v_5\Big(\sum_{i=1}^4i^{-j}\Big)-v_5(j)
                     -\lfloor\log_5(j+1)\rfloor
\]
by \eqref{eq:log}. For $j=1,2$ this bound is at least $3$, since
$\sum_{i=1}^4i^{-1}=25/12$ and $\sum_{i=1}^4i^{-2}=205/144$.
For $j=3,4,5$ it is at least $4,3,4$, respectively. For $6\le j\le9$
even the bound with the reciprocal sum omitted is at least
$(j+1)/2+1/4$. For $j\ge10$, use $v_5(j)\le j/5$ and
$\lfloor\log_5(j+1)\rfloor\le(j+1)/5$ to obtain the same conclusion
from $(3j-1)/5$. Thus coefficients of the logarithm in positive
degree $k$ have valuation at least $k/2+1/4$ and at least three.
In the $i$th power the extra $i/4$ pays for $v_5(i!)$.
The finite factors for $\Phi_r/\Phi_0$ have degree-$k$ coefficients
in $5^k\Z_5$: each nonunit factor extracted from $(4r)!$ costs a
single power of $5$ paid by $g_r$, and the remaining linear factors
are units with slopes divisible by $5$. This proves
$v_5([x^k]\Phi_r)\ge k/2$ and $\Phi_0\equiv1\bmod125$. The
coefficient of $x^n$ in $\varkappa^x$, for $\varkappa\in1+5\Z_5$, has valuation at least $n-v_5(n!)\ge3n/4$, and $v_5(z_*-1)=2$ for $z_*=Nw$. As in the proof of Theorem~\ref{th:quartic-thirteen}, this gives $v_5([x^k]G_\gamma)\ge k/2$ for every $\gamma\in5\Z_5$.

\emph{The hypotheses of Proposition~\ref{prop:branch}.} As at $p=13$, take $t_*=-65/63$, which has valuation one at $5$, so that $z_*=Nw$ and $\tau_*=64/63$. The elliptic discriminant $\tau_*^2(1-\tau_*)$ is a unit, the endomorphism $\phi_\varrho$ is defined over $\Q_5(\sqrt{-7})$, which is unramified, and the row $(8,65,0)$ spans the mixed line by \eqref{eq:marked}, an identity over $\Q$. Lemmas~\ref{lem:A-bounds} and~\ref{lem:A-regular} in Appendix~\ref{app:648} supply the coefficient bounds and the results of Section~\ref{sec:frob} at this prime. Proposition~\ref{prop:branch} gives $\gamma_*\in\Q_5$ with $\gamma_*^6=5^6$ and $\operatorname{rem}_*(G_{\gamma_*})=0$.

\emph{A finite computation.} By \eqref{eq:loss}, the division of the monomial $x^m$ loses at most
$L_m=v_5((2m)!)-v_5(m!)\le m/4+\log_5(2m)$ digits for $m\ge1$. Thus degrees $m\ge36$ contribute valuation at least six
after division, since $m/4-\log_5(2m)$ is increasing there and
exceeds six at $36$. For $m<36$ the loss is at most $L_{35}=8$.
Compute the input coefficients modulo $5^{14}$ at the $36$ nodes
$0,\ldots,35$ by the exact ratios $g_{5j+r}/g_j$. With node values
modulo $5^{22}$, Newton interpolation loses at most
$v_5(35!)=8$ digits. More precisely, reducing each high monomial
by the monic polynomial $\prod_{j=0}^{35}(x-j)$ costs no digits.
Thus the interpolation of the tail of degrees at least $36$ has
integral coefficients divisible by $5^{18}$, its unadjusted
coefficient bound; this justifies computing the true coefficients
modulo $5^{14}$ even though the tail need not vanish modulo $5^{22}$
at the nodes. For $G_{-5}$ the resulting nonzero residues in degrees
$0$ through $11$ are
\[
\begin{gathered}
6073418125,1508886875,1386994375,428159375,4236812500,2795046875,\\
4873906250,153125000,4648437500,5781250000,2001953125,2441406250.
\end{gathered}
\]
Descending division gives
\[
 \operatorname{rem}_*(G_{-5})\equiv(0,0),\qquad\operatorname{quo}_*(G_{-5})\equiv 6875+1875x\pmod{5^6}
\]
coefficientwise; here $6875=11\cdot5^4$ and $1875=3\cdot5^4$.

\emph{The eigenvalue.} Put $g_*(x)=(w/w_0)^xf(x)$. Its remainder row is congruent to $(8,0)$ modulo $5$. Indeed
$v_5(w/w_0-1)=2$, the linear coefficient $8\log z_*+65$ of $g_*$ is divisible by $5$, and its coefficient of degree $m\ge2$ has
valuation at least $2m-1-v_5(m!)$. This exceeds $L_m=v_5((2m)!)-v_5(m!)$, because $v_5((2m)!)\le2m/4<2m-1$. As in the proof of Theorem~\ref{th:quartic-thirteen},
$0=\operatorname{rem}_*(G_{-5})-(\gamma_*+5)\operatorname{rem}_*(g_*)$ and the first coordinate of $\operatorname{rem}_*(g_*)$ is a unit, so $\gamma_*\equiv-5\pmod{5^6}$. Since $\gamma_*^6=5^6$ and the sixth roots of unity in $\Z_5$ are $1$ and $-1$, this gives $\gamma_*=-5$ and $G_{-5}=K_*\operatorname{quo}_*(G_{-5})$. Put
$\mathcal J_5=5^{-4}\operatorname{quo}_*(G_{-5})\in\A$. Telescoping as in the proof of Theorem~\ref{th:quartic-thirteen} gives the exact identity
\[
 W(5n)+5W(n)=-5^4 n^3g_nw_0^n\mathcal J_5(n),\qquad
             \mathcal J_5(x)\equiv11+3x\pmod{25}.
\]
The reduction of $\mathcal J_5$ modulo $5$ is $1+3x$, with the unique simple root $3$. By the form of Hensel's lemma in the proof of Corollary~\ref{cor:thirteen-excess}, $\mathcal J_5$ has a unique zero $\mathsf z_5\in\Z_5$ with residue $3$, and $\mathcal J_5=(x-\mathsf z_5)J$ with $J\in\A$ reducing to the constant $3$; in particular $\mathcal J_5$ has no other zero in $\Z_5$, and $v_5(\mathcal J_5(n))=v_5(n-\mathsf z_5)$. Since $\mathcal J_5(13)\equiv11+39\equiv0\pmod{25}$ and the derivative is a unit, $\mathsf z_5\equiv13\pmod{25}$. With the exact identity this gives the
prefix valuation.

Define $\mathcal U_{5,a}$ by the same product as
$\mathcal U_{13,a}$, using $p=5$. Subtraction of the two prefix
endpoints now gives $B_{a+1}(m)+B_a(m)=5^{2a+3}\mathcal D_{5,a}(m)$
with the integral restricted series
\[
 \mathcal D_{5,a}(x)=x^3\mathcal U_{5,a}(x)\mathcal J_5(5^ax)
  -256\omega \mathcal H(x)\mathcal U_{5,a}(x+1)\mathcal J_5(5^a(x+1)).
\]
Integrality follows inductively from $B_0$. At $a\ge1$ its reduction is
$x^3-\mathcal H(x)\equiv x^2+4x+1\pmod5$, because $\mathcal J_5(5^ax)\equiv\mathcal J_5(0)\equiv1$ and $256\omega\equiv1$; its discriminant $12\equiv2\pmod5$ is not a square, so it has no root in $\F_5$ and $\mathcal D_{5,a}(m)$ is a unit for every $m$.
At $a=0$ its reduction is
$x^3(1+3x)-\mathcal H(x)(4+3x)\equiv(x+2)^2\pmod5$, since $\mathcal H(x)\equiv x^3+4x^2+x+4$ and $\mathcal J_5(x+1)\equiv4+3x\pmod5$; it vanishes only at $m\equiv3\pmod5$.
Direct evaluation at $m=3$ gives
$\mathcal D_{5,0}(3)=5\bmod25$. The derivative vanishes at $3\bmod5$,
so $\mathcal D_{5,0}(3+5k)\equiv5\bmod25$ for every $k\in\Z_5$.
This gives the stated exceptional valuation.

For $p=2$ the natural Teichm\"uller factor is $1$ and
$\left(\frac{2}{7}\right)=1$. Taking $a=0,m=1$ gives
$B_0(1)=73w$ and $B_1(1)=(138g_2w^2+203g_3w^3)/(2g_1)$.
Here $g_1=24,g_2=2520,g_3=369600$. After division by $2g_1$ and
reduction, $B_1(1)-B_0(1)\equiv2\bmod4$, disproving the claimed
modulus in this instance. The primes $3,7$ divide the denominator
of $w$.
\end{proof}

\section{The quadratic and cubic moment clauses}\label{sec:othermoments}
Each of Sun's Conjectures 2.23 and 2.24 consists of one affine clause and two moment clauses. The affine clauses are Theorem~\ref{th:cm-main}. The conjectures are first stated in full. The four moment clauses are then reduced to two finite differences, evaluated at split primes from Sun's split-prime evaluations, and evaluated at inert primes by comparing three isomorphic CM fibres; this proves Theorem~\ref{th:all-sun}. The all-height one-step law at split primes completes the proof of Theorem~\ref{th:cm-main}, and an explicit recursion gives every higher moment.

\subsection{The original statements and their prime ranges}\label{subsec:sun-statements}
Sun's two conjectures are recalled first exactly as stated, and then rewritten in the notation of the proofs.

Fix a prime $p>7$, excluding $p=13$ only in signature four. For $p\equiv1,2,4\pmod7$ write $p=x_7^2+7y_7^2$ with $x_7,y_7\in\Z$; Sun writes $x,y$ for $x_7,y_7$. For every odd prime $p$ put
\[
 R_7(p)=\sum_{k=0}^{(p-1)/2}\frac{\binom{2k}{k}^{3}}{k+1}
\]
as in \cite[p.~14]{Sun}. With this notation the two conjectures read as follows; the displays reproduce \cite[Conjectures~2.23 and 2.24]{Sun} with only the names of $x,y$ changed.

\smallskip\noindent\emph{Conjecture 2.23 of \cite{Sun}.} Let $p$ be a prime with $p\ne2,3,5,7,13$. If $p=x_7^2+7y_7^2\equiv1,2,4\pmod7$, then
\begin{align*}
 \sum_{k=0}^{p-1}k^2\frac{\binom{2k}k^2\binom{4k}{2k}}{(-3969)^k}&\equiv
 \frac1{274625}\Big(6176x_7^2-8272p+\frac{524p^2}{x_7^2}\Big)\pmod{p^3},\\
 \sum_{k=0}^{p-1}k^3\frac{\binom{2k}k^2\binom{4k}{2k}}{(-3969)^k}&\equiv
 \frac1{65^5}\Big(-4940384x_7^2-1487952p-\frac{40666p^2}{x_7^2}\Big)\pmod{p^3}.
\end{align*}
If $p\equiv3,5,6\pmod7$, then
\begin{align*}
 \sum_{k=0}^{p-1}k^2\frac{\binom{2k}k^2\binom{4k}{2k}}{(-3969)^k}&\equiv
 -\frac{504}{4225}R_7(p)-\frac{32256}{274625}p\pmod{p^2},\\
 \sum_{k=0}^{p-1}k^3\frac{\binom{2k}k^2\binom{4k}{2k}}{(-3969)^k}&\equiv
 \frac{193536}{65^4}R_7(p)+\frac{18335104}{65^5}p\pmod{p^2}.
\end{align*}
For every such $p$,
\[
 \sum_{k=0}^{p-1}(65k+8)\frac{\binom{2k}k^2\binom{4k}{2k}}{(-3969)^k}\equiv8\leg p7p\pmod{p^3}.
\]

\smallskip\noindent\emph{Conjecture 2.24 of \cite{Sun}.} Let $p$ be a prime with $p>7$. If $p=x_7^2+7y_7^2\equiv1,2,4\pmod7$, then
\begin{align*}
 \leg{-15}p\sum_{k=0}^{p-1}k^2\frac{\binom{2k}k\binom{3k}k\binom{6k}{3k}}{(-15)^{3k}}&\equiv
 \frac1{1323}\Big(32x_7^2-\frac{592}9p+\frac{76p^2}{9x_7^2}\Big)\pmod{p^3},\\
 \leg{-15}p\sum_{k=0}^{p-1}k^3\frac{\binom{2k}k\binom{3k}k\binom{6k}{3k}}{(-15)^{3k}}&\equiv
 \frac1{750141}\Big(2656x_7^2-7600p-\frac{3174p^2}{x_7^2}\Big)\pmod{p^3}.
\end{align*}
If $p\equiv3,5,6\pmod7$, then
\begin{align*}
 \leg{-15}p\sum_{k=0}^{p-1}k^2\frac{\binom{2k}k\binom{3k}k\binom{6k}{3k}}{(-15)^{3k}}&\equiv
 \frac{50}{567}R_7(p)+\frac{752}{11907}p\pmod{p^2},\\
 \leg{-15}p\sum_{k=0}^{p-1}k^3\frac{\binom{2k}k\binom{3k}k\binom{6k}{3k}}{(-15)^{3k}}&\equiv
 -\frac{1600}{35721}R_7(p)-\frac{44672}{750141}p\pmod{p^2}.
\end{align*}
For every such $p$,
\[
 \sum_{k=0}^{p-1}(63k+8)\frac{\binom{2k}k\binom{3k}k\binom{6k}{3k}}{(-15)^{3k}}\equiv8\leg{-15}pp\pmod{p^3}.
\]

\smallskip
Since $\binom{2k}k^2\binom{4k}{2k}=(4k)!/(k!)^4$, $\binom{2k}k\binom{3k}k\binom{6k}{3k}=(6k)!/((3k)!(k!)^3)$ and $(-15)^{3k}=(-3375)^k$, the summands are those of the quartic and sextic rows of Section~\ref{sec:intro} at $w_4=-1/3969$ and $w_6=-1/3375$. The proofs also use the signature $d=2$ at the auxiliary parameter $w_2=1$. For $d\in\{2,4,6\}$ write $N_d$ for the scale and $\sigma_d=(d-1)/d^2$ for the constant of signature $d$, as in Sections~\ref{sec:intro} and~\ref{sec:red}, and put
\[
 z_d=N_dw_d:\qquad z_2=64,\qquad z_4=-\frac{256}{3969},\qquad z_6=-\frac{1728}{3375}=-\frac{64}{125}.
\]
For every integer $k\ge0$ let $\mathsf s_{d,k}=g_kw_d^k$ be the summand of signature $d$, where $g_k$ is the factorial ratio of that signature; equivalently $\mathsf s_{d,k}=\rho_kz_d^k$ with the coefficient $\rho_k$ of Section~\ref{sec:red}. Explicitly
\[
 \mathsf s_{2,k}=\binom{2k}{k}^{3},\qquad
 \mathsf s_{4,k}=\frac{(4k)!}{(k!)^4(-3969)^k},\qquad
 \mathsf s_{6,k}=\frac{(6k)!}{(3k)!(k!)^3(-3375)^k},
\]
and put $\psi_2=\psi_4=1$ and $\psi_6=\leg{-15}{p}$.
Write $S_{d,j}=\sum_{k=0}^{p-1}k^j \mathsf s_{d,k}$ for the raw moment and $M_{d,j}=\psi_d S_{d,j}$ for the signed moment in Sun's formulation. Define also
\begin{equation}\label{eq:moment-defs}
 \Omega_d=\psi_d\sum_{k=0}^{p-2}\frac{\mathsf s_{d,k}}{k+1}.
\end{equation}
Set $k^0=1$ even at $k=0$. The cutoff $p-2$ in $\Omega_d$ keeps every denominator a unit.
Theorem~\ref{th:cm-main} proves the affine-weight identities, at the original precision $p^3$, on their full prime domains. At split primes $x_7$ is nonzero modulo $p$, so $p^2/x_7^2\in p^2\Z_p$. In the present notation the four moment clauses read as follows; the denominators are $274625=65^3$ and $11907=9\cdot1323$.
\begin{equation}\label{eq:split-table}
\begin{array}{c|c|l}
d&j&M_{d,j}\pmod{p^3}\quad(p\equiv1,2,4\bmod7)\\\hline
4&2&(6176x_7^2-8272p+524p^2/x_7^2)/65^3\\
4&3&(-4940384x_7^2-1487952p-40666p^2/x_7^2)/65^5\\
6&2&(288x_7^2-592p+76p^2/x_7^2)/11907\\
6&3&(2656x_7^2-7600p-3174p^2/x_7^2)/750141
\end{array}
\end{equation}
\begin{equation}\label{eq:inert-table}
\begin{array}{c|c|l}
d&j&M_{d,j}\pmod{p^2}\quad(p\equiv3,5,6\bmod7)\\\hline
4&2&-504R_7(p)/65^2-32256p/65^3\\
4&3&193536R_7(p)/65^4+18335104p/65^5\\
6&2&50R_7(p)/567+752p/11907\\
6&3&-1600R_7(p)/35721-44672p/750141
\end{array}
\end{equation}
Thus the Legendre factor in the sextic conjecture multiplies the \emph{left} side of both moment evaluations. The one-step assertion~\eqref{eq:step-cm} concerns the two affine weights at all primes of the two domains. Its all-height quantifier is an additional assertion beyond Sun's height-one statements.

\subsection{Reduction of the four moments to two finite differences}\label{subsec:findiff}
The factorial recurrence for $\mathsf s_{d,k}$ telescopes against the weights $k^3$ and $k^2$. The resulting two identities express the quadratic and cubic moments through the constant and linear moments and the sum $\Omega_d$. They are the specializations to the present parameters of \cite[equation (2.2) of Theorem~2.2 and equation (2.8) in its proof]{SunSplit}; there the summand is $\binom{2k}k\binom ak\binom{-1-a}k/m^k$, and the present case is $a=-1/d$, for which $a(a+1)=-\sigma_d$, and $m=4/z_d$. The computation is given in full.

Let $d\in\{2,4,6\}$ and abbreviate $z=z_d$, $\sigma=\sigma_d$ and $\mathsf s_k=\mathsf s_{d,k}$. Multiplying \eqref{eq:ratio} by $w_d^{k+1}$ and using $(k+1/d)(k+1-1/d)=k^2+k+\sigma$ gives
\[
 (k+1)^3 \mathsf s_{k+1}=z\,(k+\tfrac12)(k^2+k+\sigma)\,\mathsf s_k\qquad(k\ge0).
\]
For example, for $d=4$ one has $\mathsf s_{k+1}/\mathsf s_k=(4k+1)(4k+2)(4k+3)(4k+4)/(-3969(k+1)^4)$, and $(4k+1)(4k+2)(4k+3)(4k+4)=256(k+\tfrac12)(k^2+k+\tfrac3{16})(k+1)$. Expand
\[
 (k+\tfrac12)(k^2+k+\sigma)=k^3+\tfrac32k^2+(\tfrac12+\sigma)k+\tfrac\sigma2
 =(k+1)\big(k^2+\tfrac12k+\sigma\big)-\tfrac\sigma2 .
\]
Hence
\begin{align*}
 (k+1)^3\mathsf s_{k+1}-k^3 \mathsf s_k
  &=\Big(-(1-z)k^3+z\big(\tfrac32k^2+(\tfrac12+\sigma)k+\tfrac\sigma2\big)\Big)\mathsf s_k,\\
 (k+1)^2\mathsf s_{k+1}-k^2 \mathsf s_k
  &=\Big(-(1-z)k^2+z\big(\tfrac12k+\sigma-\frac{\sigma}{2(k+1)}\big)\Big)\mathsf s_k .
\end{align*}
Sum the first line over $0\le k<p$ and the second over $0\le k\le p-2$. The left sides telescope to the boundary terms $p^3\mathsf s_p$ and $(p-1)^2\mathsf s_{p-1}$. The factorial ratios are integers and $w_d$ is a unit, so $\mathsf s_p\in\Z_p$. Also the valuation of $\mathsf s_{d,p-1}$ is $3\lfloor(2p-2)/p\rfloor=3$ for $d=2$, $\lfloor4(p-1)/p\rfloor=3$ for $d=4$ and $\lfloor6(p-1)/p\rfloor-\lfloor3(p-1)/p\rfloor=5-2=3$ for $d=6$. Thus the boundary terms and the missing last term $(p-1)^j\mathsf s_{p-1}$ of each polynomial-weight sum vanish modulo $p^3$. Multiplication by $\psi_d$ gives
\begin{align}
 (1-z_d)M_{d,2}&\equiv z_d\Big(\sigma_d M_{d,0}+\tfrac12M_{d,1}-\tfrac{\sigma_d}2 \Omega_d\Big),\label{eq:allmom2}\\
 (1-z_d)M_{d,3}&\equiv z_d\Big(\tfrac{\sigma_d}2 M_{d,0}+(\tfrac12+\sigma_d)M_{d,1}+\tfrac32M_{d,2}\Big)\pmod{p^3}.\label{eq:allmom3}
\end{align}
Both congruences are modulo $p^3$, and the second is the value at $z_d$ of the truncated Picard--Fuchs equation of Section~\ref{sec:red}. Here $\sigma_2=1/4$, $\sigma_4=3/16$, $\sigma_6=5/36$ and
\[
 \frac{z_2}{1-z_2}=-\frac{64}{63},\qquad \frac{z_4}{1-z_4}=-\frac{256}{4225},\qquad \frac{z_6}{1-z_6}=-\frac{64}{189};
\]
the numbers $1-z_d$ are units for every prime under consideration. After division by $1-z_d$ the integer coefficient rows used below are
\[
\begin{array}{c|c|r|rrr}
 d&j&\text{denominator}&M_{d,0}&M_{d,1}&\Omega_d\ (j=2)\ \text{or}\ M_{d,2}\ (j=3)\\\hline
2&2&63&-16&-32&8\\
4&2&4225&-48&-128&24\\
4&3&4225&-24&-176&-384\\
6&2&1701&-80&-288&40\\
6&3&1701&-40&-368&-864
\end{array}
\]
Each row gives the numerator of $M_{d,j}$ at its displayed denominator. For instance, for $(d,j)=(4,2)$, \eqref{eq:allmom2} gives $M_{4,2}\equiv-\tfrac{256}{4225}\big(\tfrac3{16}M_{4,0}+\tfrac12M_{4,1}-\tfrac3{32}\Omega_4\big)=(-48M_{4,0}-128M_{4,1}+24\Omega_4)/4225$.

\subsection{Complete evaluation at split primes}\label{ssec:splitmom}
At split primes all three inputs of the preceding table are known modulo $p^3$ from earlier work, and the table turns them into the four moment clauses. Sun notes in \cite[Remarks~4.1 and 5.1]{SunSplit} that the identities of his Theorem~2.2, combined with evaluations of this kind, yield moment congruences; the computation below carries this out for the two parameters at hand.

Let $p\equiv1,2,4\pmod7$ and $d\in\{4,6\}$. For both signatures, Sun and Ye \cite[Theorems~1.8 and 1.16]{SunYeSplit} give
\[
 M_{d,0}\equiv4x_7^2-2p-\frac{p^2}{4x_7^2}\pmod{p^3}.
\]
In the same normalization, Sun \cite[Theorems 5.6 and 4.10]{SunSplit} gives, modulo $p^3$,
\[
 A_dM_{d,1}+8M_{d,0}\equiv8p,\qquad
 \Omega_4\equiv -196y_7^2/3+2p,\qquad \Omega_6\equiv-188y_7^2/5+2p.
\]
Here the sextic character has already been included in the definitions, and the quartic character $\leg p7$ is $1$ at split primes. Eliminate $y_7^2=(p-x_7^2)/7$, and record each quantity by its row of coefficients on the three ordered monomials $x_7^2$, $p$, $p^2/x_7^2$. The rows of the three inputs are
\[
\begin{aligned}
 M_{d,0}&: (4,-2,-1/4), & M_{d,1}&: (-32,24,2)/A_d,\\
 \Omega_4&:(28,-22,0)/3, & \Omega_6&:(188,-118,0)/35 .
\end{aligned}
\]
Indeed $M_{d,1}=(8p-8M_{d,0})/A_d$, $\Omega_4=-28(p-x_7^2)/3+2p$ and $\Omega_6=-188(p-x_7^2)/35+2p$.
For example, for $d=4$ the numerator of the quadratic moment has coefficient of $x_7^2$ equal to
$-48\cdot4-128(-32/65)+24(28/3)=6176/65$.
Its coefficients of $p$ and $p^2/x_7^2$ are respectively
$96-128(24/65)-24(22/3)=-8272/65$ and $12-256/65=524/65$.
Division by $4225=65^2$ gives the first row of \eqref{eq:split-table}. Write $v_{d,j}$ for the coefficient row of $M_{d,j}$, $v_0=(4,-2,-1/4)$ and $v_1=(-32,24,2)/A_d$ for those of $M_{d,0}$ and $M_{d,1}$, and $v_{\Omega}$ for that of $\Omega_d$. The other three substitutions are
\[
\begin{aligned}
 4225\,v_{4,3}&=-24v_0-176v_1-384(6176,-8272,524)/65^3,\\
 1701\,v_{6,2}&=-80v_0-288v_1+40v_{\Omega},\\
 1701\,v_{6,3}&=-40v_0-368v_1-864(288,-592,76)/11907 ,
\end{aligned}
\]
where each right side uses the inputs of its own signature. In order, the resulting rows are
\[
\begin{aligned}
 65^5 v_{4,3}&=(-4940384,-1487952,-40666),\\
 11907 v_{6,2}&=(288,-592,76),\\
 750141 v_{6,3}&=(2656,-7600,-3174).
\end{aligned}
\]
For instance, the first entry of $1701\,v_{6,2}$ is $-320+288\cdot32/63+40\cdot188/35=-320+1024/7+1504/7=288/7$, and $288/(7\cdot1701)=288/11907$. This proves the full split table \eqref{eq:split-table}, including the contributions of $p^2/x_7^2$.

For a check of the denominators, take $p=11=2^2+7\cdot1^2$. Then $x_7^2=4$ and $p^2/x_7^2=121/4\equiv363\pmod{1331}$ because $4\cdot363=121+1331$. In the quartic quadratic row the numerator reduces to
$6176\cdot4-8272\cdot11+524\cdot363\equiv141\pmod{1331}$.
The denominator $65^3$ reduces to $439$, and $439\cdot285=1+94\cdot1331$. Thus $M_{4,2}\equiv141\cdot285\equiv255\pmod{1331}$, which is also the value of the literal sum $S_{4,2}$ modulo $1331$.

\subsection{Comparison of the three isomorphic CM fibres}\label{subsec:three-marks}
At inert primes no closed evaluation of the moments is available from earlier work. The three parameters $z_2=64$, $z_4=-256/3969$ and $z_6=-1728/3375$ give isomorphic elliptic curves with $j=-3375$, and the closed Frobenius $F_{\rm cl}$ of Section~\ref{sec:cm} acts on three marked classes by one and the same matrix (Lemma~\ref{lem:marked}). The auxiliary signature $d=2$, where the moments are tied to $R_7(p)$ by \eqref{eq:allmom2}, then fixes the only unknown entry.

Throughout Sections~\ref{subsec:three-marks} and~\ref{subsec:inert-eval}, $p>7$ and $p\bmod7\in\{3,5,6\}$; for the quartic conclusions $p\ne13$. For $d\in\{2,4,6\}$ put
\[
 \varepsilon_d=-\leg{1-z_d}{p},\qquad A_2=21,\quad A_4=65,\quad A_6=63 .
\]
Thus $\varepsilon_4=\chi_4=-1$ and $\varepsilon_6=\chi_6$ by the computation in the proof of Theorem~\ref{th:cm-main} at inert primes, and $\varepsilon_2=1$ since $1-z_2=-63=-7\cdot3^2$ and $\leg{-7}{p}=\leg p7=-1$. The fibres are taken at the points
\[
 \tau_2=\frac{1+3\sqrt{-7}}2,\qquad \tau_4=\frac{64}{63},\qquad \tau_6=\frac12\Big(1+\frac{3\sqrt{105}}{25}\Big),
\]
which satisfy $4\tau_d(1-\tau_d)=z_d$; the last two are the lifts of Section~\ref{subsec:cm-lines}.

\begin{lemma}[The auxiliary fibre]\label{lem:aux}
The curve $Y^2=X(X-1)(X-\tau_2)$ has $j$-invariant $-3375$ and good reduction at $p$, and its reduction is supersingular. The residue $\bar w_2=1$ is a double Hasse root of signature $2$.
\end{lemma}
\begin{proof}
One has $4\tau_2(1-\tau_2)=(1+3\sqrt{-7})(1-3\sqrt{-7})=64$, so $\tau_2(1-\tau_2)=16$. The discriminant of the model is $16\tau_2^2(1-\tau_2)^2=16^3$, a unit at $p$. Also $1-\tau_2+\tau_2^2=1-16=-15$, so the formula for the $j$-invariant of a Legendre cubic gives $j=256(1-\tau_2+\tau_2^2)^3/(\tau_2^2(1-\tau_2)^2)=256(-15)^3/16^2=-3375$. Hence the construction of Section~\ref{subsec:cm-lines} applies to the short model of this curve and gives the endomorphism $\phi_\varrho$. It satisfies $\phi_\varrho^2-\phi_\varrho+[2]=0$: the left side multiplies the invariant differential by $\varrho^2-\varrho+2=0$, and in characteristic zero a nonzero endomorphism is separable and does not annihilate the invariant differential. Reducing this relation at $p$, an ordinary fibre would have a cyclic group of geometric $p$-torsion points of order $p$, on which the reduced endomorphism acts as multiplication by an integer $n$ with $n^2-n+2\equiv0\pmod p$. This is impossible, since the discriminant $-7$ is not a square modulo $p$. Hence the reduction is supersingular.

Let $l=(p-1)/2$. Up to sign, the Hasse invariant of the Legendre cubic is $\sum_{j=0}^{l}\binom lj^2\tau_2^j$, the coefficient of $X^{p-1}$ in $(X(X-1)(X-\tau_2))^l$; it vanishes modulo $p$ exactly at the supersingular fibres \cite[Ch.~V, Theorem~4.1(a),(b)]{Silverman}. Since $1+l\equiv-l\pmod p$, the terminating hypergeometric expansion of the Legendre polynomial gives $P_l(1-2\tau_2)={}_2F_1(-l,1+l;1;\tau_2)\equiv\sum_j\binom lj^2\tau_2^j\equiv0\pmod p$. By Lemma~\ref{lem:clausen}, whose integer $l$ equals $(p-1)/2$ for $d=2$, the residue of $z_2=4\tau_2(1-\tau_2)=64$ is a root of $F_p\bmod p$, and it is a double root because $64\not\equiv1\pmod p$. As $z_2=N_2\cdot1$, this says that $\bar w_2=1$ is a double Hasse root.
\end{proof}
The other two double Hasse roots, $\bar w_4$ and $\bar w_6$, were established before Corollary~\ref{cor:sun}.

\smallskip\noindent\emph{The marked classes.} For each $d\in\{2,4,6\}$ pass to the short model of the fibre at $\tau_d$, with coefficients $\mathsf P,\mathsf Q$ and $\mathfrak k=5\mathsf Q/(14\mathsf P)$ as in Section~\ref{subsec:cm-lines}. Denote the two eigenclasses $[\eta]$ and $[(\xi+\mathfrak k)\eta]/\mathfrak k$ of $\phi_\varrho^*$ by $\eta_1$ and $\eta_2$, and put
\[
 \mathsf H=\eta_1^2,\qquad \mathsf D=\eta_1\eta_2,\qquad \mathsf J=\eta_2^2
\]
in the symmetric square; $\mathsf D$ spans the mixed line. Let $\mathfrak l_d,\mathfrak m_d$ be defined by $\nabla_{\theta_z}\eta_1=\mathfrak l_d \eta_1+\mathfrak m_d \eta_2$ at $\tau_d$. With the coefficients $\mathfrak u_\theta,\mathfrak v_\theta$ of Section~\ref{subsec:cm-lines},
\[
 \mathfrak l_d=\mathfrak u_\theta-\mathfrak v_\theta \mathfrak k,\qquad \mathfrak m_d=\mathfrak v_\theta \mathfrak k,
\]
because $(\mathfrak u_\theta+\mathfrak v_\theta\xi)\eta=(\mathfrak u_\theta-\mathfrak v_\theta\mathfrak k)\eta+\mathfrak v_\theta\mathfrak k\cdot(\xi+\mathfrak k)\eta/\mathfrak k$. In signature two the coefficient $\mathsf f_{2}=-(1+\tau)$ of the cubic $X(X-1)(X-\tau)$ depends on the parameter. The formulas of Section~\ref{subsec:cm-lines} still apply after the translation $\xi=X-(1+\tau)/3$: a change of the relative coordinate gives the same Gauss--Manin connection on classes, so the derivative can be taken in the short model at fixed $\xi$. Indeed the two lifts of $\partial_\tau$, at fixed $X$ and at fixed $\xi$, differ by a vertical vector field, and by the Lie derivative formula their actions on a closed relative one-form differ by an exact form. In this signature
\[
 \mathsf P=\tau-(1+\tau)^2/3,\qquad \mathsf Q=(1+\tau)\tau/3-2(1+\tau)^3/27 .
\]
Substitution in the formulas for $\mathfrak u,\mathfrak v$ gives the following table, in which $G_{1,d}=G_1(z_d)=z_d/(2(1-z_d))$; the three entries $\mathsf P,\mathsf Q,\mathfrak k$ specify all twists and scalings.
\[
\begin{array}{c|rrr|rr|r}
d&\mathsf P&\mathsf Q&\mathfrak k&\mathfrak l_d&\mathfrak m_d& G_{1,d}\\\hline
2&5&2\sqrt{-7}&\sqrt{-7}/7&-4/21&1/42&-32/63\\
4&-5/63&-2/189&1/21&-4/65&-3/130&-128/4225\\
6&-1/48&-\sqrt{105}/7200&\sqrt{105}/420&-4/63&-5/252&-32/189
\end{array}
\]
For example, in signature two one obtains $\mathfrak u_\theta=-1/6$, $\mathfrak v_\theta=-\sqrt{-7}/42$, hence $\mathfrak m_2=\mathfrak v_\theta \mathfrak k=1/42$ and $\mathfrak l_2=-1/6-1/42=-4/21$. Each row has $\mathsf Q^2/\mathsf P^3=-28/125$, so $j=-3375$ and the endomorphism $\phi_\varrho$ of Section~\ref{subsec:cm-lines} is available in all three. Both $\mathfrak l_d$ and $\mathfrak m_d$ are rational, $\mathfrak m_d$ is a $p$-adic unit, and $-2\mathfrak l_d=8/A_d$. Put also $G_{0,d}=G_0(z_d)=\sigma_d z_d/(4(1-z_d))$. By Lemma~\ref{lem:PF}(3), $\nabla_{\theta_z}^2 \eta_1=G_1\nabla_{\theta_z}\eta_1+G_0 \eta_1$ in each family. Suppressing the index $d$, the product rule gives at $\tau_d$
\begin{equation}\label{eq:cyc-marked}
\begin{aligned}
 \mathbf e_0&=\mathsf H,\qquad \mathbf e_1=2\eta_1\nabla_{\theta_z}\eta_1=2\mathfrak l\, \mathsf H+2\mathfrak m\,\mathsf D,\\
 \mathbf e_2&=2(\nabla_{\theta_z}\eta_1)^2+2\eta_1\nabla_{\theta_z}^2\eta_1
    =(2\mathfrak l^2+2G_1\mathfrak l+2G_0)\mathsf H+(4\mathfrak l \mathfrak m+2G_1\mathfrak m)\mathsf D+2\mathfrak m^2\mathsf J .
\end{aligned}
\end{equation}
Thus the transition between the cyclic basis $\mathbf e_0,\mathbf e_1,\mathbf e_2$ and $\mathsf H,\mathsf D,\mathsf J$ is triangular with rational entries that are $p$-adic integers and with unit diagonal entries $1,2\mathfrak m,2\mathfrak m^2$; the same matrix expresses the conjugate classes at the conjugate point $\tau_d^{\flat}$. In what follows $\mathsf H,\mathsf D,\mathsf J$ are identified with their coordinate rows in the cyclic basis, which are rows in $\Q^3$; for instance $\mathsf H=(1,0,0)$ and $\mathsf D=(\mathbf e_1-2\mathfrak l \mathbf e_0)/(2\mathfrak m)=(-\mathfrak l/\mathfrak m,\,1/(2\mathfrak m),\,0)$. In particular
\begin{equation}\label{eq:markedD}
 8\mathbf e_0+A_d \mathbf e_1=2A_d \mathfrak m_d\, \mathsf D ,
\end{equation}
which for $d=4,6$ is \eqref{eq:marked}. Write $F_{{\rm cl},d}=F_{\rm cl}(w_d)$; it acts on coordinate rows by right multiplication.

\begin{lemma}[The closed Frobenius on the marked classes]\label{lem:marked}
There is a nonzero $\vartheta_p\in\Z_p$, the same for $d=2,4,6$, such that
\[
  \mathsf H\,F_{{\rm cl},d}=p^2\varepsilon_d\vartheta_p^{-1}\,\mathsf J,\qquad
  \mathsf D\,F_{{\rm cl},d}=p\,\varepsilon_d\,\mathsf D,\qquad
  \mathsf J\,F_{{\rm cl},d}=\varepsilon_d\vartheta_p\, \mathsf H
\]
for each $d\in\{2,4,6\}$, with $p\ne13$ when $d=4$.
\end{lemma}
\begin{proof}
\emph{Step 1: the mixed class.} The hypotheses of Lemma~\ref{lem:one-step-cm} hold at $\tau_d$ with $\phi=\phi_\varrho$: the numbers $\tau_d$ and $\varrho$ lie in $\Q(\sqrt{-7})$ or $\Q(\sqrt{105})$, both unramified at $p>7$, and $\bar w_d$ is a double Hasse root by Lemma~\ref{lem:aux} and Section~\ref{sec:blocks}. By \eqref{eq:markedD} the row $(8,A_d,0)$ spans the mixed line, so it is an eigenrow of $F_{{\rm cl},d}$ with eigenvalue $\pm p$. Its entry of index one, $A_d$, is a unit, because $A_2=21$, $A_4=65$ and $A_6=63$. Step~2 of the proof of Proposition~\ref{prop:eigenweight} therefore applies and shows that the eigenvalue is $\chi_{\rm H}\,p=\varepsilon_d\,p$.

\emph{Step 2: the interchange.} Let $\Xi$ be the crystalline map of the proof of Lemma~\ref{lem:one-step-cm}, from the cohomology of the conjugate fibre at $\tau_d^{\flat}$ to that of the fibre at $\tau_d$. The classes $\eta_1,\eta_2$ have eigenvalues $\varrho,1-\varrho$ for $\phi_\varrho^*$. Their conjugates $\eta_1^{\flat},\eta_2^{\flat}$ on the conjugate fibre have eigenvalues $\varrho^{\flat}=1-\varrho$ and $(1-\varrho)^{\flat}=\varrho$ for $(\phi_\varrho^{\flat})^*$, because $p$ is inert in $\Q(\sqrt{-7})$. Since $\phi_\varrho^*\Xi=\Xi(\phi_\varrho^{\flat})^*$, the class $\Xi\eta_1^{\flat}$ is a multiple $\mathsf c_1\eta_2$ of $\eta_2$ and $\Xi\eta_2^{\flat}$ is a multiple $\mathsf c_2\eta_1$ of $\eta_1$, with $\mathsf c_1\mathsf c_2\ne0$. The symmetric square of $\Xi$ therefore sends the conjugates of $\mathsf H,\mathsf D,\mathsf J$ to $\mathsf c_1^2\mathsf J$, $\mathsf c_1\mathsf c_2\mathsf D$, $\mathsf c_2^2\mathsf H$. By Step~3 of the proof of Lemma~\ref{lem:one-step-cm}, right multiplication by $F_{{\rm cl},d}$ is a scalar multiple of the inverse of this symmetric square, and the conjugate classes have the same coordinate rows as $\mathsf H,\mathsf D,\mathsf J$. Thus right multiplication by $F_{{\rm cl},d}$ sends $\mathsf J$, $\mathsf D$, $\mathsf H$ to the same scalar times $\mathsf c_1^{-2}\mathsf H$, $(\mathsf c_1\mathsf c_2)^{-1}\mathsf D$, $\mathsf c_2^{-2}\mathsf J$. By Step~1 the scalar is $p\,\varepsilon_d\,\mathsf c_1\mathsf c_2$, and therefore
\[
 \mathsf J\,F_{{\rm cl},d}=\frac{\mathsf c_2}{\mathsf c_1}\,p\,\varepsilon_d\,\mathsf H,\qquad
 \mathsf H\,F_{{\rm cl},d}=\frac{\mathsf c_1}{\mathsf c_2}\,p\,\varepsilon_d\,\mathsf J .
\]
The scalar relating the digit matrix and the geometric Frobenius has disappeared on dividing by the mixed eigenvalue. Put $\vartheta_{p,d}=p\,\mathsf c_2/\mathsf c_1$; then the three formulas of the lemma hold with $\vartheta_{p,d}$ in place of $\vartheta_p$. As $F_{{\rm cl},d}$, $\mathsf H$ and $\mathsf J$ have entries in $\Q_p$, the number $\vartheta_{p,d}$ lies in $\Q_p^\times$.

\emph{Step 3: independence of $d$.} Take two of the three short models, with coefficients $(\mathsf P_i,\mathsf Q_i)$ and $(\mathsf P_j,\mathsf Q_j)$. Set $\mathfrak a=(\mathsf Q_j/\mathsf P_j)/(\mathsf Q_i/\mathsf P_i)$. The equality $\mathsf Q_j^2/\mathsf P_j^3=\mathsf Q_i^2/\mathsf P_i^3$ gives $\mathfrak a^2=\mathsf P_j/\mathsf P_i$ and $\mathfrak a^3=\mathsf Q_j/\mathsf Q_i$. Choose $\mathfrak b$ with $\mathfrak b^2=\mathfrak a$ in an unramified extension, which is possible since $\mathfrak a$ is a unit and $p$ is odd. The isomorphism $(\xi_i,Y_i)\mapsto(\mathfrak b^2 \xi_i,\mathfrak b^3 Y_i)$ then carries the first curve to the second and extends to the smooth models. Its pullback sends $\eta_{1,j}$ to $\mathfrak b^{-1}\eta_{1,i}$ and $\eta_{2,j}$ to $\mathfrak b^{-1}\eta_{2,i}$, because $\mathfrak k_j=\mathfrak a\, \mathfrak k_i=\mathfrak b^2 \mathfrak k_i$; here the second index names the model. Thus it multiplies the three marked classes by the common factor $\mathfrak b^{-2}$, and its conjugate multiplies the three conjugate classes by the common factor $(\mathfrak b^{\flat})^{-2}$. The crystalline maps $\Xi$ of the two fibres commute with the reductions of the isomorphism and of its conjugate, by the functoriality used in Step~2 of the proof of Lemma~\ref{lem:one-step-cm}. Their symmetric squares, written in the marked classes, therefore differ by the scalar $(\mathfrak b/\mathfrak b^{\flat})^2$, and the ratio $\mathsf c_2/\mathsf c_1$ is the same for both fibres. Hence $\vartheta_{p,d}$ does not depend on $d$; call it $\vartheta_p$.

\emph{Step 4: integrality.} The matrix $\Fr(w_d)$ has entries in $\Z_p$, because the remainder map has norm at most one, and $\mathcal P(w_d^p,w_d)\in I+p\,\mathrm M_3(\Z_p)$ by the Taylor expansion in the proof of Lemma~\ref{lem:firstcol} below. So $F_{{\rm cl},d}$ is integral. By \eqref{eq:cyc-marked} the rows $\mathsf H,\mathsf D,\mathsf J$ form a basis of $\Z_p^3$. Hence $\mathsf JF_{{\rm cl},d}=\varepsilon_d\vartheta_p\mathsf H$ is integral, and $\vartheta_p\in\Z_p$.
\end{proof}

\subsection{Extracting the second moments at inert primes}\label{subsec:inert-eval}
The literal moments are the entries of index zero of the rows of the closed Frobenius matrix, up to an error of order $p^2$ (Lemma~\ref{lem:firstcol}). Inserting the marked form of the matrix gives the linear and quadratic moments in terms of the single unknown $\vartheta_p$, and the auxiliary signature determines $\vartheta_p$ through $R_7(p)$ (Proposition~\ref{prop:inertmom}).

For a row $v=(v_0,v_1,v_2)$ write $\operatorname{pr}_0(v)=v_0$; for a class it is the coordinate on $\mathbf e_0$ in the cyclic basis. By \eqref{eq:cyc-marked}, $\operatorname{pr}_0(\mathsf H)=1$ and $\operatorname{pr}_0(\mathsf D)=-\mathfrak l_d/\mathfrak m_d$.

\begin{lemma}[The column of index zero]\label{lem:firstcol}
Let $d\in\{2,4,6\}$, with $p\ne13$ when $d=4$. For $0\le j\le2$,
\[
 S_{d,j}\equiv \operatorname{pr}_0(\mathbf e_j\,F_{{\rm cl},d})\pmod{p^2},
\]
where $\mathbf e_j$ stands for the $j$th unit row.
\end{lemma}
\begin{proof}
Put $w=w_d$. Since $\Phi_r(0)=g_r$, the definition \eqref{eq:transfer} gives $S_{d,j}=(T_{w}x^j)(0)$. By the coefficient bounds at the beginning of Section~\ref{sec:finite}, the coefficients of $T_{w}x^j$ in degrees at least three are in $p^3\Z_p$, and its quadratic coefficient is in $p^2\Z_p$. Row $j$ of $\Fr(w)$ is the remainder $\mathcal R_{w^p}(T_wx^j)$. As the remainder map fixes polynomials of degree less than three and has norm at most one, this row differs from the coefficient row of the quadratic truncation of $T_wx^j$ by a row in $p^3\Z_p^3$. Hence the entry $\Fr(w)_{j0}$ is congruent to $S_{d,j}$ modulo $p^3$ and the entry $\Fr(w)_{j2}$ lies in $p^2\Z_p$.

Now $\delta=w^p-w$ lies in $p\Z_p$ by Fermat's theorem, and
\[
 \mathcal P(w^p,w)=I+\frac{\delta}{w}A(Nw)+p^2\,\mathrm M_3(\Z_p).
\]
Indeed the entries of $A(Nt)$ are integral power series in $t-w$ on the residue disc, because $1-Nw$ is a unit; differentiating $\theta_t\mathcal P=A(Nt)\mathcal P$ repeatedly shows that the $n$th derivative of $\mathcal P(t,w)$ in $t$ at $t=w$ is an integral matrix, equal to $A(Nw)/w$ for $n=1$, whereas $v_p(\delta^n/n!)\ge n-v_p(n!)\ge2$ for $n\ge2$. The column of index zero of the companion matrix $A(Nw)$ is $(0,0,A_{2,0}(Nw))^{\mathsf t}$. Hence
\[
 (\Fr(w)\mathcal P(w^p,w))_{j0}\equiv\Fr(w)_{j0}+\Fr(w)_{j2}\,\frac{\delta}{w}\,A_{2,0}(Nw)\equiv\Fr(w)_{j0}\pmod{p^2},
\]
which proves the lemma.
\end{proof}

\begin{proposition}[The inert moments]\label{prop:inertmom}
Let $p>7$ with $p\bmod7\in\{3,5,6\}$, and let $d\in\{2,4,6\}$, with $p\ne13$ when $d=4$. Modulo $p^2$,
\begin{equation}\label{eq:inert-general}
 S_{d,0}\equiv0,\qquad
 \varepsilon_dS_{d,1}\equiv -2\mathfrak l_d\, p,\qquad
 \varepsilon_dS_{d,2}\equiv 2\mathfrak m_d^2 \vartheta_p-(4\mathfrak l_d^2+2G_{1,d}\mathfrak l_d)p ,
\end{equation}
and
\begin{equation}\label{eq:Lambda}
 \vartheta_p\equiv112R_7(p)+128p\pmod{p^2}.
\end{equation}
Consequently the four inert entries of \eqref{eq:inert-table} hold.
\end{proposition}
\begin{proof}
\emph{The three moments.} By Proposition~\ref{prop:matrix}, $S_{d,0}=H_p(w_d)\in p^2\Z_p$. By Lemma~\ref{lem:firstcol}, this says $\operatorname{pr}_0(\mathsf HF_{{\rm cl},d})\equiv0\pmod{p^2}$. Apply $\operatorname{pr}_0(\,\cdot\,F_{{\rm cl},d})$ to the expansions \eqref{eq:cyc-marked} of $\mathbf e_1,\mathbf e_2$ and use Lemma~\ref{lem:marked}. In $\mathbf e_1$ the term $2\mathfrak l_d\mathsf H$ contributes a multiple of $p^2$ and the term $2\mathfrak m_d\mathsf D$ contributes $2\mathfrak m_d\cdot p\varepsilon_d\cdot(-\mathfrak l_d/\mathfrak m_d)$. In $\mathbf e_2$ the term in $\mathsf H$ contributes a multiple of $p^2$, the term in $\mathsf D$ contributes $(4\mathfrak l_d\mathfrak m_d+2G_{1,d}\mathfrak m_d)\cdot p\varepsilon_d\cdot(-\mathfrak l_d/\mathfrak m_d)$, and the term $2\mathfrak m_d^2\mathsf J$ contributes $2\mathfrak m_d^2\varepsilon_d\vartheta_p\operatorname{pr}_0(\mathsf H)=2\mathfrak m_d^2\varepsilon_d\vartheta_p$. Multiplying by $\varepsilon_d=\varepsilon_d^{-1}$ gives \eqref{eq:inert-general}.

\emph{The value of $\vartheta_p$.} For $d=2$ the summand is $\mathsf s_{2,k}=\binom{2k}k^3$. For $(p-1)/2<k\le p-2$ it is divisible by $p^3$, while $k+1$ is a unit, so $\Omega_2\equiv R_7(p)\pmod{p^3}$. The row $d=2$ of the table in Section~\ref{subsec:findiff}, that is \eqref{eq:allmom2} with $z_2=64$ and $\sigma_2=1/4$, reads $63S_{2,2}\equiv-16S_{2,0}-32S_{2,1}+8\Omega_2$, hence
\[
 8R_7(p)\equiv 63S_{2,2}+32S_{2,1}+16S_{2,0}\pmod{p^2}.
\]
In this signature $\varepsilon_2=1$, $\mathfrak l_2=-4/21$, $\mathfrak m_2=1/42$ and $G_{1,2}=-32/63$, so \eqref{eq:inert-general} gives $S_{2,0}\equiv0$, $S_{2,1}\equiv8p/21$ and
\[
 S_{2,2}\equiv \frac{\vartheta_p}{882}-\Big(\frac{64}{441}+\frac{256}{1323}\Big)p=\frac{\vartheta_p}{882}-\frac{64}{189}\,p .
\]
Substitution gives $8R_7(p)\equiv \vartheta_p/14-64p/3+256p/21=\vartheta_p/14-64p/7$, which is \eqref{eq:Lambda}.

\emph{The quadratic moments.} For $d=4$ one has $2\mathfrak m_4^2=9/8450$ and $4\mathfrak l_4^2+2G_{1,4}\mathfrak l_4=64/4225+1024/274625=5184/274625$; for $d=6$ one has $2\mathfrak m_6^2=25/31752$ and $4\mathfrak l_6^2+2G_{1,6}\mathfrak l_6=64/3969+256/11907=64/1701$. Inserting \eqref{eq:Lambda} in \eqref{eq:inert-general} gives
\[
\begin{aligned}
 \varepsilon_4S_{4,2}
  &\equiv \tfrac{9}{8450}(112R_7(p)+128p)-\tfrac{5184}{274625}p
  =\tfrac{504}{4225}R_7(p)+\tfrac{32256}{274625}p,\\
 \varepsilon_6S_{6,2}
  &\equiv \tfrac{25}{31752}(112R_7(p)+128p)-\tfrac{64}{1701}p
  =\tfrac{50}{567}R_7(p)+\tfrac{752}{11907}p
   \pmod {p^2}.
\end{aligned}
\]
Since $\varepsilon_4=-1$, $\psi_4=1$ and $\varepsilon_6=\psi_6$, these are the entries $j=2$ of \eqref{eq:inert-table}.

\emph{The cubic moments.} By \eqref{eq:allmom3}, which holds equally for the raw moments,
\[
 S_{d,3}\equiv\frac{z_d}{1-z_d}\left(\tfrac32 S_{d,2}+
        (\tfrac12+\sigma_d)S_{d,1}+\tfrac{\sigma_d}{2}S_{d,0}\right)\pmod{p^3}.
\]
Use $S_{d,0}\equiv0\pmod{p^2}$ and the values just obtained. For $d=4$ the coefficient $\tfrac12+\sigma_4$ is $11/16$ and $z_4/(1-z_4)=-256/4225$; for $d=6$ these numbers are $23/36$ and $-64/189$. By \eqref{eq:inert-general}, $S_{4,1}\equiv-8p/65$ and $\varepsilon_6 S_{6,1}\equiv8p/63\pmod{p^2}$. The two substitutions into the cubic formula are, in order,
\[
\begin{aligned}
 S_{4,3}&\equiv-\frac{256}{4225}
 \left[\frac32\left(-\frac{504R_7(p)}{4225}-\frac{32256p}{65^3}\right)
                 -\frac{11}{16}\cdot\frac{8p}{65}\right],\\
 \varepsilon_6S_{6,3}&\equiv-\frac{64}{189}
 \left[\frac32\left(\frac{50R_7(p)}{567}+\frac{752p}{11907}\right)
                 +\frac{23}{36}\cdot\frac{8p}{63}\right].
\end{aligned}
\]
Collecting the coefficients of $R_7(p)$ and $p$ gives, modulo $p^2$,
\[
\begin{aligned}
 S_{4,3}&\equiv
 \tfrac{193536}{65^4}R_7(p)+\tfrac{18335104}{65^5}p,\\
 \varepsilon_6 S_{6,3}&\equiv
 -\tfrac{1600}{35721}R_7(p)-\tfrac{44672}{750141}p .
\end{aligned}
\]
For instance, in the first line the coefficient of $R_7(p)$ is $\tfrac{256}{4225}\cdot\tfrac32\cdot\tfrac{504}{4225}=\tfrac{193536}{65^4}$ and that of $p$ is $\tfrac{256}{4225}\big(\tfrac{48384}{65^3}+\tfrac{11}{130}\big)=\tfrac{256}{4225}\cdot\tfrac{143243}{2\cdot65^3}=\tfrac{18335104}{65^5}$. Since $M_{4,j}=S_{4,j}$ and $M_{6,j}=\varepsilon_6 S_{6,j}$ at inert primes, these are the entries $j=3$ of \eqref{eq:inert-table}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:all-sun}]
The affine clauses are \eqref{eq:two-cm}, proved in Section~\ref{sec:cm} at all primes of the two domains. The quadratic and cubic clauses at split primes are \eqref{eq:split-table}, proved in Section~\ref{ssec:splitmom}, and those at inert primes are \eqref{eq:inert-table}, proved in Proposition~\ref{prop:inertmom}. By Section~\ref{subsec:sun-statements} these are exactly the clauses of \cite[Conjectures 2.23 and 2.24]{Sun}. All displayed denominators in the moment tables are units on the corresponding original prime domains.
\end{proof}

\subsection{Consecutive heights at split primes}\label{subsec:splitstep}
The congruence for a single step is now extended to every prime in the two
original domains, including $p\equiv1,2,4\pmod7$. At these primes $\bar w_d$ is not a double Hasse root, so
the normalized operator $C$ does not preserve the lattice $\B$.
The proof works with the integral operator $T_\omega$ and isolates the
particular affine weight.

\begin{proposition}\label{prop:splitstep}
Let $d=4$ or $6$. For every prime $p>7$ in the domain of the corresponding
clause of \cite[Conjectures 2.23 and 2.24]{Sun}, put
$f(x)=A_d x+8$ and $w=w_d$. Then $B_a(m)\in\Z_p$ for every $a,m\ge0$ and
\[
 B_{a+1}(m)-\chi_d B_a(m)\in p^{2a+2}\Z_p .
\]
\end{proposition}
\begin{proof}
At inert primes this is \eqref{eq:step-cm}, proved in Section~\ref{sec:cm}. Let $p$ be a split prime. The numbers $1-z_4=(65/63)^2$ and $1-z_6=189/125$ are units, so $w$ is regular, and the results of Sections~\ref{sec:frob} and~\ref{sec:cm} that concern regular points apply: the construction of $\Fr$, the transport matrices $\mathcal P$, and the first assertion of Lemma~\ref{lem:one-step-cm}, whose hypotheses hold as in Step~1 of the proof of Lemma~\ref{lem:marked}.

\emph{Step 1: the eigenvalue is $p$ times a sixth root of unity.} By \eqref{eq:marked} and Lemma~\ref{lem:one-step-cm}, the row $(8,A_d,0)$ is an eigenrow of $F_{{\rm cl},d}$ with an eigenvalue $\gamma\in\Q_p^\times$. By the proof of that lemma, right multiplication by $F_{{\rm cl},d}$ is a scalar multiple of the inverse of the symmetric square of a map $\Xi$ which sends the unordered pair of lines spanned by the conjugates of $\eta_1,\eta_2$ to the pair spanned by $\eta_1,\eta_2$. Hence in the basis $\mathsf H,\mathsf D,\mathsf J$ of Section~\ref{subsec:three-marks}, whose transition \eqref{eq:cyc-marked} to the cyclic basis is the same at the two conjugate points, the matrix $F_{{\rm cl},d}$ is a scalar $\varpi_0$ times the symmetric square of a diagonal or antidiagonal $2\times2$ matrix with nonzero entries $\varpi_1,\varpi_2$. The symmetric square of $\operatorname{diag}(\varpi_1,\varpi_2)$ is $\operatorname{diag}(\varpi_1^2,\varpi_1\varpi_2,\varpi_2^2)$, with determinant $(\varpi_1\varpi_2)^3$; that of the antidiagonal matrix multiplies $\mathsf D$ by $\varpi_1\varpi_2$ and interchanges $\mathsf H$ and $\mathsf J$ with the factors $\varpi_1^2,\varpi_2^2$, so its determinant is $-(\varpi_1\varpi_2)^3$. In either case $\gamma=\varpi_0\varpi_1\varpi_2$ and $\det F_{{\rm cl},d}=\pm\gamma^3$. By Step~4 of the proof of Lemma~\ref{lem:one-step-cm}, $F_{{\rm cl},d}$ is conjugate to
$\Fr(\omega)$, and \eqref{eq:det} at the fixed point $\omega^p=\omega$ gives
$(\det\Fr(\omega))^2=p^6$. Consequently $\gamma^6=p^6$, and $\gamma=p\,\varepsilon$ for a sixth root of unity
$\varepsilon\in\Z_p^\times$.

\emph{Step 2: divisibility by $p^3$.} Put $\widetilde f=U_{w/\omega}f$. Step~1 of the proof of
Proposition~\ref{prop:eigenweight}, which uses only that $w$ is regular, gives $\mathcal R_\omega(\widetilde f)=(8,A_d,0)\mathcal P(w,\omega)$, and this is an
eigenrow of $\Fr(\omega)$ with eigenvalue $\gamma$, because $F_{{\rm cl},d}=\mathcal P(w,\omega)\Fr(\omega)\mathcal P(\omega,w)$. Put
\[
 \mathcal Z=(T_\omega-\gamma)\widetilde f .
\]
By \eqref{eq:row}, $\mathcal R_\omega(T_\omega \widetilde f)=\mathcal R_\omega(\widetilde f)\Fr(\omega)=\gamma \mathcal R_\omega(\widetilde f)$, so $\mathcal R_\omega(\mathcal Z)=0$. The coefficients of $T_\omega \widetilde f$ in degrees $j\ge3$ lie in $p^3\Z_p$, by the bounds at the beginning of Section~\ref{sec:finite}. For $j\ge3$ the coefficient of $x^j$ in $\widetilde f$ is
$8(\log(w/\omega))^j/j!+A_d (\log(w/\omega))^{j-1}/(j-1)!$, which lies in $p^2\Z_p$ as in the proof of Lemma~\ref{lem:structure}(4). As $p\mid \gamma$, every coefficient of $\mathcal Z$
in degrees at least three belongs to $p^3\Z_p$.
Write $\mathcal Z=\mathcal Z_{<3}+\mathcal Z_{\ge3}$ for the splitting of $\mathcal Z$ into its terms of degree less than three and the rest. Since $\mathcal R_\omega$ fixes $\mathcal Z_{<3}$ and has norm at most one, $0=\mathcal R_\omega(\mathcal Z)$ gives that the coefficient row of $\mathcal Z_{<3}$ is $-\mathcal R_\omega(\mathcal Z_{\ge3})\in p^3\Z_p^3$. Thus $\mathcal Z\in p^3\A$ and $\mathcal R_\omega(\mathcal Z/p^3)=0$, that is, $\mathcal Z\in p^3 K_\omega\A$ by Proposition~\ref{prop:kernel}.

\emph{Step 3: the sign.} At $x=0$, the definition \eqref{eq:transfer} gives
\[
 (T_\omega \widetilde f)(0)=\sum_{n=0}^{p-1}g_n w^n f(n)=I_{1,0},
 \qquad \widetilde f(0)=8 .
\]
Since $\mathcal Z(0)\in p^3\Z_p$, it follows that $I_{1,0}\equiv8p\,\varepsilon\pmod{p^3}$.
The split evaluations in \cite[Theorems 4.10 and 5.6]{SunSplit} give
$I_{1,0}\equiv 8p\chi_d\pmod{p^2}$. Therefore
$\varepsilon\equiv\chi_d\pmod p$. The quotient $\varepsilon/\chi_d$ is a sixth root
of unity congruent to one modulo $p$. A sixth root of unity different from one annihilates the sum of its powers with exponents $0$ to $5$, whereas for a number congruent to one modulo $p$ this sum is congruent to $6\not\equiv0\pmod p$. Hence
$\varepsilon=\chi_d$ and $\gamma=p\chi_d$.

\emph{Step 4: all heights.} Write $\mathcal Z=p^3K_\omega[D_0Q]$ with $Q\in\A$. The conjugation in Proposition~\ref{prop:kernel} gives
$T_\omega^a \mathcal Z=p^{3a+3}K_\omega[D_0Q(p^ax)]\in p^{3a+3}\A$. The identity $I_{a,m}=g_m\omega^m(T_\omega^a\widetilde f)(m)$ of Section~\ref{sec:finite} holds for every unit lift $w$
without a double-root hypothesis, so
$B_a(m)=p^{-a}(T_\omega^a \widetilde f)(m)$ in $\Q_p$.
Thus
\[
 B_{a+1}(m)-\chi_d B_a(m)=p^{-a-1}\big(T_\omega^{a+1}\widetilde f-p\chi_dT_\omega^a \widetilde f\big)(m)=p^{-a-1}(T_\omega^a \mathcal Z)(m)
       \in p^{2a+2}\Z_p.
\]
Since $B_0(m)=\widetilde f(m)\in\Z_p$, induction on $a$ also gives the asserted integrality.
\end{proof}
\begin{remark}\label{rem:split-from-p2}
The proof uses the height-one evaluation at split primes only modulo $p^2$, in order to fix the sixth root of unity $\varepsilon$; Step~3 then returns $I_{1,0}\equiv8\chi_dp\pmod{p^3}$. Modulo $p^2$ the evaluation is also the ordinary case of \cite[Theorem~1]{Chisholm} for these two parameters. Hence the split case of \eqref{eq:two-cm} modulo $p^3$ can also be deduced by the present method from that congruence modulo $p^2$, without using \cite{SunSplit}.
\end{remark}

\begin{proof}[Completion of the proof of Theorem~\ref{th:cm-main}]
The congruence \eqref{eq:two-cm} was proved in Section~\ref{sec:cm} at inert primes, at split primes and for $d=4$, $p=13$. The integrality of $B_a(m)$ and the one-step law \eqref{eq:step-cm} follow from Proposition~\ref{prop:splitstep} at split primes, Proposition~\ref{prop:eigenweight} at the regular inert primes, and Theorem~\ref{th:quartic-thirteen} at the quartic parameter in $p=13$. Iterating \eqref{eq:step-cm} at $m=0$ modulo $p^2$ from $B_0(0)=8$ gives $B_a(0)\equiv8\chi_d^a\pmod{p^2}$, that is, $I_{a,0}\equiv8\chi_d^ap^a\pmod{p^{a+2}}$.
\end{proof}

\subsection{A numerical illustration and the excluded primes}\label{subsec:excluded}
One inert prime is worked out by hand, and the primes excluded from the two domains are examined directly at height one. These computations are not used in the proofs.

\paragraph{An inert specialization.}
At $p=17$ use the quartic row. The nine terms $\binom{2k}{k}^3/(k+1)$ in $R_7(17)$, for $k=0,\ldots,8$, have successive residues
\[
 1,4,72,266,107,276,281,237,19\pmod{289}.
\]
Their sum is $1263\equiv107\pmod{289}$. In the quadratic row of \eqref{eq:inert-table}, $65^2\equiv179$ and $65^3\equiv75\pmod{289}$, with inverses $155$ and $158$. The two summands reduce to $196$ and $272$, respectively. Their sum gives $M_{4,2}\equiv179\pmod{289}$, hence $M_{4,2}\equiv9\pmod{17}$. This also checks the arithmetic in the counterexample of Section~\ref{subsec:onestep}, where the same sum appears as $B_1(0)$ for the weight $17x^2$.

\paragraph{The excluded quartic prime.}
The original statement excludes $p=13$. The affine height-one sum there is evaluated directly in Section~\ref{sec:cm}. Extending the two moment formulas at this prime by their literal inert right sides fails even after combining the fractions. Since $\binom{2k}{k}/(k+1)$ is integral, $R_7(13)$ can be computed as an ordinary integer. Its seven summands give $R_7(13)=115436277$. Substitution into the two quartic entries of \eqref{eq:inert-table} gives respectively
\[
 -22376880792/1625,\qquad 8592722681728/6865625 .
\]
Their $13$-adic valuations are $-1$ and $-3$, whereas both literal moment sums are $13$-integral. At the other odd quartic exceptional prime with inert residue and unit summand base, $p=5$, one similarly finds $R_7(5)=1+4+72=77$. The literal quartic right sides reduce to $-107352/10985$ and $42412928/46411625$, with $5$-adic valuations $-1,-3$ respectively. Here too the original left sides are integral. The affine all-height law also holds at $p=13$ and $5$, by Theorems~\ref{th:quartic-thirteen} and~\ref{th:quartic-five}.

The remaining excluded primes can likewise be settled by direct arithmetic at height one. For this calculation extend $w_d,A_d$ by the same rational values and evaluate the finite sums over $\Q$. In the following table each numeric entry is the valuation of the left side minus the corresponding right side. An affine entry at least three and a moment entry at least two mean that the corresponding identity extends at its stated precision. A dash indicates that the original moment expression has no applicable substitution: $p=7$ is in neither residue branch, and $2$ has no representation $x_7^2+7y_7^2$ with $x_7,y_7\in\Z$.
\[
\begin{array}{c|r|r|rr}
 d&p&\text{affine}&j=2&j=3\\\hline
 4&2&5&-&-\\
 4&3&-5&-6&-6\\
 4&5&4&-1&-3\\
 4&7&-9&-&-\\
 4&13&3&-1&-3\\\hline
 6&2&6^{*}&-&-\\
 6&3&-3&-2&-6\\
 6&5&-9&1&1\\
 6&7&3&-&-
\end{array}
\]
The starred entry uses the Kronecker extension $(-15/2)=1$. For odd $p\mid 15$ the ordinary sextic character is zero, so its product with each rational raw moment is evaluated as zero. At $p=7$ the quartic character $\leg77$ is zero. To reproduce any entry, start with $\mathsf s_{d,0}=1$, form $\mathsf s_{d,k+1}$ by the exact rational recurrence of Section~\ref{subsec:findiff}, and sum $(A_d k+8)\mathsf s_{d,k}$ or $\psi_d k^j \mathsf s_{d,k}$ before taking the valuation. At $p=2$ the two affine left sides are $10000/1323$ and $1232/225$. Subtracting $16$ gives valuations $5$ and $6$, respectively. The remaining entries use at most thirteen terms and are reproduced by check~09 of the archive~\cite{Certificates}, which uses exact rational arithmetic. These computations concern height one.

\subsection{Arbitrary polynomial moments at height one}
The three initial moments determine every higher moment through the inhomogeneous Picard--Fuchs equation, at the precision of the corresponding branch.

Put $z=z_d$, $\sigma=\sigma_d$ and write $S_j=S_{d,j}$ for the raw moments. For $i\ge0$ apply $\theta^i$ to the truncated Picard--Fuchs equation
\[
 \big(\theta^3-z(\theta+1/2)(\theta+1/d)(\theta+1-1/d)\big)F_p
 =-p^3\rho_p z^p ,
\]
where $F_p$ and $\rho_p$ are defined in Section~\ref{sec:red}, and evaluate at $z=z_d$, where $(\theta^jF_p)(z_d)=S_j$. The term $z^p$ on the right becomes $p^i z^p$. On the left $\theta^i(zG)=z(\theta+1)^iG$ by induction on $i$. Expanding $(\theta+1/2)(\theta^2+\theta+\sigma)=\theta^3+\tfrac32\theta^2+(\tfrac12+\sigma)\theta+\tfrac\sigma2$ and $(\theta+1)^i$ by the binomial theorem, then isolating $S_{i+3}$, gives the triangular recursion
\[
\begin{aligned}
 (1-z)S_{i+3}\equiv{}&
 z\sum_{r=0}^{i-1}\binom ir S_{r+3}\\
 &+z\sum_{r=0}^i\binom ir
 \left(\tfrac32 S_{r+2}+(\tfrac12+\sigma)S_{r+1}+
 \tfrac \sigma2 S_r\right)\pmod{p^3}.
\end{aligned}
\]
The first sum is empty for $i=0$, and the case $i=0$ is \eqref{eq:allmom3}. For example $i=1$ gives $(1-z)S_4\equiv z(\tfrac52 S_3+(2+\sigma)S_2+(\tfrac12+\tfrac32 \sigma)S_1+\tfrac \sigma2 S_0)\pmod{p^3}$. As $1-z$ is a unit, each step requires only the preceding moments. The split initial data determine all moments modulo $p^3$; the inert initial data determine all moments modulo $p^2$ in terms of $R_7(p)$ and $p$. Taking linear combinations evaluates any polynomial weight with $p$-integral coefficients at that same precision.

\subsection{The three clauses of Sun's Conjecture 2.6}\label{subsec:648}
Conjecture~2.6 of \cite{Sun} concerns the quartic Ramanujan series at base $648$. Its two polynomial clauses follow from evaluations of Sun and of Sun and Ye by the telescoping of Section~\ref{subsec:findiff}. Its affine clause modulo $p^4$ carries an Euler-number term, which Z.-W.~Sun had conjectured at height one \cite[Conjecture~1.1, Eq.~(1.4)]{EulerSun} and later for every multiplier \cite[Conjecture~23, Eq.~(2.24)]{SunOpen2019}. Theorem~\ref{th:648} collects the results proved by the transfer method; Corollary~\ref{cor:648-euler} adds the evaluation that uses the companion manuscript \cite{BlocksCM}.

Here $d=4$, $w=1/648$, $z=Nw=32/81$ and $\sigma=3/16$. Write $g_k=(4k)!/(k!)^4$, $\mathsf s_k=g_k/648^k$, $S_j=\sum_{k=0}^{p-1}k^j\mathsf s_k$ (with $0^0=1$), $\Omega_{648}=\sum_{k=0}^{p-2}\mathsf s_k/(k+1)$ and $W(n)=\sum_{k=0}^{n-1}(7k+1)g_kw^k$. Thus $S_j$ and $\Omega_{648}$ are the raw moments and the sum $\Omega_d$ of \eqref{eq:moment-defs} for the present parameter, without a character.

\begin{theorem}\label{th:648}
Let $p>3$ be a prime, put $\chi=(-1)^{(p-1)/2}$ and
\[
 \mathfrak e_p(n)=\frac{648^{n-1}(W(pn)-\chi pW(n))}{(pn)^3g_n}\qquad(n\ge1).
\]
\begin{enumerate}
\item If $p>7$, the normalized blocks \eqref{eq:block} of $f(x)=7x+1$ at $w=1/648$ satisfy $B_a(m)\in\Z_p$ and $B_{a+1}(m)\equiv\chi B_a(m)\pmod{p^{2a+2}}$ for all $a,m\ge0$. In particular $W(p)\equiv\chi p\pmod{p^3}$.
\item If $p>7$, every $\mathfrak e_p(n)$ is $p$-integral and its residue modulo $p$ does not depend on $n$.
\item If $p\in\{5,7\}$, then $\mathfrak e_p(n)\equiv-5E_{p-3}/72\pmod p$ for every $n\ge1$.
\end{enumerate}
\end{theorem}
Part~(1) extends to every height and offset the affine clause of \cite[Conjecture~2.6]{Sun} at the precision $p^3$; its case $a=m=0$ at $p\equiv1\pmod4$ is \cite[Theorem~5.3]{SunSplit}. Part~(2) reduces \cite[Conjecture~23, Eq.~(2.24)]{SunOpen2019} at $p>7$ to its case $n=1$, which is \cite[Conjecture~1.1, Eq.~(1.4)]{EulerSun}. Part~(3) proves Eq.~(2.24) at the two smallest primes of its domain for every multiplier. Its proof follows below and in Appendix~\ref{app:648}.

\paragraph{The split moments.} Let $p>3$ with $p\equiv1\pmod4$, and write $p=x_4^2+4y_4^2$ with integers $x_4,y_4$; the integer $x_4$ is prime to $p$. Sun and Ye \cite[Theorem~1.7]{SunYeSplit} give $S_0\equiv4x_4^2-2p-p^2/(4x_4^2)\pmod{p^3}$, and Sun \cite[Theorem~5.3]{SunSplit} gives $7S_1+S_0\equiv p$ and $\Omega_{648}\equiv-40y_4^2/3+2p\pmod{p^3}$. Since $4y_4^2=p-x_4^2$, this gives
\[
 S_1\equiv-\frac{4x_4^2}7+\frac{3p}7+\frac{p^2}{28x_4^2},\qquad \Omega_{648}\equiv\frac{10x_4^2}3-\frac{4p}3\pmod{p^3}.
\]
The two telescopings \eqref{eq:allmom2}--\eqref{eq:allmom3} apply with $z/(1-z)=32/49$; their boundary terms vanish modulo $p^3$ because $v_p(\mathsf s_{p-1})=\lfloor4(p-1)/p\rfloor=3$ for every $p>3$. As in Section~\ref{ssec:splitmom}, record each quantity by its row of coefficients on the three monomials $x_4^2$, $p$, $p^2/x_4^2$, and write $[\,\cdot\,]$ for that row; thus $[S_0]=(4,-2,-\tfrac14)$, $[S_1]=(-\tfrac47,\tfrac37,\tfrac1{28})$ and $[\Omega_{648}]=(\tfrac{10}3,-\tfrac43,0)$. Then
\begin{align*}
 [S_2]&=\tfrac{32}{49}\left(\tfrac3{16}[S_0]+\tfrac12[S_1]-\tfrac3{32}[\Omega_{648}]\right)
       =\left(\tfrac{34}{343},-\tfrac8{343},-\tfrac{13}{686}\right),\\
 [S_3]&=\tfrac{32}{49}\left(\tfrac3{32}[S_0]+\tfrac{11}{16}[S_1]+\tfrac32[S_2]\right)
       =\left(\tfrac{1436}{16807},\tfrac{792}{16807},-\tfrac{1199}{67228}\right).
\end{align*}
For instance, the first entry of $[S_2]$ is $\tfrac{32}{49}\big(\tfrac34-\tfrac27-\tfrac5{16}\big)=\tfrac{32}{49}\cdot\tfrac{17}{112}=\tfrac{34}{343}$. These rows are the two split polynomial clauses of \cite[Conjecture~2.6]{Sun} modulo $p^3$, including $p=5$.

\paragraph{The inert moments.} Put $R_1(p)=(2p+2-2^{p-1})\binom{(p-1)/2}{\lfloor p/4\rfloor}^2$. For $p\equiv3\pmod4$, $p>3$, $p\ne7$, Sun's Theorem~3.9 in \cite{SunForms} explicitly gives
\[
 S_2\equiv\tfrac9{98}R_1(p)-\tfrac9{343}p,\qquad
 S_3\equiv\tfrac{216}{2401}R_1(p)-\tfrac{1510}{16807}p\pmod{p^2}.
\]
This is the full precision in the two inert polynomial clauses.

\paragraph{The affine block at every regular prime.}
Take $p>7$ and $f(x)=7x+1$. The point $\tau=8/9$ satisfies $4\tau(1-\tau)=32/81=z$. In the notation of Section~\ref{subsec:cm-lines}, the quartic cubic $X(X^2+X+\tau/4)$ has $\mathsf P=\tau/4-1/3$ and $\mathsf Q=2/27-\tau/12$, so at $\tau=8/9$ the short model is $Y^2=\xi^3-\xi/9$, with $\mathsf P=-1/9$ and $\mathsf Q=0$. Fix $i$ with $i^2=-1$. The automorphism
\[
 \phi_i:(\xi,Y)\longmapsto(-\xi,iY)
\]
satisfies $\phi_i^*[\eta]=i[\eta]$ and $\phi_i^*[\xi\eta]=-i[\xi\eta]$, because $\dd(-\xi)/(iY)=i\,\dd\xi/Y$. Its two eigenlines are spanned by $[\eta]$ and $[\xi\eta]$. The formulas of Section~\ref{subsec:cm-lines} for the derivative of the invariant differential, with $\partial_\tau\mathsf P=1/4$, $\partial_\tau\mathsf Q=-1/12$ and $\Delta_0=4\mathsf P^3=-4/729$, give
\[
 \mathfrak u=\frac{-2\mathsf P^2\partial_\tau\mathsf P}{2\Delta_0}=\frac9{16},\qquad
 \mathfrak v=\frac{-6\mathsf P\partial_\tau\mathsf Q}{2\Delta_0}=\frac{81}{16},\qquad
 \frac{\tau(1-\tau)}{1-2\tau}=-\frac8{63},
\]
hence $\mathfrak u_\theta=-1/14$ and $\mathfrak v_\theta=-9/14$. Therefore
\[
 (1+7\nabla_{\theta_z})[\eta]^2=[\eta]^2+14[\eta]\nabla_{\theta_z}[\eta]
 =(1+14\mathfrak u_\theta)[\eta]^2+14\mathfrak v_\theta[\eta][\xi\eta]=-9\,[\eta][\xi\eta],
\]
so the row $(1,7,0)$ spans the mixed line of $\phi_i^*$. The curve and $\phi_i$ are defined over $\Q(i)$, which is unramified at $p$, and $z$ and $1-z=(7/9)^2$ are units for $p>7$. Lemma~\ref{lem:one-step-cm} therefore gives $(1,7,0)F_{\rm cl}(w)=\gamma(1,7,0)$ with $\gamma\in\Q_p^\times$, and the last assertion of Lemma~\ref{lem:over}, applied to the row $(1,7,0)$, gives $\gamma\in\{p,-p\}$. Steps~2 and~4 of the proof of Proposition~\ref{prop:splitstep} use only that $w$ is regular and that the row of the weight is an eigenrow of $F_{\rm cl}(w)$ with eigenvalue in $p\Z_p$. Applied to $f=7x+1$, for which $\widetilde f(0)=1$, they give $(T_\omega-\gamma)\widetilde f\in p^3K_\omega\A$ and
\[
 I_{1,0}\equiv\gamma\pmod{p^3},\qquad
 B_{a+1}(m)\equiv(\gamma/p)B_a(m)\pmod{p^{2a+2}}\quad(a,m\ge0).
\]
At $p\equiv1\pmod4$ the congruence $7S_1+S_0\equiv p\pmod{p^3}$ of \cite[Theorem~5.3]{SunSplit} cited above reads $I_{1,0}\equiv p$ and fixes $\gamma=p$. At $p\equiv3\pmod4$, the residue $\bar w$ is a double Hasse root by the first row of the table preceding Corollary~\ref{cor:sun}, and Step~2 of the proof of Proposition~\ref{prop:eigenweight} gives $\gamma=\chi_{\rm H}\,p=-p\leg{1-z}{p}=-p$, since $1-z=(7/9)^2$. Thus $\gamma=\chi p$ with $\chi=(-1)^{(p-1)/2}$ at every $p>7$, and Step~4 of the proof of Proposition~\ref{prop:splitstep} gives the integrality of $B_a(m)$. This proves Theorem~\ref{th:648}(1).

\paragraph{The fourth power in the affine clause.}
At $p>7$ put $\widetilde f=U_{w/\omega}f$, and write $(T_\omega-\gamma)\widetilde f=p^3 K_\omega[D_0Q_{648}]$ using the construction just cited. At zero, $K_\omega[D_0Q_{648}](0)=-N\omega(\sigma/2)D_0(1)Q_{648}(1)$. Since $N\omega\equiv z\bmod p$, $D_0(1)\equiv1\bmod p$ and $z\sigma/2=1/27$,
\[
 (I_{1,0}-\gamma)/p^3\equiv -Q_{648}(1)/27\pmod p .
\]
The Euler numbers are defined by $2/(e^t+e^{-t})=\sum_{n\ge0}E_n t^n/n!$. Since $745/447=5/3$, the remaining claim for $p>7$, $p\ne149$, is precisely
\[
 Q_{648}(1)\equiv45E_{p-3}\pmod p .
\]
We evaluate this residue below. For the two smaller primes in Sun's affine domain, direct summation gives $I_{1,0}\equiv5\bmod625$ at $p=5$ and $I_{1,0}\equiv336\bmod2401$ at $p=7$, agreeing with $E_2=-1$ and $E_4=5$ in the conjecture. The exclusion of $149$ comes from the unsimplified denominator in Sun's statement.

\paragraph{A single multiplier determines every multiplier at this precision.}
In Z.-W.~Sun's formulation \cite[Conjecture~1.1, Eq.~(1.4)]{EulerSun} the height-one Euler term has coefficient $-5/3$ for all $p>3$. For the rest of this paragraph let $p>7$; it proves Theorem~\ref{th:648}(2), namely that $\mathfrak e_p(n)$ is $p$-integral and that its residue modulo $p$ does not depend on $n$.

Indeed $Q_{648}$ reduces to a constant. To see this, apply the small-precision coefficient bound in the proof of Corollary~\ref{cor:short} at $s=4$.
The transfer of $\widetilde f$ has degree at most three modulo $p^4$.
The same holds for $p\widetilde f$: in degree $j\ge4$ the exponential has index at least $j-1\ge3$, so the valuation is at least $1+(j-1)-v_p((j-1)!)\ge4$.
Dividing their difference by $p^3$ and reducing gives a polynomial of degree at most three equal to $K_{\bar w}\bar Q_{648}$.
Since $1-256\bar w\ne0$, the image of a nonzero polynomial has degree exactly three more than its degree. This proves the claim about $Q_{648}$.

In the digit expansion, the sum of $g_j\omega^j(T_\omega-\chi p)\widetilde f(j)$ for $0\le j<n$ equals $W(pn)-\chi pW(n)$. Insert $p^3K_\omega[D_0Q_{648}]$. Because
$(j+1)^3g_{j+1}=256(j+1/2)(j+1/4)(j+3/4)g_j$, the $K_\omega$ terms cancel in successive pairs after multiplication by $g_j\omega^j$. The initial endpoint is zero. The other endpoint gives the exact identity
\[
 \frac{648^{n-1}(W(pn)-\chi pW(n))}{(pn)^3g_n}
 =-\frac1{648}(648\omega)^nD_0(n)Q_{648}(n).
\]
This calculation takes the quotient in $\Q_p$ before reduction and therefore includes $p\mid n g_n$. Since $648\omega\equiv D_0(n)\equiv1\bmod p$, the residue is $-Q_{648}(0)/648$ for every $n$. This proves Theorem~\ref{th:648}(2). At $n=1$ the value proposed in Eq.~(2.24) is $-5E_{p-3}/72$, exactly equivalent to $Q_{648}(0)\equiv45E_{p-3}$. Theorem~\ref{th:648}(3) is Proposition~\ref{prop:648-small}, proved in Appendix~\ref{app:648} without \cite{BlocksCM}.

\paragraph{Evaluation of the residue at $p>7$.}
Let $p>7$. In this paragraph $\omega$ and $D_0$ refer to the new parameter and ratio in signature $d=2$, while $Q_{648}$ retains its original meaning. Take $w=-1/8$, its Teichm\"uller representative $\omega$, and the weight $3x+1$. Here $N=64$, and $z=Nw=-8$ and $1-z=9$ are units. The point $\tau=2$ satisfies $4\tau(1-\tau)=-8$, and the translation $\xi=X-1$ turns the Legendre cubic $X(X-1)(X-2)$ into $\xi^3-\xi$, so that $\mathsf P=-1$, $\mathsf Q=0$, and the automorphism $\phi_i$ acts as in the quartic case. By the formulas for signature two in Section~\ref{subsec:three-marks}, $\partial_\tau\mathsf P=1-2(1+\tau)/3=-1$ and $\partial_\tau\mathsf Q=(1+2\tau)/3-2(1+\tau)^2/9=-1/3$ at $\tau=2$. With $\Delta_0=-4$ and $\tau(1-\tau)/(1-2\tau)=2/3$ the formulas of Section~\ref{subsec:cm-lines} give $\mathfrak u_\theta=\tfrac23\cdot(-\tfrac14)=-\tfrac16$ and $\mathfrak v_\theta=\tfrac23\cdot\tfrac14=\tfrac16$, and
\[
 (1+3\nabla_{\theta_z})[\eta]^2=(1+6\mathfrak u_\theta)[\eta]^2+6\mathfrak v_\theta[\eta][\xi\eta]=[\eta][\xi\eta].
\]
Thus the row $(1,3,0)$ spans the mixed line. The endomorphism is defined over the unramified field $\Q_p(i)$ and its eigenvalues $i,-i$ are distinct. Lemma~\ref{lem:one-step-cm} gives an eigenvalue $\gamma_{-8}$ of $F_{\rm cl}(w)$ on this row. Its second entry is $3\ne0$, so Lemma~\ref{lem:over} gives $\gamma_{-8}\in\{p,-p\}$. Put $\widetilde f=U_{w/\omega}(3x+1)$. Under the transport of Step~1 of Proposition~\ref{prop:eigenweight}, the eigenrow equation becomes
\[
 \mathcal R_\omega\big((T_\omega-\gamma_{-8})\widetilde f\big)
 =(1,3,0)\big(F_{\rm cl}(w)-\gamma_{-8}I\big)\mathcal P(w,\omega)=0.
\]
For $j\ge3$ the degree-$j$ coefficient of the transfer is divisible by $p^3$ by Corollary~\ref{cor:est} and the bound on $f(px+r)$ in Section~\ref{sec:finite}. The corresponding coefficient of $\gamma_{-8}\widetilde f$ has valuation at least $1+(j-1)-v_p((j-1)!)\ge3$. Hence modulo $p^3$ the difference is a polynomial of degree at most two. Since $\mathcal R_\omega$ fixes such polynomials and is integral, this polynomial is zero modulo $p^3$. Dividing by $p^3$ still leaves zero remainder in characteristic zero. Proposition~\ref{prop:kernel} now gives $(T_\omega-\gamma_{-8})\widetilde f\in p^3K_\omega\A$. Evaluating at $x=0$ and using $\omega^j\widetilde f(j)=w^j(3j+1)$ gives
\[
 \mathsf C_{-8}(p):=\sum_{j=0}^{p-1}(3j+1)\binom{2j}{j}^3(-8)^{-j}\equiv\gamma_{-8}\pmod{p^3}.
\]
Chen, Xie and He \cite{ChenXieHe} prove $\mathsf C_{-8}(p)\equiv\chi p+p^3E_{p-3}\pmod{p^4}$ for every prime $p>3$. In particular $\gamma_{-8}\equiv\chi p\pmod{p^2}$. The only candidates $p,-p$ differ by $2p$ of valuation one, so $\gamma_{-8}=\chi p$. Let $Q_{-8}\in\A$ be the series with
\[
 (T_\omega-\chi p)\widetilde f=p^3K_\omega[D_0Q_{-8}],
\]
which exists and is unique by Proposition~\ref{prop:kernel}. The construction of both $Q$'s and the two mixed-line computations preceding this point are independent of the companion manuscript. In particular, they can be used in the comparison of the two primitive traces in \cite[Theorem~11.2]{BlocksCM} without invoking the following corollary. For the next corollary we use the comparison theorem of the companion manuscript as an external result. It gives the exact equality $Q_{648}(0)=45Q_{-8}(0)$ in $\Z_p$ for every prime $p>7$ \cite[Theorem~11.2]{BlocksCM}. No other result from that manuscript enters the argument.

\begin{corollary}[Consequence of Theorem~11.2 of the companion manuscript]\label{cor:648-euler}
For every prime $p>7$, the comparison of \cite[Theorem~11.2]{BlocksCM} gives
\[
 Q_{648}(0)\equiv45E_{p-3}\pmod p.
\]
Together with Theorem~\ref{th:648}(3), this proves that \cite[Conjecture~1.1, Eq.~(1.4)]{EulerSun} holds for every prime $p>3$, the affine clause of \cite[Conjecture~2.6]{Sun} holds for every prime $p>3$ (for $p=149$ with the reduced coefficient $5/3$), and $\mathfrak e_p(n)\equiv-5E_{p-3}/72\pmod p$ for every prime $p>3$ and every $n\ge1$, as asserted in \cite[Conjecture~23, Eq.~(2.24)]{SunOpen2019}.
\end{corollary}
\begin{proof}
Apply the coefficient estimate in the proof of Corollary~\ref{cor:short} with $s=4<p-1$ to the central cube. It gives $[x^j]T_\omega\widetilde f\in p^4\Z_p$ for $j\ge4$. For the other term the lower bound $j-v_p((j-1)!)$ is at least $4$ when $j=4$ and is at least $j-(j-1)/(p-1)\ge4$ for $j\ge5$. Thus the reduction of $K_\omega[D_0Q_{-8}]$ has degree at most three. Since $\bar D_0=1$, a nonzero reduction of $Q_{-8}$ of degree $r$ with leading coefficient $c$ gives leading term $(1-N\bar w)cx^{r+3}=9cx^{r+3}$ in this image. The coefficient $9c$ is nonzero, hence $r=0$. Including the zero reduction, we have $Q_{-8}(1)\equiv Q_{-8}(0)\pmod p$.
Evaluating $(T_\omega-\chi p)\widetilde f=p^3K_\omega[D_0Q_{-8}]$ at $x=0$ gives $\mathsf C_{-8}(p)-\chi p=-p^3N\omega(\tfrac12)^3D_0(1)Q_{-8}(1)$, and $-N\omega(\tfrac12)^3\equiv-(-8)\tfrac18=1$, so $(\mathsf C_{-8}(p)-\chi p)/p^3\equiv Q_{-8}(0)\pmod p$.
By the congruence of Chen, Xie and He quoted above, $Q_{-8}(0)\equiv E_{p-3}\pmod p$.
Applying the exact identity of \cite[Theorem~11.2]{BlocksCM} to this congruence and the constant reduction of $Q_{648}$ proved above gives $Q_{648}(1)\equiv Q_{648}(0)\equiv45E_{p-3}\pmod p$.
Multiplying by $-p^3/27$ gives the coefficient $-5p^3/3$ in the
affine clause, which is \cite[Conjecture~1.1, Eq.~(1.4)]{EulerSun} at $p>7$ and, since $745/447=5/3$, the affine clause of \cite[Conjecture~2.6]{Sun}. At $p=5$ and $p=7$ both follow from the two direct sums recorded above. Multiplication by $-1/648$ instead gives $\mathfrak e_p(n)\equiv-5E_{p-3}/72\pmod p$ for every $p>7$ and $n\ge1$; Theorem~\ref{th:648}(3) covers $p=5,7$.
\end{proof}

\section*{Code and reproducibility}
The programs, input tables and recorded outputs for this paper and its
companion~\cite{BlocksCM} are available in the joint archive~\cite{Certificates}
at \doi{10.5281/zenodo.24996866}. The directory
\texttt{Paper\_I/supplement} contains the computations specific to this
article. The file \texttt{CHECKS.csv} at the root lists the commands by
number and identifies the corresponding results. The finite calculations
below check the stated examples and residues. The arguments for arbitrary
primes, heights and offsets are given in the proofs.

\smallskip\noindent\emph{Running the checks.}
From the extracted directory, run \verb|python verify.py --quick| for the
four checks using only the Python standard library. For the full suite use
Python~3.12 and install the versions of SymPy and mpmath specified in
\texttt{requirements.txt} with \verb|python -m pip install -r requirements.txt|.
Then \verb|python verify.py --extended| runs all 50 checks for the two
papers on a CPU. The program verifies the SHA-256 digests, runs each
command in a temporary copy and compares its output with the reference
transcript in \texttt{expected}. For example,
\verb|python verify.py --only 13 14 15 16| selects the exceptional primes.
The CUDA sources and their recorded outputs are included separately.
The CPU suite does not require a GPU.

\smallskip\noindent\emph{Digits and matrices.}
Check~10 verifies the factorization of Section~\ref{sec:digits} in
$1{,}344$ rational evaluations. In a separate experiment, Legendre sums
on the GPU and a grouping of the linear factors by reduced fractions on
the CPU gave the same valuations. There were six balanced exponent lists
per prime and 66 inputs for each digit, hence
$6\cdot66\cdot236=93{,}456$ comparisons, since the twelve odd primes
from 3 through 41 sum to 236.
Check~05 recomputes the four elliptic discriminants, the identities
in~\eqref{eq:ellcert}, the Gram relation
$\theta\Gamma+A^{\mathsf t}\Gamma+\Gamma A=0$, the symmetric-square
coefficients and the quadratic change of variable. It compares digit
matrices obtained from factorials with their prime powers removed and
from parameter jets. For $11\le p\le251$ there are $1{,}220$ pairs of a
double root and a signature, with $2{,}440$ nonstationary comparison
lifts. The high-precision tests include $p=11$, $h=13$, where some
differences of interpolation nodes are nonunits.

The CPU reconstruction agrees with all $39{,}330$ entries of the
$1{,}695$ matrices in the archived spectral calculation. For $p=11,13,17$
the four signatures give 16 regular double roots in total. Two lifts,
two offsets and the four heights $0,\ldots,3$ give
$16\cdot2\cdot2\cdot4=256$ choices for each of the weights $x$, $1$ and $7x+1$.
The CPU and CUDA evaluations of the resulting 768 block sums agree
and give 384 comparisons between heights two apart.

\smallskip\noindent\emph{Complex multiplication and moments.}
Checks~06--09 concern the degree-two isogeny, the marked classes,
the inert coefficients and the exceptional residues.
Checks~11 and~12 compare \eqref{eq:step-cm} with direct sums in 144
and 168 cases, respectively, including offsets with $p\mid g_m$.
For \eqref{eq:two-cm}, a CUDA kernel on an NVIDIA GeForce RTX~3050
evaluated the two sums modulo $p^3$ for the inert primes
$7<p\le100000$, omitting $p=13$ in the quartic case.
All $4{,}810$ quartic and $4{,}811$ sextic residues agree with the
formula. Check~36 independently recomputes 347 residues using factorial
units, including 17 primes above 2000, and evaluates 15 small cases
with ordinary integer factorials.

For the three moment weights in each signature, the second CUDA calculation
covers all $9{,}588$ primes $7<p\le100000$. Omitting the quartic row at
13 leaves $3(2\cdot9{,}588-1)=57{,}525$ comparisons. All agree.
The split calculation uses $p=x_7^2+7y_7^2$ and the inert calculation
evaluates the defining sum $R_7(p)$. Check~37 repeats $1{,}893$ of the
comparisons by factorial arithmetic. For base~648, check~38 recomputes
the height-one residues for all 781 primes $5\le p\le6000$.

\smallskip\noindent\emph{Ramified parameters and small primes.}
Checks~13 and~14 reproduce the transfer, quotient and remainder residues
in Theorems~\ref{th:quartic-thirteen} and~\ref{th:quartic-five} and
Corollary~\ref{cor:thirteen-excess}. Check~16 tests the block laws by
direct summation. The separate CUDA calculation of
$(65k+8)g_k(-3969)^{-k}$ uses $599{,}781$ terms modulo $13^{16}$ and
$84{,}375$ terms modulo $5^{25}$. It checks the first-digit polynomial
at 13 for $0\le a\le3$, $0\le m\le20$ (84 blocks) and the exact
valuation at 5 for $0\le a\le4$, $0\le m\le26$ (135 blocks).
The CPU calculation removes prime powers from the factorials. The GPU
combines the unit parts, prime powers and affine weight by Montgomery
multiplication.

Check~15 regenerates the certificate for Appendix~\ref{app:648} by
rational arithmetic. It checks the two identities of
Proposition~\ref{prop:648-small} for $1\le n\le25$ at $p=5$ and
$1\le n\le17$ at $p=7$, and verifies Eq.~(2.24) of
\cite[Conjecture~23]{SunOpen2019} directly for $1\le n\le12$ at both
primes.

\appendix
\section{Base \texorpdfstring{$648$}{648} at the primes \texorpdfstring{$5$}{5} and \texorpdfstring{$7$}{7}}\label{app:648}
Section~\ref{subsec:648} reduces Eq.~(2.24) of \cite[Conjecture~23]{SunOpen2019} at every prime $p>7$ to its case $n=1$. Its two remaining primes need separate arguments. At $5$ the parameter is regular, but the coefficient bounds of Section~\ref{sec:digits} were proved only for $p>7$. At $7$ the parameter is not regular, because $1-z=(7/9)^2$. Proposition~\ref{prop:648-small} below proves Eq.~(2.24) at both primes for every positive multiplier. The prime $5$ follows the regular argument of Proposition~\ref{prop:splitstep} with one extra digit, and the prime $7$ uses the division at a branch point of Proposition~\ref{prop:branch}. Neither uses the evaluation of the residue $Q_{648}(0)$ taken from \cite{BlocksCM} in Section~\ref{subsec:648}. Check~15 of the archive~\cite{Certificates} reproduces the residues below in exact rational arithmetic.

Throughout, $g_k=(4k)!/(k!)^4$, $N=256$, $w=1/648$, $z=Nw=32/81$, $f(x)=7x+1$, $\mathcal H(x)=(x+\tfrac14)(x+\tfrac12)(x+\tfrac34)$ and
\[
 W(n)=\sum_{k=0}^{n-1}(7k+1)\frac{g_k}{648^k}\qquad(n\ge1).
\]
For $p\in\{5,7\}$ the symbols $\Phi_r$, $T_t$, $K_t$, $\mathcal R_t$, $D_0$, $\Fr$, $\mathcal P$ and $F_{\rm cl}$ are defined by the formulas of Sections~\ref{sec:digits}--\ref{sec:frob} and~\ref{sec:cm}. The integers $1,24,2520,369600,63063000$ are $g_0,\ldots,g_4$.

\begin{proposition}\label{prop:648-small}
\begin{enumerate}
\item For every $n\ge1$ one has $W(5n)-5W(n)\in5^4n^3g_n\Z_5$.
\item There is $q_7\in\Z_7\langle x\rangle$ with $q_7-343\in7^4\Z_7\langle x\rangle$ such that $W(7n)+7W(n)=-n^3g_n256^{-n}q_7(n)$ for every $n\ge1$.
\end{enumerate}
Consequently Eq.~\textup{(2.24)} of \cite[Conjecture~23]{SunOpen2019} holds at $p=5$ and at $p=7$ for every positive integer $n$.
\end{proposition}
\begin{proof}[Proof of the consequence]
At $p=5$ the sign in Eq.~(2.24) is $(-1)^{(5-1)/2}=1$, and the right side is $-5E_2/72=5/72\equiv0\pmod5$. By (1), the left side $648^{n-1}(W(5n)-5W(n))/((5n)^3g_n)$ lies in $5\Z_5$. At $p=7$ the sign is $-1$. By (2), the left side is
\[
 \frac{648^{n-1}(W(7n)+7W(n))}{(7n)^3g_n}=-\frac1{648}\Big(\frac{648}{256}\Big)^{n}\frac{q_7(n)}{343}\equiv-\frac1{648}\pmod 7,
\]
because $648/256=81/32\equiv1\pmod7$ and $q_7(n)/343\in1+7\Z_7$. Finally $E_4=5$, and $-1/648\equiv-5E_4/72\pmod7$ because $648=9\cdot72$ and $1/9\equiv4\equiv25\pmod 7$.
\end{proof}
At $n=1$ the two assertions are the direct sums recorded in Section~\ref{subsec:648}: the five summands of $W(5)$ are $1,579,75,475,125$ modulo $625$, with sum $5$, and the seven summands of $W(7)$ are $1,356,525,777,1470,2352,2058$ modulo $2401$, with sum $336$.

\subsection{Coefficient bounds and the regular comparison at \texorpdfstring{$5$}{5} and \texorpdfstring{$7$}{7}}
The arguments from Sections~\ref{sec:digits}--\ref{sec:frob} used in the two lemmas below require the hypothesis $p>7$ only through the coefficient bounds of Lemma~\ref{lem:analytic} and Corollary~\ref{cor:est} and through properties of the punctures and exponents. We check both for the quartic ratio and for the central binomial cube, the second signature used in \hyperref[ext:quadratic-branch]{the quadratic variant of Section~\ref*{subsec:branch}}. In Lemma~\ref{lem:A-bounds} and its proof the letters $a,b$ denote the numerator and the denominator of a reduced fraction, as in Section~\ref{sec:digits}.

\begin{lemma}\label{lem:A-bounds}
Let $p\in\{5,7\}$ and let $g_k=(4k)!/(k!)^4$ or $g_k=\binom{2k}{k}^3$. Then $\Phi_0\in1+p^3x\A$ and $v_p([x^j]\Phi_0)\ge j/2$ for every $j$. For every digit $r$ write $\Phi_r=\Phi_0\Phi_r^\circ$ as in the proof of Corollary~\ref{cor:est}; then $v_p([x^j]\Phi_r^\circ)\ge j$. Consequently the conclusions of Corollary~\ref{cor:est} hold, $D_0\in1+p^3x\A$, and for every $f\in\A$ and $t\in\Z_p$ the coefficient of $x^j$ in $T_tf$ lies in $p^{\min(j,3)}\Z_p$ and has valuation at least $j/2$.
\end{lemma}
\begin{proof}
For both factorial ratios the bound for summand $s$ of \eqref{eq:log} is
\[
 \mathfrak b_s=s+v_p(\Sigma_s^*)-v_p(s)-\lfloor\log_p(s+1)\rfloor .
\]
Indeed the exponents $e_\ell$ and the powers of $\ell$ are integral, and the only denominators in the falling-factorial summation of $\Pi_s$ are integers between $1$ and $s+1$. At $5$, pairing $i$ with $5-i$ gives $\Sigma_1^*=5(1/4+1/6)=25/12$, and reduction in the cyclic group $\F_5^\times$ gives $\Sigma_s^*\equiv0\pmod5$ when $4\nmid s$. Thus for $s=1,\ldots,9$ the respective lower bounds on $\mathfrak b_s$ are
\[
 3,\ 3,\ 4,\ 3,\ 4,\ 6,\ 7,\ 7,\ 9 .
\]
For $s\ge10$, $v_5(s)\le s/5$ and $\lfloor\log_5(s+1)\rfloor\le(s+1)/5$ give $\mathfrak b_s\ge(3s-1)/5\ge(s+1)/2+1/4$. In both ranges $\mathfrak b_s\ge3$ and $\mathfrak b_s\ge j/2+1/4$ for $j\le s+1$. The coefficient of degree $j$ in $\Lambda^k/k!$, $k\ge1$, therefore has valuation at least $3k-v_5(k!)\ge3$ and at least $j/2+k/4-v_5(k!)\ge j/2$. This proves the two bounds for $\Phi_0=\exp\Lambda$ at $5$.

Let $p=7$. By \eqref{eq:log}, the summand of index $s$ of the logarithm of the zero digit has degree at most $s+1$ and coefficients of valuation at least $s+v_7(\Sigma_s^*)-v_7(s)-\lfloor\log_7(s+1)\rfloor$, with $\Sigma_s^*=\sum_{i=1}^6i^{-s}$. By the proof of Lemma~\ref{lem:analytic}, $\Sigma_1^*\in49\Z_7$ and $\Sigma_s^*\in7\Z_7$ for $s=2,\ldots,5$. The bound is therefore at least $3$ for $s=1,2$, at least $s+1$ for $3\le s\le5$, and at least $5$ for $s=6,7$. For $s\ge8$ use $v_7(s)\le s/7$ and $\lfloor\log_7(s+1)\rfloor\le(s+1)/7$; the bound is at least $(5s-1)/7\ge(s+1)/2+1$. In each range the bound is at least $j/2+1$ for every degree $j\le s+1$, and at least three. As in the proof of Lemma~\ref{lem:analytic}, $[x^j]\Lambda^k/k!$ has valuation at least $j/2+k-v_7(k!)\ge j/2$ and at least $3k-v_7(k!)\ge3$, so $\Phi_0\in1+7^3x\A$ and $v_7([x^j]\Phi_0)\ge j/2$.

For both primes $p>L$ in either signature, so \eqref{eq:digits} applies. In signature four $c_2=c_4=1$ and $c_3=0$, while in signature two $c_2=3$. Since $4r<p^2$ for $r<p$, the count of linear factors $1+bx/a$ in the middle product, with multiplicities, is
\[
 \begin{cases}
 \lfloor4r/p\rfloor=v_p((4r)!/(r!)^4),&d=4,\\
 3\lfloor2r/p\rfloor=v_p\big(\binom{2r}{r}^3\big),&d=2 .
 \end{cases}
\] Each of them has unit linear coefficient, and the factor $g_r$ supplies one power of $p$ for each. The remaining factors and the reciprocals of the denominator factors have their coefficients of degree $j$ in $p^j\Z_p$. Hence $v_p([x^j]\Phi_r^\circ)\ge j$. The consequences follow as in Corollary~\ref{cor:est}, Proposition~\ref{prop:kernel} and the first paragraph of Section~\ref{sec:finite}: $\Phi_r\equiv\Phi_r^\circ\pmod{p^3\A}$, the coefficient of degree $j$ in $f(px+r)$ lies in $p^j\Z_p$, and $D_0=\prod_{i\ge0}\Phi_0(p^ix)$ converges to an element of $1+p^3x\A$.
\end{proof}

\begin{lemma}\label{lem:A-regular}
Let $p\in\{5,7\}$ and take signature $d=2$ or $d=4$. Proposition~\ref{prop:kernel} at regular parameters, Lemma~\ref{lem:over} with its Gram identity, Lemma~\ref{lem:compare}, the first paragraph of the proof of Lemma~\ref{lem:geometric}, Lemma~\ref{lem:constant}, the first assertion of Lemma~\ref{lem:one-step-cm}, the identity $F_{\rm cl}(w)=\mathcal P(w,\omega)\Fr(\omega)\mathcal P(\omega,w)$ of Step~4 of its proof and Step~1 of the proof of Proposition~\ref{prop:eigenweight} hold with the same proofs, on the complement of the residue discs of $0,1,1/2,\infty$ in the $\tau$-line.
\end{lemma}
\begin{proof}
The proof of Proposition~\ref{prop:kernel} uses $p>L$, so that $\mathcal S\subset\Z_p$, and $D_0\in1+p^3x\A$; both hold by Lemma~\ref{lem:A-bounds}. The proof of Lemma~\ref{lem:over} uses only the bound $v_p([x^j]T_wx^i)\ge j/2$ of Lemma~\ref{lem:A-bounds} and a choice of $\varepsilon_{\rm oc}$ with $2p\varepsilon_{\rm oc}<1/2$. The Gram identity uses the oddness of $p$, the symmetry $\mathsf m(-1-y)=\mathsf m(y)$ and the convergence of the series $\Lambda_1$, which follows from the bounds in the proof of Lemma~\ref{lem:A-bounds}. In the proof of Lemma~\ref{lem:compare} the four punctures $0,1,1/2,\infty$ have distinct reductions because $p$ is odd, the exponents have denominators dividing four, which are prime to $p$, the discriminants $16\tau^2(1-\tau)^2$ and $\tau^2(1-\tau)$ of the Legendre and quartic models are units off the discs of $0$ and $1$, and the monodromy argument for absolute irreducibility does not involve $p$. The first paragraph of the proof of Lemma~\ref{lem:geometric} uses only Lemma~\ref{lem:compare} at a Teichm\"uller point $\omega_1$ for which $N\omega_1$ and $1-N\omega_1$ are units; such a point exists because the pairs $(64,256)$ reduce to $(4,1)$ modulo $5$ and $(1,4)$ modulo $7$, and for either scale exactly one nonzero residue class is excluded. The proof of Lemma~\ref{lem:constant} uses in addition only \eqref{eq:det}. The proof of the first assertion of Lemma~\ref{lem:one-step-cm} uses $p>7$ only to make the fibre smooth and its endomorphism unramified; these properties are checked for each fibre where the lemma is applied. The identity of Step~4 uses only that $w$ and $\omega$ are regular and lie in one residue disc. Step~1 of the proof of Proposition~\ref{prop:eigenweight} uses only the regularity of $w$ and the convergence of $U_{w/t}$, valid for every odd $p$.
\end{proof}
The fibre used below is $\tau=8/9$, for which $4\tau(1-\tau)=32/81$. Its short model $Y^2=\xi^3-\xi/9$ has $\Delta_0=4(-1/9)^3+27\cdot0^2=-4/729$. Its Weierstrass discriminant $-16\Delta_0=64/729$ agrees with $\tau^2(1-\tau)$ for the translated model $Y^2=X(X^2+X+2/9)$ and is a unit at $5$ and at $7$. The automorphism $(\xi,Y)\mapsto(-\xi,iY)$ is defined over $\Q_p(i)$, which equals $\Q_5$ at $p=5$ and is the unramified quadratic extension of $\Q_7$ at $p=7$. Its action on $H^1_{\rm dR}$ has the distinct eigenvalues $i$ on $[\eta]$ and $-i$ on $[\xi\eta]$. These are the eigenvalues of the automorphism $\phi_i$ of Section~\ref{subsec:648}. By the computation in that section, which is valid over $\Q$, the row $(1,7,0)$ spans the mixed line of $\phi_i^*$.

\subsection{The prime 5}\label{subsec:A-five}
At $5$ the parameter is regular and the regular argument applies. The last step obtains a fourth power of $5$ in place of the third by an explicit evaluation at four offsets.

\begin{proof}[Proof of Proposition~\ref{prop:648-small}(1)]
\emph{Step 1: regularity.} Here $w\equiv2\pmod5$, so its Teichm\"uller representative $\omega$ is a primitive fourth root of unity, and $1-N\omega\equiv1-z\equiv4\pmod5$ is a unit. Modulo $625$ one has $w\equiv462$, $\omega\equiv182$ and $u=w/\omega\equiv291$. Put $\widetilde f=U_uf$.

\emph{Step 2: the eigenrow.} By Lemma~\ref{lem:A-regular} and the paragraph preceding this subsection, the first assertion of Lemma~\ref{lem:one-step-cm} gives $(1,7,0)F_{\rm cl}(w)=\gamma(1,7,0)$ with $\gamma\in\Q_5^\times$. The Gram identity of Lemma~\ref{lem:over}, applied to this row, whose linear coordinate $7$ is nonzero, gives $\gamma\in\{5,-5\}$. As in Steps~1 and~2 of the proof of Proposition~\ref{prop:splitstep}, $\mathcal R_\omega(\widetilde f)$ is an eigenrow of $\Fr(\omega)$ with eigenvalue $\gamma$, and $\mathcal R_\omega((T_\omega-\gamma)\widetilde f)=0$.

\emph{Step 3: the sign.} By Lemma~\ref{lem:A-bounds} the coefficients of $T_\omega\widetilde f$ in degrees at least three lie in $125\Z_5$. The coefficient of $x^j$ in $\widetilde f$ is $(\log u)^j/j!+7(\log u)^{j-1}/(j-1)!$, and $v_5((\log u)^i/i!)\ge i-v_5(i!)\ge2$ for $i\ge2$; hence $\gamma\widetilde f$ has its coefficients of degree at least three in $125\Z_5$. As in Step~2 of the proof of Proposition~\ref{prop:splitstep}, $(T_\omega-\gamma)\widetilde f\in125\A$. At $x=0$ this gives $W(5)\equiv\gamma\pmod{125}$. Since $W(5)\equiv5\pmod{625}$, $\gamma=5$.

\emph{Step 4: one more digit.} Write $T_\omega\widetilde f=\Phi_0\mathsf V$ with $\mathsf V=\sum_{r<5}\omega^r\Phi_r^\circ(x)\widetilde f(5x+r)$. By Lemma~\ref{lem:A-bounds}, the coefficient of $x^j$ in $\mathsf V$ lies in $5^j\Z_5$, and $\mathsf V(0)=W(5)\in5\Z_5$; hence $\mathsf V\in5\A$. As $\Phi_0-1\in125\A$, one has $T_\omega\widetilde f\equiv\mathsf V\pmod{625\A}$, and $\mathsf V$ is congruent modulo $625$ to a polynomial of degree at most three. The coefficient of $x^j$ in $5\widetilde f$ lies in $625\Z_5$ for $j\ge4$, because $i-v_5(i!)\ge3$ for $i\ge3$ and both indices $j$ and $j-1$ are at least three. Thus $(T_\omega-5)\widetilde f$ is congruent modulo $625\A$ to a polynomial of degree at most three. Its values at $m=0,1,2,3$ are differences of
\[
 (T_\omega\widetilde f)(m)=u^{5m}\sum_{r=0}^{4}w^r\big(7(5m+r)+1\big)\frac{g_{5m+r}}{g_m},\qquad 5\widetilde f(m)=5u^m(7m+1),
\]
and both quantities reduce to $5,390,450,60$ modulo $625$. The Vandermonde determinant on the nodes $0,1,2,3$ is $12$, a unit. Therefore $(T_\omega-5)\widetilde f\in625\A$. Its remainder is zero by Step~2, so Proposition~\ref{prop:kernel} gives $(T_\omega-5)\widetilde f=625K_\omega[P]$ with $P\in\A$.

\emph{Step 5: telescoping.} Multiply the identity at $x=m$ by $g_m\omega^m$. As in Section~\ref{sec:finite}, $g_m\omega^m(T_\omega\widetilde f)(m)=\sum_{r<5}g_{5m+r}w^{5m+r}f(5m+r)$ and $g_m\omega^m\widetilde f(m)=g_mw^mf(m)$. By \eqref{eq:ratio}, $(m+1)^3g_{m+1}=N\mathcal H(m)g_m$, so $g_m\omega^mK_\omega[P](m)=m^3g_m\omega^mP(m)-(m+1)^3g_{m+1}\omega^{m+1}P(m+1)$. Summing over $0\le m<n$ gives
\[
 W(5n)-5W(n)=-625\,n^3g_n\omega^nP(n),
\]
which proves (1), including the values of $n$ with $5\mid ng_n$.
\end{proof}

\subsection{The prime 7}
At $7$ the parameter lies in the residue disc of the singular point $z=1$, where the regular quotient of Section~\ref{sec:quot} is not available over $\Z_7$. Proposition~\ref{prop:branch} replaces it. The operator $K_*$, the maps $\operatorname{quo}_*$, $\operatorname{rem}_*$, the loss $L_m$ and the series $G_\gamma$ are those of Section~\ref{subsec:branch}, with $p=7$, $w=1/648$ and $f(x)=7x+1$.

\begin{proof}[Proof of Proposition~\ref{prop:648-small}(2)]
\emph{Step 1: the hypotheses of Proposition~\ref{prop:branch}.} Take $t_*=-7/9$, which has valuation one. Then $z_*=1-t_*^2=32/81=Nw$ and $\tau_*=(1-t_*)/2=8/9$. By the paragraph preceding Section~\ref{subsec:A-five}, the fibre at $\tau_*$ is smooth, its automorphism $\phi_i$ is defined over the unramified extension $\Q_7(i)$ and has two distinct eigenvalues, and the row $(1,7,0)$ spans the mixed line. Lemmas~\ref{lem:A-bounds} and~\ref{lem:A-regular} supply the coefficient bounds and the results of Section~\ref{sec:frob} at $p=7$. Proposition~\ref{prop:branch} therefore gives $\gamma_*\in\Q_7$ with
\[
 \gamma_*^6=7^6\qquad\text{and}\qquad\operatorname{rem}_*(G_{\gamma_*})=0 .
\]

\emph{Step 2: coefficient bounds and the loss of precision.} For $\varkappa\in1+7\Z_7$ the coefficient of $x^n$ in $\varkappa^x$ has valuation at least $n-v_7(n!)\ge5n/6$. Put $g_*(x)=z_*^x(7x+1)$, so that $G_\gamma=G_{-7}-(\gamma+7)g_*$. Since $z_*-1=-49/81$, $v_7(\log z_*)=2$, and for $m\ge1$ the coefficient $[x^m]g_*=(\log z_*)^m/m!+7(\log z_*)^{m-1}/(m-1)!$ has valuation at least $2m-1-v_7(m!)\ge m/2$. With Lemma~\ref{lem:A-bounds} this gives $v_7([x^j]G_\gamma)\ge j/2$ for every $\gamma\in7\Z_7$. By \eqref{eq:loss}, $L_m\le v_7((2m)!)\le m/3$, so a term of degree $m$ of such a series contributes to the quotient and to the remainder with valuation at least $m/6$.

\emph{Step 3: a finite computation.} Evaluate $G_{-7}$ at the nodes $m=0,\ldots,23$ by $\Phi_r(m)=g_{7m+r}/g_m$, modulo $7^{10}$. Newton interpolation on these nodes loses at most $v_7(23!)=3$ digits. The terms of $G_{-7}$ of degree at least $24$ have coefficients of valuation at least $12$; reducing them modulo the monic polynomial $\prod_{m=0}^{23}(x-m)$ keeps this valuation, so they change the interpolating polynomial only modulo $7^{12}$, and by Step~2 they contribute valuation at least $4$ to the quotient and to the remainder. For $m<24$ the division loses at most $L_{23}=v_7(46!)-v_7(23!)=3$ digits. Thus the coefficients of $G_{-7}$ in degrees less than $24$ are obtained modulo $7^7$, and the quotient and the remainder modulo $7^4$. The monomial coefficients of $G_{-7}$ modulo $7^7$, from the constant term on, are
\[
 319676,\ 205800,\ 377643,\ 343343,\ 470596,\ 705894,\ 0,\ 0,\ \ldots .
\]
Descending division by $K_*$ gives
\[
 \operatorname{rem}_*(G_{-7})\equiv(0,0)\pmod{7^4},\qquad \operatorname{quo}_*(G_{-7})\equiv343\pmod{7^4}
\]
coefficientwise.

\emph{Step 4: the eigenvalue.} The remainder row of $g_*$ is congruent to $(1,0)$ modulo $7$. Indeed $\operatorname{rem}_*(1)=(1,0)$ and $\operatorname{rem}_*(x)=(0,1)$, the constant term of $g_*$ is $1$, its linear coefficient $\log z_*+7$ lies in $7\Z_7$, and in degree $m\ge2$ its coefficient has valuation at least $2m-1-v_7(m!)$, which exceeds $L_m=v_7((2m)!)-v_7(m!)$ because $v_7((2m)!)\le m/3<2m-1$. Applying $\operatorname{rem}_*$ to $G_{\gamma_*}=G_{-7}-(\gamma_*+7)g_*$ gives $0=\operatorname{rem}_*(G_{-7})-(\gamma_*+7)\operatorname{rem}_*(g_*)$. The first coordinate of $\operatorname{rem}_*(g_*)$ is a unit, so $\gamma_*\equiv-7\pmod{7^4}$. Write $\gamma_*=7\zeta$ with $\zeta^6=1$; then $\zeta\equiv-1\pmod{7^3}$, and $\zeta=-1$ because the sixth roots of unity in $\Z_7$ are pairwise incongruent modulo $7$. Hence $\gamma_*=-7$ and $G_{-7}=K_*q_7$ with $q_7=\operatorname{quo}_*(G_{-7})$, an element of $\A_{\Q}$ with $q_7-343\in7^4\A$.

\emph{Step 5: telescoping.} Multiply the identity $G_{-7}=K_*q_7$ at $x=m$ by $g_mw_0^m$. By \eqref{eq:Ggamma} the left side becomes $\sum_{r<7}g_{7m+r}w^{7m+r}f(7m+r)+7g_mw^mf(m)$. Since $(m+1)^3g_{m+1}w_0=g_m\mathcal H(m)$ by \eqref{eq:ratio}, the right side becomes $m^3g_mw_0^mq_7(m)-(m+1)^3g_{m+1}w_0^{m+1}q_7(m+1)$. Summing over $0\le m<n$ gives $W(7n)+7W(n)=-n^3g_nw_0^nq_7(n)$, which is (2) because $w_0=1/256$.
\end{proof}

\end{document}